\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\hypersetup{pdfauthor={Santiago Pineda Montoya},pdftitle={Adelic comparisons at prescribed means}}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}
\makeatletter
\renewcommand{\theintrotheorem}{\ifnum\value{introtheorem}>104 D\@Alph{\numexpr\value{introtheorem}-104\relax}\else\ifnum\value{introtheorem}>78 C\@Alph{\numexpr\value{introtheorem}-78\relax}\else\ifnum\value{introtheorem}>52 B\@Alph{\numexpr\value{introtheorem}-52\relax}\else\ifnum\value{introtheorem}>26 A\@Alph{\numexpr\value{introtheorem}-26\relax}\else\Alph{introtheorem}\fi\fi\fi\fi}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\newtheorem{hyp}[thm]{Hypothesis}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cC}{\mathcal C}

\newcommand{\one}{\mathbf 1}
\newcommand{\Sp}{\mathsf S}
\newcommand{\V}{\mathsf{Vect}_K^{\mathrm{fd}}}
\newcommand{\gr}{\mathsf{Gr}^{b}_{\Gamma}}
\newcommand{\ord}{\preccurlyeq}
\newcommand{\bp}{\boxtimes}
\newcommand{\pow}[2]{#1^{\boxtimes #2}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ch}{\operatorname{Hom}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\E}{\mathbb E}
\newcommand{\Hh}{\mathcal H}
\newcommand{\Pp}{\mathcal P}
\newcommand{\Bb}{\mathcal B}

\newcommand{\ph}{\Phi_{f,\ell}}
\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\OAI}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1/paper.pdf}{OpenAI Math Release}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=2pt}
\makeatletter
\let\MSauthors\@setauthors
\def\@setauthors{\MSauthors\par\vspace{2pt}\centerline{\normalfont\small\scshape Research Manuscript}\par\nobreak\vspace{2pt}
\centerline{\normalfont\small\href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}}}
\makeatother
\title[Adelic comparisons at prescribed means]{Adelic comparisons at prescribed means}

\author[S. Pineda Montoya]{Santiago Pineda Montoya}

\address{Independent Researcher, Medellín, Colombia}
\date{December 31, 2026}


\begin{document}
\begin{abstract}
We compare geometric and local tensor profiles at a prescribed mean degree. The results distinguish the choice of a simultaneous law from the use of an already prescribed one. We prove a sufficient correction criterion for a face of the support coupled to independent edges. It applies to a triangular network with a one-dimensional kernel generated by a matrix of rank two. We also give finite precision tests and comparisons on curves. We classify integral characters of filtered free lattices with free graded pieces and compute the optimal distortion for the resulting tilted prices. For a fixed law, common projections below a sharp rank can make every projected arithmetic loss small while a single prescribed mean has arbitrarily large simultaneous losses. We determine the minimum support and alphabet for hiding simultaneous losses, and the exact rank required to preserve the summed optimum.
For arbitrary three-site tensors on a line we compute the geometric value from successive expansion ratios. A simultaneous estimate gives the full half correction for balanced ratios and a quantified loss in general.
\end{abstract}
\maketitle
\begingroup\small
\tableofcontents
\endgroup

\section{Introduction}\label{s:intro}

Optimizing at different degrees at different places can destroy the relation between local prices. We fix a common mean and study the savings that remain available under this constraint. Section~\ref{new:half} isolates the contribution of extra independent wires. The resulting sufficient condition keeps the original law throughout the computation.

\subsection{Conventions and main results}

Let $K$ be a field, $k\ge2$, and $\cC$ an essentially small additive
$K$-linear symmetric monoidal category with biadditive $K$-bilinear tensor
product and nonzero unit $\one$. A state has the form
$T:\one\to X_1\otimes\cdots\otimes X_k$. We write $T\ord U$ if one
morphism at each site takes $U$ to $T$. The semiring $\Sp_k(\cC)$
uses mutual restriction, direct sum in disjoint blocks at all sites and
sitewise product $\bp$. Write $\Delta_k(\cC)$ for the zero- and
unit-preserving monotone homomorphisms to $\R_{\ge0}$, with pointwise topology.

Let $\Gamma$ be an abelian group and let $b:\Gamma^2\to K^\times$ be a
bicharacter satisfying $b(g,h)b(h,g)=1$. In $\gr\cC$ objects have finite
degree support, morphisms preserve degree and a crossing contributes
$b(g,h)$ times the original symmetry. Put
\[
 L=\ker\bigl(\Gamma^k\xrightarrow{\ \sum\ }\Gamma\bigr),\qquad
 L^*=\ch_{\rm Ab}(L,\R).
\]
Write $T_a$ for the state in $\cC$ obtained by projecting to the tuple
$a\in L$ and removing its degree labels. Let $E_a$ have the unit at each
site in degree $a_i$ and the unit state. Here $L^*$ has the topology of pointwise convergence. The support of
$T$ consists of the tuples with $T_a\ne0$. An empty nonnegative maximum is zero.

Cut ranks are insensitive to denominators. To compare the same
tensor at different places we must keep track of which degree
is being tested before taking the local optimum. Optimizing
independently could put the archimedean and finite contributions
on different faces of the support. We fix the mean degree $q$
and record the loss at each embedding and the corresponding
coordinate scale at each finite place. We write $\pow Tn$ for
the power in the sitewise product, using the prescribed crossing
to group the $n$ copies at each site. A cut partitions the sites
into two nonempty parts. Its matrix is obtained by first permuting
the legs with the prescribed symmetry, then using the two parts
for rows and columns. All logarithms are natural.

Let $K$ now be a number field, $T\ne0$ a graded tensor in homogeneous
coordinate bases and $b$ valued in roots of unity. For
$A=\supp T=\{a:T_a\ne0\}$, take $V=\langle A\rangle_{\Z}\otimes_{\Z}\R$
and $Q_T=\conv\{\bar a:a\in A\}$, where bars denote the map to $V$.
Choose any norm on $V$. The neighborhoods used below are independent of
this choice in the limit, since $A$ is finite and all norms on its real
span are equivalent. The index $a$ in a power runs through sums of $n$
support elements. The normalization by the positive integer $n$ places
each resulting mean in the same polytope $Q_T$.

For a logarithmic cost $\Pi$ on ordinary tensors put
\begin{equation}\label{eq:profileintro}
 h_\Pi(q)=\lim_{\delta\downarrow0}\ 
 \sup_{\substack{n\ge1,\ B=(\pow Tn)_a\ne0\\
                  \|\bar a/n-q\|<\delta}}\frac{\Pi(B)}n,
 \qquad q\in Q_T .
\end{equation}
When several arrays occur we retain a second subscript
$h_{\Pi,T}$ for the array defining the profile. The price $H$
will be geometric and the price $P_v$ local at $v$. We write
$\Hh_T=h_{H,T}$ and $\Pp_{v,T}=h_{P_v,T}$, suppressing $T$
when fixed. Use $d=[K:\Q]$, $n_v=[K_v:\Q_p]/d$ at $v\mid p$, and
$|p|_v=p^{-1}$. For each embedding $\sigma:K\hookrightarrow\C$ define
\begin{align}
 \mu_{\sigma,a}&=\frac{\|\sigma T_a\|_{\rm F}^2}{\|\sigma T\|_{\rm F}^2},
 &I_\sigma(q)&=\sup_{\theta\in V^*}
 \left(\theta(q)-\log\sum_{a\in A}\mu_{\sigma,a}e^{\theta(\bar a)}\right),
 \label{eq:rate}
\end{align}
using the Frobenius norm. At a finite place let $m_v$ denote the maximum
absolute value of the coordinates. Write
\begin{align}
 c_v(q)&=\max\left\{\sum_a t_a\log m_v(T_a)\ \middle|\
   t_a\ge0,\ \sum_a t_a=1,\ \sum_a t_a\bar a=q\right\},\label{eq:roof}\\
 \Bb_T(q)&=\frac1d\sum_\sigma
  \left(\log\|\sigma T\|_{\rm F}-\tfrac12 I_\sigma(q)\right)
       +\sum_{v\nmid\infty}n_v c_v(q).\label{eq:budget}
\end{align}
Only finitely many terms in the last sum can be nonzero. In fact
every nonzero coordinate is a unit outside a finite set of places,
where every nonempty block has maximum norm one. For an ordinary
nonzero array $Y$ put $h_\infty(Y)=d^{-1}\sum_\sigma
\log\|\sigma Y\|_{\rm F}$. This convention retains every embedding
separately, including both members of each complex conjugate pair.

At a finite place the nonzero elementary divisors are the diagonal
entries of a Smith form with respect to the chosen local lattices.
One can first clear a common denominator, take Smith form over the
valuation ring and then divide the entries by that denominator.
Their absolute values are independent of the unit factors. This
convention retains the scale of the block in the local comparison.

\begin{introtheorem}[Adelic comparison at a fixed mean degree]\label{D}
Use the preceding data, $q\in Q_T$, $\lambda>0$, and put
$\Hh=h_H$, $\Pp_v=h_{P_v}$. Then the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For any fixed nontrivial cut and $w>0$, apply to each ordinary
block $B$ its cut matrix. Let $r$ be its rank and $s_{v,j}$ the absolute
values of its nonzero local elementary divisors. Set
\[
 H(B)=w\log r,\qquad P_v(B)=w\log\sum_{j=1}^r s_{v,j}^{\,\lambda/w}.
\]
One has the unconditional estimate
\[
 0\le\sum_{v\nmid\infty} n_v
 \bigl(\Hh(q)-\Pp_v(q)+\lambda c_v(q)\bigr)
 \le\lambda\left(\Bb_T(q)-\frac{\Hh(q)}{2w}\right).
\]
The coefficient $1/2$ of $\Hh(q)/w$ is best possible.
\item For distinct sites in the plane suppose the simultaneous comparison
law in Hypothesis~\ref{hyp:atg} holds. For its geometric $H$ and random
local $P_v$ at scale $\lambda$, with expectation conditional on $v$, one has
\[
 0\le\sum_{v\nmid\infty}n_v\,\E_v
 \bigl[\Hh(q)-\Pp_v(q)+\lambda c_v(q)\bigr]
 \le\lambda\Bb_T(q).
\]
\end{enumerate}
Each parenthesized defect is nonnegative in its own setting. Both
bounds are invariant under $T\mapsto zT$ for $z\in K^\times$.
\prooflink{s:adelic}
\end{introtheorem}

Scalar invariance removes one ambiguity in representing an
arithmetic state. An arbitrary change of homogeneous basis also
moves the lattice. Applying a change and its inverse gives a local
distortion bound in which scalar rescalings cost zero. This will
be our first test for comparing different realizations.

\begin{introtheorem}[Lattice change]\label{E}
In either setting of Theorem~\ref{D}, write
$\mathcal L_v(T,q)=\Hh(q)-\Pp_v(q)+\lambda c_v(q)$.
For any tuple of invertible degree-preserving matrices $g_i$ over $K$,
at each fixed local functional in the stated comparison,
\[
 \left|\mathcal L_v((\otimes_i g_i)T,q)-\mathcal L_v(T,q)\right|
 \le\lambda\sum_i\log\big(m_v(g_i)m_v(g_i^{-1})\big).
\]
Here $m_v$ is the maximum entry norm, also for matrices.
The coefficient one is sharp uniformly in the dimensions, already
for two sites with neutral degrees. A sharper bound retaining $q$
is given in \eqref{eq:dist}.
\prooflink{s:lattice}
\end{introtheorem}

\subsection{Planar networks and connected symmetries}
The two parts of Theorem~\ref{D} differ by a rank correction.
To see where an analogous saving could come from in the plane,
start with a network whose labels are explicitly shared. Each edge
then supplies a probability distribution. We will charge for the
entropy of each distribution and for the arithmetic size of the
local column flags.

Let $S$ be the finite set of distinct site positions in the plane.
For a nonempty $e\subseteq S$ write
\[
 W(e)=\frac12\int_0^{2\pi}\max_{x\in e}
               \langle x,(\cos t,\sin t)\rangle\,dt .
\]
In particular a pair has width equal to its Euclidean distance.
Put $w=W(S)$ and $w_e=W(e)$. On the full set of sites each price
$\Pi$ is additive on products and obeys
$\exp(\Pi(B\oplus C)/w)=\exp(\Pi(B)/w)+\exp(\Pi(C)/w)$.
It is monotone for local maps, with integrality required at a
finite place. The scalar rule adds $\lambda\log|z|_v$ to the
local price under nonzero scaling by $z$ and leaves the geometric
price unchanged. We use measurable evaluations for the random
local prices. Write
$\mathfrak D_T(q)=\sum_{v\nmid\infty}n_v\E_v\mathcal L_v(T,q)$.
For the next result we only require the ordinary local and geometric
rules, the scalar rules, the pointwise bound
$P_v(Y)\le H(Y)+\lambda\log m_v(Y)$ for nonzero $Y$, and the
normalization of a diagonal of size $m$ on $e\subset S$ at
$W(e)\log m$ for both prices. We require no global height inequality.
The laws may be point masses. In particular the theorem is an
implication for every such choice of prices. It does not construct
the simultaneous law.

A hypergraph on $S$ has a finite nonempty list of labelled edges
$e$, possibly repeated, of size at least two. On each edge take a
diagonal with finite nonempty alphabet $Z_e$ and balanced
degree tuple $a_e(z)$ on label $z$, extended by zero to $S$. Form their
graded product $R$. At every site $i$ apply any injective degree-preserving
linear map $g_i$ in homogeneous bases, and put $T=(\otimes_i g_i)R$.
Let $s(t)=-\sum_z t(z)\log t(z)$ with $0\log0=0$.
For edge distributions $t=(t_e)_e$, each input column of $g_i$
has the product probability of its incident letters. Within each
degree order these columns by decreasing probability. For each
nonempty prefix take the projective height of the vector of maximal
minors of its column matrix, using Euclidean norms at infinity and
maximum norms elsewhere. Weight that height by the difference
between the probabilities of the last column of the prefix and
the next column, with a final zero appended. Denote the sum over
all prefixes, degrees and sites by $L_g(t)$. The formula and
independence of choices at ties are given in \eqref{eq:flagheight}.

\begin{introtheorem}[Graded hypergraph networks]\label{F}
For $q\in Q_T$ let $t=(t_e)_e$ maximize
$\sum_e W(e)s(t_e)$ over probability vectors with
$\sum_{e,z}t_e(z)\bar a_e(z)=q$. Then
$\Hh_T(q)=\sum_e W(e)s(t_e)$. Suppose that at least one of the
following conditions holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Some $b_i\ge0$ satisfy $W(e)=\sum_{i\in e}b_i$ for every edge.
\item The uniform edge distributions realize the given mean.
\end{enumerate}
With the nonnegative height $L_g(t)$ of \eqref{eq:flagheight} one has
\begin{equation}\label{eq:F}
 0\le\mathfrak D_T(q)\le
 \lambda\left(\Bb_T(q)-\tfrac12\sum_e s(t_e)-L_g(t)\right)
 \le\lambda\left(\Bb_T(q)-\frac{\Hh_T(q)}{2W(S)}\right).
\end{equation}
Condition \textup{(i)} always holds on three planar sites. Condition
\textup{(ii)} includes all ungraded networks. The last coefficient
$1/2$ is optimal in this class.
\prooflink{s:net}
\end{introtheorem}

There is a complementary test for tensors without a given hypergraph
presentation. For an ordinary placed array $Y$, pair disjoint designated
legs of equal dimension $D_j$ within each pair. Move the first and
second members by opposite vectors of length $g>0$ (the direction
can depend on $j$), obtaining $Y_g$. Set
\[
 A_0=\sum_j\log D_j,\qquad m_g=H(Y)+2gA_0-H(Y_g).
\]
The common use of all placements in the next result is essential.

\begin{introtheorem}[A finite set of primes and a saturated displacement]\label{G}
Assume the simultaneous comparison on all placements, including
translation invariance, as in Section~\ref{s:bridge}. For integral
$Y\ne0$ and a finite set $B$ of rational primes containing $2$,
\begin{align*}
 \sum_{p\in B}\sum_{v\mid p}n_v\E_v[H(Y)-P_v(Y)]
 &\le \lambda\big(h_\infty(Y)-A_0/2\big)+|B|m_g
 +\frac{\lambda^2\log2}{2g}A_0 .
\end{align*}
If $m_g\to0$ along displacements with $g\to\infty$, the full sum is
at most $\lambda(h_\infty(Y)-A_0/2)$. In particular one obtains the
coefficient $1/2$ of $H(Y)/W(S)$ whenever $H(Y)\le W(S)A_0$ as well.
\prooflink{s:bridge}
\end{introtheorem}

A third route applies when a presentation is known but injectivity
fails at a vertex. For a triangle, suppose the map at $A$ kills
exactly $U\otimes V$ on its two edge factors and the other maps
are injective. Under the simultaneous law, Theorem~\ref{t:qbound}
gives a numerical test and Corollary~\ref{c:qsize} proves the
half correction in three dimension ranges. These include edges
of sizes $4,4,3$ when one decomposable direction is killed at
the vertex incident to the two edges of size four.

\subsection{Finite precision at a nonarchimedean place}
The scalar data entering a comparison may themselves be known only
to finite precision. In the next statement the price scale is $w$
and $\eta=\lambda/w$. A primitive block is an integral nonzero
block with at least one unit entry. Witt length $m$ over a finite
residue field records the coefficients modulo $p^m$ in the
unramified valuation ring. The effective presentation permits
first-order valued-field conditions with algebraic constants
specified by polynomials and isolating residue balls.
\begin{introtheorem}[Least precision for all cuts]\label{AJ}
Fix the effective data of Section~\ref{s:witt7}, in particular
primitive block support, a definable family over a fixed finite
unramified extension of $\Q_p$, algebraic $p^\eta$ with $\eta>0$
and algebraic $C>1$. The least positive Witt length ensuring error
at most $w\log C$ for every mean and every chosen cut is computable
without rank input. Under the hypotheses of Section~\ref{s:wittall7}
strict uniform bounds over integral prices admit finite certificates.
\prooflink{s:wittall7}
\end{introtheorem}

The last statement uses compactness of a character space.
Equality with the requested threshold requires separate care.
For cuts we retain the joint valuations of the minors and can
perform the exact comparison.

We turn to the arithmetic meaning of a degree. At a fixed mean
let $\mathcal A$ be the sum of expected local losses divided
by scale in the limit of small positive scale, with the scalar
content removed as in Proposition~\ref{ar14:scales}.
Here and in Theorem~\ref{BU} we assume the simultaneous
comparison and scale properties specified there.

\begin{introtheorem}[The arithmetic information lost by forgetting degree]\label{BT}
On an equilateral triangle there are pairs $T^+,T^0$ with
identical underlying integral arrays and identical supported
degree tuples. Zero is an interior mean relative to their
polytope. Every nonzero elementary divisor of every cut of
every occupied block of every power is a unit. Nevertheless,
along even $n\to\infty$ the construction gives
\[
  \mathcal A_{T^+}(0)\sim n\log 2,\qquad
  \mathcal A_{T^0}(0)+\mathcal A_{T_{\rm ord}}(0)=o(1),
\]
where $T_{\rm ord}$ is the same array without its grading.
\prooflink{ar14:sec}
\end{introtheorem}

The inputs to the ungraded comparison in this example agree
entry by entry. Thus the restricted observations cannot
determine the answer even up to bounded additive error.
The same distinction matters for a varying tensor. An estimate
for the exceptional fibers of a polynomial family becomes
an estimate for the losses of its integer values.

For a specialization at $t$, write $D(t)$ for the sum over finite
places of $n_v$ times the expected right limit, as $\lambda$ tends
to zero, of the difference of geometric and local profiles divided
by $\lambda$. Both profiles use $T(t)$ at the given mean. This is
the loss before including the roof $c_v(q)$. Exceptional values of
$t$ at which the support changes are excluded.

\begin{introtheorem}[Contacts and prime sums]\label{BU}
For the integral polynomial family $T(U)$ of degree at most
$d$ and mean $q$ in Theorem~\ref{li14:arith}, let $\tau_x(q)$
measure the least normalized jet order carrying the full generic
price. The sum of these orders over the projective line is at
most $d$. For any finite set $A$ of algebraic integers and the
uncorrected first-order loss $D(t)$ at integer $t$,
\[
 \sum_{\alpha\in A}\tau_\alpha(q)
 \le\liminf_{|t|\to\infty}\frac{D(t)}{\log|t|}
 \le\limsup_{|t|\to\infty}\frac{D(t)}{\log|t|}
 \le d-\tau_\infty(q).
\]
Equality of the outer quantities gives the individual local
contact formula in weighted mean.\prooflink{li14:sec}
\end{introtheorem}

The geometric inequality on the line is independent of the
number-field hypothesis. It extends to nondiscrete valuations.
The reason is that a single element in the span of the
coefficients controls every place and every scale on a block.

\begin{introtheorem}[A geometric product formula]\label{BV}
Over any field extension of algebraically closed constants
of characteristic zero equipped with a measurable product
formula trivial on the constants as in Theorem~\ref{li14:all},
every ordinary spectral character on the constants has greatest
extensions satisfying simultaneous comparison. The inequality
integrates the pointwise supremum of the normalized defects
over all positive scales and holds at every prescribed mean.
\prooflink{li14:global}
\end{introtheorem}

The correction from the Euclidean norm at infinity poses a
different problem. For a fixed system of additive widths we
construct the prices from a local envelope and an estimate
on the dimensions of exceptional subspaces. The slope assumption
used below is subadditivity of the maximal slope of a tensor
product of two Hermitian bundles. Slopes are normalized degrees
divided by ranks and one takes the supremum over nonzero
subspaces with induced metrics. The precise norms are fixed
before \eqref{pl14:CY}.

\begin{introtheorem}[An optimal half for a choice of prices]\label{BW}
Fix a number field, a triangle of distinct planar points
and a positive scale. Assume the maximal-slope bound
\eqref{pl14:CY} for two factors over the number field and
its finite extensions. There exist one geometric price and
local probability laws, common to all formats, all graded
arrays as in Theorem~\ref{D} and all means on this triangle,
such that
\[
 0\le\mathfrak D_T(q)\le
   \lambda\big(\Bb_T(q)-\Hh_T(q)/(2W(S))\big).
\]
The coefficient $1/2$ is optimal. The result extends to fixed
systems of additive widths under the corresponding slope
hypothesis.\prooflink{pl14:sec}
\end{introtheorem}

For an application to classical exponential sums we include an
independent comparison. In particular one can isolate which
gain is still present without any comparison law. We write
$\operatorname{bias}_p$ for the normalized complete exponential
sum and $\operatorname{GR}_p$ for geometric rank after reduction.

\begin{introtheorem}[A product of exceptional primes]\label{BX}
Let $0<c\le1$, $0\le b<1$ be fixed. For integral trilinear
forms $T$ with dimensions at most $N$ and complex asymptotic
subrank at least $cN$, uniformly as $N\to\infty$,
\[
 \prod_{\substack{p\ {\rm prime}\\
       \operatorname{bias}_p(T)\ge p^{-N^b}\ \text{or}\
       \operatorname{GR}_p(T)\le N^b}}p
 \le\|T\|_{\rm F}^{\,1+O_{b,c}(1/\log N)}.
\]
The limiting exponent is optimal. This result uses neither
simultaneous comparison nor tensor semistability.
\prooflink{sv14:sec}
\end{introtheorem}

The proof uses the slice estimates of Cohen and Moshkovitz
\cite{ar14:CM} and Lampert \cite{ar14:Lam}. The stronger
weighted statement in Theorem~\ref{sv14:main} retains prime
powers and admits a blockwise version. The improvement due
to \eqref{pl14:CY} is stated separately there.

\subsection{The half correction without tensor semistability}
The entropy price in Theorem~\ref{BW} is the maximum weighted
sum of the marginal entropies in the complex orbit closure.
The following two results specify how much of the comparison
we can recover without either the slope hypothesis or the
simultaneous inputs in Theorem~\ref{BT}. They use the support
theorem of Sakabe, Do\u{g}an and Walter \cite{pl14:SDW} and
the absolute minimum inequality of Gaudron and R\'emond
\cite{sc14:GR}.

\begin{introtheorem}[A common law and an arithmetic separation]\label{BY}
On a fixed triangle one can prescribe that entropy price and
construct laws for every scale with the uncorrected simultaneous
comparison on this placement. Under a common coupling the
normalized losses at each prime have an $L^1$ limit at zero.
Write $\mathcal A^*$ for the sum of the expected limits with
the weights of Theorem~\ref{D}. The pair of arrays of
Theorem~\ref{BT} satisfies, at $n=216$, $R=n^6$ and $M=2^n$,
\[
 \mathcal A^*_{T^+}(0)>142.2,\qquad
 \max(\mathcal A^*_{T^0}(0),\mathcal A^*_{T_{\rm ord}}(0))
     <0.01330 .
\]
The estimate at algebraic contacts in Theorem~\ref{BU} also
holds for the corresponding uncorrected first-order losses.
\prooflink{pl14:sec}
\end{introtheorem}

The filtration behind the normalization of a diagonal applies
more generally when each site can distinguish its local letters
by weights. We call the support tight when these weights can be
chosen integral, injective at each site and with sum zero on
each supported tuple.

\begin{introtheorem}[Tight supports and local valuations]\label{BZ}
The laws of Theorem~\ref{BY} can be chosen so that all graded
tensors tight in their given bases satisfy the sharp half
correction at every mean, also at first order. For an ordinary
tight array $U$ with a unique maximizing support distribution
$p$ for the weighted marginal entropies, the expected first-order
loss before removing content is exactly
$-\sum_a p_a\log|U_a|_v$ at each finite place. The conclusions
extend to fixed systems of additive widths.
\prooflink{pl14:tight}
\end{introtheorem}

For a primitive integral weighted $W$ tensor on an equilateral
triangle this reads $\operatorname{ord}_\ell(xyz)\log\ell/3$
at every prime $\ell$. This tensor already falls outside the
injective network condition of Theorem~\ref{F}. The price
selection for Theorem~\ref{BZ} is part of its conclusion.

At a fixed mean there is a positive result about local
prices. The prescribed rules must allow translations, new sites
and the wires used to transport letters.

\begin{introtheorem}[A sharp half for prescribed prices]\label{CD}
Let one distinguished site record the joint assignment and
each observer on a line through that site read a function of
the corresponding line record. Allow arbitrary nonzero joint
coefficients and homogeneous injections at the observers.
For full product support, and more generally under the
product maximizer condition of Theorem~\ref{line15:plane},
every simultaneous law satisfying its rules gives
\[
 \sum_{v\nmid\infty} n_v\sup_{\lambda>0}
  \left(\frac{\Hh_T(q)-\Pp_{v,\lambda,T}(q)}{\lambda}
                        +c_{v,T}(q)\right)
       \le \Bb_T(q)-\frac{\Hh_T(q)}{2W(S)} .
\]
On one line the coordinate version gives exact prices at
every scale for arbitrary incidence relations.\prooflink{line15:sec}
\end{introtheorem}

For free degrees and the ordinary symmetry the power formula overlaps
exactly with the coefficient limit of \cite[Proposition 2.5]{Sim} for
monomials marking homogeneous blocks. The height estimate with Newton
cuts in \cite[Theorem 2.11]{Sim} is a further antecedent. Our comparison
retains a prescribed mean degree on both sides, even when the local
optimum occurs elsewhere. The matrix proof develops the rank term
of Bost and Chen \cite[Proposition 4.2, (53)]{BC} and its antecedent
in Bost and K\"unnemann \cite[Proposition 3.4.1]{BK} together with
local elementary divisors. The integral tensor semirings of Sheshadri
\cite[\S\S2--3]{Sh} address a different restriction problem over rings.
We make no claim of priority for the decomposition method, the Gauss
extension, the rank profile matrix or the underlying arithmetic comparison
law. For Theorem~\ref{F} and Theorem~\mbox{A~\cite{companion2}} we discuss tight support,
the adelic bridge and the invariant valuation cone at the points of
use. The program of constructing simultaneous motivic realizations
remains open. Section~\ref{s:witt} gives a uniform local precision
estimate for truncated coordinates, including Witt vectors.

The product rule of Theorem~\ref{r18:balance} supplies simultaneous maximizing marginals for overlapping components. The application in Corollary~\ref{r18:stars} retains the prescribed comparison law.

Section~\ref{r19:integral} returns to finite places. It gives an exact comparison constant for tilted prices on filtered lattices and distinguishes integral splittings from arbitrary rational sections.

To compare the graded and ordinary measurements with the same inputs,
we keep both the price and its scale fixed. A change of grading is
applied simultaneously at every site.

\begin{introtheorem}[Loss of arithmetic information under projection]\label{CQ}
Take ordinary symmetry, $k$ sites, degrees in $\Z^d$, and
$0\le r<\min(d,k-1)$. Fix $w,\lambda>0$, a nonempty finite
set of rational primes $S$ and $B,\epsilon>0$. There is a primitive
integral diagonal over $\Q$ with zero coordinate roof at each finite place
such that for every choice of prices obeying the sum, product
and scalar rules of Theorem~\ref{D}, the following hold.
At a single mean the normalized defect exceeds $B$ at every
$p\in S$. After each common regrading $\Z^d\to\Z^r$ the sum over
all primes of the largest defect at any projected mean is below
$\epsilon$. The same estimate holds for tilted defects.
\prooflink{tilt20:sec}
\end{introtheorem}

Here the ordinary measurement is included by taking the zero map.
The loss is uniform over the indicated laws, including the
deterministic cut measurements.

The size of the diagonal in Theorem~\ref{CQ} can now be optimized.
A degree counts once even if it carries several letters. A letter
uses one separate basis vector at each site. For $B\ge\epsilon>0$
write $q=\binom{r+2}{2}$, $R=\lfloor e^{B/w}\rfloor+1$ and
$s=|S|$.

\begin{introtheorem}[Minimum support and minimum alphabet]\label{ad21:CY}
Among integral diagonals as in Theorem~\ref{CQ}, the minimum
number of occupied degrees is $q+1$. The minimum number of letters
is attained on that many degrees and is given exactly by
\eqref{ad21:min}. For fixed $r$ its asymptotic value as $B/w\to\infty$
is
\[
           (1+o(1))\frac{\exp(B/w)}{1-\exp(-\epsilon/(sw))}
\]
uniformly for $0<\epsilon\le\min(B,sw)$. If every vertex is required
to have zero defect at every prime, the minimum number of degrees is
$q+2$. In that case one fixed set of degrees works for all $B$ and
$\epsilon$, with the large simultaneous defect at its relative
interior point zero.
\prooflink{ad21:sec}
\end{introtheorem}

Only the ordinary diagonal price rules enter these minima.
In particular they apply to the unconditional cut prices of
Theorem~\ref{D}\textup{(i)}.

One can keep a neutral tensor intact during elimination. This
removes the need for separating weights on its support. The
price of doing so is controlled by the elementary divisors of
whole blocks of columns. At the embeddings a condition on the
ordinary one-site Gram matrices can eliminate the remaining loss.

For the next statement we use $L_{\rm core}$ for the expanded
flag height, to distinguish it from the distance $L$ on a line.
At a given site the one-site Gram matrix is the product of the
flattening there with its conjugate transpose.

\begin{introtheorem}[A correction without a support condition]\label{ade26:main}
Use the prescribed law of Hypothesis~\ref{hyp:atg} and the
edge normalizations and ordering hypotheses of Theorem~\ref{F}.
Let $X$ be any nonzero neutral tensor with scalar one-site Gram
matrices at every embedding. Apply degree-preserving injections
to the product of $X$ and the independent edges. If these
injections have integral left inverses and integral entries at
all finite places, the half correction holds whenever
\[
                 \sum_e(w-w_e)s(t_e)+2wL_{\rm core}\ge H(X).
\]
Here $t$ maximizes the edge price at the prescribed mean and
$L_{\rm core}\ge0$ is the flag height with each incident label repeated
once per core letter and its weight split equally. For arbitrary
injections the same test holds with $L_{\rm core}$ replaced by
$L_{\rm core}-\eta_{\rm spread}$, where $\eta_{\rm spread}$ is
the finite sum denoted by $\eta$ in \eqref{ade26:spread}. A stronger test
in Section~\ref{ade26:sec} allows arbitrary Gram matrices.
\prooflink{ade26:sec}
\end{introtheorem}

For three collinear sites Theorem~\ref{ade26:rect} supplies
a core saving of $\tfrac12\log\min(m,n)$ for rectangular
middle slices with dimension expansion ratio $m/n$. Its proof
uses an auxiliary support of size at most $m^N+n^N-1$ on
the $N$th power.

An expansion filtration removes the full-expansion hypothesis
from the computation of the three-site geometric price. For
middle slices $M_a:V\to U$, the expansion of a nonzero subspace
$D$ is $\dim(\sum_a M_a D)/\dim D$. At each step take the largest
subspace minimizing this ratio, remove it and its joint image by
passing to the two quotients, and iterate. The lemma in
Section~\ref{r30fxi:line} proves that this prescription is unique.
\begin{introtheorem}[A formula on the line]\label{introXI30}
For a nonzero tensor at $-L,0,R$ with $L,R>0$ use the line
prices of Section~\ref{r30fxi:line}. Compress the ends and
filter the middle slices by the successive largest minimum
expansion subspaces. Let $m_j,n_j$ be the output and input
dimensions of the successive quotients, $w=L+R$, and
$z_j=m_j^{L/w}n_j^{R/w}$. Then
\[
             H(X)=w\log\sum_j z_j .
\]
The prescribed half correction holds if
$\sum_j z_j\log(m_j/n_j)=0$. Theorem~\ref{r30fxi:correction}
gives a bound even without balance.\prooflink{r30fxi:line}
\end{introtheorem}

\section{Proof strategy and dependencies}\label{s:dep}

Arrows trace the inputs to each conclusion. Dashed frames identify external inputs and dotted frames signal hypotheses.

\tikzset{boxstep/.style={draw,rounded corners=1.8pt,thin,align=center,font=\small,
text width=3.85cm,minimum height=10mm,inner sep=3pt},
main/.style={boxstep,very thick,fill=black!6},ext/.style={boxstep,dashed,draw=citeblue},
cond/.style={boxstep,draw=linkred,densely dotted,thick,fill=linkred!3},
dep/.style={-{Stealth[length=1.9mm]},line width=.55pt}}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=4.85cm,y=1.65cm]
\node[boxstep] (sq) at (0,0) {Block bounds\\Lemmas~\mbox{4.1~\cite{companion1}}, \mbox{4.2~\cite{companion1}}};
\node[boxstep] (norm) at (1,0) {Coordinate products\\Lemma~\ref{l:norm}};
\node[cond] (ext) at (2,0) {Hypothesis~\ref{hyp:atg}\\\cite[Thm.~1.3]{Sim}};
\node[boxstep] (pr) at (0,-1) {Profiles\\Proposition~\ref{p:profile}};
\node[boxstep] (trn) at (1,-1) {Transfer\\Lemma~\ref{l:transfer}};
\node[boxstep] (ma) at (0,-2) {Local matrix values\\Lemma~\ref{l:smith}};
\node[main] (pl) at (2,-2) {Planar prices\\Theorem~\ref{D}(ii)};
\node[main] (cu) at (1,-2) {Arbitrary cuts\\Theorem~\ref{D}(i)};
\node[boxstep] (ne) at (0,-3) {Neutral subrank\\Corollary~\ref{c:neutral}};
\node[ext] (st) at (1,-3) {Subrank duality\\\cite[Prop.~1.6]{CVZ}};
\node[boxstep] (tilt) at (2,-3) {Tilted bound\\Corollary~\ref{c:tilt}};
\foreach \a/\b in {sq/pr,norm/trn,pr/trn,trn/cu,trn/pl,ma/cu,ext/pl,st/ne,cu/tilt,pl/tilt}
  \draw[dep] (\a)--(\b);
\draw[dep] (pr.west)--++(-.085,0)|-(ne.west);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=4.85cm,y=1.53cm]
\node[boxstep] (norm) at (0,0) {Local norms\\Lemma~\ref{l:norm}};
\node[boxstep] (profiles) at (1,0) {Degree profiles\\Proposition~\ref{p:profile}};
\node[boxstep] (smith) at (2,0) {Sharpness example\\Lemma~\ref{l:smith}};
\node[boxstep] (axioms) at (0,-1.05) {Integral maps and\\scalar covariance};
\node[main] (E) at (1,-1.05) {Lattice change\\Theorem~\ref{E}};
\node[boxstep] (eq) at (2,-1.05) {Adelic sum\\Section~\ref{s:lattice}};
\foreach \a/\b in {norm/E,profiles/E,smith/E,axioms/E,E/eq}
 \draw[dep] (\a)--(\b);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=4.9cm,y=1.63cm]
\node[ext] (origin) at (0,0) {Tight support\\\cite{Str91,Graph}};
\node[boxstep] (types) at (1,0) {Edge counts\\Lemma~\ref{l:edge}};
\node[boxstep] (trans) at (2,0) {Word averaging\\Lemma~\ref{l:average}};
\node[boxstep] (order) at (0,-1) {Ordering columns\\Lemma~\ref{l:order}};
\node[main] (net) at (1,-1.45) {Minor heights\\Theorem~\ref{F}};
\node[boxstep] (norm) at (2,-1) {Block norms\\Lemma~\ref{l:norm}};
\node[boxstep] (tri) at (0,-2.6) {Triangle tensors\\Corollary~\ref{c:triangle}};
\node[boxstep] (close) at (1,-2.6) {Composition\\Proposition~\ref{p:close}};
\node[boxstep] (prof) at (2,-2.6) {Profile duality\\Proposition~\ref{p:profile}};
\foreach \a/\b in {origin/order,order/net,types/net,trans/net,norm/net,net/tri,net/close,prof/close}
 \draw[dep] (\a)--(\b);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=4.9cm,y=1.65cm]
\node[cond] (law) at (0,0) {All placements\\\cite[Thm.~1.3]{Sim}};
\node[ext] (op) at (1,0) {Midpoint operation\\\cite[\S A10]{Adelic}};
\node[boxstep] (block) at (2,0) {Block limits\\Lemma~\ref{l:transfer}};
\node[main] (G) at (.5,-1.15) {Finite prime sets\\Theorem~\ref{G}};
\node[boxstep] (graded) at (2,-1.15) {Graded criterion\\Corollary~\ref{c:move}};
\foreach \a/\b in {law/G,op/G,G/graded,block/graded}\draw[dep] (\a)--(\b);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[x=4.85cm,y=1.53cm]
\node[boxstep] (m) at (0,0) {Matching \cite{HallMatching}\\Lemma~\ref{l:qmatch}};
\node[boxstep] (p) at (1,0) {Frequencies\\Lemma~\ref{l:qprofile}};
\node[boxstep] (o) at (2,0) {Order of columns\\Lemma~\ref{l:qorder}};
\node[cond] (h) at (0,-1.1) {Comparison\\Hypothesis~\ref{hyp:atg}};
\node[main] (q) at (1,-1.1) {Rectangular kernel\\Theorem~\ref{t:qbound}};
\node[boxstep] (r) at (2,-1.1) {Dimension ranges\\Corollary~\ref{c:qsize}};
\foreach \a/\b in {m/p,p/o,p/q,h/q,o/q,q/r}\draw[dep] (\a)--(\b);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

\begin{center}
\setbox0=\hbox{\begin{tikzpicture}[b/.style={draw=black!60,rounded corners=1pt,align=center,
 font=\footnotesize,text width=3.97cm,minimum height=11mm,inner sep=3pt},
 extbox/.style={b,dashed,draw=citeblue},fin/.style={b,very thick,draw=black!75},
 arr/.style={-{Stealth[length=1.6mm]},semithick}]
\node[extbox] (a) at (0,0) {Simultaneous ATG\\\cite{Sim}, assumed};
\node[extbox] (b) at (4.92,0) {Absolute minimum\\\cite{sc14:GR}};
\node[extbox] (c) at (9.84,0) {Slopes \eqref{pl14:CY}\\assumed};
\node[b] (d) at (0,-1.62) {Scale at each prime\\Proposition~\ref{ar14:scales}};
\node[b] (e) at (4.92,-1.62) {Filtered diagonal labels\\Theorem~\ref{sc14:free}};
\node[b] (f) at (9.84,-1.62) {Height of quotients\\Proposition~\ref{pl14:height}};
\node[fin] (g) at (0,-3.24) {Coupled ATG prices\\Theorems~\ref{BT} and~\ref{BU}};
\node[fin] (h) at (4.92,-3.24) {Selected triangle laws\\Theorem~\ref{sc14:gain}};
\node[fin] (i) at (9.84,-3.24) {Half for all arrays\\Theorem~\ref{BW}};
\foreach \p/\q in {a/d,b/e,c/f,d/g,e/h,f/i}
 \draw[arr] (\p)--(\q);
\end{tikzpicture}}
\ifdim\wd0>\linewidth\resizebox{\linewidth}{!}{\box0}\else\box0\fi
\end{center}

For the regrading problem all arrows preserve the same choice of prices.
\begin{center}
\begin{tikzpicture}[x=4.65cm,y=1.5cm]
\node[boxstep] (a) at (0,0) {Profile duality\\\eqref{eq:dual}};
\node[boxstep] (b) at (1,0) {Projected losses\\Prop.~\ref{tilt20:duality}};
\node[ext] (c) at (2,0) {Missing directions\\\cite[Theorem~12.1]{companion1}};
\node[main] (d) at (1,-1) {Simultaneous loss\\Theorem~\ref{CQ}};
\foreach \a/\b in {a/b,b/d,c/d}\draw[dep] (\a)--(\b);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}[a/.style={draw,rounded corners,align=center,inner sep=4pt,text width=38mm,font=\small,minimum height=9mm}]
\node[a] (x0) at (0,-0.0) {Block sizes \ref{ad21:local}};
\node[a] (y0) at (5,-0.0) {\ref{ad21:support}, \ref{ad21:exact}, \ref{ad21:interior}};
\node[a,thick,fill=black!4] (z0) at (10,-0.0) {Sizes \ref{ad21:CY}};
\draw[-{Stealth}] (x0)--(y0);\draw[-{Stealth}] (y0)--(z0);
\node[a] (x1) at (0,-1.35) {Projected prices};
\node[a] (y1) at (5,-1.35) {Duality \ref{tilt20:duality}};
\node[a,thick,fill=black!4] (z1) at (10,-1.35) {Joint rank \ref{ad21:joint}};
\draw[-{Stealth}] (x1)--(y1);\draw[-{Stealth}] (y1)--(z1);
\end{tikzpicture}
\end{center}

\par\smallskip
The following routes indicate the additional dependencies.
The arrows indicate inputs to an argument, with the final
step in a shaded box.
\begin{center}
\begin{tikzpicture}[stepbox/.style={draw,rounded corners=2pt,align=center,text width=38mm,minimum height=10mm,font=\small}]
\node[stepbox] (N00) at (0,-0.0){Minimum expansion\\\ref{r30fxi:flag}};
\node[stepbox] (N01) at (5,-0.0){Line price\\\ref{r30fxi:price}};
\node[stepbox,very thick,fill=black!6] (N02) at (10,-0.0){Correction\\\ref{r30fxi:correction}};
\draw[-Stealth] (N00)--(N01); \draw[-Stealth] (N01)--(N02);
\end{tikzpicture}
\end{center}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Comparison and the data at finite places}}
{\centering\small\scshape Comparison and the data at finite places\par}\nopagebreak
\section{Filtrations and compatible geometric prices}\label{s:flags}
A grading matters both for the maps we allow and for the values we
assign to states. We first enlarge the class of maps to those
preserving a filtration. We then keep degree-preserving maps and
ask how the choice of weights can depend on where the legs of
the state are placed.

In an increasing filtration a vector first appearing at level $c$
can map into any earlier level $a\le c$. Monotonicity on lines thus
selects an orthant of the possible weights. The point requiring proof
is that several higher levels contributing to a single lower one
impose no further inequalities. This will let us choose a different
weight filtration at each site of a representation in
Section~\mbox{3~\cite{companion2}}.

\begin{prop}[Finite filtrations]\label{p:flags}
Consider arbitrary tensors in $k$ vector spaces with increasing,
exhaustive, separated finite $\Z$-filtrations, using filtered local maps,
the direct-sum filtration and the convolution tensor filtration. Use
the ordinary symmetry. The character space is homeomorphic to
\[
 \Delta_k(\V)\times\R_{\ge0}^k .
\]
For a split filtration, the formula of Theorem~\mbox{A~\cite{companion1}} uses all
$a\in\Z^k$ and $\ell(a)=\sum_i t_i a_i$ with $t_i\ge0$. It is
independent of the splitting.
\end{prop}
\begin{proof}
In this statement a tensor is any vector in the ambient product. We do
not require it to be the image of a filtered map from a fixed unit.
Choose complements of successive filtration steps, so $F_j$ is the sum
of the spaces of degree at most $j$. With only degree-preserving maps
the proof of Theorem~\mbox{A~\cite{companion1}} applies to $\Z^k$ because the shuffle is
ordinary, all degree tuples are allowed, projections and inclusions exist,
and the lines are invertible. A filtered character restricts to this
semiring. A line in degree $a$ is obtainable from one in degree $c$
when $a\le c$ coordinatewise. Evaluation on the $k$ coordinate directions
therefore requires $t_i\ge0$.

Conversely, let $U$ map to $T$ by filtered local maps. In each power a
degree-$a$ output is a sum of images of degree-$c$ inputs with $c\ge a$,
since the induced maps are filtered for convolution. The sum is obtained
by folding a direct sum of the input blocks. For each $a$ this gives
\[
 e^{\ell(a)} f((\pow Tn)_a)
 \le \sum_{c\ge a}e^{\ell(c)}f((\pow Un)_c)
 \le Z(\pow Un).
\]
Take the maximum and $n$th roots, then use Lemma~\mbox{4.2~\cite{companion1}}.
Two splittings are related by filtered isomorphisms, so the character
is independent of the chosen complements. Continuity in each direction
follows from the same supremum and infimum formulas and the coordinate
lines. For decreasing filtrations reindex $j$ by $-j$.
\end{proof}

Filtered fiber functors on Tannakian categories have their own splitting
theory \cite{Ziegler}. Here the complements are chosen on individual
finite vector spaces. We have made no simultaneous tensor splitting
assumption. Allowing weight-lowering maps with a Koszul crossing would
in general violate naturality. For example, lowering both odd lines to
even ones changes the crossing sign in characteristic different from two.

Return now to balanced, degree-preserving states and let the sites
vary. A label carried by two sites can be priced in isolation or in
the presence of arbitrarily many unused sites. A common price for
these descriptions places a compatibility condition on the weights
in Theorem~\mbox{A~\cite{companion1}}. Two-site lines suffice to detect it.

\begin{prop}[Compatibility on subsets]\label{p:sites}
Suppose each finite subset $S$ of a set of sites with $|S|\ge2$ has
a scale $w_S>0$ and an ordinary character $f_S$ of vector spaces such
that $H_S=w_S\log f_S$ is unchanged upon adjoining unused unit sites.
Use a fixed order inherited from the ambient set. For graded states put
$H'_S=w_S\log\Phi_{f_S,\ell_S}$. The $H'_S$ are compatible under
adjoining degree-zero unit sites if and only if there are additive
$u_x:\Gamma\to\R$, unique up to simultaneous translation by one
homomorphism, such that
\[
 w_S\ell_S(a)=\sum_{x\in S}u_x(a_x)\qquad(a\in L_S).
\]
If $H'_S$ is nonnegative on every nonzero graded state, all differences
$u_x-u_y$ vanish. The same conclusion follows from invariance under
the two-point isometry interchanging the positions of two labelled legs.
\end{prop}
\begin{proof}
On the line $E_a$ the price is $w_S\ell_S(a)$. Hence compatibility
forces these additive maps to agree under extension by zero. Choose a
reference site $o$, take $u_o=0$ and evaluate on pairs with degree
$g$ at $x$ and $-g$ at $o$ to define $u_x(g)$. Decompose any balanced
tuple into such pairs in $S\cup\{o\}$ and use compatibility. Evaluating
on arbitrary pairs proves uniqueness up to common translation.
Conversely a padded power has the same blocks with neutral sites added,
and the logarithmic numerator of Theorem~\mbox{A~\cite{companion1}} at power $n$ is
\[
 \max_{a}\big\{H_S((\pow Tn)_a)+\textstyle\sum_x u_x(a_x)\big\}.
\]
Both terms are unchanged upon padding. Taking the limit after division
by $n$ proves sufficiency. Lines of degrees $a$ and $-a$ have opposite
prices, proving the nonnegativity assertion. Exchanging the two
positions of a balanced pair changes the sign of its price, proving
the isometry assertion.
\end{proof}

\subsection{A diagrammatic transport inequality}
Suppose one output of a state is needed at a different point. We
may supply a coevaluation between the old and new points and then
contract at the old point. The transfer cost of a graded leg can
therefore be read from a single wire. It depends on the distribution
of its dimensions among the degrees and on the potentials at its
endpoints.

Suppose $w_S=W(S)$ and the base prices give a two-site diagonal of size
$m$ the value $d(x,y)\log m$. These are the ordinary data in
\cite[Theorem 1.1]{Euclid}, converted to natural logarithms.
For the mean-width normalization see also
\cite[Example 10 and (3)]{BT}. In the plane $W(S)=\frac12\int_0^{2\pi}\max_{s\in S}
\langle s,(\cos t,\sin t)\rangle\,dt$. At a singleton assign value zero
to any nonzero state. A state at that site is concentrated in total
degree zero and remains of price zero after padding, since any nonzero
vector at a single site is equivalent to the unit.

For a graded space $X$ of dimension $m$ place $X^\vee$ at $x$ and $X$
at $y$. The coevaluation wire, in the order dictated by the symmetry,
is a two-site direct sum of lines of degrees $(-g,g)$. A swap may
multiply a line by a unit, which is harmless. Its cost for $x\ne y$ is
\begin{equation}\label{eq:wire}
 C_{x,y}(X)=d(x,y)\log
 \sum_g (\dim X_g)
 \exp\!\left(\frac{(u_y-u_x)(g)}{d(x,y)}\right).
\end{equation}
Indeed restriction of the price to the pair is justified by
Proposition~\ref{p:sites}, and on the pair the normalized character is
additive. At the same site the wire costs zero. Applying evaluation at
$x$ after adjoining this wire transports the leg $X$ from $x$ to $y$
by the triangle identity. Keep each tensor in its original leg order,
using the symmetry to group co-located outputs, and write $H'_x,H'_y$
for the two resulting prices. Locality gives
$H'_y-H'_x\le C_{x,y}(X)$ and the reverse move uses $C_{y,x}(X)$.
In particular
\[
 |H'_y-H'_x|\le d(x,y)\log m+
 \max_{g:X_g\ne0}|(u_y-u_x)(g)|.
\]
This argument includes a move into an occupied site. For a one-dimensional
homogeneous leg on a balanced pair, moving it to its partner changes
the price by exactly the absolute potential difference. The usual
dimension-only transport bound would force that difference to vanish.
With neutral potentials, every ungraded tensor in degree zero has its
original price. In particular $H'_S(D_S(m))=W(S)\log m$ for the neutral
shared label. This recovers the geometric input on that subcategory.

\section{Profiles, duality and neutral subrank}\label{s:prof}
A potential rewards certain degrees and leaves the maximizing degree
free to vary. For arithmetic comparison this can obscure the loss of
interest. A geometric functional and a local functional subjected to
the same potential can select different degree blocks. We therefore
fix the mean $q$ first and ask for the largest rate attainable there.
A tilt by $\beta$ will then recover the optimization over $q$.

We now work with based finite-dimensional vector spaces. Fix a scale
$w>0$. On ordinary tensors let $\Pi$ be real on nonzero states, $-\infty$
at zero, additive on grouped products, and satisfy the block sum rule
\[
 \Pi(B\oplus C)=w\log(e^{\Pi(B)/w}+e^{\Pi(C)/w}).
\]
Require monotonicity under local maps, either all maps or only integral
maps for a fixed nonarchimedean absolute value. In the latter case
assume every shuffle multiplier is a local unit. The projections, folds
and inverse scalar maps in Lemma~\mbox{4.1~\cite{companion1}} are then allowed for
$f=e^{\Pi/w}$. This observation extends the power argument to each
finite-place functional. All blocks below are ungraded after projection.

The normalization by tensor length in \eqref{eq:profileintro} is
chosen so that concatenation averages means. This gives a geometric
description of the profile. Each nonzero block supplies a point with
horizontal coordinate equal to its mean and vertical coordinate
equal to its price per copy. We describe the closed region below
these points and explain when the approximation of a mean by nearby
ones can be dispensed with.

\begin{prop}[Concave profile and recovery]\label{p:profile}
For the data above and $T\ne0$, $h_\Pi$ of \eqref{eq:profileintro}
is finite, concave and upper semicontinuous on $Q_T$. For
$\beta\in V^*$ define
\[
 \Pi_\beta(T)=\lim_{n\to\infty}\frac1n
  \max_{a:(\pow Tn)_a\ne0}
 \bigl\{\Pi((\pow Tn)_a)+\beta(\bar a)\bigr\}.
\]
Then
\begin{align}
 \Pi_\beta(T)&=\max_{q\in Q_T}\{h_\Pi(q)+\beta(q)\},&
 h_\Pi(q)&=\inf_{\beta\in V^*}\{\Pi_\beta(T)-\beta(q)\}.
 \label{eq:dual}
\end{align}
For a rational $q$ in the lattice coordinates modulo torsion,
$h_\Pi(q)$ is the supremum using only exact means $\bar a=nq$.
At $q=0$ one may further impose $a=0$ in the group itself.
\end{prop}
\begin{proof}
Put $B_{n,a}=(\pow Tn)_a$. For each pair of nonzero blocks,
Lemma~\mbox{4.1~\cite{companion1}} gives
\begin{equation}\label{eq:super}
 \Pi(B_{n+m,a+c})\ge\Pi(B_{n,a})+\Pi(B_{m,c}).
\end{equation}
The support of a power consists of all sums of $n$ supported tuples,
since the pair projection has nonzero image. Thus the means are dense
in $Q_T$. Each normalized value is bounded below by
$\min_{a\in A}\Pi(T_a)$ by \eqref{eq:super} and above by
$w\log\sum_{a\in A}\exp(\Pi(T_a)/w)$ by submultiplicativity of $Z$.
The closed downward hull obtained by taking the closure of
\[
 \bigcup_{n,a:B_{n,a}\ne0}
 \{(\bar a/n,t):t\le\Pi(B_{n,a})/n\}
\]
is exactly the hypograph of \eqref{eq:profileintro}. To see convexity,
repeat two given blocks $r$ and $s$ times. Their lengths contribute
proportions $rn/(rn+sm)$ and $sm/(rn+sm)$. These proportions
approximate any desired mixing ratio, and \eqref{eq:super} keeps
the mixed height. Passage to the closure proves the claim.

The limit defining $\Pi_\beta$ equals the supremum by
Lemma~\mbox{4.2~\cite{companion1}} with weights $\exp(\beta(\bar a)/w)$. Maximizing
the linear expression $t+\beta(q)$ over the closed hypograph gives
the first formula. For the other direction, a point
$(q,h_\Pi(q)+\eps)$ with $\eps>0$ is strictly separated from this
closed convex set by a linear form. Its coefficient of height is
nonnegative by downward closure and strictly positive because the
hypograph contains $(q,h_\Pi(q))$. Normalize that coefficient to one.
Then $\Pi_\beta(T)-\beta(q)<h_\Pi(q)+\eps$. The reverse weak
inequality follows from the first formula. No supporting slope at a
boundary point is required.

For exact means, fix $n$ and take the upper concave envelope $g_n$
of the finitely many points $(\bar a/n,\Pi(B_{n,a})/n)$, meaning the
maximum interpolated height using probability weights of barycentre
$q$. Their convex domain is $Q_T$ because it contains every original
degree from constant words. The preceding separation proof applies
to this finite hull. For every $\beta$ the level-$n$ maximum differs
from $\Pi_\beta$ by at most $w|A|\log(n+1)/n$, uniformly in $\beta$.
Taking the two infima therefore gives
\[
 g_n(q)\le h_\Pi(q)\le g_n(q)+w|A|\log(n+1)/n.
\]
At a rational $q$ the maximizing weights can be chosen rational.
Indeed the feasible polytope has rational constraint matrix and right
side, and a maximizing vertex solves a nonsingular rational subsystem
after eliminating redundant constraints. Clear a common denominator
and concatenate the prescribed numbers of blocks. Inequality
\eqref{eq:super} gives an exact mean with height at least $g_n(q)$.
If $q=0$ the resulting total tuple is torsion in the subgroup generated
by $A$. Repetition by its finite order makes the tuple zero. Sending
$n$ to infinity proves both exact-mean assertions.
\end{proof}

For a fixed $q$ and a random $\Pi$ whose coordinate evaluations are
measurable, the same holds for $h_\Pi(q)$, since radii $1/j$ suffice
and there are only countably many blocks. A maximizing sequence in
\eqref{eq:profileintro} may always be taken with lengths tending to
infinity by repetition and \eqref{eq:super}.

The exact assertion at mean zero has a direct conversion consequence.
An output in degree zero forces every local map to factor through
the corresponding zero component. For one tensor power this is a
stronger requirement than allowing torsion degrees. Concatenating a
suitable number of copies removes the torsion, so that the distinction
disappears in the optimal rate.

\begin{cor}[Unassisted neutral subrank]\label{c:neutral}
For graded vector spaces let $Q_0(U)$ be the largest size of a
degree-zero diagonal obtainable from $U$ by graded local maps.
For arbitrary $\Gamma$ and every nonzero $T$,
\[
 \sup_{n\ge1}Q_0(\pow Tn)^{1/n}
 =\inf_{f\in\Delta_k(\V),\ \ell\in L^*}\ph(T).
\]
\end{cor}
\begin{proof}
All maps to a neutral space annihilate nonzero degrees. Conversely a
map on the zero component extends by zero on its complement. Thus
$Q_0(\pow Tn)=Q(B_{n,0})$, where ordinary subrank $Q$ is the
largest diagonal size under unrestricted local maps and $Q(0)=0$.
For fixed $f$, Proposition~\ref{p:profile} with $\Pi=\log f$ gives
\[
 \inf_\ell\ph(T)=\sup_n f(B_{n,0})^{1/n}.
\]
Here $f$ is positive on every nonzero ordinary tensor by coordinate
extraction. Linear forms on $V$ extend to $L\otimes_\Z\R$ by extending
a vector-space basis, since tensoring the subgroup inclusion with $\Q$
and then $\R$ is injective. If $0\notin Q_T$, strict separation from
zero gives a form negative on $Q_T$, and scaling it sends the infimum
to zero as required.

The upper bound for $Q_0$ follows from monotonicity. For the lower
bound take $0<t$ strictly below the right side. The open sets
$\{f:f(B_{n,0})>t^n\}$ cover the ordinary spectrum. This spectrum is
compact since each coordinate is bounded by ordinary tensor rank and the
character equations and order inequalities are closed in the product
of these compact intervals. Choose a finite subcover and take a common
multiple $N$ of its lengths. By \eqref{eq:super} every $f$ satisfies
$f(B_{N,0})>t^N$. The minimum is attained. Ordinary subrank duality
\cite[Theorem 3.8]{Strassen}, in the formulation of
\cite[Proposition 1.6]{CVZ}, applies to the full fixed-arity tensor
semiring over $K$ with unrestricted local maps. It gives
$\sup_m Q((B_{N,0})^{\bp m})^{1/m}=\min_f f(B_{N,0})>t^N$.
Projecting $B_{Nm,0}$ to $m$ successive zero-degree groups produces
that ordinary product. Hence the left side exceeds $t$. Letting $t$
increase proves the assertion, with the zero case already covered.
\end{proof}
For the torsion line following Theorem~\mbox{B~\cite{companion1}}, odd powers have zero
neutral subrank and even powers have subrank one. A limit over all
positive integers would fail in this example.

\section{Adelic comparison of the profiles}\label{s:adelic}
At a fixed mean, the archimedean and finite-place norms of a block
encode different statistics of the same words. The squared Frobenius
norm adds the weights of all words of the specified degree, whereas
the finite norm retains the largest coefficient. This accounts for
the two terms of $\Bb_T(q)$ in \eqref{eq:budget}. We will estimate
each term before comparing the spectral prices.

Retain the conventions of Theorem~\ref{D}. Write
$h_\infty(Y)=d^{-1}\sum_\sigma\log\|\sigma Y\|_{\rm F}$.
We first isolate an ordinary comparison that suffices for the graded
argument. A deterministic local value is allowed as a law with one atom.

\begin{hyp}[Planar comparison input]\label{hyp:atg}
For a fixed placement at distinct points $S$ of the plane take a
geometric $H$ and a law of $P_v$ at each finite place of $K$, as obtained
by conditioning the laws in \cite[Definitions 1.1--1.2 and Theorem 1.3]{Sim}
on the place of $K$. Both obey the rules of Section~\ref{s:prof} with
$w=W(S)$, with all local maps for $H$ and $v$-integral maps for $P_v$.
One has $H(zY)=H(Y)$ and $P_v(zY)=P_v(Y)+\lambda\log|z|_v$ for $z\ne0$.
For all nonzero integral arrays $Y$ of every format on $S$ the same
laws satisfy
\[
 P_v(Y)\le H(Y),\qquad
 \sum_{v\nmid\infty} n_v\E_v[H(Y)-P_v(Y)]
       \le\lambda h_\infty(Y).
\]
Coordinate evaluations are measurable. The first inequality holds on
the support of the laws. Here integral means integral at every finite
place of $K$.
\end{hyp}

The cited statement over $\overline\Q$ assigns mass $n_v$ to places
restricting to $v$ over a given rational prime. Conditioning therefore
gives precisely these weights. The simultaneous law matters, because
a different local optimizer for every power would not define the
profile of a single local functional. We treat this input as a
hypothesis for part (ii). The argument for part (i) will construct all
the required data independently.

The next step uses only the coordinates of the tensor. A projected
block may contain many words of the given total degree. Each word
contributes to its squared norm with a positive weight at an
embedding. The sum of these weights after normalization is
controlled by an exponential moment. At a finite place the count
vector of the word, divided by the length, is feasible in the
maximization defining the roof $c_v$.

\begin{lem}[Norm of a block]\label{l:norm}
For $B=B_{n,a}\ne0$ and $q_n=\bar a/n$ one has
\begin{align}
 n^{-1}\log\|\sigma B\|_{\rm F}
 &\le \log\|\sigma T\|_{\rm F}-\tfrac12 I_\sigma(q_n),
 \label{eq:arch}\\
 n^{-1}\log m_v(B)&\le c_v(q_n).\label{eq:fin}
\end{align}
The functions $I_\sigma$ are finite, nonnegative and lower
semicontinuous on $Q_T$, and $c_v$ is upper semicontinuous there.
\end{lem}
\begin{proof}
A coordinate of a grouped power determines the whole ordered word
of coordinates of the original factors. Its coefficient is their
product multiplied by shuffle factors. There is no summation in this
coordinate, even if many words give the same degree. The multipliers
have absolute value one at every place because $b$ takes root-of-unity
values. In particular
\[
 \frac{\|\sigma B\|_{\rm F}^2}{\|\sigma T\|_{\rm F}^{2n}}
  =\sum_{a_1+\cdots+a_n=a}\prod_{j=1}^n\mu_{\sigma,a_j}.
\]
For any $\theta\in V^*$ multiply each summand by
$\exp(\sum_j\theta(\bar a_j)-n\theta(q_n))=1$.
Dropping the degree constraint gives the upper bound
$e^{-n\theta(q_n)}(\sum_c\mu_{\sigma,c}e^{\theta(\bar c)})^n$.
Taking logarithms and optimizing proves \eqref{eq:arch}. This
exponential moment argument uses no limit theorem. If two degrees
differ by torsion, the exact group sum on the left still distinguishes
them. Only the upper bound merges their real images.

The zero form gives $I_\sigma\ge0$. For a convex combination $q$,
$\theta(q)\le\max_a\theta(\bar a)$, so
$I_\sigma(q)\le-\log\min_a\mu_{\sigma,a}<\infty$. A supremum of
continuous functions is lower semicontinuous. At a finite place the
frequencies of the degrees in any word form an admissible vector in
\eqref{eq:roof}. The logarithmic norm of that word divided by $n$
is at most the corresponding average of the block logarithms. Taking
the maximum proves \eqref{eq:fin}. For a convergent sequence of means,
maximizing frequency vectors have a convergent subsequence realizing
the limsup by compactness of the simplex. Its limit is feasible at the
limiting mean. This proves upper semicontinuity.
\end{proof}

The transfer has an asymmetry worth making explicit. To prove that
a local defect is nonnegative, we can optimize separately at that
place. To bound the sum over places we need a common sequence of
global tensors. A sequence approaching the geometric profile serves
for every local functional, because a local maximum is at least the
value obtained along that sequence.

\begin{lem}[Transfer from ordinary tensors]\label{l:transfer}
Suppose the ordinary rules of Section~\ref{s:prof} and the scalar
rules of Hypothesis~\ref{hyp:atg} hold. Assume for each $Y\ne0$
\begin{equation}\label{eq:localdom}
 P_v(Y)\le H(Y)+\lambda\log m_v(Y)
\end{equation}
and, for each globally integral $Y\ne0$, assume for some $\kappa\ge0$
\begin{equation}\label{eq:globaldom}
 \sum_{v\nmid\infty} n_v\E_v[H(Y)-P_v(Y)]
 \le\lambda\big(h_\infty(Y)-\kappa H(Y)\big).
\end{equation}
Then, for every $q\in Q_T$,
\begin{equation}\label{eq:transfer}
 0\le\sum_{v\nmid\infty} n_v\E_v
 [\Hh(q)-\Pp_v(q)+\lambda c_v(q)]
 \le\lambda\big(\Bb_T(q)-\kappa\Hh(q)\big).
\end{equation}
\end{lem}
\begin{proof}
First apply \eqref{eq:localdom} to a sequence of blocks approaching
the supremum for the \emph{local} profile at $q$. By
\eqref{eq:fin} and upper semicontinuity of $c_v$,
$\Pp_v(q)\le\Hh(q)+\lambda c_v(q)$. This is pointwise and proves
nonnegativity.

Now assume $T$ integral. Choose a single deterministic sequence
$B_j=B_{n_j,a_j}$, $n_j\to\infty$, with $q_j=\bar a_j/n_j\to q$
and $H(B_j)/n_j\to\Hh(q)$, as in Proposition~\ref{p:profile}.
All $B_j$ are integral, since the shuffle multipliers are units.
For each realization $\limsup_j P_v(B_j)/n_j\le\Pp_v(q)$.
Consequently
\[
 0\le\Hh(q)-\Pp_v(q)
 \le\liminf_{j\to\infty}\frac{H(B_j)-P_v(B_j)}{n_j}.
\]
The left inequality uses $c_v(q)\le0$ for integral $T$.
Each function on the right is nonnegative by \eqref{eq:localdom}.
On the disjoint union of the local probability spaces give the
$v$th space measure $n_v$ times its law. Measurability follows from
Section~\ref{s:prof}. Fatou's lemma and \eqref{eq:globaldom} give
\begin{align*}
 \sum_{v\nmid\infty}n_v\E_v[\Hh(q)-\Pp_v(q)]
 &\le\liminf_j\lambda\left(\frac{h_\infty(B_j)}{n_j}
                              -\kappa\frac{H(B_j)}{n_j}\right)\\
 &\le\lambda\left(h_\infty(T)
 -\frac1{2d}\sum_\sigma I_\sigma(q)-\kappa\Hh(q)\right).
\end{align*}
The last step uses \eqref{eq:arch}, lower semicontinuity of each
$I_\sigma$ and the finite number of embeddings. Adding the finite sum
$\lambda\sum_v n_v c_v(q)$ over finite places proves
\eqref{eq:transfer} for integral $T$. No assumption of finite support
for the random losses has been made.

For $z\in K^\times$ the blocks of $zT$ acquire the scalar $z^n$.
The geometric profile stays fixed, $\Pp_v$ increases by
$\lambda\log|z|_v$, and $c_v$ increases by $\log|z|_v$.
Every $\mu_{\sigma,a}$ is unchanged. The variation of $\Bb_T$ is
\[
 d^{-1}\sum_\sigma\log|\sigma z|+
 \sum_{v\nmid\infty}n_v\log|z|_v=0
\]
by the product formula. Choosing $z$ clearing all denominators
establishes the assertion for every nonzero $T$.
\end{proof}

For a cut, a single nonzero maximal minor can be used at every place.
At finite places its size is bounded by the product of the nonzero
elementary divisor sizes. At infinity the same minor is bounded by
an arithmetic--geometric mean inequality for singular values.
The factor $\sqrt{r}$ in the latter estimate is the source of the
rank term.

\begin{lem}[Local matrix values and the rank term]\label{l:smith}
The costs in Theorem~\ref{D}(i), cf.\ \cite[\S1.2, rank and height]{Sim}, obey the ordinary product, block sum,
scalar and monotonicity rules and satisfy \eqref{eq:localdom} and
\eqref{eq:globaldom} with $\kappa=1/(2w)$.
\end{lem}
\begin{proof}
Pass to the matrix across the chosen cut. At a finite place choose a
nonzero entry of largest absolute value. Permute it to the first
position and use row and column elimination to clear its column and
row. The ratios used are integral, and the inverse operations are
integral. The ultrametric inequality ensures that the remaining
entries have size at most that of the pivot. Repeat on the remaining
matrix. This gives $s_1\ge\cdots\ge s_r>0$ and zeros, with
$s_1=m_v(Y)$. The maximum absolute value of a $j$-minor is invariant
under these operations by the Cauchy--Binet formula applied to the
operations and their inverses. On the diagonal it is $s_1\cdots s_j$,
so the list is intrinsic to the local lattices. This construction
works for entries in $K$, including denominators.

To see monotonicity of each $s_j$, pad the list by zeros. Its $j$th
term equals the infimum of $m_v(Y-N)$ over matrices $N$ of rank less
than $j$. Integral invertible transformations preserve this distance.
On the diagonal, keeping the first $j-1$ entries gives the upper bound.
For $j\le r$ a smaller error would make the first $j$-square block of
$N$, after division of each row by its diagonal pivot, congruent to the
identity modulo the maximal ideal. Its determinant would be a unit,
contrary to the rank condition. For $j>r$ take $N=Y$. Multiplication
on either side by integral rectangular matrices cannot increase the
error or the rank of the approximant. Local maps at the individual
sites are of this form on the two sides of the cut.

A direct sum gives the union of the two nonzero lists, since mixed
spaces add zero rows or columns. A Kronecker product gives the pairwise
products by diagonalizing both factors. Ordinary ranks respectively add
and multiply. These facts prove the spectral rules, including the
scalar rules by scaling the diagonal. The inequality
$\sum_j s_j^{\lambda/w}\le r\,m_v(Y)^{\lambda/w}$ gives
\eqref{eq:localdom}.

Choose a fixed nonzero $r$-minor $D$ of $Y$. Arithmetic--geometric
mean and the minor description imply
\[
 H(Y)-P_v(Y)\le-\frac{\lambda}{r}\log\prod_{j=1}^r s_j
 \le-\frac{\lambda}{r}\log |D|_v .
\]
For integral $Y$ the losses are nonnegative. Sum and apply the product
formula to $D$. At each embedding the squared singular values of the
selected $r$-square submatrix sum to at most $\|\sigma Y\|_{\rm F}^2$.
Their product is $|\sigma D|^2$, whence
$|\sigma D|\le(\|\sigma Y\|_{\rm F}/\sqrt r)^r$.
It follows that
\[
 \sum_{v\nmid\infty}n_v(H(Y)-P_v(Y))
 \le\frac{\lambda}{rd}\sum_\sigma\log|\sigma D|
 \le\lambda\bigl(h_\infty(Y)-\tfrac12\log r\bigr).
\]
This proves \eqref{eq:globaldom}. The determinant argument is the
coordinate form of the rank correction in \cite[Prop.~4.2, (53)]{BC}.
\end{proof}

We can now compare the two inputs to the transfer. The cut supplies
its own local and global bounds. For the planar law the global bound
is given on integral arrays, and the local inequality must still
be put in a form valid at a specified place for an arbitrary array.

\begin{proof}[Proof of Theorem~\ref{D}]
For (i) apply Lemma~\ref{l:transfer} with Lemma~\ref{l:smith}.
For a neutral identity matrix $I_r$ with $r>1$ all local losses vanish,
$\Bb_T(0)=\frac12\log r$ and $\Hh(0)=w\log r$. A larger coefficient
would make the right side negative. Identity matrices can also be
embedded at any given cut by using only one nontrivial leg on each side.

For (ii) the global assumption with $\kappa=0$ is exactly the stated
hypothesis. To obtain local domination even with denominators we give
the argument of \cite[\S2.4]{Sim}. Let $\mathfrak a$ be the fractional
ideal of $\mathcal O_K$ generated by the coordinates of $Y$. Choose
$z\in\mathfrak a^{-1}\setminus\mathfrak p_v\mathfrak a^{-1}$.
Such a choice exists since the ideal is invertible and
$\mathfrak p_v$ is proper. Then $zY$ is globally integral and
$|z|_v m_v(Y)=1$ because $z\mathfrak a$ is the unit ideal locally
at $v$. Apply the local inequality to $zY$ and subtract
$\lambda\log|z|_v$ to get \eqref{eq:localdom}. Lemma~\ref{l:transfer}
now proves (ii), completing Theorem~\ref{D}.
\end{proof}

Returning to a tilt gives a useful consequence when only a maximizing
mean of the geometric functional is known. The local functional may
choose a different mean. Evaluating it at the geometric choice gives
the inequality in the required direction, for each such choice.

\begin{cor}[A bound at every maximizing mean]\label{c:tilt}
In either case of Theorem~\ref{D}, let $\beta\in V^*$, and take
any $q$ maximizing $\Hh(q)+\beta(q)$. Put
$h(T)=h_\infty(T)+\sum_{v\nmid\infty}n_v\log m_v(T)$.
With $\kappa=1/(2w)$ in (i) and $\kappa=0$ in (ii),
\begin{align*}
 0&\le\sum_{v\nmid\infty}n_v\E_v
 [H_\beta(T)-(P_v)_\beta(T)+\lambda\log m_v(T)]\\
 &\le\lambda\left(h(T)-\frac1{2d}\sum_\sigma I_\sigma(q)
                              -\kappa\Hh(q)\right).
\end{align*}
\end{cor}
\begin{proof}
Every block satisfies $m_v(B_{n,a})\le m_v(T)^n$. Applying
\eqref{eq:localdom} inside the maximum gives the lower bound term
by term. By \eqref{eq:dual},
$(P_v)_\beta(T)\ge\Pp_v(q)+\beta(q)$ while
$H_\beta(T)=\Hh(q)+\beta(q)$. Hence the local loss before normalization
is at most $\Hh(q)-\Pp_v(q)$. Add
$\lambda(\log m_v(T)-c_v(q))$ to the corresponding normalized
profile bound. The added terms have finite support and give the stated
inequality upon summation.
\end{proof}

\subsection{Lattice distortion at a prescribed degree}\label{s:lattice}
We prove a basis-change estimate that can be used when two realizations
are compared by an isomorphism over a number field. Fix one finite
place $v$. Write $g=(g_i)_i$ for invertible degree-preserving changes
of coordinates on the legs of $T$, $gT=(\otimes_i g_i)T$, and $g_{i,c}$
for the matrix of $g_i$ on degree $c$. Let $A_i$ be the projection of
$A$ on the $i$th factor. The projection induces a real linear map
$V\to\langle A_i\rangle_\Z\otimes\R$ taking $q$ to $q_i$. Define
\begin{align*}
 d_{v,i}(g_i;q_i)
 &=\max\left\{\sum_{c\in A_i}t_c\log m_v(g_{i,c})\ \middle|\
 t_c\ge0,\ \sum_c t_c=1,\ \sum_c t_c\bar c=q_i\right\},\\
 d_v(g;q)&=\sum_i d_{v,i}(g_i;q_i).
\end{align*}
The maximum is over a nonempty compact polytope. The function
$d_{v,i}$ is upper semicontinuous by the subsequence proof of
Lemma~\ref{l:norm}. We write $\mathcal L_v(T,q)$ for the normalized
local defect defined in Theorem~\ref{E}.

A tighter bound uses the joint support. Define
\begin{equation}\label{eq:joint}
 D_v(g;q)=\max_{\substack{t\in\Delta(A)\\\sum_a t_a\bar a=q}}
           \sum_a t_a\sum_i\log m_v(g_{i,a_i}),
\end{equation}
where $\Delta(A)$ denotes the probability simplex on $A$. It is
upper semicontinuous by the same compactness argument, and it is at
most $d_v(g;q)$ because joint distributions have feasible marginals.

The distinction between $D_v$ and $d_v$ is a constraint on which
degree words can occur together. To use it, we project a power once
more, now recording at each site the number of occurrences of every
degree. Any nonzero piece witnesses the joint feasibility of its
local counts, and there are only polynomially many pieces.

\begin{proof}[Proof of Theorem~\ref{E}]
Invertibility in each degree preserves the support and the geometric
profiles. For $B=B_{n,a}$ put $q_n=\bar a/n$. At every site project onto
the local words having specified counts of each occurring degree.
There are at most $(n+1)^m$ simultaneous count lists, with
$m=\sum_i|A_i|$. A nonzero piece contains a coordinate coming from a
word of $n$ supported degree tuples of $T$, by the coordinate argument
of Lemma~\ref{l:norm}. Its empirical distribution has exactly these
marginals and mean $q_n$. Every local transformation on this piece is
block diagonal over the retained words. On a word $c_1,\ldots,c_n$
the matrix is $g_{i,c_1}\otimes\cdots\otimes g_{i,c_n}$ by naturality.
The maximum norm is the product of the entry maxima. This is constant
over the words of the given local counts. Thus the sum of the logarithms
of the local norms is at most $nD_v(g;q_n)$.

Divide each matrix by an entry of maximal absolute value as in
\cite[\S1.2, bounds from entries]{Sim}. Apply integral monotonicity,
then restore the scalars. Projection to the original piece was also
integral, and folding all output pieces costs at most $wm\log(n+1)$
above their largest value. Hence
\[
 P_v((\pow{(gT)}n)_a)\le P_v(B)+n\lambda D_v(g;q_n)+wm\log(n+1).
\]
Use a sequence approaching the profile of $gT$, divide by $n$ and
apply upper semicontinuity. Repeating with the inverse gives
\[
 -D_v(g^{-1};q)\le
 \frac{\Pp_v^{gT}(q)-\Pp_v^T(q)}{\lambda}\le D_v(g;q).
\]
The same interval contains $c_v^{gT}(q)-c_v^T(q)$ because
$m_v((gT)_a)\le m_v(T_a)\prod_i m_v(g_{i,a_i})$ by the ultrametric
inequality. Average the logarithms with the maximizing joint distribution
for $c_v^{gT}$ and then reverse the maps. Taking the difference of
two numbers in this interval yields
\begin{equation}\label{eq:dist}
 |\mathcal L_v(gT,q)-\mathcal L_v(T,q)|
 \le\lambda\bigl(D_v(g;q)+D_v(g^{-1};q)\bigr).
\end{equation}
Bounding each average by the logarithm of the full matrix norm yields
the claimed uniform bound. If each $g_i$ is a scalar times an integral
matrix with integral inverse, the product of the two maximum norms is
one, so the defect is unchanged.

For sharpness take a neutral $I_r$ over $\Q$ and apply
$g_1=\operatorname{diag}(1,p,\ldots,p)$ at the first end, leaving
the other end unchanged. The logarithmic condition number is $\log p$
at $p$. Both entry maxima are one, and the original defect vanishes.
Lemma~\ref{l:smith} gives the new defect
\[
 w\log\frac{r}{1+(r-1)p^{-\lambda/w}}
 \ \longrightarrow\ \lambda\log p\qquad (r\to\infty).
\]
The upper bound in Theorem~\ref{D}(i) here is
$\tfrac{\lambda}{2}\log((1+(r-1)p^2)/r)$, with the same positive limit.
No smaller uniform coefficient works in the lattice estimate. This proves Theorem~\ref{E}.
\end{proof}

For example, use the three degree tuples $(-1,1),(0,0),(1,-1)$,
one-dimensional spaces per degree, and mean zero. Act by $p^{-1}$ and
$p$ on the respective degree-zero spaces and by the identity elsewhere.
Every supported product of scalars is one. Both joint maxima at $p$
are zero, while each sum of marginal maxima is $\log p$ (use a point
mass at zero or equal endpoint masses). Thus the joint bound can improve
strictly on the marginal one.

For a fixed global $g$, its entries and those of its inverse are
integral outside finitely many places. Thus the right side of
\eqref{eq:dist} vanishes there, and summing the estimates with the
weights $n_v$ gives an adelic bound for the change of the expected
defects. This uses the same realization of each local law for both
tensors. In particular the estimate separates an integral change of
basis from the cost of changing the lattice.

\subsection{A sharp example and the difference between the two losses}
Even for two sites the operation of optimizing over the mean can
change the size of a local loss by an unbounded amount. We exhibit
this on a diagonal whose entries lie in different degrees. The same
example shows that the finite-place term of the budget can cancel a
large unnormalized loss exactly.

We refine the ungraded Smith example in
\cite[\S1.2, rank and height]{Sim}. Take $K=\Q$, two sites, $b=1$, $\Gamma=\Z$,
$T=\operatorname{diag}(1,p^m)$, $m\ge1$, and row degrees $0,1$
with opposite column degrees. Identify $Q_T$ with $[0,1]$ by the first
coordinate. Put $s(q)=-q\log q-(1-q)\log(1-q)$ with $0\log0=0$.
The block with $j$ ones in $n$ factors is $p^{mj}I_{\binom nj}$
up to the choice of bases. Thus
\begin{align*}
 \Hh(q)&=w s(q),&
 \Pp_p(q)&=w s(q)-\lambda m q\log p,&
 c_p(q)&=-m q\log p.
\end{align*}
At every other prime the two profiles agree and $c_v=0$.
Indeed for $x=j/n$ the probability of $j$ successes in $n$ Bernoulli
trials with parameter $x$ is maximal among the $n+1$ counts. This
follows from the ratio $(n-i)x/((i+1)(1-x))$ of consecutive masses
for $0<x<1$, with the endpoints deterministic. The maximum lies
between $1/(n+1)$ and one. Hence
$s(x)-\log(n+1)/n\le n^{-1}\log\binom nj\le s(x)$, proving the profile
formulas by approximation and continuity.

Writing $a=p^{2m}$, the moment sum in \eqref{eq:rate} is
$(1+ae^\theta)/(1+a)$. For $0<q<1$ the derivative of the objective
vanishes at $e^\theta=q/(a(1-q))$, a maximum since the logarithm of
the moment sum is convex. Taking limits for $q=0,1$ gives throughout
\[
 I(q)=\log(1+a)-s(q)-q\log a,\qquad \Bb_T(q)=\tfrac12s(q).
\]
Thus Theorem~\ref{D}(i) is an equality at every mean, including
nontrivial mixtures. At zero tilt the geometric maximizer has $q=1/2$.
The unnormalized fixed-mean loss there is $\lambda m\log p/2$, while
the unnormalized tilted loss equals
\[
 w\log\frac{2}{1+p^{-m\lambda/w}}<w\log2.
\]
The first grows without bound with $m$. The second stays bounded
because the local optimum can change its mean. A comparison of tilted
values alone at this slope would lose that information.

\subsection{The coefficient construction in the ordinary symmetry}
There is a useful way to see which part of the construction already
occurs in the arithmetic theory of ordinary tensors. Formal monomials
record the degree of each block, and multiplication of the monomials
records addition of degrees in a tensor product. This description
also identifies precisely where the symmetry enters.

Suppose $b=1$ and $\langle A\rangle_{\Z}$ is free. Choose lattice
coordinates and embed each $T_a$ in the original array by filling
the other entries with zeros. For $X$ a list of variables set
$Y(X)=\sum_a T_a X^a$. In ordinary grouped tensor powers the coefficient
of $X^c$ in $Y(X)^{\bp n}$ is the zero-padded $B_{n,c}$, since its
summands are exactly the words with total tuple $c$. Projections and
inclusions remove the padding integrally. Multiplication by $X^h$
for a common shift $h$ clears negative exponents and adds $\beta(h)$
to the limiting tilted value. With Gauss weights $-\beta$ this is the
coefficient formula in \cite[Proposition 2.5]{Sim}. This identifies
the overlap explicitly. Its height theorem \cite[Theorem 2.11]{Sim}
allows deformations and Newton cuts. We use the ordinary comparison
on selected blocks instead, and retain a prescribed real mean and a
separate local profile. No general dominance over the Newton-cut
inequality is asserted. For nontrivial $b$ the ordinary polynomial
power would omit \mbox{(3.1)~\cite{companion1}}.

\section{Adelic comparison for graded hypergraph networks}\label{s:net}
We now study the correction term left open by Theorem~\ref{D}(ii).
Two features of the proof of Theorem~\ref{F} are important. A prescribed
edge frequency does not prescribe the joint frequencies of letters at
a site. Also, a triangular basis change can alter the norm in a direction
that would give a negative coefficient of a minor height. We address
the first issue by averaging over independent permutations of copies
and the second by constructing an order on incident letters.

\subsection{Data and precedents}
Think of a hyperedge as a choice of one label read at several
sites. A site incident to two edges receives an ordered pair of
labels. Even if the two labels were supplied independently, a local
linear map may mix their pairs within a degree. The task is to
recover enough information about the separate edges after these
maps have acted.

Use a finite nonempty list of edges and finite nonempty alphabets in the
setup of Theorem~\ref{F}. The two-site prices, the diagonal rule on every
subset and the transport interpretation come from
\cite[\S1.2]{Sim}. The graph tensor and its tight support are classical.
See Strassen \cite{Str91} and Christandl, Vrana and Zuiddam
\cite[Definition 1.1.27 and Lemma 1.1.28]{Graph}. The archimedean
estimate below is related to norm minimization on group orbits in
Kempf--Ness theory \cite{KN}. We give the minors and the local
inequalities directly. The axioms required here are more limited than
the arithmetic conclusion of Hypothesis~\ref{hyp:atg}. For fixed $S$ use
the product, block sum, monotonicity and scalar rules of
Sections~\ref{s:prof}--\ref{s:adelic}, measurability, and
\eqref{eq:localdom}. Require explicitly that for both prices a diagonal
on any $e$ padded by neutral lines has its own width $W(e)$.
For the laws in \cite[Theorem 1.3]{Sim} the rule follows by taking the
sum on $e$ before padding. Throughout, $w=W(S)>0$ and $w_e=W(e)>0$.

A site letter is a tuple $x\in X_i=\prod_{e\ni i}Z_e$ with degree
$c_i(x)=\sum_{e\ni i}a_{e,i}(x_e)$. An isolated site has one empty
letter. For an edge assignment $z=(z_e)_e$ write $x_i(z)$ for the
restricted tuple. The support of $R$ consists of the distinct coordinates
$(x_i(z))_i$, each carrying a root of unity from the shuffle. In
particular every degree $\sum_e a_e(z_e)$ occurs. The $g_i$ have
degree-preserving left inverses over $K$, obtained by extending a basis
in every degree. Consequently the support in degrees and the geometric
values of all degree blocks of powers are unchanged. This also proves
$Q_T=\sum_e\conv\{\bar a_e(z)\}$, with the sum interpreted as a
Minkowski sum. In this section take real coordinates in the group
generated by the individual edge degrees, enlarged to the direct sum
of finitely generated site groups if needed. The original span embeds
there by exactness of tensoring with $\R$ over $\Z$. Linear forms extend
from the original span, so neither the means nor the rate functions change.

Start with $R$, before applying the maps $g_i$. Fixing total degree
alone may leave many possibilities for the frequency of a particular
label. We refine the degree block by fixing each of these frequencies.
Every edge then carries a uniform label whose alphabet consists of
words with prescribed counts. Its size determines the contribution
of that edge to both prices.

\begin{lem}[Edge counts]\label{l:edge}
Let $k_{ez}\ge0$ be integers with $\sum_z k_{ez}=n$ on every edge,
$u_e(z)=k_{ez}/n$, and $M_e=n!/\prod_z k_{ez}!$. Project $R^{\bp n}$
at every site onto words in which the marginal counts on every incident
edge are $k_{ez}$. The resulting tensor $U$ lies in degree
$a=\sum_{e,z} k_{ez}a_e(z)$ and has
\[
 H(U)=P_v(U)=\sum_e w_e\log M_e,\qquad
 \|\sigma U\|_{\rm F}^2=\prod_e M_e .
\]
For the full network the following maximum has a unique optimizer,
where the variables are edge probability vectors.
\[
 \Hh_T(q)=\max_{\sum_{e,z}t_e(z)\bar a_e(z)=q}\sum_e w_e s(t_e).
\]
\end{lem}
\begin{proof}
The projection is a coordinate projection on each site. Its supported
coordinates are in bijection with independent choices of a word of the
given counts on each edge. Regroup the $n$ copies by edges. Symmetry
and naturality identify the two grouped products by local permutations
of factors with unit multipliers. In detail, swapping adjacent edge
states before gathering at the sites interchanges two maps out of
the unit, with trivial crossing on the two units. After gathering, the
corresponding swap is performed separately within every site. This
follows by applying the symmetry axiom to the two whole states and
then interleaving their legs. The swaps carry the same count conditions
to the regrouped order. Within an edge the word diagonal may have
a unit coefficient depending on the word. A diagonal change on one
of its legs removes it. In gathering the different edge powers the
total degrees of the words on each edge and site are fixed, so the
remaining shuffle contributes a common unit. Thus $U$ is equivalent
to the product of ordinary edge diagonals of sizes $M_e$ by monomial
matrices whose entries and inverse entries have absolute value one
when nonzero. Both prices and the norm formula follow.

For a fixed degree, every supported coordinate has exactly one count
list. Its piece is obtained by projections and the sum of the pieces
is the image of their external block sum under the inclusions at every
site. Even when images overlap this fold is integral. There are at most
$(n+1)^{\sum_e|Z_e|}$ lists. The geometric price of the block lies
between the greatest piece price and that price plus
$w\sum_e|Z_e|\log(n+1)$. On each edge
\[
 n s(u_e)-|Z_e|\log(n+1)\le\log M_e\le n s(u_e).
\]
Indeed the multinomial probability at $k$ for law $u_e$ is
$M_e e^{-ns(u_e)}$. This is a mode. From any other positive-probability
list move one count from a coordinate with excess over $k$ to one
with deficit. For current counts $l$ the ratio is
$l_z k_{ez'}/((l_{z'}+1)k_{ez})\ge1$. Zero-probability letters can be
discarded. There are at most $(n+1)^{|Z_e|}$ possibilities, giving
the bounds. This is the elementary type estimate of information
theory, cf.\ \cite[Chapter 11]{CT}.

Take a sequence computing the geometric profile and pass to a convergent
subsequence of its maximizing frequency lists. Their limits satisfy
the required real constraint and the upper bound follows by continuity.
Conversely approximate any feasible list by rational frequencies of
common denominator $n$, rounding down and distributing the missing
counts separately on every edge. The resulting exact degrees may
vary, but their normalized real images converge to $q$. The lower
bound follows from the projected piece and \eqref{eq:profileintro}.
The feasible set is nonempty and compact. Strict concavity of entropy
on each simplex and positivity of all $w_e$ give uniqueness.
\end{proof}

\subsection{Orders and flags}
We next recover the arithmetic information in the maps $g_i$. An
ordered list of independent columns gives a flag of subspaces, one
for each prefix of the list. Its successive volumes will enter the
estimate with coefficients determined by the edge frequencies.
If all letters in a degree are equally likely, only the volume of
the full list survives. Unequal probabilities can make shorter
prefixes relevant as well.

For the optimizing $t$, define $\mu_i(x)=\prod_{e\ni i}t_e(x_e)$.
At a site, order the columns within each homogeneous group $c$ by
decreasing $\mu_i$. Write the ordered weights as $\mu_{icj}$ for
$1\le j\le d_{ic}$ and put $\mu_{ic,d_{ic}+1}=0$. Let $G_{icj}$ be the
matrix of the first $j$ columns of that group in the target of degree
$c$. Write $\Delta(G)$ for the vector of all maximal minors of a
full-column-rank matrix. For a nonzero coordinate vector $y$ use
\[
 h(y)=\frac1d\sum_\sigma\log\|\sigma y\|_2+
             \sum_{v\nmid\infty}n_v\log m_v(y).
\]
By comparison with any one nonzero coordinate and the product formula
this height is nonnegative. Set
\begin{equation}\label{eq:flagheight}
 L_g(t)=\sum_{i,c}\sum_{j=1}^{d_{ic}}
 (\mu_{icj}-\mu_{ic,j+1})\,h\big(\Delta(G_{icj})\big).
\end{equation}
The columns are independent. At a tie, internal differences vanish and
the prefix ending with the tie has the same minors up to sign.
Thus $L_g(t)$ is well defined, including when a letter is absent in
the optimizing distributions.

Ordering by probability makes the height coefficients nonnegative.
For triangular elimination we also need to rule out contributions
from off-diagonal entries. We do this by assigning numbers to the
letters which increase along the chosen order and whose sum over
all sites is fixed by the edge counts. A triangular operation can
then preserve the sum only by preserving each letter.

\begin{lem}[An order compatible with the edge counts]\label{l:order}
Under either hypothesis of Theorem~\ref{F} there exist real functions
$u_{ie}$ on $Z_e$ such that
\[
 \sum_{i\in e}u_{ie}(z)\text{ is independent of }z,\qquad
 u_i(x)=\sum_{e\ni i}u_{ie}(x_e)
\]
is injective within each degree and, there, $\mu_i(x)>\mu_i(y)$
implies $u_i(x)<u_i(y)$.
\end{lem}
\begin{proof}
First prepare tie breakers. Index the edges by distinct positive integers
$h_e$, label each alphabet by distinct integers $j_e(z)$ and choose
nonzero integers $\eta_{ie}$ of sum zero on each edge, for instance
$1,\ldots,1,1-|e|$. The functions
$\eta_{ie}N^{h_e}j_e(z)$ have sum zero along an edge. At each site
two distinct letters have a nonzero polynomial difference in $N$,
because at least one coefficient is nonzero. A single positive integer
$N$ avoids the finitely many roots. This gives the required order
under (ii), since the uniform lists maximize each entropy separately
and all $\mu_i$ are then constant. It also resolves ties in any weak
order by adding a sufficiently small positive multiple, which preserves
every strict inequality in the finite collection.

Under (i) first assume $b_i>0$ and every $t_e(z)>0$. Differentiate the
objective on the affine space of constraints. Its differential vanishes
on the kernel of the linear constraints, since both signs of a small
variation are feasible. The annihilator of that kernel is the row
space, even for redundant constraints. Absorbing signs and the
constant derivatives of the linear terms gives a linear form $\ell$
and constants $C_e$ with
\[
 w_e\log t_e(z)=\ell(\bar a_e(z))+C_e .
\]
Extend $\ell$ to a sum of forms $\ell_i$ on the site spaces and set
$u_{ie}(z)=-b_i\log t_e(z)+\ell_i(\bar a_{e,i}(z))$.
Their sum on $e$ is $-C_e$. Within degree $c$ the site value is
$-b_i\log\mu_i(x)+\ell_i(\bar c)$, which gives the required strict
comparisons. Apply the tie breakers.

For the general case let $t^0$ be uniform with mean $q^0$. For $0<\delta<1$
use the positive auxiliary weights $w_e^\delta=\sum_{i\in e}(b_i+\delta)$
and mean $(1-\delta)q+\delta q^0$. The list
$(1-\delta)t+\delta t^0$ is strictly positive and feasible.
Every maximizing list is positive, since otherwise moving a distance
$\epsilon$ toward this feasible list gains a positive multiple of
$-\epsilon\log\epsilon$ on the zero coordinates and changes the
other terms by $O(\epsilon)$. Each limit of optimizers as $\delta\downarrow0$
has mean $q$ and its original objective is at least that of $t$, by
comparison with the interpolated list and continuity. Uniqueness implies
convergence to $t$. All strict comparisons of the limiting $\mu_i$
therefore hold simultaneously for any sufficiently small fixed $\delta$.
Use the codes at that $\delta$, with tie breakers. Their edge sums
are constant on the whole alphabet, including letters of limiting
weight zero. Only the order uses the auxiliary weights.
\end{proof}

\subsection{Symmetrization and the proof of the estimate}
Fix a word length $n$ and a list of counts on each edge. On two incident
binary edges whose words contain equally many zeros and ones, the ones
may occupy identical or complementary sets of positions. The marginal counts alone give no control over this
alignment. A second tensor power, of length $l$, allows us to count
entire local words as letters. On each resulting piece diagonal
weights act by a single scalar. We can then average over permutations
of the words and take $l$ to infinity with $n$ fixed. This order of
limits matters because the number of word letters grows with $n$.

\begin{lem}[A transitive local average]\label{l:average}
Suppose a nonzero ordinary tensor $U$ has a finite group of simultaneous
permutations of the letters at its sites, transitive on each local
alphabet $J_i$, preserving $U$ up to local diagonal units. For any
nonzero $r_{ij}\in K$ let $D_i=\operatorname{diag}(r_{ij})_{j\in J_i}$.
Then
\begin{equation}\label{eq:aver}
 P_v((\otimes_iD_i)U)\ \ge\
 P_v(U)+\lambda\sum_i\frac1{|J_i|}\sum_{j\in J_i}\log|r_{ij}|_v .
\end{equation}
\end{lem}
\begin{proof}
For a fixed price split $U^{\bp l}$ by the counts of each letter on
each site. The projections and fold used in Lemma~\ref{l:edge} give
a nonzero piece $B$ of price at least
$lP_v(U)-w\sum_i|J_i|\log(l+1)$. Let its counts be $b_{ij}$.
For every group element $\gamma$, translate this very piece before
applying the diagonal maps. This is again a count piece, of the same
price since the changes of phases are units with integral inverses.
On it the diagonal product is a scalar. Projection of the weighted
power onto that piece therefore gives
\[
 lP_v((\otimes_iD_i)U)\ge P_v(B)+
 \lambda\sum_{i,j} b_{ij}\log|r_{i,\gamma j}|_v.
\]
For uniform $\gamma$, each $\gamma j$ is uniform on $J_i$ by
orbit--stabilizer. Average, use $\sum_j b_{ij}=l$, divide by $l$
and send $l$ to infinity with the alphabets fixed. The choice of
piece need not be common to the different prices. The estimate is
pointwise with no choice of a random maximizing piece.
\end{proof}

To combine the two lemmas we use the same order of columns at every
place. At a finite place we may use integral row operations, while at
an embedding we may use unitary ones. In both cases the order forces
the projected tensor to depend only on the diagonal pivots. Their
weighted logarithms can then be added across places as heights of
the same flags.

\begin{proof}[Proof of Theorem~\ref{F}]
Fix the orders of Lemma~\ref{l:order}. At each finite place perform
row elimination separately in each degree of $g_i$ without changing
the column order. At step $j$ choose a largest nonzero entry of column
$j$ among unused rows, interchange rows there and subtract integral
multiples of the pivot row from the rows below it. A pivot exists by
independence, since the preceding columns span the first $j-1$
coordinate rows after elimination. The operations and their inverses
are integral. At an embedding use unitary row operations instead,
rotating the unused tail of the column onto its first coordinate. The
result at any place $\nu$ is upper triangular with zero extra rows.
Denote its pivots by $r^\nu_{i,x}$, indexing rows by the corresponding
column letters. Set
\[
 A_\nu(t)=\sum_{i,x}\mu_i(x)\log|r^\nu_{i,x}|_\nu.
\]
On a prefix of $j$ columns, the only nonzero maximal minor of the
triangular matrix is the product of its first $j$ pivots. At a finite
place Cauchy--Binet in both directions preserves the maximum minor
norm. At infinity the squared Euclidean norm of the minors is the
Gram determinant by Cauchy--Binet and is invariant under a unitary
matrix. Summing the prefix logarithms with successive differences of
weights telescopes, since $\sum_{j\ge l}(\mu_{icj}-\mu_{ic,j+1})
=\mu_{icl}$. Hence
\begin{equation}\label{eq:allflags}
 d^{-1}\sum_\sigma A_\sigma(t)+\sum_{v\nmid\infty}n_v A_v(t)=L_g(t).
\end{equation}
All but finitely many finite prefix norms equal one, by choosing
one nonzero minor in each of the finitely many prefixes.

Choose edge counts as in Lemma~\ref{l:edge} with $u_e\to t_e$,
and write $a_n$ for their degree, $q_n=\bar a_n/n$. In the block
$B_n=(T^{\bp n})_{a_n}$ apply these row operations at every copy,
then project the output onto the used rows with the prescribed
edge counts. The row operations commute with the groupings since
they preserve degree. We claim that only the diagonal entries of the
triangular maps contribute to the projected tensor. In a contributing
term the output letter at each site and copy can only move to a
smaller or identical code within its degree. Each input coordinate
has total code $n\sum_e C'_e$, where $C'_e=\sum_{i\in e}u_{ie}(z)$.
Each retained output word tuple, even one whose labels do not match
pointwise between sites, has total code
\[
 \sum_{e,z}k_{ez}\sum_{i\in e}u_{ie}(z)=n\sum_e C'_e .
\]
Thus no code decreases anywhere. Injectivity within a degree forces
equality of the input and output letters. The projected result is
exactly $U$ of Lemma~\ref{l:edge} multiplied on each local word
$(x_1,\ldots,x_n)$ by $\prod_{h=1}^n r^\nu_{i,x_h}$.

At a finite place the local alphabet of this $U$ is the product,
over incident edges, of the sets of words with the prescribed counts.
By the monomial identification in Lemma~\ref{l:edge}, the group
$\prod_e\mathfrak S_n$ permuting positions independently on the
edges acts transitively at each site, preserving the tensor up to
local units. In a uniform local word, the letter at a given position
therefore has distribution $\prod_{e\ni i}u_e(x_e)$.
Apply Lemma~\ref{l:average} to these \emph{word} alphabets, with $n$
fixed while $l$ tends to infinity. Integrality of the preceding
projections gives
\[
 P_v(B_n)\ge\sum_e w_e\log M_e+\lambda n A_v(u).
\]
Here $A_v(u)$ uses the same pivots, with the product weights formed
from $u$ instead of $t$. Sending $n$ to infinity gives
\begin{equation}\label{eq:netlocal}
 \Pp_{v,T}(q)\ge\Hh_T(q)+\lambda A_v(t).
\end{equation}
In particular it was unnecessary to assume that a single letter-count
piece has the product distribution.

At an embedding, the projected tensor has exactly $\prod_e M_e$
nonzero coordinates. Under the uniform measure on these coordinates the
edge words are independent and uniform. The mean logarithm of the
absolute values of the coordinates is $n A_\sigma(u)$, since the
initial phases have modulus one. The squared norm of the original
block dominates that of its orthogonal projection. Arithmetic--geometric
mean on the squared absolute values and Lemma~\ref{l:norm} give
\[
 \log\|\sigma T\|_{\rm F}-\tfrac12 I_\sigma(q_n)
 \ge n^{-1}\log\|\sigma B_n\|_{\rm F}
 \ge \frac1{2n}\sum_e\log M_e + A_\sigma(u).
\]
Use lower semicontinuity of $I_\sigma$ to obtain
\begin{equation}\label{eq:netarch}
 \log\|\sigma T\|_{\rm F}-\tfrac12 I_\sigma(q)
 \ge \tfrac12\sum_e s(t_e)+ A_\sigma(t).
\end{equation}
By local domination and the first paragraph of the proof of
Lemma~\ref{l:transfer}, each normalized defect is nonnegative.
By \eqref{eq:netlocal} it is at most $\lambda(c_v(q)-A_v(t))$,
which vanishes off a finite set. Take expectations and add. Substituting
\eqref{eq:allflags} and \eqref{eq:netarch} proves the first upper
bound in \eqref{eq:F}. Inclusion of convex hulls gives $w_e\le w$
by the width formula of Section~\ref{s:flags}. This and $L_g(t)\ge0$
give the second upper bound.

For three sites put $b_i=(d_{ij}+d_{ik}-d_{jk})/2$, where $d_{ij}$
is ordinary distance. The triangle inequalities give nonnegativity,
and $b_i+b_j=d_{ij}$ and $\sum_i b_i=W(S)$ cover every edge, also
in the collinear case. Finally take one full neutral edge of size
$m>1$ with identity maps. Its two prices are $w\log m$, its budget
is $\tfrac12\log m$ and the defect vanishes. Increasing the last
coefficient makes the right side negative.
\end{proof}

The formula simplifies when the grading is trivial. All edge
assignments then have the same mean, and each edge can realize its
full entropy. This gives a direct estimate for a familiar trilinear
tensor even after arbitrary injections of its three spaces.

\begin{cor}[Neutral networks and matrix multiplication]\label{c:triangle}
In the neutral case write $M=\prod_e|Z_e|$ and
$d_i=|X_i|$. For arbitrary full-column-rank $g_i$ the stronger
correction in Theorem~\ref{F} is
\[
 \tfrac12\log M+\sum_i d_i^{-1}h(\Delta(g_i)).
\]
This includes the tensor of the trilinear form $\operatorname{tr}(ABC)$
on compatible rectangular matrix spaces.
\end{cor}
\begin{proof}
The means are all zero, so each $t_e$ is uniform. Within a site the
only nonzero final difference of weights is $1/d_i$. For three edges
with alphabets indexed by $a,b,c$, the triangle has coordinates
$\sum_{a,b,c}e_{ab}\otimes e_{bc}\otimes e_{ca}$ up to local reorderings.
Pairing with $A,B,C$ gives the trace formula. This familiar graph
tensor is discussed in \cite{Graph}. The changes on its local matrix
spaces may mix the two incident indices.
\end{proof}

For a nonconstant profile a change in the geometry of one column
has a cost proportional to its frequency. The next example computes
that cost at every mean, with an integral retraction making it
possible to separate the archimedean contribution.

\begin{ex}[A nonconstant profile and a nonzero flag height]\label{ex:flag}
Over $\Q$ take a triangle of side two. Each edge carries two labels
$0,1$ with opposite endpoint degrees $z e_j,-z e_j$ in $\Z^3$, where
$e_j$ marks that edge. The mean fixes the three frequencies $p_j$ of
the label one. For an incident pair of letters at the first site of
the form $(1,z)$ replace its basis vector by $(1,1)$ in a separate
two-dimensional space of the same degree. Send all other vectors
to distinct coordinate vectors in their respective degrees. Here
the first bit marks edge one. Each degree has a single input column.
Thus $L_g(t)=\tfrac12p_1\log2$, since each doubled column has
squared norm two and is primitive. We have
$\Hh_T(q)=2\sum_j s((1-p_j,p_j))$. Each local change has an integral
left inverse, and each degree block contains an entry of modulus one
at all finite places. Hence the normalized losses vanish by
Lemma~\ref{l:edge} and the polynomial fold bound, also for $P_v$.
The first upper bound is an equality. Indeed the grouped squared norms
factor over the three bits with weights $(1,2),(1,1),(1,1)$, respectively.
In \eqref{eq:rate} the three variables separate because each edge
degree varies in an independent direction. For weights $(1,a)$ the
infimum of $\log(1+ae^u)-pu$ is $s((1-p,p))+p\log a$ by setting
$ae^u=p/(1-p)$ and using limits at the endpoints. Substitution gives
$\Bb_T(q)=\tfrac12\sum_j s((1-p_j,p_j))+\tfrac12p_1\log2$.
\end{ex}

In the preceding construction each degree specifies the incident
letters completely. When two letters have the same degree, a change
of basis within that degree can alter a prefix of the flag even if
its full image is unchanged.

\begin{ex}[Mixing two letters of equal degree]\label{ex:mix}
On the same triangle use degrees in $\Z$. At site 1 the two incident
bits $a,b$ have degrees $a,b$, and the opposite ends carry $-a,-b$.
The third bit $c$ has degree zero at both ends. The tensor has
coordinates indexed by the three pairs shown below. The small exterior
lines indicate the output spaces.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line width=.65pt,font=\small]
\node[draw,fill=black!5,rounded corners=1.5pt] (X) at (0,1.65) {$g_1(a,b)$};
\node[draw,rounded corners=1.5pt] (Y) at (-2.0,0) {$(a,c)$};
\node[draw,rounded corners=1.5pt] (Z) at (2.0,0) {$(b,c)$};
\draw (X)--node[above left] {$a$} (Y)--node[below] {$c$} (Z)--node[above right] {$b$} (X);
\draw (X.north)--++(0,.4);
\draw (Y.west)--++(-.45,0);
\draw (Z.east)--++(.45,0);
\node[align=left,anchor=west] at (3.0,.85)
 {$g_1|_{c_1=1}=\begin{pmatrix}1&0\\1&1\end{pmatrix}$\\[5pt]
  ordered letters $(1,0),(0,1)$};
\end{tikzpicture}
\end{center}
All other maps or blocks are identities. At mean
$q=(1,-3/4,-1/4)$ the frequencies of ones for $a,b$ are forced to
be $3/4,1/4$ respectively. For $c$ the optimizer is uniform by
strict concavity and symmetry. In the degree-one block the weights
are $9/16$ and $1/16$. The first column has height
$\tfrac12\log2$ and the determinant has height zero. Therefore
$L_g(t)=\tfrac14\log2$, although the full matrix is unimodular.
The two-dimensional block mixes independent edge labels. Its first
prefix, lost in a determinant-only estimate, is responsible for the
positive correction. For every finite place both directions of this
change are integral, so the local profiles are the original ones.
The roofs are zero since every nonzero degree block of the original
tensor contains a unit and both maps preserve maximum norms.
\end{ex}

The preceding example separates the contribution of a prefix from the determinant of the entire block. We next isolate the part of the coding argument that can be checked directly on the optimizer.

\begin{rem}[A test beyond additive widths]\label{r:LP}
The proof needs only the codes in Lemma~\ref{l:order}. Their existence
for a given optimizer can also be tested by finitely many linear
constraints. Use the equalities of edge sums, and require
$u_i(y)-u_i(x)\ge1$ for each strict weight comparison in one degree.
Strictly feasible differences can all be scaled to at least one, and
ties can then be separated by the perturbation in that lemma.
For the complete graph on the vertices of a unit square, additive
widths would force all three sums of distances of opposite pairs
to be equal. They are $2,2,2\sqrt2$. This rules out that sufficient
condition. It does not disprove the inequality. In particular all
neutral changes on this graph are covered by Corollary~\ref{c:triangle}.
\end{rem}

\section{Products, sums and the exact slack}\label{s:closure}
The edge presentation was used to prove a lower bound on the part
of the height left after accounting for local losses. Once we have
that bound on each of several states, we can combine the states at
the level of their profiles. The remaining issue is how to divide
a prescribed total mean among the factors or summands.

Fix the same sites, scales and functionals on all factors. We keep
track of the archimedean contribution $J_{\sigma,T}$ and the slack
$\mathcal S_T$ in the inequality with coefficient $1/2$. In this
form we will be able to combine estimates even if the resulting
network no longer admits the order of Lemma~\ref{l:order}. Define
\[
 J_{\sigma,T}(q)=\log\|\sigma T\|_{\rm F}-\tfrac12 I_{\sigma,T}(q),\qquad
 \mathcal S_T(q)=\Bb_T(q)-\lambda^{-1}\mathfrak D_T(q)
                 -\frac{\Hh_T(q)}{2w}.
\]
Use the finite local domination rule. Assume the defect sums on the input
tensors converge at every mean. They may have infinitely many nonzero terms.
Then
\begin{equation}\label{eq:slack}
 \mathcal S_T(q)=\frac1d\sum_\sigma J_{\sigma,T}(q)
  -\frac{\Hh_T(q)}{2w}
  -\frac1\lambda\sum_{v\nmid\infty}n_v\E_v
   [\Hh_T(q)-\Pp_{v,T}(q)] .
\end{equation}
Indeed the roofs $c_v$ cancel term by term, and only finitely many
are nonzero.

For a product one chooses a mean in each factor and adds the means.
For a sum one must also specify how frequently each summand occurs.
The possible orders of the summands contribute an entropy term.
Its coefficient in the geometric price and its coefficient in the
archimedean norm are linked by the same factor $1/(2w)$ that
appears in the sharp comparison.

\begin{prop}[Composition at fixed mean]\label{p:close}
Let $T_j\ne0$ share a grading group and a bicharacter satisfying
$b(g,h)b(h,g)=1$. Embed the
finitely many mean spaces in their common real span. For a grouped
product $T=T_1\bp\cdots\bp T_m$ and $h=h_\Pi$ for either price, one has
\[
 h_T(q)=\max_{\sum_j q_j=q}\sum_j h_{T_j}(q_j).
\]
For $T=\bigoplus_j T_j$ on all sites one has
\[
 h_T(q)=\max_{\sum_j p_j q_j=q}
 \left(\sum_j p_j h_{T_j}(q_j)+w s(p)\right),
\]
where $p$ is a probability vector and $q_j\in Q_{T_j}$ in both formulas.
Take any maximizing split for the geometric profile. In the two cases,
respectively,
\[
 \mathcal S_T(q)\ge\sum_j\mathcal S_{T_j}(q_j),
 \qquad
 \mathcal S_T(q)\ge\sum_jp_j\mathcal S_{T_j}(q_j).
\]
In particular the sharp coefficient passes to any finite expression
built by these two operations from the families of Theorem~\ref{F}.
\end{prop}
\begin{proof}
The supports give the Minkowski sum for a product and the convex hull
of the union for a full sum. There is no cancellation, since factor
or summand coordinates can be recovered from any supported entry.
For each $\beta$ the tilted quantities of Proposition~\ref{p:profile}
add for products and take the soft sum of width $w$ for sums. Indeed
the character proof of Theorem~\mbox{A~\cite{companion1}} applies to $e^{\Pi/w}$ and
$\beta/w$, since all maps in the block estimates are integral and all
shuffle factors are units. It suffices to work over the subgroup
generated by the data at all sites. The linear form extends from the
mean span to this real balanced space.

Both right sides in the profile formulas are upper semicontinuous,
by taking convergent subsequences of optimizers in compact sets. Terms
with $p_j=0$ cause no problem since the profiles are bounded above and
below on their polytopes, by Proposition~\ref{p:profile} and the
finite vertex set. They are concave. In the sum case combine two
maximizers by mixing the probabilities and then, for positive mixed
mass at $j$, averaging the two means in proportion to their contributions
to that mass. Use concavity of the profiles and entropy. The tilted
maximum of the first candidate is the sum of the tilted maxima. For
the second, first optimize the separate $q_j$, then use
\[
 w\log\sum_j e^{a_j/w}
 =\max_p\{\textstyle\sum_j p_j a_j+w s(p)\}.
\]
Indeed the difference for a fixed $p$ is $wD(p\Vert r)$ where
$r_j=e^{a_j/w}/\sum_l e^{a_l/w}$ and
$D(p\Vert r)=\sum_{p_j>0}p_j\log(p_j/r_j)\ge0$ by
$\log x\le x-1$. Equality holds at $p=r$. This is the standard
relative entropy identity for the divergence of Kullback and Leibler \cite{KL},
cf.\ \cite[Chapter 2]{CT}. Separation of the
closed hypographs as in \eqref{eq:dual} proves the profiles agree.

For the archimedean terms,
$2J_{\sigma,T}(q)=\inf_\theta(\log\sum_a
\|\sigma T_a\|_{\rm F}^2 e^{\theta(\bar a)}-\theta(q))$.
The sums inside the logarithm multiply on products, as each coordinate
comes from one tuple of entries up to a phase. They add on full sums.
Taking an infimum of a sum bounds it below by the sum of the infima.
In the sum case first use the preceding entropy identity at width one
and the fixed $p$. Thus $J_{\sigma,T}$ dominates the sum of the
respective terms in the product case and the $p$-average plus
$s(p)/2$ in the sum case. For each local law evaluate the profile
at the chosen geometric split. Subtracting from the geometric maximum
bounds its loss by the corresponding combination of the individual
losses. This also proves summability, since negative parts are confined
to the finite support of the roofs and bounded by them. Substitute in
\eqref{eq:slack}. The term $s(p)/2$ cancels the geometric entropy
term divided by $2w$.
\end{proof}

In degree zero there is only one possible mean. For a direct sum,
each place still assigns its own relative weights to the summands.
The difference between these weights and the geometric ones accounts
for the entire gain in the preceding inequality.

\begin{cor}[Equality for a neutral block sum]\label{c:kl}
For neutral $T=\bigoplus_j T_j$ put $p_j\propto e^{H(T_j)/w}$,
$r_{\sigma,j}\propto\|\sigma T_j\|_{\rm F}^2$ and
$r_{v,j}\propto e^{P_v(T_j)/w}$, normalizing each list to sum one.
Suppress the mean zero in the notation. Then
\[
 \mathcal S_T=\sum_jp_j\mathcal S_{T_j}
 +\frac1{2d}\sum_\sigma D(p\Vert r_\sigma)
 +\frac{w}{\lambda}\sum_{v\nmid\infty}n_v\E_v D(p\Vert r_v).
\]
Equality with the weighted average occurs exactly when the archimedean
lists agree with $p$ at every embedding and the finite lists agree
with $p$ almost surely at every place.
\end{cor}
\begin{proof}
The geometric split is the displayed $p$. In the proof of
Proposition~\ref{p:close} retain the two exact relative entropy
differences. There is only one mean, so there is no further loss
from optimization. The series converges by the loss identity and
summability for the inputs and output. Strictness of $\log x\le x-1$
away from one proves the stated equality criterion.
\end{proof}

\section{A comparison retaining finitely many primes}\label{s:bridge}
A tensor may have a large cost of transport even when we do not know
a hypergraph presentation with injective maps. Moving a pair of its
legs apart can then be used to estimate a correction to the height.
There is a price for every rational prime we decide to retain. This
is why the argument starts with a fixed finite set and keeps track
of the gap $m_g$ in the movement inequality.

Here we use all placements, including products of translated arrays and
additional points at which several legs may coincide. At a common point
one groups the spaces and allows joint maps. We assume the simultaneous
law and local domination of Hypothesis~\ref{hyp:atg} with this scope,
the diagonal rule on subsets, and invariance under common translation
for $H$ and each $P_v$. Translation invariance is part of the conclusion
of \cite[Lemma 2.1]{Sim}. The following proof adapts the bridge
inequality of OpenAI \cite[\S A10, Proposition A.12]{Adelic}. Its
matched copies, midpoint sign matrix, recovery by a shared bit and
dyadic correction are theirs. We retain the losses at any prescribed
finite set of primes, apply the simultaneous estimate directly to the
output array, and use its exact Frobenius norm. This avoids any need
for local archimedean prices. Different pairs may move in different
directions.

\begin{proof}[Proof of Theorem~\ref{G}]
A leg of dimension $D$ can be moved by supplying a diagonal of size
$D$ between its two positions and contracting at the old one, as in
Section~\ref{s:flags}. The cost is at most the distance times $\log D$.
This proves $m_g\ge0$. When there are no nontrivial pairs the conclusion
is immediate by dropping nonnegative terms. First suppose the dimensions
are powers of two and split each pair into bit pairs by local reindexing.
There are $r=A_0/\log2$ such pairs. Denote the positions of pair $j$
by $x_j,y_j$ and the prescribed moves by $h_j,-h_j$ with $\|h_j\|=g$.

\emph{Matching.}
Index $M=N^r$ copies by $\alpha\in\{1,\ldots,N\}^r$, translated by
$\tau_\alpha=\sum_j\alpha_j(x_j+h_j-y_j)$. Match the first bit of
type $j$ in copy $\alpha$ to the second bit in copy $\alpha+e_j$
whenever $\alpha_j<N$. Their positions are $x_j+\tau_\alpha$ and
$x_j+h_j+\tau_\alpha$. Interchanging their locations performs the
desired moves. Every bit belongs to at most one match, even when
translations coincide. The number of matches is $L=rM(1-1/N)$
and $2rM/N$ individual bits are unmatched.

\emph{The midpoint operation.}
For a matched pair with indices $a,b\in\{0,1\}$ keep both indices and
add a midpoint index $c\in\{0,1\}$ with multiplier
$2^{-1}(-1)^{c(a+b)}$. Call the output of all matches $U$.
The $2^L$ extensions of each coefficient occupy distinct coordinates
and have equal absolute value at infinity. Thus
\begin{equation}\label{eq:bridgeArch}
 h_\infty(U)=M h_\infty(Y)-\tfrac{L}{2}\log2,\qquad 2^L U
 \text{ is integral}.
\end{equation}
To recover the swapped pair, supply a common bit $t$ at the endpoints
and midpoint. Sum out $c$ with factor $(-1)^{ct}$. The resulting factor
is $\tfrac12\sum_c(-1)^{c(a+b+t)}$, one if $t=a+b$ modulo two and
zero otherwise. Adding $t$ to each endpoint modulo two exchanges $a,b$.
The three collinear points have width $g$. Move the unmatched bits
directly. Translation invariance and additivity therefore give
\begin{equation}\label{eq:bridgeH}
 H(U)\ge M H(Y_g)-(L+2rM/N)g\log2 .
\end{equation}

\emph{The finite places.}
The operation can be made using one sign matrix $((-1)^{ca})_{c,a}$
on each half interval. At each endpoint identify its supplied index
with the old bit and keep the bit. At the midpoint identify the two
new indices, keeping one. All these maps are integral. Row subtraction,
then column subtraction and a sign change diagonalize the matrix to
$\operatorname{diag}(1,2)$ by integral invertible maps. At $v\nmid2$
the price of each matrix is $(g/2)\log2$ and $1/2$ is a unit.
At $v\mid2$ the two matrices and the scalar together cost
\[
 g\log(1+e^{-2\lambda\log(2)/g})+\lambda\log2
 =g\log2+g\log\cosh(\lambda\log(2)/g).
\]
Thus with $\rho=g\log\cosh(\lambda\log(2)/g)$,
\[
 P_v(U)\le M P_v(Y)+L(g\log2+\mathbf1_{v\mid2}\rho).
\]
Combining this with \eqref{eq:bridgeH}, using
$2L+2rM/N=2rM$, gives exactly
\begin{equation}\label{eq:bridgepoint}
 M(H(Y)-P_v(Y))\le H(U)-P_v(U)+Mm_g+L\mathbf1_{v\mid2}\rho.
\end{equation}

\emph{The choice of primes.}
Apply the simultaneous inequality to $2^L U$ and drop the places outside
$B$ by integral nonnegativity. On returning to $U$, the term
$\lambda L\log2$ added to the archimedean side cancels exactly the
one added to the finite sum, since $2\in B$ and
$\sum_{v\mid2}n_v=1$. Thus the partial sum for $U$ is at most
$\lambda h_\infty(U)$ even though $U$ may have denominators.
Sum \eqref{eq:bridgepoint} over $B$ with the stated weights and
expectations, divide by $M$, and let $N\to\infty$.
By \eqref{eq:bridgeArch} the result is
\[
 \lambda(h_\infty(Y)-A_0/2)+|B|m_g+
       \frac{gA_0}{\log2}\log\cosh(\lambda\log(2)/g)
\]
as an upper bound. The inequality $\log\cosh z\le z^2/2$ follows
by integrating $\tanh z\le z$ for $z\ge0$ and using evenness.

\emph{General dimensions and limits.}
For fixed $g$ apply the bit result to $l$ grouped copies of $Y$ with
each designated dimension $D_j^l$ padded to $2^{\lceil l\log_2 D_j\rceil}$.
Inclusion and retraction are integral in both placements and the
padding only adds zeros to the norm. Hence the values of the arrays
are multiplied by $l$ and the sum of the log dimensions is
$lA_0+\epsilon_l$ with $0\le\epsilon_l<(\#\text{pairs})\log2$.
The new margin is $lm_g+2g\epsilon_l$. Divide by $l$ and pass to
the limit. For fixed $B$ one can now use the sequence in the statement
to remove both errors. Only after this limit do we exhaust the primes.
All original losses on $Y$ are nonnegative, so monotone convergence
proves the assertion.
\end{proof}

A power block gives more flexibility than a single copy. Its legs
can be factored and paired afresh at each length. For the fixed-mean
bound it suffices that the movement gap and the dyadic error, divided
by that length, both tend to zero along one sequence computing the
geometric profile.

\begin{cor}[A graded displacement criterion]\label{c:move}
For integral $T$ and a prescribed mean, choose integral degree blocks
$Y_j$ of powers $n_j\to\infty$ with means tending to $q$ and
$H(Y_j)/n_j\to\Hh_T(q)$. Suppose that after factoring legs at their
sites by coordinate reindexing there are disjoint pairs for each $Y_j$
of total log dimension $A_j$ and moves $g_j>0$ such that
\[
 \liminf_j A_j/n_j\ge\Hh_T(q)/w,\qquad
 m_{g_j}(Y_j)/n_j\longrightarrow0,\qquad A_j/(n_jg_j)\longrightarrow0 .
\]
Then $\mathfrak D_T(q)\le\lambda(\Bb_T(q)-\Hh_T(q)/(2w))$.
\end{cor}
\begin{proof}
Use Theorem~\ref{G} first with fixed $B$. Divide by $n_j$.
The two error terms tend to zero, and Lemma~\ref{l:norm} bounds
the archimedean limsup by $d^{-1}\sum_\sigma J_{\sigma,T}(q)$.
As in Lemma~\ref{l:transfer}, the pointwise lower limit of the
normalized losses dominates the uncorrected profile loss.
Fatou's lemma then gives the desired uncorrected estimate on $B$.
Exhaust the primes using nonnegativity for integral $T$. Finally
add $\lambda\sum_v n_v c_v(q)$ to both sides. Scalar invariance
also permits a single preliminary clearing of denominators.
\end{proof}

The next example exhibits the geometric mechanism in the simplest
setting. The two outer sites already account for the full width of
the placement. This leaves the vectors at intermediate sites free
to be linearly dependent.

\begin{ex}[Dependent spectator vectors]\label{ex:move}
Put two ends at distance $D$ and all other sites on the segment
between them. Take
$Y=\sum_{a=1}^r e_a\otimes e_a\otimes\bigotimes_i u_{ia}$
with all spectator vectors nonzero. They need not be independent at
any site. The full diagonal gives the upper bound $D\log r$ by
local maps. At each spectator choose a form nonzero on every
$u_{ia}$. This is possible over the infinite number field since a
product of nonzero linear polynomials cannot vanish identically.
Contraction gives a diagonal of rank $r$ after nonzero rescalings,
so $H(Y)=D\log r$. Moving the ends outward by $g$ proves the same
formula with $D+2g$. The margin vanishes for every $g$, and
Theorem~\ref{G} gives the sharp correction because $W(S)=D$.
Here the argument uses the global input. No injectivity of the
spectator maps has been used.
\end{ex}

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Integral precision and certificates}}
{\centering\small\scshape Integral precision and certificates\par}\nopagebreak
\section{Precision of local profiles and Witt truncation}\label{s:witt}
We return to the arithmetic question of comparing realizations. Even
if two systems of coordinates have been identified over a valued
field, one may know their entries only modulo a power of the maximal
ideal. A useful error estimate should work at every mean, including
those supported on a proper face of the degree polytope.

The local value and the geometric value behave differently under
congruence. We record a quantitative distinction that applies before
taking any expectation. Use a discretely valued field with uniformizer
$\pi$, $0<|\pi|_v<1$, and two tensors $X,Y$ on the same based graded
spaces with unit shuffle factors. Assume the ordinary price rules of
Section~\ref{s:prof}, with integral monotonicity and scalar covariance at
scale $\lambda$. The elementary entry estimates come from
\cite[\S1.2]{Sim}. For background on the related question of precision
in matrix computations see Caruso, Roe and Vaccon \cite{CRV}.

The key is to control all tilts at once. A potential can give a very
large weight to a block with small entries. Relative precision
within that block bounds its contribution to the error in terms of
the same weighted entry maximum. Duality then gives control of the
entire profile.

\begin{prop}[Uniform precision in the mean]\label{p:witt}
Suppose $A=\supp X$ is nonempty, $Y$ vanishes outside $A$, and
\[
 m_v(X_a-Y_a)\le |\pi|_v^l m_v(X_a)\qquad(a\in A)
\]
for an integer $l\ge1$. Let $N$ be the sum over $a\in A$ of the
numbers of coordinate positions in the blocks $X_a$. Then $Y$ has
support $A$ and the same roof $c_v$. For every $q\in Q_X$,
\begin{equation}\label{eq:witt}
 |\Pp_{v,X}(q)-\Pp_{v,Y}(q)|
 \le w\log\bigl(1+N|\pi|_v^{l\lambda/w}\bigr).
\end{equation}
If the geometric profiles coincide this also bounds the change in
$\mathcal L_v$ uniformly. No compatibility between different finite
places is required.
\end{prop}
\begin{proof}
Strict relative precision implies equal maxima by the ultrametric
inequality applied to an entry attaining the maximum. This proves
the two initial assertions and makes the hypothesis symmetric.
For a tilt $\beta$ let $F_\beta(T)=\exp((P_v)_\beta(T)/w)$, with
$F_\beta(0)=0$. The proof of Proposition~\ref{p:close} gives additivity
on external sums and integral monotonicity for degree-preserving
maps. Folding the two copies of the same space at every site
sends $T\oplus U$ to $T+U$. Consequently
$F_\beta(T+U)\le F_\beta(T)+F_\beta(U)$.
A single coefficient $z$ in degree $a$ has value
$|z|_v^{\lambda/w}e^{\beta(\bar a)/w}$ by the scalar rule and the power
formula. Inserting such a line and extracting any coordinate of a
tensor are integral maps preserving degrees. Thus with
$R_\beta=\max_a m_v(X_a)^{\lambda/w}e^{\beta(\bar a)/w}$,
\[
 R_\beta\le\min\{F_\beta(X),F_\beta(Y)\},\qquad
 F_\beta(X-Y)\le N|\pi|_v^{l\lambda/w}R_\beta.
\]
Use subadditivity in both directions, since a sign is a unit, and take
logarithms. The absolute difference between the two tilted prices is
bounded by the right side of \eqref{eq:witt} independently of $\beta$.
Subtract $\beta(q)$ and take infima in the two inequalities using
\eqref{eq:dual}. The final assertion follows by cancellation.
\end{proof}

For Witt vectors, the input precision is the number of coordinates
retained in the truncation. In the matrix case one can go further.
Each elementary divisor larger in absolute value than the precision
threshold is already determined, so only the remaining part of the
list contributes uncertainty.

\begin{cor}[Finite Witt data and matrix tails]\label{c:witt}
Let $k_0$ be a finite field of characteristic $p$. Use the Witt ring
$W(k_0)$ with $|p|_v=p^{-1}$. For blocks of maximum one with prescribed
support, the length-$l$ reductions determine local profiles up to
the diameter in \eqref{eq:witt}. A sufficient precision for diameter
at most $\epsilon>0$ is
\[
 l\ge\max\left\{1,\left\lceil
 \frac{w}{\lambda\log p}\log\frac{N}{e^{\epsilon/w}-1}
 \right\rceil\right\}.
\]
For an ordinary primitive matrix of known rank $r$ let $s_1,\ldots,s_b$
be the elementary divisor sizes strictly greater than $p^{-l}$.
These sizes are determined by the reduction. With
$S_l=\sum_{j=1}^b s_j^{\lambda/w}$ the possible local values in
Theorem~\ref{D}(i) lie in
\[
 [\,w\log S_l,\ w\log(S_l+(r-b)p^{-l\lambda/w})\,].
\]
This interval has the best possible endpoints given the reduction
and rank, allowing a limiting lower endpoint.
\end{cor}
\begin{proof}
Over a perfect field the Witt ring is the unramified complete discrete
valuation ring with residue field $k_0$ and uniformizer $p$. Truncation
to length $l$ has kernel $p^lW(k_0)$, since the Verschiebung shifts by
one coordinate and its product with bijective Frobenius is multiplication
by $p$. See \cite[Appendix A.2]{FO}. Apply Proposition~\ref{p:witt}
and solve the exponential inequality for $l$.

For the matrix assertion let $M,M'$ be lifts. For any matrix $B$ of
rank less than $j$,
$m_v(M'-B)\le\max\{p^{-l},m_v(M-B)\}$. The infimum characterization
in Lemma~\ref{l:smith} gives $s'_j\le\max\{p^{-l},s_j\}$.
Interchange the lifts. This proves equality whenever either size
exceeds the threshold. The visible sum is positive because a primitive
matrix has $s_1=1$. The other $r-b$ nonzero terms contribute at most
$(r-b)p^{-l\lambda/w}$. To see sharpness, diagonalize one lift by
integral invertible row and column operations. Keep the visible entries
and put $p^l$ in the remaining $r-b$ nonzero positions, or put $p^m$
there for $m\to\infty$. The inverse operations preserve the reduction
and the rank. These lifts attain the upper endpoint and approach the
lower one.
\end{proof}

For example, $\operatorname{diag}(1,0)$ and
$\operatorname{diag}(1,p^l)$ have identical length-$l$ data. The
difference of their local values is $w\log(1+p^{-l\lambda/w})$,
whereas the difference of their geometric values is $w\log2$.
With both roofs zero the difference of the defects tends to $w\log2$.
The hypothesis on geometric profiles in Proposition~\ref{p:witt}
therefore matters even for primitive neutral matrices.

\section{A quotient at one vertex of a triangle}\label{s:quotients}

We consider a partial matrix multiplication tensor in which one matrix
has a prescribed rectangular block of zeros. The case of a single
missing entry in a $2\times2$ matrix goes back to Bini, Capovani,
Romani and Lotti \cite{BCRL}. For the complexity of partial products
see Sch\"onhage \cite{Schoenhage} and Vrana \cite[\S1]{VranaPartial}.
Our question concerns the adelic loss after arbitrary injective changes
of the remaining local spaces. The main point is to separate the positions
of the missing entries from the labels still free on each edge.

\subsection{The quotient and a tensor of disjoint sets}
Throughout this section the grading is neutral. Take three distinct
sites $A,B,C$ of the plane, with distances $d_{AB},d_{AC},d_{BC}$.
Write $w=W(\{A,B,C\})$ and $b_A=w-d_{BC}$, $b_B=w-d_{AC}$,
$b_C=w-d_{AB}$. These numbers are nonnegative and sum to $w$.
Use the geometric and finite prices of Section~\ref{s:net}. For the
arithmetic assertion we also assume the simultaneous comparison of
Hypothesis~\ref{hyp:atg}. We suppress the mean zero.

Start with edge alphabets $[m],[n],[k]$ on $AB,AC,BC$, respectively,
where $[l]=\{1,\ldots,l\}$. Suppose the map at $A$ has kernel
$U\otimes V\subset K^m\otimes K^n$, with
\[
 0<r=\dim U<m,\qquad 0<t=\dim V<n,\qquad k\ge1,
\]
and the maps at $B,C$ are injective. Choose bases of the first two
edge spaces beginning with bases of $U,V$. On the other end of each
edge use the inverse transpose of the basis change. This leaves the
edge tensor unchanged since $(M\otimes M^{-\mathsf t})\sum_i e_i\otimes
e_i=\sum_i e_i\otimes e_i$. The remaining basis pairs at $A$ span a
complement of the kernel. Thus the given tensor has a presentation
\begin{equation}\label{eq:qform}
 T=(g_A\otimes g_B\otimes g_C)R,\qquad
 R=\sum_{\substack{a\in[m],\ b\in[n],\ c\in[k]\\
                    a>r\ \mathrm{or}\ b>t}}
 e_{ab}\otimes e_{ac}\otimes e_{bc}
\end{equation}
in which all three displayed maps are injective on their indicated
spaces. We fix such a presentation. All height terms involving $g$
refer to this choice. The original tensor and its norms are unchanged.

Call $a\le r$ and $b\le t$ exceptional. In a word of length $N$ let
$I,J$ be the positions of the exceptional $a$'s and $b$'s. They must
be disjoint. For integers $i,j\ge0$ with $i+j\le N$, define
\[
 V_{N,i,j}=\sum_{\substack{I,J\subseteq[N],\ I\cap J=\varnothing\\
                  |I|=i,\ |J|=j}}e_{I,J}\otimes e_I\otimes e_J,
 \qquad F_N(i,j)=H(V_{N,i,j}).
\]
The first site records both sets. Its map can therefore depend on
$J$, while the second site must use a single map for all $J$.
This distinction gives the two binomial coefficients in the next lemma.

\begin{lem}[Two restrictions between levels]\label{l:qmatch}
For $0\le i\le i'\le N-j$ put $C_l=\binom Nl$ and
$D_l=\binom{N-j}l$. Then
\begin{equation}\label{eq:qmatch}
 d_{AB}\log(D_{i'}/D_i)
 \le F_N(i',j)-F_N(i,j)
 \le d_{AB}\log(C_{i'}/C_i).
\end{equation}
For changes in $j$ the same bounds hold after interchanging
$i,j$ and $B,C$.
\end{lem}
\begin{proof}
We use the regular bipartite matching result of K\H onig
\cite{KonigMatching}, in the form supplied by Hall's theorem
\cite[Theorem 1]{HallMatching}. In an $M$-element ground set, take
$\binom M{i'}$ copies of each $i$-subset and $\binom Mi$ copies of
each $i'$-subset. Join copies whenever the smaller set is contained
in the larger. The sides have equal cardinalities. Each side has a
constant positive degree by permutation symmetry. Counting edges gives
the same degree on both sides. Counting the edges from any subset of
one side shows that its neighborhood has at least its cardinality.
Hall's condition gives a perfect matching.

Write $D_{AB}(l)$ for the wire of size $l$. With $M=N$, use the
matching to take
\[
 V_{N,i,j}\bp D_{AB}(C_{i'})
 \quad\text{to}\quad V_{N,i',j}\bp D_{AB}(C_i).
\]
At $B$ relabel each pair consisting of $I$ and its copy number by the
matched pair with set $I'$. Do the same at $A$ while retaining $J$,
and discard terms with $I'\cap J\ne\varnothing$. Every desired term
has a unique preimage, since $I\subseteq I'$ implies
$I\cap J=\varnothing$ whenever $I'\cap J=\varnothing$. Monotonicity
and the wire rule give the upper bound.

For the other direction take
\[
 V_{N,i',j}\bp D_{AB}(D_i)
 \quad\text{to}\quad V_{N,i,j}\bp D_{AB}(D_{i'}).
\]
At $B$ use one matrix $M_0$ whose columns are the pairs $(I',l')$,
$l'\in[D_i]$, and whose rows are $(I,l)$, $l\in[D_{i'}]$. Allow an
independent indeterminate in every entry with $I\subseteq I'$ and put
zero elsewhere. For a fixed $J$, restrict rows and columns to sets
disjoint from $J$. The resulting square matrix $M_J$ has size
$D_iD_{i'}$. The matching on $[N]\setminus J$ gives a determinant
monomial with coefficient $\pm1$, distinct from the monomials of all
other permutations. Thus the product of the determinants over all
$J$ is a nonzero polynomial. Since $K$ is infinite there is a single
specialization over $K$ making every $M_J$ invertible. Indeed one can
specialize successively, retaining a nonzero coefficient polynomial
in the remaining variables at each step.

For an input column avoiding $J$, every possible output row also
avoids $J$ by inclusion. At $A$ apply $M_J^{-\mathsf t}$ on the
block indexed by $J$, with $J$ retained. On each block the two maps
take the diagonal to the diagonal, yielding the required tensor.
Monotonicity gives the lower bound. Swapping the roles of the
two subsets proves the assertion for $j$. These specializations
are used only for $H$, so no assertion about their local inverses
at finite places is required.
\end{proof}

\subsection{Locating a maximizing pair}
The logarithmic size of a wire can have a nonintegral limit per copy.
To describe the remaining term, put
$\Omega=\{(x,y)\in\R_{\ge0}^2:x+y\le1\}$ and $z=1-x-y$.
Use $h_2(x)=s((x,1-x))$ and $h_3(x,y)=s((x,y,z))$, with $s$
the entropy of Theorem~\ref{F}. Define
\begin{align*}
 L_a(x)&=x\log r+(1-x)\log(m-r),\\
 L_b(y)&=y\log t+(1-y)\log(n-t),\qquad L_c=\log k,\\
 f(x,y)&=\lim_{\delta\downarrow0}\ \limsup_{N\to\infty}
 \max_{\substack{i,j\ge0,\ i+j\le N\\
         |i/N-x|+|j/N-y|<\delta}}N^{-1}F_N(i,j).
\end{align*}
For fixed $\delta>0$ the set of pairs is nonempty for large $N$
by rounding down. The support bound gives
$0\le F_N(i,j)\le w\log\binom{N}{i,j,N-i-j}$.
For each pair of real frequencies one can choose a sequence
$N\to\infty$ and counts approaching them with $F_N/N\to f$.
Indeed use radii $1/l$ and choose successively larger $N$ realizing
the inner limit superior to within $1/l$. Every approaching sequence
has upper limit at most $f$, by first fixing a radius and then sending
it to zero. This also proves upper semicontinuity by choosing one
such approximation for each member of a convergent sequence of pairs.

\begin{lem}[Geometric value and frequencies]\label{l:qprofile}
In the presentation \eqref{eq:qform},
\begin{equation}\label{eq:qvalue}
 H(T)=\max_{(x,y)\in\Omega}
 \{f(x,y)+d_{AB}L_a(x)+d_{AC}L_b(y)+d_{BC}L_c\}.
\end{equation}
Every maximizing pair satisfies
\begin{equation}\label{eq:qranges}
 (1-y)r/m\le x\le r/m,\qquad (1-x)t/n\le y\le t/n .
\end{equation}
The following upper bounds hold throughout $\Omega$,
\begin{align}
 f(x,y)&\le w h_3(x,y), \label{eq:qentropy}\\
 f(x,y)&\le d_{AB}h_2(x)+d_{AC}h_2(y), \label{eq:qwire}\\
 f(x,y)&\le b_A h_3(x,y)
 +\tfrac{b_B}{2}\big(h_3(x,y)+h_2(x)\big)
 +\tfrac{b_C}{2}\big(h_3(x,y)+h_2(y)\big). \label{eq:qaverage}
\end{align}
\end{lem}
\begin{proof}
Since the displayed $g$'s are injective, local left inverses give
$H(T)=H(R)$. In $R^{\bp N}$ retain words with $|I|=i, |J|=j$,
using coordinate projections at all three sites. At each end of $AB$
list the exceptional letters in their order of occurrence and then
the ordinary letters in their order of occurrence. Retaining $I$
makes this relabelling invertible. Do the same on $AC$ with $J$,
and keep the $c$-word on $BC$. The piece is therefore a product of
$V_{N,i,j}$ and three wires, of sizes
\[
 r^i(m-r)^{N-i},\qquad t^j(n-t)^{N-j},\qquad k^N .
\]
Every such piece is a restriction. Folding back at most $(N+1)^2$
pieces costs at most $2w\log(N+1)$ in addition to the largest
geometric value. Divide by $N$ and take a convergent subsequence of
maximizing frequencies for the upper bound in \eqref{eq:qvalue}.
For the lower bound use an approaching sequence realizing $f(x,y)$.
The maximum exists by upper semicontinuity on the compact triangle.

Fix $y$ and $0\le x<x'\le1-y$. In the lower estimate of
\eqref{eq:qmatch} use counts realizing $f(x,y)$ and choose
$i'=\min(N-j,\max(i,\lfloor Nx'\rfloor))$. Then $i'/N\to x'$.
For the upper estimate start with a sequence realizing $f(x',y)$
and put $i=\min(i',\lfloor Nx\rfloor)$. The binomial estimates
from Lemma~\ref{l:edge} have error $O(\log(N+1))$, uniformly
including zero counts. Hence
\[
 \begin{aligned}
 d_{AB}\big(\psi_y(x')-\psi_y(x)\big)
 &\le f(x',y)-f(x,y)\\
 &\le d_{AB}\big(h_2(x')-h_2(x)\big),
 \qquad \psi_y(x)=(1-y)h_2(x/(1-y)).
 \end{aligned}
\]
At $y=1$ set $\psi_1(0)=0$ as the only admissible value.
For $0<M\le1$ the function $M h_2(x/M)+L_a(x)$ increases strictly
up to $Mr/m$ and decreases strictly thereafter on $[0,M]$. In the
interior its derivative is $\log((M-x)r/(x(m-r)))$. Thus if
$x<(1-y)r/m$ the lower estimate strictly increases the objective
on replacing $x$ by $(1-y)r/m$. If $x>r/m$ the upper estimate
strictly increases it on replacing $x$ by $r/m$. The same argument
with the sites exchanged gives both bounds for $y$. These comparisons
also apply at equality of a frequency with an endpoint by continuity
of the entropy expressions. This proves \eqref{eq:qranges}.

The support bound gives \eqref{eq:qentropy}. For \eqref{eq:qwire}
supply independent $AB$ and $AC$ wires of sizes $\binom Ni,\binom Nj$
and discard intersecting pairs at $A$. For a second construction fix
$J$. The corresponding tensor has a single $C$-letter and is an $AB$
wire of size $\binom{N-j}i$. Folding the sum over $J$ therefore gives
\[
 F_N(i,j)\le w\log\binom Nj+d_{AB}\log\binom{N-j}i.
\]
Pass to the limit and use $h_2(y)+\psi_y(x)=h_3(x,y)$, obtained
by expanding the logarithms and extending continuously. This gives
$f\le d_{AB}h_3+b_C h_2(y)$. Fixing $I$ gives
$f\le d_{AC}h_3+b_B h_2(x)$. Their average is \eqref{eq:qaverage}.
\end{proof}

\subsection{Column orders and height comparison}
Fix any maximizer $(x,y)$ in \eqref{eq:qvalue}. Assign mass $x$
uniformly to the pairs with $a\le r,b>t$, mass $y$ uniformly to
those with $a>r,b\le t$, and mass $z$ uniformly to $a>r,b>t$.
Choose $c$ independently and uniformly. Denote the induced letter
probabilities at the three sites by $\mu_D$ for $D=A,B,C$.
Compute the flag height $L_g(x,y)$ from \eqref{eq:flagheight}
with the one neutral degree and these probabilities in place of
the product probabilities there. It is nonnegative by the same
product formula argument.

\begin{lem}[Ordering the surviving columns]\label{l:qorder}
There are real functions $u_A(a,b)$, $u_B(a,c)$ and $u_C(b,c)$ on the
surviving letters, each a sum of two functions of individual edge
labels, with the two contributions on an edge opposite. Each $u_D$
is injective and its increasing order is a nonincreasing order of
$\mu_D$.
\end{lem}
\begin{proof}
At $B$ an exceptional letter has mass $x/(rk)$ and an ordinary one
has mass $(1-x)/((m-r)k)$. The former is at most the latter by
$x\le r/m$. At $C$ use $y\le t/n$. The three masses per letter
at $A$, in the order of the preceding paragraph, are
\[
 p_1=\frac{x}{r(n-t)},\qquad
 p_2=\frac{y}{(m-r)t},\qquad
 p_0=\frac{z}{(m-r)(n-t)} .
\]
Now $p_1\ge p_0$ is equivalent to $mx\ge r(1-y)$, and
$p_2\ge p_0$ to $ny\ge t(1-x)$. Both follow from
\eqref{eq:qranges}. Choose $\alpha,\beta>0$ with
$\alpha>\beta$ if $p_1>p_2$ and $\beta>\alpha$ if $p_2>p_1$.
Use the preliminary functions
\[
 u_B=\alpha\mathbf1_{a\le r},\qquad
 u_C=\beta\mathbf1_{b\le t},\qquad
 u_A=-\alpha\mathbf1_{a\le r}-\beta\mathbf1_{b\le t}.
\]
They respect all strict probability comparisons, including those
against zero. Add a small positive multiple of the integer functions
in the first paragraph of the proof of Lemma~\ref{l:order} on the
full triangle, restricted to surviving letters. There are only
finitely many comparisons, so all strict orders persist and all
ties in the functions are separated.
\end{proof}

The loss on the disjoint-set tensor is the only part of the estimate
below requiring a global comparison. Keeping this term separate
allows one to improve the conclusion whenever a sharper estimate
on that tensor becomes available.

\begin{thm}[A rectangular kernel]\label{t:qbound}
In \eqref{eq:qform} assume Hypothesis~\ref{hyp:atg} and the subset
normalizations of Section~\ref{s:net}. For every maximizing pair of
\eqref{eq:qvalue}, abbreviate $L_a=L_a(x)$ and $L_b=L_b(y)$. Then
\begin{equation}\label{eq:qgain}
 0\le\mathfrak D_T\le
 \lambda\left(\Bb_T-\tfrac12(L_a+L_b+L_c)-L_g(x,y)\right).
\end{equation}
In particular,
\begin{equation}\label{eq:qcondition}
 b_C L_a+b_B L_b+b_A L_c+2w L_g(x,y)\ge f(x,y)
 \quad\Longrightarrow\quad
 \mathfrak D_T\le\lambda\left(\Bb_T-\frac{H(T)}{2w}\right).
\end{equation}
\end{thm}
\begin{proof}
Use the fixed orders of Lemma~\ref{l:qorder}. Perform the triangular
eliminations in the proof of Theorem~\ref{F} on the three injective
matrices in \eqref{eq:qform}. Write $r^\nu_{D,l}$ for the nonzero
diagonal pivot of the column indexed by letter $l$ at site $D$ and
place or embedding $\nu$. Set
\[
 A_\nu=\sum_{D,l}\mu_D(l)\log|r^\nu_{D,l}|_\nu .
\]
The prefix-minor calculation in \eqref{eq:allflags} uses only the
order of the probabilities and injectivity. It gives
\begin{equation}\label{eq:qflags}
 d^{-1}\sum_\sigma A_\sigma+\sum_{v\nmid\infty}n_v A_v=L_g(x,y).
\end{equation}
Only finitely many finite places have any pivot of absolute
value different from one, as each pivot norm is the ratio of two
successive prefix norms, starting with one.

\emph{Choosing the projections.}
Use a sequence $N,i,j$ realizing $f(x,y)$ at the chosen pair.
Within each of the four classes of $a$- and $b$-labels distribute
its number of occurrences $i,N-i,j,N-j$, respectively, as equally
as possible over its individual labels. Do the same with the $N$
occurrences of $c$. The resulting five lists consist of nonnegative
integers differing by at most one within each list. On each edge
prescribe these exact counts at both ends. Write $M_a$ for the
product of the two multinomial coefficients within the $a$-classes,
$M_b$ for the analogous product and $M_c$ for the multinomial
coefficient of the $c$-list. An empty list of occurrences contributes
one. For a class of size $l$ with $p$ occurrences, the balanced
multinomial coefficient is a maximum since moving one count from
a larger count to a smaller one increases the coefficient when
their difference exceeds one. All coefficients sum to $l^p$ and
there are at most $(p+1)^l$ lists. It follows that
\begin{equation}\label{eq:qcounts}
 N^{-1}(\log M_a,\log M_b,\log M_c)\longrightarrow(L_a,L_b,L_c).
\end{equation}

On the unweighted power $R^{\bp N}$ these projections give a tensor
$U_N$ isomorphic by local permutations to
\[
 V_{N,i,j}\bp D_{AB}(M_a)\bp D_{AC}(M_b)\bp D_{BC}(M_c).
\]
Indeed the reordering from Lemma~\ref{l:qprofile} now lists only
words of the prescribed counts within each class. In particular the
word alphabet at $A$ consists of pairs of disjoint sets and two label
lists, at $B$ of a set $I$ and the $a,c$ lists, and at $C$ of a set
$J$ and the $b,c$ lists. All such local words occur because
$i+j\le N$.

At any $\nu$ apply the row operations to each copy of $T$, discard
unused output rows and project each site onto the very same word
alphabet. An entry of an upper triangular matrix can only decrease
or preserve the letter's ordering function. Every input term has
total function value zero since each edge contributes opposite values
at its two ends. Every retained output tuple also has total value
zero, even if two ends do not match position by position. Indeed the
individual label counts on each edge are identical at its two ends.
This is the reason for prescribing the finer counts after choosing
$i,j$. No strict decrease is possible anywhere. By injectivity only
diagonal pivots contribute. The projected tensor is $U_N$ multiplied
on each local word $(l_1,\ldots,l_N)$ by
$\prod_{h=1}^N r^\nu_{D,l_h}$. The fixed orders need agree with the
limiting probabilities only.

\emph{The local averages.}
Simultaneous permutations of $[N]$ on the sets $I,J$ act transitively
on disjoint pairs of the prescribed sizes. In the reordered description
of $U_N$, combine these with arbitrary simultaneous permutations of
the two ends of each of the three independent wire alphabets.
The group preserves $U_N$ and is transitive on each local word
alphabet. Projection of the uniform distribution on supported
coordinates is therefore uniform at each site. For a uniformly
chosen supported coordinate the probability of the three classes
of pairs in a fixed position is $i/N,j/N,1-(i+j)/N$.
Given $I,J$, the label lists are independent. Within a list of
length $p>0$ the probability of a label in any given slot equals
its count divided by $p$, since the order of the list is uniform.
For instance, at a position in $I$ and for $a\le r,b>t$, the
probability of the pair $(a,b)$ is the product of the count of
$a$ divided by $i$ and the count of $b$ divided by $N-j$.
This product is independent of the particular $I,J$ containing
the position in $I$. The $c$-word is independent with the
prescribed counts.
Consequently the one-position letter laws $\mu_D^{(N)}$ converge
to $\mu_D$. Indeed a class with positive limiting frequency has
diverging length, so its conditional letter frequencies tend to
uniformity. A class of vanishing frequency contributes at most that
frequency to the joint law. Put
\[
 A_{\nu,N}=\sum_{D,l}\mu_D^{(N)}(l)\log|r^\nu_{D,l}|_\nu,
 \qquad
 W_N=d_{AB}\log M_a+d_{AC}\log M_b+d_{BC}\log M_c.
\]
Thus $A_{\nu,N}\to A_\nu$ at every fixed $\nu$ and
$(F_N(i,j)+W_N)/N\to H(T)$ by \eqref{eq:qvalue} and
\eqref{eq:qcounts}.

At a finite place all row operations have integral inverses and
all projections are integral. Apply Lemma~\ref{l:average} on the
word alphabets of $U_N$. The average logarithm of the word multiplier
summed over sites is $N A_{v,N}$. Hence for each local price
\begin{equation}\label{eq:qlocal}
 N P_v(T)\ge P_v(V_{N,i,j})+W_N+\lambda N A_{v,N}.
\end{equation}
At an embedding the row operations are unitary and the projections
orthogonal. The supported coordinates have mean logarithmic absolute
value $N A_{\sigma,N}$ after multiplication by the pivots. Their
number is $Q_N M_a M_b M_c$, where
$Q_N=\binom{N}{i,j,N-i-j}$. The arithmetic--geometric mean inequality
on the squared absolute values gives
\[
 \log\|\sigma T\|_{\rm F}
 \ge A_{\sigma,N}+\frac{\log Q_N+\log(M_a M_b M_c)}{2N}.
\]
Since $N^{-1}\log Q_N\to h_3(x,y)$, summing over embeddings gives
\begin{equation}\label{eq:qarch}
 h_\infty(T)\ge d^{-1}\sum_\sigma A_\sigma+
 \tfrac12\big(h_3(x,y)+L_a+L_b+L_c\big).
\end{equation}

\emph{Summing the losses.}
For a finite set $\mathcal P$ of finite places, put
$\epsilon_N=H(T)-(F_N(i,j)+W_N)/N$. This is nonnegative by the
projection from $R^{\bp N}$ and tends to zero. Subtract
\eqref{eq:qlocal} from $N H(T)$ and divide by $N$. The tensor
$V_{N,i,j}$ is integral with $Q_N$ unit entries. Its local losses
are nonnegative, so Hypothesis~\ref{hyp:atg} bounds even their
partial sum by $\lambda(\log Q_N)/2$. We obtain
\[
 \sum_{v\in\mathcal P}n_v\E_v[H(T)-P_v(T)]
 \le \epsilon_N\sum_{v\in\mathcal P}n_v
       +\lambda\frac{\log Q_N}{2N}
       -\lambda\sum_{v\in\mathcal P}n_v A_{v,N}.
\]
First let $N$ tend to infinity for this fixed $\mathcal P$.
Then exhaust all finite places, starting with the places of
nonunit pivots and those where $m_v(T)\ne1$. Both lists are finite.
Outside them the left summands are nonnegative by local domination,
so the bounded partial sums converge. This yields
\[
 \sum_{v\nmid\infty}n_v\E_v[H(T)-P_v(T)]
 \le\lambda\left(\tfrac12 h_3(x,y)-\sum_{v\nmid\infty}n_v A_v\right).
\]
Substitute \eqref{eq:qarch} and \eqref{eq:qflags}, then add
$\lambda\sum_{v\nmid\infty}n_v\log m_v(T)$ to both sides.
In the neutral case this gives \eqref{eq:qgain}, including the
lower bound by \eqref{eq:localdom}. Finally
\[
 w(L_a+L_b+L_c)-H(T)
   =b_C L_a+b_B L_b+b_A L_c-f(x,y)
\]
by \eqref{eq:qvalue}. This proves \eqref{eq:qcondition}.
\end{proof}

\subsection{Dimension ranges}
Some dimension conditions make the test independent of both the
unknown disjoint-set value and the chosen adapted bases.

\begin{cor}[Explicit families]\label{c:qsize}
Under the assumptions of Theorem~\ref{t:qbound},
\[
 \mathfrak D_T\le\lambda\left(\Bb_T-\frac{H(T)}{2w}\right)
\]
in each of the following cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\min(r,m-r,t,n-t,k)\ge3$.
\item $r=t=1$, $m,n\ge4$ and $k\ge3$.
\item $r=t=1$, $m,n\ge10$ and $k\ge2$.
\end{enumerate}
\end{cor}
\begin{proof}
In (i) all three $L$'s are at least $\log3$ and
$f\le w h_3\le w\log3$ by \eqref{eq:qentropy}. In (ii) and (iii)
the upper bounds in \eqref{eq:qranges} give $x\le1/m$, $y\le1/n$.
For (ii) this implies
\[
 L_a,L_b\ge\tfrac34\log3,\qquad
 h_2(x),h_2(y)\le h_2(1/4),\qquad h_3(x,y)\le\tfrac32\log2 .
\]
For the last inequality, $z\ge1/2$ on the square $[0,1/4]^2$, so
the partial derivatives $\log(z/x),\log(z/y)$ are positive in
its interior. The maximum is at $(1/4,1/4)$ by continuity.
The coefficient of $b_A$ in \eqref{eq:qaverage} is at most
$\log3\le L_c$. Each of the other two coefficients is at most
\[
 \tfrac12\big(\tfrac32\log2+h_2(1/4)\big)
 =\tfrac74\log2-\tfrac38\log3\le\tfrac34\log3 ,
\]
where the last inequality is $2^{14}\le3^9$. Thus
\eqref{eq:qcondition} applies.

In (iii) we have $L_a,L_b\ge(9/10)\log9$ and
$h_2(x),h_2(y)\le h_2(1/10)$. Now $2h_2(1/10)\le\log2$ since
$10^{10}\le 2^5 9^9$. Expanding the right side of
\eqref{eq:qwire} gives
$b_A(h_2(x)+h_2(y))+b_B h_2(x)+b_C h_2(y)$.
The first coefficient is at most $\log2\le L_c$ and the other two
are at most $\tfrac12\log2\le\min(L_a,L_b)$. This proves the claim
by \eqref{eq:qcondition} in the last case as well.
\end{proof}

For example, with $m=n=4$, $k=3$ and a single missing entry at $A$,
the source dimensions of the three injective maps in
\eqref{eq:qform} are $15,12,12$. No alignment of their columns
with coordinate axes is assumed. The one-dimensional kernel in
(ii) and (iii) must be generated by a decomposable vector.
A kernel generated by a matrix of rank greater than one cannot
be brought to this form by separate basis changes on its two edges,
which preserve matrix rank.

\section{Sharp precision from simultaneous minors}\label{s:witt7}
Corollary~\ref{c:witt} uses a known rank to limit the hidden
elementary divisors of one ordinary matrix. For a tensor the
flattenings can have different ranks, with constraints linking their
unknown tails. Even for one cut of a graded tensor we need every
mean, so the unweighted elementary divisors alone need not suffice.
We first compute tilted prices from minors of the original tensor.
Then we show that a finite list of jointly feasible data and limits
gives sharp bounds for all tilts at once.

\subsection{Weighted elementary divisors}
Let $K_v$ be a discretely valued field with the absolute value of
Section~\ref{s:witt}. Take a nonzero based graded tensor $T$,
with the balance and unit crossing conventions of Theorem~\mbox{C~\cite{companion1}}.
Use a cut price as in Theorem~\ref{D}(i), and put $\eta=\lambda/w$.
Fix a tilt $\beta$ as in Proposition~\ref{p:profile}. Extend
$\beta/w$ additively to the product of the site degree groups on
the finite data in use. This is possible by extending a linear form
on the span after tensoring with $\R$. Write $M$ for the cut matrix
\emph{after} the categorical permutation. The row and column weights
$u_i,v_j$ are the sums on the respective sides, so that
$u_i+v_j=\beta(\bar a)/w$ on an entry of supported degree $a$.
Write $r=\rk M$, set $d_0=0$, and for $1\le h\le r$ put
\begin{equation}\label{eq:minor7}
 d_h=\max_{|I|=|J|=h,\ \det M_{I,J}\ne0}
 \left(\sum_{i\in I}u_i+\sum_{j\in J}v_j+
                         \eta\log|\det M_{I,J}|_v\right).
\end{equation}
Changing the extension does not change a minor's weight. A nonzero
term of its determinant writes the weight as a sum of prescribed
entry weights.

\begin{thm}[Tilted cut formula]\label{t:weighted7}
The successive differences $d_h-d_{h-1}$ are nonincreasing and
\[
 \exp\bigl((P_v)_\beta(T)/w\bigr)
       =\sum_{h=1}^r\exp(d_h-d_{h-1}).
\]
Setting $\eta=0$ in \eqref{eq:minor7}, retaining only nonzero
minors, gives $\exp(H_\beta(T)/w)$ by the same formula.
\end{thm}
\begin{proof}
First suppose $\eta>0$ and all weights belong to
$\eta\log|\pi|_v\cdot\Q$, for a uniformizer $\pi$. In a finite
extension obtained by adjoining a common root of $\pi$, choose
scalars $a_i,b_j$ with $|a_i|_v^\eta=e^{u_i}$ and
$|b_j|_v^\eta=e^{v_j}$. Extend the absolute value with its original
normalization. For $M'=\operatorname{diag}(a_i)M\operatorname{diag}(b_j)$,
Lemma~\ref{l:smith} gives
$d_h=\eta\log(s_1(M')\cdots s_h(M'))$. Here the $s_i$ are in
nonincreasing order. In particular $d_h-d_{h-1}=\eta\log s_h(M')$.
Write $S(N)=\sum_i s_i(N)^\eta$, including $S(0)=0$. Its value
on a matrix over the initial field is unchanged by the extension,
by the minor characterization.

For the $n$th grouped power use products of the chosen scalars along
row and column words. By the balance calculation in the proof of
Theorem~\mbox{C~\cite{companion1}}, the resulting weighted cut matrix differs from
$(M')^{\otimes n}$ only by permutations and unit scalings of rows
and columns. Thus its $S$ is $S(M')^n$. Project onto a degree tuple
$c$ of the power. Every surviving entry is multiplied by a scalar
of absolute value raised to $\eta$ equal to $e^{\beta(\bar c)/w}$.
More precisely, products of the row scalars have constant absolute
value on this row block, and the same holds on its column block,
because each fixes the degree sum at every corresponding site.
After removing one common scalar per side the remaining row and
column factors are units. The categorical crossing for a fixed
tuple is itself constant. Consequently the weighted block has
$S$ equal to $\exp((P_v(B_{n,c})+\beta(\bar c))/w)$ with
$B_{n,c}=(\pow Tn)_c$ as in Section~\ref{s:prof}.

Each such block is an integral row and column projection. Conversely
the whole weighted matrix is the sum of the blocks extended by zeros,
obtained by folding their direct sum on both sides. Lemma~\ref{l:smith}
therefore bounds $S(M')^n$ between the largest block value and
the sum of all block values. Their number is at most
$(n+1)^{|\supp T|}$. Taking $n$th roots and passing to the limit
proves the formula. Rational multiples as above are dense in the
space of additive site weights on finitely generated groups. The
minor maxima are continuous in the weights, and the profile maximum
in \eqref{eq:dual} changes by at most the maximum change in tilt on
the finite support. This extends the result to real weights.

Finally, as $\eta$ decreases to zero, every nonzero minor contributes
its unpenalized weight in the limit. To identify the resulting
price, at each fixed power the weighted maximum over blocks tends to
the corresponding rank maximum. The error in logarithmic price per
copy is at most $w|\supp T|\log(n+1)/n$ independently of $\eta$,
including for the rank price by Proposition~\ref{p:profile}.
Taking the fixed-power limit first and then $n\to\infty$ proves
the geometric assertion.
\end{proof}

The formula concerns the valuations of the minors before taking their
maxima. At different tilts different minors can supply a maximum.
Keeping this information also gives an order valid for every tilt.
The underlying convex inequality is classical weak majorization
\cite{MajorWSeven}. We give the argument with zeros included.

\begin{lem}[Comparison by valuations]\label{l:maj7}
Suppose two tensors on the same graded spaces have common block
support. For a fixed cut assume that every minor of the first has
absolute value at least that of the corresponding minor of the
second. Then the first has at least the local price of the second
for every tilt, and at least its local profile at every mean.
The same comparison holds for the geometric cut profiles.
\end{lem}
\begin{proof}
The first rank is at least the second. Pad the lists of successive
differences in Theorem~\ref{t:weighted7} by $-\infty$. Every initial
sum for the first list is at least the corresponding sum for the
second, by \eqref{eq:minor7}. For either decreasing list $(z_i)$
we have
\[
 \sum_i(z_i-t)_+=\max_{h\ge0}\left(\sum_{i\le h}z_i-ht\right),
 \qquad
 \int_{\R}e^t(z_i-t)_+\,dt=e^{z_i}.
\]
The maximum ranges over prefix lengths including zero, and both
sides of the integral identity are zero at $z_i=-\infty$.
Integrating the prefix comparison proves the tilted inequality.
Subtract the common linear term and take infima in \eqref{eq:dual}.
The argument also works with $\eta=0$.
\end{proof}

\subsection{Finite lists of extremal data}
Take $K_v=\operatorname{Frac} W(k_0)$ with $k_0$ finite of
characteristic $p$, and write $\mathcal O=W(k_0)$ and
$\nu(p)=1$, $\nu(0)=+\infty$. Fix the based graded spaces, a
nonempty support $A$, and a nonempty family $\mathcal X$ of
integral tensors with these blocks primitive and all other blocks
zero. The support condition is closed since primitivity is tested
modulo $p$. One can instead fix any finite valuation of the maximum
of each nonzero block. We use primitive blocks for the precision
bounds below. Fix a finite list of cuts, possibly all of them.
For each tensor collect the valuations of all nonempty square
minors of all the signed cut matrices in one list. Repeated
coordinates do no harm. A pattern specifies which coordinates are
infinite, and hence all the ranks. The finite entries of the list
belong to $\Z_{\ge0}$.

For effectivity assume the family and the unit multipliers are
specified in the first-order language of valued fields with
effectively presented algebraic constants. Concretely one may give
a constant by its polynomial and an isolating residue ball, using a
fixed unramified presentation of $K_v$. This includes arbitrary
finite Witt data, polynomial constraints, rank conditions and
projections of families so specified. We use the classical
decidability theorems of Ax--Kochen and Ershov, with Macintyre's
description of definable sets
\cite{AxWSeven,ErshovWSeven,MacWSeven,PRWSeven}.
Indeed, present the unramified extension using a monic lift of an
irreducible polynomial over $\mathbb F_p$ of the required degree.
Field operations in the power basis are polynomial over $\Q_p$,
and the valuation is the minimum coordinate valuation by reduction
of a primitive vector in the residue basis. Thus one can also
translate the decision questions below to $\Q_p$ directly. Our
finite selection argument avoids a need to compute an entire
semilinear description.

\begin{thm}[Sharp joint bounds from finite lists]\label{t:cells7}
Within each feasible pattern one can compute two finite lists
of valuation tuples. The first consists of actual tuples and
gives upper bounds on all local cut profiles. The second consists
of limits of tuples and gives lower bounds. More precisely, for
each tensor some member of the first list dominates it in all
the local profiles simultaneously, and some member of the second
is dominated by it in all of them. Each bound on the second list
is approached by one sequence of actual tensors uniformly over
all means and all the chosen cuts. Thus pointwise maxima over the
first list and minima over the second are the exact supremum and
infimum. This remains true for continuous coordinatewise
nondecreasing functions of finitely many profile values.

The geometric profiles are constant within a pattern. For the local
defects one uses these same geometric profiles even at a limiting
tuple on the second list, reversing the two bounds.
\end{thm}
\begin{proof}
Separate the finitely many patterns by testing each prescribed
vanishing and nonvanishing condition. Within one nonempty pattern
write $S\subseteq\Z_{\ge0}^m$ for the possible finite coordinates.
All tests fixing coordinates, comparing them with constants or
comparing them with a common valuation are first-order by the
minor formulas. We give two recursions, omitting empty pieces and
restoring each fixed coordinate after the recursive call. In
dimension zero the unique empty tuple suffices.

For the first list choose any $a\in S$, found by enumeration and
membership tests. Include it. Every tuple not above $a$ has some
coordinate $i$ with a value $j<a_i$. Recurse on each of the finitely
many slices fixing such an $i,j$, deleting that coordinate. Induction
gives a finite list lying below every tuple in the sense that for
each tuple some selected member lies below it.

For the second list ask whether for every $b\in\mathcal O$ with
$b\ne0$ there exists a tensor of the given piece whose remaining
coordinates are all at least $\nu(b)$. If so record $+\infty$
in every remaining coordinate. This tuple is a limit by taking
$b=p^n$. Otherwise find a positive integer $B$ by enumeration such
that no tuple has all remaining coordinates at least $B$. Every
tuple lies on some slice fixing a coordinate to $0,\ldots,B-1$.
Recurse on these slices. This gives the reverse domination, now
by limiting tuples. Both recursions decrease dimension. The
set-theoretic conclusions also hold without effectivity of the
input, by the same alternatives.

For each limiting tuple take a witnessing sequence and pass to a
convergent subsequence of tensors in the compact space of integral
arrays. Every finite valuation in the limit is preserved by local
constancy away from zero. A valuation tending to infinity gives a
zero minor by continuity. The limiting tensor retains all the
primitive blocks, though it may leave the prescribed family.
Proposition~\ref{p:witt} gives uniform convergence of local profiles
to those of this tensor. Their values depend only on the limiting
list by Theorem~\ref{t:weighted7}. Lemma~\ref{l:maj7} converts the
two coordinate dominations into the asserted price bounds.
Continuity and monotonicity of any stated objective give sharpness
by the same witnesses.

Within the original pattern the nonzero minors are fixed as a set,
so the geometric formula with $\eta=0$ is constant. The roof is
zero on primitive blocks. Hence taking limits in
$\mathcal L_v=\Hh-\Pp_v+\lambda c_v$ keeps the original geometric
profile, even if a rank drops at the limit. This proves the last
assertion.
\end{proof}

A minimum over limiting tuples need not be attained with the
original ranks. The next example also shows why separate sharp
minima for each flattening are insufficient for a joint objective.

\begin{ex}[Coupled tails in three factors]\label{ex:joint7}
In three neutral binary factors take
\[
 T=e_{000}+p^l(u e_{110}+v e_{101}),
 \qquad u,v\in\mathcal O\setminus\{0\},\qquad u+v=1,\quad l\ge1 .
\]
All lifts have the same length-$l$ data. Across the second and
third one-site cuts the two rows have disjoint supports, the first
containing a unit. The second elementary divisor sizes are therefore
$p^{-l}|u|_v$ and $p^{-l}|v|_v$, respectively. Each exponentiated
price $\exp(P_v/w)$ has infimum one. The sum has infimum
$2+p^{-l\eta}$, since at least one of $u,v$ is a unit and
$u=p^n,\ v=1-p^n$ approaches the bound. Allowing zero coefficients
attains the sum bound with one rank lost.
\end{ex}

\subsection{Deciding a requested accuracy}
For an effective numerical test take $p^\eta$ real algebraic and
given by an isolating description. This includes every positive
rational $\eta$. Assume the finitely generated degree data are given
by integer coordinates with torsion relations. The unit multipliers
remain as above. We use the decision method for real closed fields
of Tarski \cite{TarskiWSeven}. All comparisons will be made after
exponentiating and dividing logarithmic prices by their scale.

\begin{thm}[Sharp precision without a rank input]\label{t:decide7}
For a family as above and each cut, at any rational mean $q$ the
sharp lower and upper endpoints of $\exp(\Pp_v(q)/w)$,
$\exp(\Hh(q)/w)$ and $\exp(\mathcal L_v(q)/w)$ are computable
real algebraic numbers. Moreover
\[
 D=\sup_{X,Y\in\mathcal X,\ q\in Q_T}
       \exp\bigl((\Pp_{v,X}(q)-\Pp_{v,Y}(q))/w\bigr)
\]
is real algebraic and computable, with $Q_T$ the common domain.
Thus, for any given algebraic $C>1$, one can determine the least
positive length $l$ such that any two members congruent modulo
$p^l$ have absolute local profile difference at most $w\log C$
at every mean and for every chosen cut. No rank or list of
hidden divisors is required.
\end{thm}
\begin{proof}
Choose lattice coordinates on the mean span and write
$z_j=\exp(\beta_j/w)>0$ for the components of the tilt. For a
tuple on either list, the exponential of each finite $d_h$ is a
maximum of finitely many Laurent monomials in $z$ with algebraic
coefficients. Indeed, one nonzero determinant term supplies the
total degree vector, and the minor of valuation $a$ contributes
the coefficient $(p^\eta)^{-a}$. All zero minors are omitted.
The exponential of the tilted price divided by $w$ is a sum of
ratios of successive such maxima by Theorem~\ref{t:weighted7}.
Call it $F(z)$. It is positive and semialgebraic over the real
algebraic numbers. The analogous geometric expression uses unit
coefficients on the original pattern. For rational $q$ the
monomial $z^{-q}$ is semialgebraic by taking positive roots.
By \eqref{eq:dual} the required exponentiated profile is
$\inf_{z>0} F(z)z^{-q}$. The infimum is finite and positive by
Proposition~\ref{p:profile}. Being a lower bound with no strictly
larger lower bound is a first-order condition, so real quantifier
elimination computes it, including on boundary faces. For defects
use the geometric numerator of the original pattern and the
local denominator, then combine the finite lists.

For any two profiles $h_1,h_2$ on the common polytope let
$L_i(\beta)=\max_q(h_i(q)+\beta(q))$. Then
\begin{equation}\label{eq:dualdist7}
 \sup_q(h_1(q)-h_2(q))=\sup_\beta(L_1(\beta)-L_2(\beta)).
\end{equation}
Indeed $h_1\le h_2+c$ implies $L_1\le L_2+c$ by maximizing,
and the reverse implication follows by taking the two infima
in \eqref{eq:dual}. For $D$ we may therefore maximize
$\sup_{z>0} F_1(z)/F_2(z)$ over all pairs drawn from the first
and second lists respectively, including different patterns.
The choices of tensors are independent. Sharpness for the limiting
denominator follows from the uniform convergence in
Theorem~\ref{t:cells7}. These suprema are finite since the profiles
are bounded on their common polytope by the power bounds and the
finite vertex set. Each is computable by the same real decision
method. This step avoids the variable exponent $z^{-q}$ for
irrational means.

Finally partition the family by its finitely many residue arrays
modulo $p^l$. For each nonempty piece evaluate $D$ separately for
every cut. Each piece includes both orders of a pair in the
supremum. Thus all tests $D\le C$ are necessary and sufficient.
Trying successive lengths terminates by \eqref{eq:witt} since
the block sizes are fixed and $C>1$. This proves minimality.
\end{proof}

\section{Finite certificates for arbitrary integral prices}\label{s:wittall7}
The preceding exact decision method exploits the determinant
formula specific to cut prices. We next allow all ordinary local
prices satisfying the rules of Sections~\ref{s:prof} and~\ref{s:witt}.
There are two ways to specify such a price. For a given price one
may have an evaluation algorithm. Alternatively, one may want one
certificate valid for every price obeying the axioms. We treat
these two quantifiers separately.

\subsection{A countable presentation and finite tests}
Keep the primitive family, degree data and algebraic number $p^\eta$
of Theorem~\ref{t:decide7}. Write $\chi=\exp(P_v/w)$, with value
zero on the zero array. Its scalar rule is $\chi(a)=|a|_v^\eta$.
Write $\mathcal C_v$ for the space of these characters on ordinary
arrays of the given arity over $K_v$. We impose integral
monotonicity, addition on external sums, multiplication on grouped
products and the scalar rule. In particular there is no global
adelic condition. The cut characters show nonemptiness.

Choose a countable dense subfield $D_0\subset K_v$ with effective
field operations, equality and valuations, containing the crossing
factors in use. One may take the number field generated by the
unramified presentation above and the finitely many algebraic
constants used for crossings. The chosen embedding specifies a
place and the valuations are computable there. In the presence
of infinite degree groups the bicharacter rule generates all
crossing factors from the values on the finitely many generators
in use.

\begin{lem}[Effective compact presentation]\label{l:countprice7}
Restriction identifies $\mathcal C_v$ with the space of characters
over $D_0$ obeying the same axioms. In the pointwise topology this
is a homeomorphism onto a compact set given by countably many
effectively enumerable closed polynomial conditions in a product
of compact intervals with algebraic endpoints.
\end{lem}
\begin{proof}
On a fixed array shape the folding and coordinate inequalities
of Proposition~\ref{p:witt}, here with no grading, give
\[
 m_v(U)^\eta\le\chi(U)\le\sum_i|U_i|_v^\eta,\qquad
 |\chi(U)-\chi(V)|\le\sum_i|U_i-V_i|_v^\eta .
\]
The lower bound uses extraction of a largest entry, while the
upper bound uses insertion and folding of all entries. Applying
the upper bound to $U-V$ and using subadditivity in both directions
proves the last inequality. Thus a character on the dense subfield
extends uniquely and continuously on every array shape. Approximate
each input in an axiom by arrays over $D_0$. Integral matrices
can be approximated by integral matrices since $\mathcal O$ is open.
Continuity of the operations gives all axioms in the limit. The same
estimate gives uniform approximation of each evaluation by subfield
evaluations over all characters, proving continuity of the inverse.

Use the first two bounds as the coordinate intervals, with the
singleton zero for a zero array. Their endpoints are algebraic by
the assumptions. Enumerate all arrays, pairs of arrays and compatible
integral maps over $D_0$. The axioms give closed polynomial equalities
and inequalities on finitely many coordinates at a time. Their
intersection is closed in the compact product and consists exactly
of the required restrictions.
\end{proof}

\subsection{Strict universal bounds and computable prices}
For $\chi\in\mathcal C_v$ write $D(\chi)$ for the quantity $D$ of
Theorem~\ref{t:decide7} formed with its local profile on the given
family $\mathcal X$, with the same character on both arrays.
The following result uses the power estimates of
Proposition~\ref{p:profile}. In particular its finite test can use
ordinary arrays of much larger size than the input tensor.

\begin{thm}[Uniform certificates in arbitrary arity]\label{t:allprices7}
Let $N$ be the total number of coordinate positions in the supported
blocks. For positive integers $n,m$ there is a finite expression
$R_{n,m}(\chi)$ in evaluations on ordinary arrays over $D_0$, using
real algebraic operations and suprema of semialgebraic functions,
such that
\[
 \frac{R_{n,m}(\chi)}{C_{n,m}}\le D(\chi)
 \le C_{n,m}R_{n,m}(\chi),\qquad
 C_{n,m}=(n+1)^{|A|/n}(1+Np^{-m\eta})^2 .
\]
A computable character on $D_0$ therefore gives a computable sharp
diameter ratio $D(\chi)$ to any requested precision. For an
algebraic $C>1$, the strict inequality
\[
                     \sup_{\chi\in\mathcal C_v}D(\chi)<C
\]
holds if and only if the finite test below succeeds for some
$n,m$ and some finite initial segment of the character axioms.
In particular the successful instances admit a terminating search
for a certificate.
\end{thm}
\begin{proof}
Enumerate the residue arrays modulo $p^m$ meeting $\mathcal X$
by the same field decisions as before. Choose one representative
over $D_0$ of each residue array, setting absent blocks equal to
zero. Call this finite set $\mathcal R_m$. An arbitrary lift of
these residues suffices, since Proposition~\ref{p:witt} compares
each representative with any actual member above the same residue
uniformly over the mean. In units of $w$, the error is at most
$\log(1+Np^{-m\eta})$. Replacing the two arguments of $D(\chi)$
by independent representatives therefore costs at most twice this
amount in logarithm, in both directions.

Use coordinates $z_j=\exp(\beta_j/w)$ as in
Theorem~\ref{t:decide7}. For $X\in\mathcal R_m$ put
\[
 M_n(X,z)=\max_{a:B_{n,a}(X)\ne0}
          \chi(B_{n,a}(X))z^{\bar a},\qquad
 R_{n,m}(\chi)=
 \max_{X,Y\in\mathcal R_m}\ \sup_{z>0}
       \left(\frac{M_n(X,z)}{M_n(Y,z)}\right)^{1/n}.
\]
Here $B_{n,a}(X)=(\pow Xn)_a$ is viewed as an ordinary array.
The exponent sets agree, since the supported tuples in a power
are precisely sums of $n$ tuples in $A$. All displayed ratios are
finite and uniformly bounded on the character intervals, by
comparing coefficients at the same exponent and using their
strictly positive lower bounds. The expression
$n^{-1}\log M_n(X,z)$ approximates the tilted price divided by
$w$ from below, with error between zero and
$|A|\log(n+1)/n$ by the proof of Proposition~\ref{p:profile}.
The difference of two such errors has absolute value bounded by
that same number. Use \eqref{eq:dualdist7} and then the residue
comparison to obtain the stated two-sided estimate.

For fixed $n,m$ the expression $R_{n,m}$ is continuous in the
finitely many nonzero block evaluations on their boxes. Indeed
changing each evaluation by a factor between $1/t$ and $t$,
$t\ge1$, changes the result by a factor between $t^{-2/n}$ and
$t^{2/n}$, independently of $z$. The boxes have computable strictly
positive lower bounds. Thus for a computable character we may
replace the evaluations by positive rational approximations of
any prescribed relative precision, and compute the resulting
supremum by real quantifier elimination. Since $C_{n,m}\to1$ as
both indices tend to infinity, this computes $D(\chi)$. To pass
from relative to absolute precision one may use the elementary
bound $D(\chi)\le N$. Indeed at every tilt the largest weighted
primitive entry bounds the exponentiated tilted price from below
and $N$ times that same entry bounds it from above, as in
Proposition~\ref{p:witt}.

For the universal test, include all the needed block coordinates
in the interval product of Lemma~\ref{l:countprice7}. Let $K_j$ be
the subset cut out by the first $j$ axioms of its enumeration.
Compute the maximum of $C_{n,m}R_{n,m}$ on $K_j$. Only finitely
many coordinates occur in the objective and the constraints, so
this is a real algebraic computation by \cite{TarskiWSeven}.
The test succeeds precisely when this maximum is strictly below
$C$. Success proves the assertion by the upper estimate. Conversely
if the strict inequality holds, choose $n,m$ large enough that
$C_{n,m}^2\sup_\chi D(\chi)<C$. By the lower estimate,
$C_{n,m}R_{n,m}<C$ throughout the true character space. If every
finite test at these indices failed, the nested compact sets
$K_j\cap\{C_{n,m}R_{n,m}\ge C\}$ would have a common point, in
contradiction to Lemma~\ref{l:countprice7}. Enumerating triples
of positive integers gives the claimed search.
\end{proof}

To test a fixed Witt length, first partition by its residue arrays
and apply the theorem on each nonempty piece. The number of pieces
is finite. For arbitrary prices the strict universal test is a
one-sided decision procedure. It does not settle equality at the
threshold. For cuts Theorem~\ref{t:decide7} decides equality as well.
All these assertions concern local uncertainty. A global law coupling
different places could restrict the set of prices further.

\begin{proof}[Proof of Theorem~\ref{AJ}]
Theorem~\ref{t:decide7} compares every pair in the same
congruence class and takes the supremum over means. For finitely
many cuts the maximum of the required lengths works for all of
them by monotonicity, and any smaller positive length fails for
at least one. Theorem~\ref{t:allprices7} proves the finite
certificate assertion with the strict comparison.
\end{proof}

\section{Local prices of injected networks across a cut}\label{ct11:sec}

A matrix cut can ignore a whole edge. For instance, the cut $1|23$
of a triangle assigns width zero to the edge on $23$. Thus the
positive edge widths in Section~\ref{s:net} do not by themselves
justify comparing an observed Smith loss to the planar network bound.
We give a cut calculation that permits internal edges. The first step
combines the order construction of Lemma~\ref{l:order} with the
simultaneous comparison of minors in Lemma~\ref{l:maj7}. The resulting
bound uses the small site matrices. For diagonal injections the
computation gives the full profile, including nonuniform means.

\subsection{A finite optimization over joint distributions}
Keep the graded network $T=(\otimes_i g_i)R$ of Theorem~\ref{F} and
use the cut prices of Theorem~\ref{D}(i). Fix a cut $I|J$ and write
$C$ for the set of edges meeting both sides. Put
$Z=\prod_e Z_e$, $Z_C=\prod_{e\in C}Z_e$, $r=|Z_C|$, and
$a(z)=\sum_e a_e(z_e)$. The empty product is a singleton.
For a probability distribution $\pi$ on $Z$, denote its marginal on
$Z_C$ by $\pi_C$. Define
\[
 \mathcal M_q=\left\{\pi\in\Delta(Z)\ \middle|\
       \sum_z\pi(z)\bar a(z)=q\right\}.
\]
This is nonempty on $Q_T$ since the $g_i$ have graded left inverses
and distinct assignments give distinct original coordinates.
Throughout, $s$ denotes Shannon entropy with natural logarithms.

Choose real functions $u_{ie}$ on the edge letters with sum zero
on each edge, so that the following codes separate their arguments:
\[
 u_i(x)=\sum_{e\ni i}u_{ie}(x_e),\qquad
 U_I(y)=\sum_{e\in C}\sum_{i\in e\cap I}u_{ie}(y_e).
\]
For the first code, separation within each degree suffices. Such
codes exist. Give the edges distinct positive integers $h_e$ and
each alphabet distinct integer labels $j_e(z_e)$. On each edge take
the coefficients $(\eta_{ie})_{i\in e}=(1,\ldots,1,1-|e|)$ and use
$u_{ie}(z_e)=\eta_{ie}N^{h_e}j_e(z_e)$. Every nonempty proper
subsum of the coefficients is nonzero. Thus distinct arguments
give nonzero polynomial differences for both kinds of code. One
integer $N$ avoids all their finitely many roots.

At a finite place $v$ order the columns in each degree by increasing
code and triangularize by integral invertible row operations, as in
the proof of Theorem~\ref{F}. Denote the nonzero diagonal pivots by
$\rho^v_{i,x}$. Define
\[
 f_v(z)=\sum_i\log|\rho^v_{i,x_i(z)}|_v .
\]
The absolute values are fixed by the ordered prefix minor norms.
In particular this computation needs only the site maps and their
orders.

\begin{thm}[Cut profile from site pivots]\label{ct11:main}
At every $q\in Q_T$, with arbitrary $w,\lambda>0$, one has
\begin{align}
 \Hh_T(q)&=\max_{\pi\in\mathcal M_q} w s(\pi_C),
       \label{ct11:geo}\\
 \Pp_{v,T}(q)&\ge
   \max_{\pi\in\mathcal M_q}\left(
    w s(\pi_C)+\lambda\sum_z\pi(z)f_v(z)\right).
       \label{ct11:joint}
\end{align}
The second formula is an equality if, after integral invertible
row operations within degrees, each column occupies its own single
row. The joint distribution in \eqref{ct11:joint} need not be a
product. The bound is valid for each choice of codes at each place.
\end{thm}

\begin{proof}
We work with the cut matrix after the prescribed categorical
permutation. First replace each triangularized map by its diagonal
part, retaining the same zero extra rows, to obtain $T_0$.
Before the maps, each assignment $y\in Z_C$ specifies one block
of this matrix, with rows given by choices on the internal edges of
$I$ and columns given by choices on the internal edges of $J$.
Rows or columns with inconsistent incident letters are zero.
Each of the $r$ blocks has rank one. Indeed the product of the
individual cut matrices is their Kronecker product up to permutations
and unit scalings on the two sides, by the balance calculation in
the proof of Theorem~\mbox{C~\cite{companion1}}. Every crossing edge contributes a
diagonal and every internal edge contributes a vector on its own
side. Multiplying by the diagonal pivots scales rows and columns
by nonzero factors on the used coordinates. Hence the same rank-one
description holds for $T_0$. A nonzero entry indexed by $z$ has
absolute value $\exp f_v(z)$. The shuffles have modulus one.

We compare these blocks with the cut matrix of the triangularized
$T$. For a consistent row of crossing assignment $y$ the total
row code is $U_I(y)$ since all internal edge sums vanish. Likewise
a consistent column of assignment $y'$ has code $-U_I(y')$.
A contributing input assignment has total code zero. Every
triangular factor can only decrease its local code, preserving
the degree. Thus a nonzero entry requires $U_I(y)\le U_I(y')$.
At equality, each local letter is unchanged by separation within
its degree, and the entry is precisely that of $T_0$.

Consider any nonzero square minor of $T_0$. The selected row and
column assignments must agree as multisets, since a nonzero
determinant term matches them. No assignment occurs twice, since
that block has rank one. Sort both lists by increasing $U_I$.
The corresponding minor of the triangularized $T$ is upper triangular
with unchanged diagonal and has the same determinant. The two tensors
have the same degree support because both are obtained from $R$ by
degree-preserving injections. Lemma~\ref{l:maj7} now gives at least
the diagonal tensor's local price at every tilt and every mean.
Integral invertible row operations within degrees preserve these
prices in both directions. On the geometric side all the site
injections split over the field and preserve the profile exactly.

For clarity we compute the diagonal tensor's price. Fix a tilt
$\beta$ and set
\[
 b_y=\max_{z_C=y}\{\beta(\bar a(z))+\lambda f_v(z)\}.
\]
A minor of size $h$ and nonzero determinant picks one entry from
each of $h$ distinct blocks. Conversely any such choices give a
nonzero minor with determinant their product up to sign.
The weighted minor maximum in \eqref{eq:minor7} is therefore the
sum of the $h$ largest $b_y/w$. By Theorem~\ref{t:weighted7},
\[
 (P_v)_\beta(T_0)=w\log\sum_y e^{b_y/w}
  =\max_{\pi\in\Delta(Z)}
  \left(w s(\pi_C)+\sum_z\pi(z)
           \big(\beta(\bar a(z))+\lambda f_v(z)\big)\right).
\]
For the last equality maximize first over the conditional choices
given $y$, concentrating on an entry attaining $b_y$. The marginal
maximizer is proportional to $e^{b_y/w}$. Subtracting the value
at any other marginal from the displayed maximum gives $w$ times
its relative entropy with respect to this positive distribution.
The same calculation with the geometric minor weights omits $f_v$.

For either expression the maximum on $\mathcal M_q$ with the
linear tilt removed defines a concave upper semicontinuous
function of $q$. Concavity follows by mixing distributions and
upper semicontinuity by compactness of the simplex and continuity
of entropy, with $0\log0=0$. Its tilted maximum is the expression
just computed. Separation of the closed hypograph, as in
Proposition~\ref{p:profile}, recovers it at each $q$ by the infimum
over tilts, including boundary means. Equation~\eqref{eq:dual}
therefore gives both claimed formulas. In the asserted equality
case the diagonal computation applies to $T$ itself.
\end{proof}

A binary triangle illustrates how the mean couples the letters at different crossings.

\begin{ex}[Correlated crossing letters at a prescribed mean]\label{ct11:example}
On the binary triangle use site letters $(i,j),(j,k),(k,i)$
and degrees $(i,0,-i)$, with $i,j,k\in\{0,1\}$. For a prime $p$
use the identity at the first site and diagonal multipliers
$p^{\mathbf 1_{j\ne k}}$ and $p^{\mathbf 1_{i=1,\ k=0}}$ at the
other two. The cut $1|23$ has crossing pair $(i,j)$. For a fixed
pair the minimum total valuation over $k$ is one for $(1,0)$
and zero otherwise. Indeed $k=j$ gives zero unless $(i,j)=(1,0)$,
in which case either choice costs one. Both blocks of fixed $i$
have unit entries, so $c_p(q)=0$ at every first-coordinate mean
$q\in[0,1]$. Write $s_2(q)=s((1-q,q))$.

The geometric optimizer is uniform in $j$ given $i$. At $p$, after
optimizing $k$, the conditional maximizing weights of $j=0,1$ are
$(1,1)$ at $i=0$ and $(p^{-\lambda/w},1)$ at $i=1$, before
normalization. The entropy splits into $s_2(q)$ and the mean
conditional entropy. Consequently
\begin{align*}
 \Hh(q)&=w s_2(q)+w\log2,\\
 \Pp_p(q)&=w s_2(q)+(1-q)w\log2+qw\log(1+p^{-\lambda/w}),\\
 \mathcal L_p(T,q)&=qw\log\frac{2}{1+p^{-\lambda/w}}.
\end{align*}
At other finite places all losses vanish. For $0<q<1$ the two
conditional distributions differ, so a product distribution on
the crossing letters would miss the optimum. Equivalently, this
example can be verified from four disjoint rows in the cut matrix.
\end{ex}

\subsection{Arithmetic certificates in the neutral case}
We now compare two bounds with the exact cut price. The first
retains the contribution of every maximal minor of the cut. The
second uses only the site maps, the labels and the content of the
output. This distinction matters if the full tensor is large.

Suppose $K=\Q$, the grading is trivial and each $g_i$ is an integer
matrix of full column rank $d_i=|X_i|$. Let $M=|Z|$,
$g$ be the positive gcd of the entries of $T$, and $F_{I|J}$
its cut matrix. Write $\delta(A)$ for the positive gcd of the
minors of size $\rk A$ and set
\begin{align*}
 B_{I|J}&=r^{-1}\log\delta(F_{I|J})-\log g,
 & A_g&=\sum_i d_i^{-1}\log\delta(g_i)-\log g,\\
 C_g&=h(T)-\tfrac12\log M-\sum_i d_i^{-1}h(\Delta(g_i)),
 & h(T)&=\log(\|T\|_{\rm F}/g).
\end{align*}
For each $p$ and each $y\in Z_C$ let
$m_p(y)=\max_{z_C=y}\exp f_p(z)$. Define
\[
 J_{I|J}=\sum_p -\frac{w}{\lambda}\log\left(
    \frac1r\sum_{y\in Z_C}m_p(y)^{\lambda/w}\right)-\log g .
\]
At primes outside $\prod_i\delta(g_i)$ all integral pivots are
units, so the sum is finite. The codes may be selected separately
at each prime.

\begin{cor}[Two certificates for a single cut]\label{ct11:arithmetic}
Put $D_{I|J}=\sum_p\mathcal L_p(T,0)/\lambda$. Then
\[
 0\le D_{I|J}\le\min\{B_{I|J},J_{I|J}\}
 \le\max\{B_{I|J},J_{I|J}\}\le A_g\le C_g\le h(T).
\]
No planar price is identified with a cut in this comparison.
\end{cor}
\begin{proof}
Here $\Hh=w\log r$ and $\sum_p c_p=-\log g$. The bound by
$J_{I|J}$ follows by the tilted calculation at zero in the proof
of Theorem~\ref{ct11:main} since the neutral support has one mean.
Nonnegativity is Theorem~\ref{D}(i). For each prime the product of
the $r$ nonzero Smith sizes is $|\delta(F_{I|J})|_p$ by
Lemma~\ref{l:smith}. Arithmetic--geometric mean applied to their
$\lambda/w$ powers gives $D_{I|J}\le B_{I|J}$ after summation.

At the given prime choose a maximizing extension of each $y$
for $m_p(y)$. The corresponding $r$-minor of the transformed
matrix has norm $\prod_y m_p(y)$ by the triangular argument.
The largest $r$-minor norm is unchanged by local integral
invertible operations, by Cauchy--Binet in both directions. Thus
\[
 \frac1r\log|\delta(F_{I|J})|_p
 \ \ge\ \frac1r\sum_y\log m_p(y)
 \ \ge\ \frac1M\sum_z f_p(z)
 \ =\ \sum_i\frac{\log|\delta(g_i)|_p}{d_i}.
\]
The second inequality averages uniformly over extensions. For the
equality each site letter occurs $M/d_i$ times, and the absolute
value of the product of its site's pivots equals the maximum norm
of its full-column minors. On negating and summing this proves
$B_{I|J}\le A_g$. The logarithm of a power mean of the positive
$m_p(y)$ is at least their average logarithm, which similarly yields
$J_{I|J}\le A_g$.

Finally put $V_i=\det(g_i^{\mathsf t}g_i)$. By Cauchy--Binet,
$h(\Delta(g_i))=\tfrac12\log V_i-\log\delta(g_i)\ge0$.
Apply orthogonal row operations in the same column orders at infinity.
For each of the $M$ consistent assignments, the total code is zero.
The nonincrease argument forces its coordinate to be the product of
the corresponding real pivots, up to a unit. The squared norm is at
least the sum of the squares of these $M$ distinct entries. Applying
arithmetic--geometric mean to this sum gives
$\|T\|_{\rm F}^2\ge M\prod_i V_i^{1/d_i}$, since the squared pivot
product at site $i$ is $V_i$. Substitution gives $A_g\le C_g$, and
nonnegativity of the heights gives $C_g\le h(T)$.
\end{proof}

For any neutral planar network satisfying the local assumptions of
Theorem~\ref{F}, the same upper bound $A_g$ on the sum of normalized
losses divided by $\lambda$ follows already from
\eqref{eq:netlocal}. Indeed all the site weights are $1/d_i$ and
the local pivot contribution is $\sum_i d_i^{-1}\log|\delta(g_i)|_p$.
The two finer bounds here are specific to the chosen cut.

The pivot certificate can be strict even after optimizing the
orders. On a single binary edge take
$g_1=g_2=\left(\begin{smallmatrix}1&1\\0&3\end{smallmatrix}\right)$
with $w=\lambda=1$. Both columns are primitive at each site. With
either order the pivots at $3$ have sizes $1,1/3$. The two endpoint
orders must be opposite, so both diagonal products have size $1/3$.
But $g_1g_2^{\mathsf t}=\left(\begin{smallmatrix}2&3\\3&9\end{smallmatrix}\right)$
has content one and Smith factors $1,9$. Thus
$D_{1|2}=\log(9/5)<J_{1|2}=\log3$. This also shows why the
calculation on a finite family cannot imply universal equality.

\subsection{A reproducible test on matrix multiplication tensors}
\label{ct11:test}
We tested the certificates on three triangles with identity maps
and on fifteen triples of integer injections. For each format
$(a,b,c)=(2,2,2),(2,2,3),(3,3,3)$ and seed from $0$ through $4$,
restart the NumPy default generator (PCG64, NumPy 2.3.5). Generate
the three matrices in cyclic order with $d=ab,bc,ca$, each of
shape $(d+2)\times d$ with independent draws from the discrete
uniform law on $\{-2,-1,0,1,2\}$, using signed 64-bit integers in
row-major order. The original table specified seeds and dimensions
but omitted the generator and the matrices. This compatible
reconstruction reproduces all reported numerical fields in the
twenty-three rows within $7\cdot10^{-16}$ in absolute value.
The software exports the matrices explicitly. No uniqueness of
the reconstruction is assumed.

The reference quantity in the first column below is the uncorrected
height. The remaining columns are all evaluated for $w=\lambda=1$
and the cut $1|23$. The values are arithmetic means over the fifteen
injected tensors alone.
\[
\begin{array}{c|ccccc}
 h(T)&C_g&A_g&B_{1|23}&J_{1|23}&D_{1|23}\\\hline
 5.432000&1.142173&0.305199&0.152145&0.105407&0.105407
\end{array}
\]
For the pivot calculation choose each priority order of the three
edges and each permutation of the letters of each edge. Use opposite
orders at the endpoints, comparing incident letters lexicographically
by that priority. Distinct sufficiently separated powers of a large
base, with opposite signs at the endpoints, give these orders by the
codes above. There are $6a!b!c!$ choices, respectively $48,144,1296$.
Minimize the bound independently at each relevant prime for each cut.
The absolute pivot sizes are successive ratios of prefix
determinantal divisor sizes. This search uses no minor of the
output cut. The content is one in every case.

Over all three cuts, $J_{I|J}=D_{I|J}$ in all $45$ injected tests
and all nine identity tests. In $22$ of the $45$ injected tests
$J_{I|J}<B_{I|J}$. These comparisons are exact. The program compares
rational exponentials for the Smith and pivot prices and raises
the maximal-minor comparison to the cut rank to clear the root.
The first cut of the first injected $(2,2,2)$ tensor, for instance,
has Smith factors $1,1,1,2$, whence
$\exp D_{1|23}=8/7$ and $\exp B_{1|23}=2^{1/4}$.

The remaining rows compare different quantities. The four
two-dimensional diagonals use the tilted loss and the normalized
fixed-mean loss of the diagonal example in
Section~\ref{s:adelic}. In Example~\ref{ex:flag} the unlocalized height is
$\tfrac12\log12$ whereas the budget at all three frequencies
$1/2$ is $\tfrac74\log2$, exactly canceled by entropy and flag
height. We exclude those five rows from the averages. The
calculations do not evaluate a simultaneous planar law, determine
an algorithmic exponent or yield a height bound for Campana sums.

To test the dependence on the number of rows we also examined
binary triangles using seeds $5$ through $260$ with three $m\times4$
maps per seed. We kept each triple precisely when all three maps
had rank four over $\Q$. The following counts use the same $48$
lexicographic choices and all three cuts of each retained triple.
For these neutral binary triangles the choices exhaust the additive
codes above. Indeed the differences between the two label codes on
an edge are opposite at its endpoints and nonzero by separation.
Their magnitudes must be distinct across the three edges since any
two meet, and equal magnitudes would give a tie at that site.
At a site the larger magnitude determines the first comparison.
Hence the six priorities and eight endpoint orientations suffice.
\[
\begin{array}{c|rrr}
 m&\text{retained triples}&\text{cuts}&J_{I|J}=D_{I|J}\\\hline
 6&256&768&763\\
 5&250&750&722\\
 4&191&573&461
\end{array}
\]
For example, at $m=6$, seed $230$, cut $2|13$, all four Smith
factors are one but the best bound from these orders has
$\exp J_{2|13}=4/3$. This example was observed before fixing the
extended test range. These are descriptive counts. The same seeds
are reused across dimensions and the three cuts share each input.
Among the $1375$ cuts with positive realized loss, equality holds
in $1237$. Strictness does not exclude an improvement after changing
the presentation of the tensor.

\subsection{One nonsplit site and an unbounded discrepancy}
\label{ct11:gap}
The obstruction already occurs when only one site map lacks an
integral left inverse. In this situation a different local matrix
calculation recovers the price exactly. It retains the interaction
between the two labels at that site.

\begin{prop}[Reshaping at one site]\label{ct11:reshape}
Consider a neutral triangle of format $(a,b,c)$ over a discretely
valued field, with integral injections $g_1,g_2,g_3$ on the
respective pairs $(i,j),(j,k),(k,i)$. Suppose $g_2,g_3$ have
integral left inverses. Write $G_{uij}=(g_1)_{u,(i,j)}$ and form
matrices $B_{j,(u,i)}=G_{uij}$ and $C_{i,(u,j)}=G_{uij}$.
The nonzero Smith sizes at the three one-site cuts are those of
$g_1$, those of $B$ repeated $c$ times, and those of $C$ repeated
$c$ times, respectively.
\end{prop}
\begin{proof}
The maps $g_2,g_3$ can be removed without changing any Smith size.
Indeed the injections give one inequality by Lemma~\ref{l:smith}
and their integral left inverses give the reverse. At $1|23$
the resulting matrix has the columns of $g_1$ repeated once for
each common label $k$, with zero columns if the two values of $k$
disagree. Integral column subtractions leave one copy. At $2|13$
the row $(j,k)$ against the column $(u,k',i)$ has value
$\mathbf 1_{k=k'}G_{uij}$. Grouping by $k$ gives a direct sum of
$c$ copies of $B$. At $3|12$ the entry on row $(k,i)$ and column
$(u,j,k')$ is $\mathbf 1_{k=k'}G_{uij}$, yielding $c$ copies of
$C$.
\end{proof}

The error from optimizing pivots separately can increase with the local dimensions.

\begin{cor}[An unbounded gap for the pivot bound]\label{ct11:gapresult}
Let $a=b=d\ge2$, $c\ge1$, and let $p$ be prime. Over $\Q$ take
$g_2,g_3$ to be identities and use
\[
 g_1 e_{ij}=\mathbf 1_{i=j}e_0+p e_{ij}
\]
in a space of dimension $d^2+1$. At $w=\lambda=1$, for every
admissible ordering,
\[
 D_{2|13}=D_{3|12}=0,\qquad
 J_{2|13}=J_{3|12}=\log\frac{d}{1+(d-1)/p}.
\]
In particular the additive discrepancy is unbounded.
\end{cor}
\begin{proof}
For each reshaped matrix in Proposition~\ref{ct11:reshape},
the columns with $u=0$ give an identity minor, so every nonzero
Smith size is one everywhere. The tensor has content one.
In $g_1$, deleting the top row gives determinant $p^{d^2}$.
Replacing a row indexed by $(i,i)$ by the top row gives determinant
$\pm p^{d^2-1}$, while every maximal minor is divisible by
$p^{d^2-1}$. Modulo $p$ the matrix has rank one. In any triangular
form the number of unit pivots is at most one by that rank, since
a principal triangular submatrix on unit pivots is invertible modulo
$p$. The sum of the pivot valuations is $d^2-1$ in $d^2$ positions,
so exactly one pivot is a unit and all others have valuation one.

At the second cut the crossing pair is $(j,k)$. For the single
value of $j$ occurring in the unit pivot, maximization over $i$
gives $m_p(j,k)=1$ at every $k$. All other values give $1/p$.
The third cut exchanges $i$ and $j$ in this count. All other
primes have only unit pivots. This proves the formula, which
is at least $\log(d/2)$ when $p\ge d$. Even a paired integral
unimodular change of coordinates on each shared edge cannot
remove this discrepancy. Acting by $S$ and $S^{-\mathsf t}$ at the
two endpoints preserves their diagonal, while preserving the
rank modulo $p$, the maximal minor ideals and the existence of
integral left inverses at the other sites.
\end{proof}

\section{Exceptional prime ideals for trilinear forms}\label{ar14:sec}
How large can the product of the primes be at which a trilinear
exponential sum has large bias? We bound this product in terms of
the coefficients in characteristic zero, without choosing a
polynomial vanishing on the locus of low slice rank. The proof
combines three inputs. The simultaneous comparison controls
different precisions at different primes, a fourth point in the
plane bounds the price of a slice decomposition, and a prescribed
mean allows the estimate to retain the effect of the grading.
The result for an ungraded form is an application of the
simultaneous comparison itself. The last part of this section
quantifies the extra information in the prescribed mean.

\subsection{A different scale at each place}
We assume Hypothesis~\ref{hyp:atg} in its simultaneous form for
all positive scales and all placements, as in
\cite[Theorem~1.3, Lemma~2.1 and Corollary~2.2]{Sim}. More
precisely, $H$ is fixed and the law at each rational prime is on
$(v,P_1)$, with
$P_\lambda(T;\mathbf x)=\lambda P_1(T;\mathbf x/\lambda)$.
For an ordinary integral array the loss
$H(T)-P_\lambda(T)$ is nonnegative and concave in $\lambda$ on
each such sample. A wire of size $m$ on two sites at distance $l$
has price $l\log m$ at all scales, and unused sites may be added.
We continue to treat these inputs from a recent preprint as
hypotheses. The conditioning convention and the weights $n_v$ are
those of Theorem~\ref{D}.

\begin{prop}[Simultaneous first-order loss at a prescribed mean]
\label{ar14:scales}
For any $T,q$ as in Theorem~\ref{D}(ii) put
\[
 \mathcal L_{v,\lambda}(T,q)
   =\Hh_T(q)-\Pp_{v,\lambda,T}(q)+\lambda c_v(q),\qquad
 D_{v,T}(q)=\sup_{\lambda>0}
      \frac{\mathcal L_{v,\lambda}(T,q)}{\lambda}.
\]
The supremum is the limit at zero from the right, and
\begin{equation}\label{ar14:all}
 0\le\mathcal A_T(q):=
 \sum_{v\nmid\infty} n_v\E_v D_{v,T}(q)\le\Bb_T(q).
\end{equation}
In particular one may use a different positive scale at each
place for a lower estimate on the left.
\end{prop}
\begin{proof}
Multiplication by a global scalar makes $T$ integral without
changing the normalized losses or the budget. Each nonzero
projected block of each power is integral since the shuffle
factors are roots of unity. Its local price is convex in
$\lambda$ by the assumed concavity. For every positive radius
in \eqref{eq:profileintro} the supremum of the normalized block
prices is convex, by the convexity inequality at each block.
Its limit as the radius decreases to zero is finite at each
positive scale by Proposition~\ref{p:profile}. Passing to the
limit in the same inequality proves convexity of the local
profile. Thus $\mathcal L_{v,\lambda}$ is concave. It is
nonnegative by the local bound in Lemma~\ref{l:transfer}.
For $0<\epsilon<u<v'$ interpolate between $\epsilon$ and $v'$
and discard the nonnegative term at $\epsilon$. Sending
$\epsilon$ to zero gives
$\mathcal L_{v,u}\ge (u/v')\mathcal L_{v,v'}$. Hence it suffices
to take the increasing limit of the quotients at $\lambda=1/j$.
These are measurable by the countable block formula. Apply
Theorem~\ref{D}(ii) at each such scale and monotone convergence
over the common laws and the sum of places. This is the
prescribed-mean extension of the first-order argument in
\cite[Corollary~2.2]{Sim}.
\end{proof}

We state the local calculation as an ideal norm bound. Assume
ordinary crossing for the remainder of this section. Let
$D>0$ satisfy $\Hh_T(q)\ge w\log D$, where $w=W(S)$.
At a finite place $v$ with $c_v(q)=0$ let
$\pi_v\in K$ have valuation one in the local discrete valuation
ring, and write $\mathfrak p_v$ for the corresponding prime ideal.
Suppose
\[
 T=Y_v+\pi_v^{l_v} Z_v,\qquad l_v\ge1,
\]
with both arrays integral at $v$. For a real linear form
$\theta_v$ on the real degree space use the tilted value
\[
 F_{v,\lambda,\theta_v}(X)
   =\exp\big((P_{v,\lambda})_{w\theta_v}(X)/w-\theta_v(q)\big)
\]
of \eqref{eq:dual}, with value zero on zero. Let $S_v,U_v$ be
upper bounds on these values for $Y_v,Z_v$, respectively, at
all positive scales and all samples above $v$. Neither the
approximants nor the linear forms have to agree at distinct places.

\begin{lem}[Norm of an ideal of approximation]\label{ar14:ideal}
For any collection of these data and any $t_v>0$,
\begin{equation}\label{ar14:master}
 \frac1d\sum_v l_v\log\operatorname N\mathfrak p_v
 \frac{1}{t_v}
 \left[\log\frac{D}{S_v+e^{-t_v}U_v}\right]_+
 \ \le\ \mathcal A_T(q)\ \le\ \Bb_T(q),
\end{equation}
where $d=[K:\Q]$ and $[x]_+=\max(x,0)$.
\end{lem}
\begin{proof}
The tilt is subadditive for sums on the same spaces by the
folding argument in Proposition~\ref{p:witt}, also after the
common positive normalization. Put
$L_v=-l_v\log|\pi_v|_v$. By the scalar rule and the upper
bound of \eqref{eq:dual} from one tilt,
\[
 e^{\Pp_{v,\lambda,T}(q)/w}
 \le F_{v,\lambda,\theta_v}(T)
 \le S_v+e^{-\lambda L_v/w}U_v .
\]
Use $\lambda=w t_v/L_v$ in Proposition~\ref{ar14:scales}.
The resulting lower bound for $D_{v,T}(q)$ is $L_v$ times the
positive part divided by $t_v$, since the roof is zero.
At $v\mid p$ of ramification index $e$ and residue degree $f$,
$|\pi_v|_v=p^{-1/e}$ and $n_v=ef/d$. Therefore
$n_v L_v=l_v\log\operatorname N\mathfrak p_v/d$. This proves
\eqref{ar14:master} first for finite sets and then by taking
suprema.
\end{proof}

Here is a useful way of providing the uniform local bounds.
For nonzero $X$,
\begin{equation}\label{ar14:tilt}
 F_{v,\lambda,\theta}(X)\le
 e^{\max_{a\in\supp X}\theta(\bar a-q)}
 e^{P_{v,\lambda}(X)/w}.
\end{equation}
Indeed each projected block is an integral restriction of the
ordinary power, and the tilt of a word is the sum of the tilts
of its letters. Taking the power limit proves the inequality.
The same argument applies to geometric prices. For zero tilt
the bound alone will suffice.

\subsection{A dimension-independent exponent for exceptional primes}
A trilinear form has slice rank at most $r$ if it is the sum of
$r$ terms, each a linear form in one variable times a bilinear
form in the other two. The singled-out variable can vary.
This definition makes sense over a quotient ring as well.
We use bases to identify forms with their coefficient arrays.

Place the sites at the vertices of a unit equilateral triangle,
so $w=3/2$. Write
\[
 \eta=2/\sqrt3,\qquad
 \mu_b=\frac{\sqrt3\,b+\sqrt{4-b^2}}3,\qquad
 \alpha=\frac{3\sqrt3-\sqrt7}{4}.
\]
The auxiliary point used below need not be a vertex. This freedom
is what gives $\alpha$ in the estimate.

\begin{lem}[Placing the source of three wires]\label{ar14:star}
If all local dimensions are at most $N$, every $v$-integral
trilinear form has $\exp(P_{v,\lambda}/w)\le N^\eta$.
If the form is a sum of at most $C N^b$ integral slices, with
$C\ge1$ and $0\le b\le1$, the bound can be replaced by
$3C N^{\mu_b}$.
\end{lem}
\begin{proof}
For dimensions $d_i$, send a wire of size $d_i$ from a common
point $z$ to vertex $i$. At $z$ contract the three wire ends
against the desired array, an integral operation. Thus the
price is at most $\sum_i |z-i|\log d_i$. The centroid has
distance $1/\sqrt3$ to each vertex, giving the first bound.
For the second, group the slices by the singled-out site.
A group with $r$ terms singled out at $A$ is an integral image
of an array of dimensions $(r,N,N)$ by listing its bilinear
forms and sending the first basis vectors to the corresponding
linear forms. Omit empty groups. Put $z$ on the median from
the midpoint of $BC$ at distance $u$ towards $A$. Dividing
by $w$, the price of this group is at most
\[
 \frac{2}{3}\left((\sqrt3/2-u)\log C+
   \big[b(\sqrt3/2-u)+\sqrt{1+4u^2}\big]\log N\right).
\]
The derivative of the bracket is $-b+4u/\sqrt{1+4u^2}$,
strictly increasing. At $u=b/(2\sqrt{4-b^2})$ the bracket
is $(\sqrt3\,b+\sqrt{4-b^2})/2$, and this $u$ lies on the
median. The coefficient of $\log C$ is less than one.
The bound holds for each orientation by rotating the
construction. Add the three estimates after exponentiation,
using the direct sum and the fold at the original three
sites. The extra point has been contracted away before folding.
\end{proof}

For $0\le b<\alpha$ put
\[
 \rho_b=\frac{\eta-\mu_b}{1-\mu_b},\qquad
 K_N=\frac{(\eta-\mu_b)\log N}
 {(1-\mu_b)\log N-\log((3C+1)/c)} .
\]
Here $0<c\le1$ is fixed, $C\ge1$ is fixed, and $N>1$ is
large enough to make the denominator positive. Indeed $\mu_b$
increases strictly on $[0,1]$ and solving $\mu_b=1$ gives
$\alpha$ on this interval. Thus $K_N=\rho_b+O_{b,c,C}(1/\log N)$.

\begin{thm}[Product of exceptional prime powers]\label{ar14:sieve}
Assume the simultaneous inputs of this section. Let $T$ have
coefficients in $\mathcal O_K$ and dimensions at most $N$ at
each of the three sites. Suppose $\Hh_T(q)\ge w\log(cN)$.
Consider any prime powers $\mathfrak p_v^{l_v}$ at distinct
finite places with $c_v(q)=0$ for which the reduction of $T$
has slice rank at most $C N^b$ over
$\mathcal O_K/\mathfrak p_v^{l_v}$. Then
\begin{equation}\label{ar14:sieveeq}
 \frac1d \log\operatorname N\!\left(
      \prod_v \mathfrak p_v^{l_v}\right)\le K_N\Bb_T(q).
\end{equation}
In particular only finitely many such prime powers occur,
even when each decomposition is chosen independently.
\end{thm}
\begin{proof}
Lift each linear and bilinear factor of a decomposition over
the quotient to integral coefficients and let $Y_v$ be the
sum of their products. Then $T-Y_v=\pi_v^{l_v}Z_v$ with
$Z_v$ integral at $v$. Use zero tilt in Lemma~\ref{ar14:ideal}
and apply Lemma~\ref{ar14:star} with
\[
 D=cN,\quad S_v=3C N^{\mu_b},\quad U_v=N^\eta,\quad
 t_v=(\eta-\mu_b)\log N .
\]
The denominator in the logarithm in \eqref{ar14:master} is
$(3C+1)N^{\mu_b}$. The resulting coefficient is $1/K_N$.
The norm inequality holds for every finite selection. Every
prime contributes at least $\log 2$ before division by $d$,
and at a fixed prime the lengths are bounded by the same
inequality, proving finiteness.
\end{proof}

For an integral trilinear form on three lists of variables define
\[
 \operatorname{bias}_p(T)=\mathbb E_{x,y,z}
           \exp(2\pi\mathrm i T(x,y,z)/p)
\]
with independent uniform variables in the corresponding prime
field spaces. Summing over $z$ identifies this number with
$\Pr[T(x,y,\cdot)=0]$, so it is positive and real.
The analytic rank is $-\log_p\operatorname{bias}_p(T)$.
Write $\operatorname{GR}_p(T)$ for the geometric rank, the
codimension over $\overline{\mathbf F}_p$ of the zero locus
of the bilinear map $(x,y)\mapsto T(x,y,\cdot)$. This notion
of rank is distinct from the geometric price $H$.
Kopparty, Moshkovitz and Zuiddam
\cite[Theorems~4 and~8.1]{ar14:KMZ} recover geometric rank
in characteristic zero from a limit inferior of analytic ranks.
Our question concerns a product over exceptional primes at a
specified threshold, with a characteristic-zero subrank input.

\begin{cor}[A bound for large complete exponential sums]\label{ar14:bias}
Let $T$ be an integral trilinear form over $\Z$ with dimensions
at most $N$ and complex asymptotic subrank at least $cN$.
For fixed $0\le b<\alpha$, under the same simultaneous inputs,
\[
 \prod_{\substack{p\ {\rm prime}\\
   \operatorname{bias}_p(T)\ge p^{-N^b}\ \text{or}\
   \operatorname{GR}_p(T)\le N^b}} p
       \ \le\ \|T\|_{\rm F}^{\,\rho_b+O_{b,c}(1/\log N)} .
\]
The implied bound is uniform in $T$ as $N\to\infty$.
For $b=1/2$ the limiting exponent is $3.35008\ldots$.
\end{cor}
\begin{proof}
Use neutral grading. Complex subrank at each fixed power can
be witnessed over $\overline\Q$. Indeed a restriction to a
diagonal of given size is a finite polynomial system over
$\overline\Q$. A complex point makes the ideal proper, and the
weak Nullstellensatz gives an algebraic point. Monotonicity
and the diagonal normalization at each power now give the
required price lower bound on taking roots.

At primes of small geometric rank use Cohen and Moshkovitz
\cite[Theorem~1]{ar14:CM}, which gives slice rank at most
three times geometric rank over a perfect field. At primes of
large bias use Lampert \cite[Theorem~1.2]{ar14:Lam}, valid
also at two. With $a$ the analytic rank, the slice rank is at
most $5a+4\log_p(a+1)+29$. If $a\le N^b$ then
$\log_p(a+1)\le N^b$, since $1+x\le 2^x$ for $x\ge1$.
Thus $C=38$ suffices for the union.

For primitive $T$ every finite roof is zero and the claim
follows from Theorem~\ref{ar14:sieve} with $\Bb_T(0)=\log\|T\|_{\rm F}$.
In general divide by the positive content $g$. Away from $g$
the two reduction tests are unchanged. The extra primes have
product at most $g$. Since $K_N\ge1$,
$g(\|T\|_{\rm F}/g)^{K_N}\le\|T\|_{\rm F}^{K_N}$.
\end{proof}

This corollary uses the ungraded simultaneous comparison.
The prescribed-mean result \eqref{ar14:sieveeq} is useful when
a subrank witness occurs on particular degrees and the norm
of the other coefficients is large. For example, for primitive
blocks and ordinary crossing, $\Bb_T(q)$ removes the mean of
$I_\sigma(q)/2$ from the archimedean height. We next show
how large the difference can be, even when every cut has good
reduction.

\subsection{An interior mean detecting an ideal invisible to cut losses}
The next family distinguishes three data sets. One may keep all
matrix defects of all projected powers, one may use the entire
first-order comparison on the ungraded array, or one may use
the planar price at an interior mean. The third detects essentially
the full logarithmic size of an integer, while the first vanishes
and the second tends to zero. The claim concerns those specific
observations. An observer allowed to project to additional
subtensors has more information.

Take even $n\ge216$, integers $M\ge2$ and $R\ge1$, and write
$d_i=2i-n-1$ for $1\le i\le n$. In the following formulas
juxtaposition denotes a tensor product in the order $A,B,C$.
Use independent basis vectors $a_{ij},b_{ij},c_{ij}$ at the
three sites for $1\le i,j\le n$. Add $a_i^0,b_j^0,c_k^0$ at
their respective sites, with $2\le k\le2n$. Set
\[
 X_M=\sum_{i,j=1}^n
 \big(a_i^0 b_{ij}c_{ij}+a_{ij}b_j^0 c_{ij}
       +a_{ij}b_{ij}c_{i+j}^0+M a_{ij}b_{ij}c_{ij}\big).
\]
The four terms in a parenthesis have the same tuple of integer
degrees $(d_i,d_j,-d_i-d_j)$. This is consistent at $C$ since
$d_i+d_j$ depends only on $i+j$. Put
$E_r=a_*\sum_{s=1}^r b_s^*c_s^*$ on separate summands of the
three spaces. Use two gradings on
\[
               T=X_M\oplus E_R\oplus E_1 .
\]
Set $L=20n(R+1)$. For $T^+$ put $E_R$ at tuple $(0,L,-L)$
and $E_1$ at zero. For $T^0$ exchange those assignments.
The two graded arrays have identical ordinary coefficients and
the same supported tuples. The mean zero is in the relative
interior since the first two coordinates of the core degrees
already span a square about zero in the balanced plane.

\begin{thm}[An asymptotically full planar defect]\label{ar14:mask}
In either grading, every cut of every nonzero degree block of
every tensor power has all nonzero elementary divisors equal
to units at every prime. Each initial homogeneous block is
integrally isomorphic to its counterpart for $M=0$.
Under the simultaneous inputs, for the equilateral placement,
\begin{align}
 \tfrac16\log M\ \le\ &\mathcal A_{T^+}(0)
 \ \le\ \tfrac12\log\!\left(2^{1/10}n^2(M^2+3)+2\right),
 \label{ar14:detect}\\
 \max\{\mathcal A_{T^0}(0),\mathcal A_{T_{\rm ord}}(0)\}
 &\le \frac{4n^2+1}{R^{2/3}+4n^2+1}
       \cdot\tfrac12\log\big(n^2(M^2+3)+1\big),
 \label{ar14:hide}
\end{align}
where $T_{\rm ord}$ denotes the neutral grading on the entire
array. For $R=n^6$, $M=2^n$, along even $n\to\infty$ one has
\[
 \mathcal A_{T^+}(0)\sim\log M,\qquad
 \mathcal A_{T^0}(0)+\mathcal A_{T_{\rm ord}}(0)=o(1).
\]
\end{thm}
\begin{proof}
Fix one site as row site. In the core call the double-indexed
letters high and the superscript-zero letters low. Each pair
$(i,j)$ gives a separate initial degree block. Changing the
low $A$-letter in that block by $a_i^0\mapsto a_i^0+M a_{ij}$
is a unimodular substitution giving precisely the desired
coefficient. This substitution depends on $j$ and the proof
makes no simultaneous choice on all blocks.

Consider a row word present in a projected power and choose
a word of supported terms completing it. In each core position
of that word retain the chosen $(i,j)$. If the row letter is
low, select the two high letters at the other sites as its
column. On the full array that column has the chosen row
entry one and the corresponding high row entry $M$. For a
high row letter take one low and one high letter at the other
sites, with the low site chosen in a fixed order. This column
has just the desired row entry one, since its high letter
specifies both indices. The column for a low row is distinguished
from these by its two high letters. On each separate wire take
a unit column of its ordinary cut matrix. In all cases these
changes preserve the tuple of degrees. The chosen column word
has entry one in its original row and can have other nonzero
entries only in rows with strictly more high letters. In
particular different rows chose different columns, as each
chosen column has a unique row of minimal high count. Ordering
by that count produces a triangular minor with determinant one
of size the number of nonzero rows. This proves the assertion
for every cut and length. In particular every cut defect of
Theorem~\ref{D}(i) vanishes. All finite roofs are zero because
every initial block contains a unit.

Projecting onto the high letters at all three sites gives
$M D_3(n^2)$ with the displayed core degrees. In powers of length
$k$ divisible by $n^2$, the words using each label equally
often have total degree zero. Restricting to those words gives
a scalar times a diagonal of size $k!/((k/n^2)!)^{n^2}$.
Its logarithm divided by $k$ tends to $\log(n^2)$, by the
multinomial estimate in Lemma~\ref{l:edge}. Hence
$\Hh_{T^+}(0)\ge w\log(n^2)$.

For a prime dividing $M$ separate the high diagonal from the
remaining terms. Use the tilt
$\theta(a,b,c)=-b(\log2)/(20n)$ in Lemma~\ref{ar14:ideal}.
On the core its exponential is at most $u=2^{1/20}$.
The first summand of the core, summed first over $j$ at fixed
$i$, is a wire of size $n$ between $B,C$. Its unweighted
exponentiated price in the triangle is $n^{2/3}$. There are
$n$ such wires. The second summand gives the same bound by
summing first over $i$. The third gives wire sizes
$r_k=\#\{(i,j):i+j=k\}$ with
\[
 \sum_k r_k^{2/3}\le(2n-1)^{1/3}(n^2)^{2/3}
 \le 2^{1/3}n^{5/3}
\]
by concavity. The contribution of $E_R$ after the tilt is at
most $R^{2/3}2^{-(R+1)}\le1$, and $E_1$ contributes one.
Using \eqref{ar14:tilt}, folding and $l_p=\operatorname{ord}_p M$
we may take
\[
 D=n^2,\qquad S_p=u(2+2^{1/3})n^{5/3}+2,\qquad U_p=u n^2 .
\]
Indeed the error divided by $p^{l_p}$ is a diagonal times a
$p$-unit. At $t_p=\log8$ we have
\[
 \frac{S_p+e^{-t_p}U_p}{D}
 \le \frac{26}{25}\left(\frac{2+63/50}{6}+\frac18\right)
              +\frac{2}{216^2}<\frac7{10}<2^{-1/2}.
\]
Here $u<26/25$ and $2^{1/3}<63/50$ follow by raising to the
corresponding integer powers. Lemma~\ref{ar14:ideal} yields the
lower bound of \eqref{ar14:detect}. With
$t_p=(\log n)/6$ instead, the same ratio is at most
\[
 n^{-1/6}\left(u+u(2+2^{1/3})n^{-1/6}+2n^{-11/6}\right).
\]
Consequently the lower bound improves to
$(1-O(1/\log n))\log M$ as $n$ grows. At infinity use
$2\theta$ in \eqref{eq:rate}. The sum of squared coordinates
weighted by $e^{2\theta}$ is at most
$u^2 n^2(M^2+3)+R2^{-2(R+1)}+1$, proving the stated upper
bound by \eqref{ar14:all}.

For either comparison in \eqref{ar14:hide} set
$V=X_M\oplus E_1$ with its corresponding grading. Since the
other summand $E_R$ is neutral, the direct sum formula of
Proposition~\ref{p:close} at mean zero gives, for each price,
\[
       e^{h_{\Pi,T}(0)/w}=R^{2/3}+e^{h_{\Pi,V}(0)/w}.
\]
In fact any positive proportion assigned to $V$ must have
mean zero there, and optimizing the binary entropy gives this
sum. The geometric value of $V$ after exponentiation is at
most $4n^2+1$ by folding its coordinate lines and using
ordinary crossing. Its local value cannot exceed its geometric
one, by the zero roof. The derivative of
$x\mapsto w\log(R^{2/3}+e^{x/w})$ is increasing and at the
upper endpoint is at most the fraction in \eqref{ar14:hide}.
Apply the mean value inequality at each scale, divide by the
scale and pass to the first-order limit. Now
$\mathcal A_V(0)\le\Bb_V(0)\le\log\|V\|_{\rm F}$ by
\eqref{ar14:all}. This proves \eqref{ar14:hide}. Substituting
$R=n^6$ and $M=2^n$ gives both limits.
\end{proof}

The comparison is quantitative even on the same underlying
array. The grade positions of the two extra wires control
whether the large wire can contribute appreciably at the
specified mean. In this example $M$ itself can be read from
the coefficients. The arithmetic point is the size of the
loss that can be certified, not a faster way to factor $M$.
An ordinary comparison applied after first projecting out the
two added wires has different input data. We make no assertion
that every application of the Newton cuts of
\cite[Theorem~2.11]{Sim} must lose this information.

\par\medskip\phantomsection\addcontentsline{toc}{section}{\textsc{Specialization and the half correction}}
{\centering\small\scshape Specialization and the half correction\par}\nopagebreak
\section{An adelic comparison on curves and specialization at integers}
\label{li14:sec}
There is an arithmetic question even when all the coefficients of
a tensor are functions of just one parameter. At how many points
can the geometric price fall, and how much of the height of an
integer specialization can be charged to those points? Counting
exceptional specializations alone does not give the weights needed
in the second question. We assign a real multiplicity to each
point, including the point at infinity. This gives a comparison
over a function field and, under the simultaneous number-field
input, bounds for actual sums over rational primes.

The coefficient method comes from OpenAI
\cite[Proposition~2.5]{Sim}. We also use the specialization
principle of Lemma~\mbox{18.1~\cite{companion2}} and its precedents
\cite{CHNVZField,ZhouCut}. The device of discarding a set of
exponents which cannot support the geometric price is the idea
of the Newton cuts in \cite[Theorem~2.11]{Sim}. Here the cutoff
at infinity will be the smallest order of a Taylor coefficient
retaining a \emph{prescribed} limiting degree. The curves in the
first comparison may have arbitrary genus.

\subsection{Local orders of a prescribed block}
Let $k$ be an algebraically closed field of characteristic zero,
$C/k$ a smooth projective integral curve, and $\mathcal M$ an
invertible sheaf of degree $d$. Let $T$ be a nonzero array of
global sections of $\mathcal M$, so $d\ge0$. Work at fixed arity
at least two, with the grading and crossing of Section~\ref{s:prof}
defined over $k$. For an ordinary character $f$ over $k$ and
$w>0$ put $H=w\log f$. There is no adelic assumption on $f$.
Write $H_\eta$ for $w$ times the logarithm of the greatest
trivially valued extension to $k(C)$ from
Lemma~\mbox{18.1~\cite{companion2}}. We use a rational trivialization of
$\mathcal M$ at the generic point. A change of that trivialization
multiplies the array by a nonzero scalar, leaving $H_\eta$ fixed.

At $x\in C(k)$ choose a local generator of $\mathcal M$ and a
uniformizer $z$. Expand coefficients in $k[[z]]$. For $s>0$
let $P_{x,s}$ be $w$ times the logarithm of the greatest Gauss
extension of $f$ at $|z|=\exp(-s/w)$, continued to $k((z))$
by \mbox{(16.1)~\cite{companion2}}. Thus $P_{x,s}(z)=-s$.
Lemma~\mbox{17.1~\cite{companion2}} applies over the infinite trivially
valued constants. Any integral character on the completion
agreeing with $f$ restricts to one dominated by this extension
on $k(z)$ and hence on its completion, by continuity. The
character is therefore independent of the uniformizer. A change
of local generator is a unit and makes no change in $P_{x,s}$.

For $q$ in the generic degree polytope use the profiles
\[
       h(q)=h_{H_\eta}(q),\qquad p_{x,s}(q)=h_{P_{x,s}}(q).
\]
In the second profile the local array uses the regular
trivialization, even at a common zero of its entries. Write
$B_{n,a}=(\pow Tn)_a$ and let $C_{x,n,a,j}$ be its coefficient of
$z^j$ in the induced local generator of $\mathcal M^{\otimes n}$.
Zero arrays have price $-\infty$.

\begin{lem}[Two coefficient estimates]\label{li14:jets}
Let $N$ be the number of coordinates of $T$, including zeros.
For any occupied block $B=B_{n,a}$ put $g_j=H(C_{x,n,a,j})$
and $J=nd+\lceil nw\log N/s\rceil$. Then
\begin{align}
  g_j&\le H_\eta(B)+w\log(nd+1) \qquad (j\ge0),\label{li14:generic}\\
 H_\eta(B)&\le \max_{0\le j\le nd}g_j+w\log(nd+1),\label{li14:recover}\\
 -w\log(nd+1)&\le
 \max_{0\le j\le nd}(g_j-sj)-P_{x,s}(B)
             \le w\log(2(J+1)).\label{li14:trunc}
\end{align}
\end{lem}
\begin{proof}
A nonzero section of $\mathcal M^{\otimes n}$ has zero divisor
of degree $nd$. This follows by identifying the sheaf with that
of its zero divisor, as in \cite[Tag~0B40]{li14:stacks}.
Consequently the first $nd+1$ jets at one point determine the
section. More generally jets of total length greater than $nd$
at distinct points suffice, since otherwise a nonzero section
would have more than $nd$ zeros counted with multiplicity.

Evaluations at points in a dense open subset with a fixed
trivialization span the dual of the space of sections. A section
annihilated by them vanishes on that open subset. The dimension
is at most $nd+1$ by the jet test. Expressing each coefficient
functional by at most that many evaluations proves
\eqref{li14:generic}, since all the evaluated prices are at most
$H_\eta(B)$ by \mbox{(18.1)~\cite{companion2}}. Conversely each evaluation
is a combination of the first $nd+1$ jet functionals. Taking
the supremum over the same open subset gives \eqref{li14:recover}.

For the local upper bound on $P_{x,s}(B)$ choose a basis of
sections with distinct orders $j_i$ at $x$ by elimination in
the matrix of jets, normalizing each leading coefficient to one.
Writing $B$ in this basis, the $i$th coefficient array is a
linear combination of jets of orders at most $j_i$. In fact
one may reduce the other basis elements to zero at every pivot
column, so this array is the single jet at $j_i$. Since the
basis element has price $-sj_i$, folding the sum gives the
left inequality of \eqref{li14:trunc}.

For the other inequality, entry extraction gives
$P_{x,s}(B)\ge-snd$ since a nonzero entry has order at most
$nd$. The tail beyond $J$ has price at most
$nw\log N-s(J+1)<-snd$ by its at most $N^n$ entries.
The polynomial truncation at $J$ therefore has price at most
$P_{x,s}(B)+w\log2$ by folding. Apply
\mbox{(17.1)~\cite{companion2}} at power one to this polynomial of degree
at most $J$. It gives the upper bound on every $g_j-sj$
for $j\le nd$.
\end{proof}

The next theorem assigns a multiplicity even when the geometric
value of a particular fiber is hard to compute. In a matrix
example this multiplicity becomes the average order of the
nonzero Smith factors. In more than two factors it can be
defined using jets without a Smith decomposition.

\begin{thm}[Simultaneous comparison on a curve]\label{li14:curve}
For every $q$ as above, the nonnegative differences
$h(q)-p_{x,s}(q)$ are concave and nondecreasing in $s\ge0$
with value zero at zero. One has
\begin{equation}\label{li14:sum}
 \tau_x(q)=\lim_{s\downarrow0}\frac{h(q)-p_{x,s}(q)}s,\qquad
                     \sum_{x\in C(k)}\tau_x(q)\le d .
\end{equation}
The sum means the supremum over finite subsets. The same choices
of generic and local characters work for all arrays and degrees.

More precisely, $\tau_x(q)$ is the least limit of $j/n$
among sequences $n\to\infty$, $\bar a/n\to q$, $0\le j\le nd$
with $g_j/n\to h(q)$. This least limit can be attained along a
subsequence of any prescribed sequence of occupied blocks tending
to $q$. In particular if a finite list of places uses different
positive scales $s_x$, then
\[
          \sum_x \frac{h(q)-p_{x,s_x}(q)}{s_x}\le d.
\]
\end{thm}
\begin{proof}
Fix a sequence of occupied blocks with means tending to $q$.
Such sequences exist by rounding convex coefficients of degree
vectors and using the corresponding words. For any of the
characters just defined, normalized prices converge along this
sequence to the corresponding profile. Indeed by
Theorem~\mbox{8.1~\cite{companion1}} the difference from the profile at
the actual mean tends to zero. The profile is continuous by
the uniform approximation in Proposition~\ref{p:profile} by
finite concave roofs. Each such roof is continuous on the entire
polytope, as in the proof of Theorem~\mbox{8.2~\cite{companion1}}. All local
crossing factors are constant units.

Let $E_x$ be the set of subsequential limits $(u,b)$ of
$(j/n,g_j/n)$ with $j\le nd$ and nonzero coefficient, allowing a
choice of $j$ at each length. This is a nonempty compact subset
of $[0,d]\times[0,w\log N]$, by entry extraction and the
coordinate upper bound. By \eqref{li14:generic}--\eqref{li14:trunc}
and the preceding convergence,
\[
 h(q)=\max_{E_x} b,\qquad
               p_{x,s}(q)=\max_{E_x}(b-su).
\]
The errors divided by $n$ vanish at every fixed $s>0$. These
formulas prove the asserted shape and continuity at zero.
If $u_*$ is the smallest $u$ with $(u,h(q))\in E_x$, using
this point bounds the difference quotient above by $u_*$.
A maximizing point $(u_s,b_s)$ at $s>0$ bounds it below by
$u_s$. Along $s\downarrow0$ every limit of such maximizers has
$b=h(q)$ by continuity, so the limit of the quotient is $u_*$.
It is independent of the original sequence.

Suppose now that a finite set of $\tau_x(q)$ has sum greater
than $d$. Retaining only its positive members, choose numbers
$0<r_x<\tau_x(q)$ with sum still greater than $d$. On the same
sequence of blocks, the maximum of $g_j/n$ for
$0\le j<\lfloor nr_x\rfloor$ stays below $h(q)$ by a fixed
positive gap at each chosen point. Otherwise a subsequence
would give a point of $E_x$ with $b=h(q)$ and $u\le r_x$.
For large $n$ these jet lists have total length greater than
$nd$. They determine each section. Hence the generic price of
the block is at most the largest price in the lists plus
$w\log(nd+1)$, by extracting a basis of the dual as in
Lemma~\ref{li14:jets}. Division by $n$ contradicts convergence
to $h(q)$. This proves \eqref{li14:sum}, and concavity gives the
assertion at arbitrary positive scales.
\end{proof}

For example take an ungraded matrix with entries in
$H^0(C,\mathcal M)$ and generic rank $r>0$. At $x$, write its
nonzero elementary divisors in the local ring as $z^{a_i}$
up to units. Invertible integral operations preserve the price,
so the local value is $w\log\sum_i\exp(-sa_i/w)$. Differentiating
gives $\tau_x=r^{-1}\sum_i a_i$. Hence \eqref{li14:sum} says that
the common zero divisor of the $r$-minors has degree at most
$rd$, also obtained by taking just one nonzero minor.
For $T$ equal to a nonzero scalar section times a constant tensor,
the sum is exactly $d$, proving sharpness even with no variation
in the projective class.

\subsection{How many specializations can lose a prescribed amount?}
A positive drop in a fiber forces a whole interval of Taylor
orders to be inefficient. We make this quantitative. Write
$A_0$ for the generic set of degree tuples, $Q$ for its real
polytope and $R=w\log N$. At $x$ let $h_x$ be the geometric
profile of the specialized array on the residue field $k$, extended
by $-\infty$ off its polytope and everywhere for a zero array.
Use a Euclidean structure on the real degree space.

\begin{cor}[Exceptional fibers]\label{li14:count}
For $\delta>0$ choose an integer $b\ge1$ with
$w|A_0|\log(b+1)/b\le\delta/2$. Form the finite set of row
vectors $p-q$, with $p$ ranging over the real means of all
words of length $b$ in $A_0$. Let $M$ be the maximum of
\[
          \sqrt l\,\|D^{\mathsf t}(DD^{\mathsf t})^{-1}\|_{\rm op}
\]
over matrices $D$ of $l\ge1$ independent such rows, together
with zero. Set
\[
 C_\delta=R-h(q)+\delta/2+
                  \operatorname{diam}(Q)M(R+\delta).
\]
Let $r_\delta$ be the smallest $u\in[0,1]$ with
$w h_2(u)+u C_\delta\ge\delta/2$, where $h_2$ is binary entropy
in natural logarithms. Then $r_\delta>0$ and
\[
    \#\{x\in C(k): h_x(q)\le h(q)-\delta\}
           \ \le\ \lfloor d/r_\delta\rfloor .
\]
Moreover $\tau_x(q)=0$ if and only if $h_x(q)=h(q)$.
In the ungraded case use the sharper threshold
$w h_2(u)+u(R-h(q)+\delta)\ge\delta$.
\end{cor}
\begin{proof}
Every generic price lies between zero and $R$ per copy by
entry bounds, so the threshold is reached at $u=1$ and fails
at zero. For a point in the indicated set suppose first that
$T(x)\ne0$. For each occupied length-$b$ block $A'$ of $T(x)$
with mean $p$ impose
\[
            \theta(p-q)\le h(q)-\delta-H(A')/b .
\]
These inequalities have a solution. If $q$ is in the fiber
polytope, linear programming duality for the finite upper
concave roof at $q$ gives feasibility, since that roof is at
most $h_x(q)$. Outside the polytope a sufficiently large
multiple of a strictly separating functional works. Choose
the solution of smallest Euclidean norm. It lies in the span
of its active rows, since otherwise a small step removing
its orthogonal component would decrease its norm while
preserving all the inequalities. Taking a basis of active
rows gives $\theta=D^{\mathsf t}(DD^{\mathsf t})^{-1}v$
in column notation for the corresponding right sides $v$,
or $\theta=0$ if the rank is zero. Hence
$\|\theta\|\le M(R+\delta)$. The uniform roof estimate
of Proposition~\ref{p:profile} at level $b$ gives
\[
   h_x(p)+\theta(p-q)\le h(q)-\delta/2
               \qquad(p\in Q_{T(x)}).
\]

Write the local series as $T(x)+zE(z)$. Take a sequence of
jets realizing $\tau_x(q)$ as in Theorem~\ref{li14:curve}.
In the coefficient of order $j$, group terms by the subset of
$\ell\le\min(j,n)$ factors supplying $zE(z)$ and by the total
degree of the remaining factors. There are at most
$(n+1)^{|A_0|}$ choices of that degree. Permuting factors in
the graded product uses invertible local maps on the grouped
spaces, since each input has total degree zero. By
\mbox{(3.1)~\cite{companion1}}, after fixing the two degree totals the cross multiplier
between the groups is a scalar. The first group of $n-\ell$
constant factors therefore contributes, after adding $\theta$
of its degree minus $(n-\ell)\theta(q)$, at most
$(n-\ell)(h(q)-\delta/2)$. The other group's jet is an array
of at most $N^\ell$ entries, of mean in $Q$ whenever nonzero.
With the corresponding linear adjustment it contributes at most
$\ell(R+\|\theta\|\operatorname{diam}(Q))$. An empty group has
zero adjusted price. The adjustments add to
$\theta(\bar a-nq)=o(n)$ independently of the split.

Fold the sums, using $\binom n\ell\le\exp(n h_2(\ell/n))$
for each size and at most $n+1$ sizes. Dividing by $n$ and
passing along a subsequence realizing the largest upper bound
with $\ell/n\to u\le\min(1,\tau_x(q))$ gives
$\delta/2\le w h_2(u)+u C_\delta$. Thus
$\tau_x(q)\ge r_\delta$. If $T(x)=0$, the first $n$ jets
of every length-$n$ block vanish and $\tau_x(q)\ge1$.
Without degrees take $\theta=0$ and use the full drop $\delta$
for each constant factor. In all cases \eqref{li14:sum} proves
the count. Evaluation at $x$ cannot increase a generic
block value, so $h_x(q)\le h(q)$. Every strict drop now implies
$\tau_x(q)>0$. If $h_x(q)=h(q)$ choose blocks approaching this
value in the specialized profile. The same blocks are generically
occupied and their jets of order zero are those specialized
blocks. The characterization of Theorem~\ref{li14:curve} gives
$\tau_x(q)=0$.
\end{proof}

\subsection{Specialization of a polynomial family at integers}
We now use two different kinds of places. A point $\alpha$ on the
parameter line has its function-field weight $\tau_\alpha(q)$.
A finite place $v$ of a number field measures the proximity of
an integer to $\alpha$. A lower bound on the latter loss comes
from comparing Taylor coefficients at the former point. An
upper bound requires control of the whole sum over primes.

Take $C=\mathbb P^1_{\overline\Q}$,
$\mathcal M=\mathcal O(d)$, and a polynomial array
$T(U)$ of degree at most $d$ over the integers of a number field
$K$, with root-of-unity crossing factors in $K$. Choose $w=W(S)>0$
on distinct planar sites and $H$ and the coupled laws of
Proposition~\ref{ar14:scales}. The geometric input on the
constants in Theorem~\ref{li14:curve} is $f=\exp(H/w)$.
At infinity the regular local expression is $z^dT(1/z)$.
All assertions below involving number-field losses use the
simultaneous comparison.

For an integer $t$ outside finitely many specializations the
degree support of $T(t)$ is the generic one. Fix $q$ in its
polytope, put $h_t=h_{H,T(t)}(q)$ and use the \emph{uncorrected}
losses of the displayed integral array,
\[
 D_v(t)=\lim_{\lambda\downarrow0}
         \frac{h_t-h_{P_{v,\lambda},T(t)}(q)}{\lambda},
 \qquad
 D(t)=\sum_{v\nmid\infty}n_v\E_v D_v(t).
\]
These are the first-order losses before adding $c_v(q)$.
They exist and are nonnegative by Proposition~\ref{ar14:scales}
and integrality. In particular scalar content contributes to
them. Clearing denominators separately at each $t$ would change
the quantity being compared.

\begin{lem}[Generic values along a curve]\label{li14:spec}
As $|t|\to\infty$ through integers, $h_t\to h(q)$.
\end{lem}
\begin{proof}
Each specialized block has price at most the corresponding
generic price by \mbox{(18.1)~\cite{companion2}}. For any fixed nonzero
generic block its price is approximated to any given positive
error at all but finitely many points by
Lemma~\mbox{18.1~\cite{companion2}}. Indeed a proper closed subset of a
curve is finite. Given $\epsilon>0$, choose a finite convex
combination of normalized generic block values with mean exactly
$q$ and value at least $h(q)-\epsilon$, by the finite concave
roofs of Proposition~\ref{p:profile}. At all but finitely many
$t$ the same combination has value at least $h(q)-2\epsilon$.
Concavity then proves the lower bound for $h_t$.
\end{proof}

Specialization affects both upper and lower bounds. We record them in a common normalization.

\begin{thm}[A two-sided specialization bound]\label{li14:arith}
For any finite set $A$ of distinct algebraic integers, after
including them in $K$, one has
\begin{equation}\label{li14:bounds}
 \sum_{\alpha\in A}\tau_\alpha(q)
 \le \liminf_{|t|\to\infty}\frac{D(t)}{\log |t|}
 \le \limsup_{|t|\to\infty}\frac{D(t)}{\log |t|}
 \le d-\tau_\infty(q).
\end{equation}
If $\tau_\infty(q)+\sum_{\alpha\in A}\tau_\alpha(q)=d$, the
limit exists and the individual contacts account for the losses
up to an error $o(\log |t|)$ in weighted mean absolute value.
Precisely, write $m_{v,\alpha}=-\log|t-\alpha|_v$ and assign a
place with some positive $m_{v,\alpha}$ to one of its largest
contacts $\alpha_v$, breaking ties in any manner. Put
$M_v(t)=\tau_{\alpha_v}(q)m_{v,\alpha_v}$ there and zero
elsewhere. Then
\begin{equation}\label{li14:lone}
 \sum_{v\nmid\infty}n_v\E_v|D_v(t)-M_v(t)|=o(\log|t|).
\end{equation}
\end{thm}

\begin{proof}
\emph{Finite contacts.}
Fix $\alpha$ with $m=m_{v,\alpha}>0$. For each occupied
$B_{n,a}(t)$ expand its defining polynomial at $\alpha$.
The coefficient arrays $C_{\alpha,n,a,j}$ are integral, by
integrality of $\alpha$, the binomial formulas and the crossing
units. Hence at each sample, using the scalar and addition rules
and local domination,
\[
 P_{v,\lambda}(B_{n,a}(t))
 \le \max_{0\le j\le nd}
       \{H(C_{\alpha,n,a,j})-\lambda m j\}+w\log(nd+1).
\]
Apply \eqref{li14:trunc} with $s=\lambda m$ and pass to any
sequence of occupied degrees converging in mean to $q$.
The convergence used in Theorem~\ref{li14:curve} gives
\[
 h_{P_{v,\lambda},T(t)}(q)\le p_{\alpha,\lambda m}(q).
\]
For each $\epsilon>0$ choose $s>0$ small enough that all
$\alpha\in A$ satisfy
$(h(q)-p_{\alpha,s}(q))/s\ge\tau_\alpha(q)-\epsilon$.
Set $\lambda=s/m$, separately at each place. Since first-order
loss dominates every positive-scale quotient, for all sufficiently
large $|t|$ Lemma~\ref{li14:spec} gives
\[
 D_v(t)\ge m\left(\tau_\alpha(q)-\epsilon
           -\frac{h(q)-h_t}{s}\right)
       \ge m(\tau_\alpha(q)-2\epsilon).
\]
The size threshold for $|t|$ is independent of $v$ and the sample.

The product formula gives
$\sum_{v\nmid\infty}n_v m_{v,\alpha}
 = [K:\Q]^{-1}\sum_\sigma\log|t-\sigma\alpha|
 =\log |t|+o(1)$.
If a positive contact with $\alpha$ loses to another contact
with $\beta$, then $m_{v,\alpha}\le-\log|\alpha-\beta|_v$.
The sum over $v$ of these latter bounds is finite, and there
are only finitely many distinct pairs. Thus
\[
 \sum_v n_v M_v(t)=\left(\sum_{\alpha\in A}\tau_\alpha(q)\right)
                     \log|t|+O_A(1),\qquad
 \sum_v n_v\E_v(M_v(t)-D_v(t))_+=o(\log|t|),
\]
where both sums are over finite places. For the second statement
first bound the limsup after division by $\log|t|$ by
$2|A|\epsilon$, then decrease $\epsilon$. This proves the
left inequality in \eqref{li14:bounds}.

\emph{The cutoff at infinity.}
First suppose $0<r<\tau_\infty(q)$. Fix any sequence of
occupied blocks with $n\to\infty$ and $\bar a/n\to q$.
In the polynomial $B_{n,a}(U)$ retain just the terms of
degree at most $\lfloor n(d-r)\rfloor$ in $U$, and denote the
result by $L_n(U)$, the discarded part by $R_n(U)$. The
coefficients in $R_n$ have orders $j<nr$ in the local expression
$z^{nd}B_{n,a}(1/z)$. By the characterization of
$\tau_\infty$ in Theorem~\ref{li14:curve} and
\eqref{li14:generic}, each of their prices divided by $n$ is
at most $h(q)-3\delta$ for some $\delta>0$ and all sufficiently
large $n$. Hence uniformly for integer $t$,
\[
       H(R_n(t))/n\le h(q)-2\delta
\]
by folding the at most $nd+1$ summands. Specializations at zero
of individual terms are harmless. The same bound applies to
$P_{v,\lambda}(R_n(t))/n$ by integrality.
Fix $|t|$ so large that $h_t>h(q)-\delta$ and the supports agree.
Since $B_{n,a}(t)=L_n(t)+R_n(t)$ and
$H(B_{n,a}(t))/n\to h_t$, folding in both directions gives
\[
 \begin{aligned}
 H(L_n(t))/n&\longrightarrow h_t,\\
 \limsup_n P_{v,\lambda}(L_n(t))/n
 &\le\max\{h_{P_{v,\lambda},T(t)}(q),h(q)-2\delta\}.
 \end{aligned}
\]
In particular $L_n(t)$ is nonzero for all sufficiently large
$n$. For a constant $C_T\ge1$ independent of $n,t$ one has
\[
          h_\infty(L_n(t))\le
             n\log C_T+n(d-r)\log |t|.
\]
In each embedding the sum of the Frobenius norms of the
coefficient arrays of a product is at most the product of
the corresponding sums, by convolution and the triangle
inequality. The shuffle has entries of modulus one on its
permuted coordinates and the block projection is contractive.
Thus one can take $C_T$ to dominate the initial sum in every
embedding.

Apply the simultaneous comparison to the integral array
$L_n(t)$ at a common scale $\lambda>0$. Divide by $n\lambda$
and take the lower limit using Fatou's lemma for the nonnegative
losses. We get
\[
 \sum_{v\nmid\infty} n_v\E_v
  \min\left\{
    \frac{h_t-h_{P_{v,\lambda},T(t)}(q)}{\lambda},
    \frac{h_t-h(q)+2\delta}{\lambda}
  \right\}
 \ \le\ (d-r)\log|t|+\log C_T .
\]
The second numerator is positive. As $\lambda\downarrow0$
the minimum increases to $D_v(t)$ under the common scale-one
law. Monotone convergence gives the same upper bound for
$D(t)$. Taking the limsup after division by $\log |t|$ and then
$r\uparrow\tau_\infty(q)$ proves the assertion. If
$\tau_\infty=0$ use $L_n=B_{n,a}$ without any discarded part.
The same norm estimate with $r=0$ and Fatou's lemma directly
bound the first quotient, giving the required upper bound.

Under equality of endpoint constants,
$\sum_v n_v\E_v(D_v(t)-M_v(t))=o(\log|t|)$.
Adding twice the negative part estimated above proves
\eqref{li14:lone}.
\end{proof}

\subsection{What the restriction on the mean can buy}
A specialization with a single uniform norm estimate can have
different leading losses at different means. This distinction
persists even with no scalar content at the prescribed mean.

\begin{ex}\label{li14:example}
At two sites with $w=1$, take $T(U)=\operatorname{diag}(1,U,1)$,
with the first two diagonal words of degree tuple $(0,0)$ and
the third of tuple $(1,-1)$. Prescribe the fraction $\theta$
of the latter, $0\le\theta\le1$. Each homogeneous component has
a unit entry at every finite place. For $l$ third labels at
length $n$ the matrix has $\binom nl 2^{n-l}$ nonzero diagonal
entries generically. At $0$ their orders have mean $(n-l)/2$,
since the degree-zero choices are independent bits. At infinity
the local polynomial is $\operatorname{diag}(z,1,z)$, giving
mean order $l+(n-l)/2$. More explicitly the local price of the
block at $0$ is
$\log\binom nl+(n-l)\log(1+e^{-s})$ and at infinity it is the
same value minus $ls$. Passing to $l/n\to\theta$ before
differentiating therefore gives
\[
 \tau_0=(1-\theta)/2,\qquad \tau_\infty=(1+\theta)/2 .
\]
The leading total loss at integers is $(1-\theta)\log|t|/2$,
in fact exactly by the same diagonal calculation. The
archimedean norm of the full block gives the leading coefficient
$1-\theta$ before the cutoff. The ungraded first-order value
has leading coefficient $1/3$. The fixed-mean value ranges from
zero to $1/2$. The matrix computation is also available directly
from Smith factors. Theorem~\ref{li14:arith} gives the comparison
for all arities, without a simultaneous diagonalization.
\end{ex}

The degree bound has a converse use in Diophantine estimates.
An argument assigning lower contributions solely through these
Taylor contact slopes on a fixed polynomial family cannot make
their sum larger than $d-\tau_\infty(q)$. The upper bound on
the same losses has exactly that leading constant. Consequently
these contacts by themselves cannot give a strict contradiction
in leading order for all large integer parameters. Extra
arithmetic input would have to force additional loss, lower a
budget, or restrict the specializations. This statement does not
exclude finer arguments using other deformations or several
coupled arithmetic constraints.

\subsection{One scalar controlling all valuations}
\label{li14:global}
The curve argument suggests a more general question. Can one
retain the bound on a sum of losses when orders come from
unrelated valuations, possibly with nondiscrete value groups?
The greatest extension from Section~\mbox{21~\cite{companion2}} supplies a
single scalar in the span of the entries of each block,
simultaneously for every valuation. This gives an argument
without local parameters or a dimension assumption on a variety.

Let $k$ be algebraically closed of characteristic zero with
trivial valuation, $E/k$ any field extension, and $H=w\log f$
on the constants as in Section~\ref{li14:sec}. Write $H_E$ for
the corresponding greatest price on $E$ with trivial valuation.
For every real additive valuation $v$ on $E$ trivial on $k$
and every $s>0$, let $P_{v,s}$ be $w$ times the logarithm
of the greatest extension at absolute value $\exp(-sv/w)$
from Corollary~\mbox{21.2~\cite{companion2}}.

\begin{lem}[A scalar for all places and scales]\label{li14:witness}
For a nonzero ordinary array $B$ over $E$, let $W$ be the
$k$-span of its entries and $m=\dim_k W$. There exists
$y\in W\setminus\{0\}$ such that for every $v,s$,
\[
 \begin{aligned}
 H_E(B)-s v(y)-c_m &\le P_{v,s}(B)\\
 &\le H_E(B)-s\min_{B_i\ne0}v(B_i)+c_m,
 \qquad c_m=w\log(4(m+1)^2).
 \end{aligned}
\]
\end{lem}
\begin{proof}
Choose a basis $e_j$ of $W$ adapted to $v$, meaning that
the valuation of a nonzero combination is the minimum
valuation of its terms. The nested subspaces of elements of
valuation at least a given real number have only finitely
many distinct members, as dimensions strictly decrease on
strict inclusion. Lifting bases of their successive quotients
gives such a basis. It can be extended to an adapted basis
of $W+k$ by extending bases in each graded quotient. Indeed
the filtration of $W$ is induced from $W+k$. Write
$B=\sum_j e_j C_j$. We claim
\begin{equation}\label{li14:adapted}
 \max_j(H(C_j)-sv(e_j))\le P_{v,s}(B)+w\log(4(m+1)).
\end{equation}
To verify the estimate in the trivially valued base case,
use the Puiseux extension of the constants and the corresponding
Gauss extension of $E$ constructed in the proof of
Corollary~\mbox{21.2~\cite{companion2}}. The adapted basis remains
orthogonal over the enlarged constants. For coefficients which
are Laurent polynomials in a common fractional power of the
auxiliary variable, take the maximum norm first over exponents
by the Gauss rule, and then over the $e_j$ by the choice of
basis. Interchanging the two finite maxima gives the asserted
orthogonality. Approximation by Laurent polynomials gives it
over the Puiseux field and its completion. Thus this basis still
spans the enlarged coefficient space together with the optional
basis vector for $1$, and is independent there. Apply
Theorem~\mbox{21.1~\cite{companion2}} at power one over those completed
fields. Its base is complete, nontrivially valued and
algebraically closed as in Corollary~\mbox{21.2~\cite{companion2}}.
The extra coefficient if present is zero. Restriction of the
greatest extension is exactly the one used to define $P_{v,s}$,
as proved in that corollary. This gives \eqref{li14:adapted}.
The same estimate with the trivial valuation applies to every
basis and gives $H(C_j)\le H_E(B)+w\log(4(m+1))$.
Folding in an adapted basis now gives the upper bound, since
$\min_j v(e_j)=\min_{B_i\ne0}v(B_i)$.

For the lower bound consider the linear span in $W^\vee$ of
all functionals $\ell$ satisfying
\[
                H(\ell(B))<H_E(B)-w\log m.
\]
This span is proper. Otherwise choose a basis among those
functionals and expand $B$ in its dual basis. The sum bound
with trivial valuation gives the contradiction $H_E(B)<H_E(B)$.
Choose $y\ne0$ annihilating this span. In every adapted basis,
each dual coordinate nonzero on $y$ has coefficient price at
least $H_E(B)-w\log m$. Among these coordinates one has
$v(e_j)=v(y)$, by adaptedness. Apply \eqref{li14:adapted}
to that coordinate. The choice of $y$ preceded both the
valuation and the scale.
\end{proof}

Consider a measure space $(\Omega,\nu)$ indexing such valuations
$v$ and suppose that $v\mapsto v(a)$ is measurable, integrable
and has integral zero for every $a\in E^\times$. This is the
nonarchimedean product formula setting of adelic curves, see
\cite[\S3.1]{li14:CM}. Weighted sums are allowed. In particular
on a normal projective variety over $k$ one may take prime
divisors with their orders and weights given by intersection
with the appropriate power of a very ample class. A principal
divisor has intersection number zero since it is rationally
equivalent to zero \cite[Chapters~1--2]{FultonFive}.

\begin{thm}[Comparison for geometric product formulas]\label{li14:all}
For a graded $T$ over $E$ with crossings over $k$ and a mean $q$
in its degree polytope put
\[
 m_v(q)=\min_{\substack{t_a\ge0,\ \sum t_a=1\\\sum t_a\bar a=q}}
     \sum_{a\in\supp T}t_a\min_{(T_a)_i\ne0}v((T_a)_i).
\]
Then the following simultaneous inequality holds:
\[
 0\le\int_\Omega^{*}
   \sup_{s>0}\left\{\frac{h_{H_E}(q)-h_{P_{v,s}}(q)}{s}
                           -m_v(q)\right\}\,d\nu(v)
         \le -\int_\Omega m_v(q)\,d\nu(v).
\]
The integrand on the left is pointwise nonnegative, and the
upper integral allows an arbitrary indexing measure space.
For a weighted sum the upper integral is the usual sum. The
same local characters work for all tensors. No number-field
comparison hypothesis enters this theorem.
\end{thm}
\begin{proof}
Take occupied blocks $B_n$ along any sequence of lengths tending
to infinity with means $q_n\to q$. Their entries are products
of $n$ entries of $T$ up to constants. Thus $m$ in
Lemma~\ref{li14:witness} grows at most polynomially in $n$,
by counting exponent lists. The minimum valuation among their
nonzero entries is at least $nm_v(q_n)$. This finite linear
program has a continuous piecewise affine value on its polytope
by the lower convex hull description, so $m_v(q_n)\to m_v(q)$.
As a function of $v$ it is measurable for fixed $q$ by taking
the finite minimum over vertices of the feasible polytope, and
it is bounded in absolute value by the largest absolute
valuation of a nonzero entry of $T$, an integrable function.

Let $y_n$ be supplied by the lemma for $B_n$. Divide its
two inequalities by $n$ and take limits as in
Theorem~\ref{li14:curve}. For every $v$ and $s>0$ one obtains
\[
 m_v(q)\le\frac{h_{H_E}(q)-h_{P_{v,s}}(q)}s
               \le \liminf_n\frac{v(y_n)}n .
\]
The right side is a measurable majorant common to all scales.
Each $v(y_n)/n$ is bounded below by the minimum valuation
of a nonzero entry of $T$, since $y_n$ belongs to the span
over $k$ of the entries of $B_n$. The product formula gives
integral zero for every $v(y_n)/n$. Fatou's lemma with the
integrable lower bound gives integral at most zero for the
lower limit. Subtracting $m_v(q)$ from this majorant proves
the result.
\end{proof}

The scalar in Lemma~\ref{li14:witness} uses a single fixed
ordinary character on the constants. A different character
can change the subspace of discarded coefficient functionals.
The proof requires the valuations to be trivial on the constants
and does not produce an analogous scalar for the archimedean
places of a number field.

\section{An adelic half correction for a fixed system of additive widths}\label{pl14:sec}

We distinguish a choice of laws on a fixed set of sites from a
prescribed law on all placements. For the former problem we can
treat every tensor on a triangle, allowing dependent columns,
arbitrary kernels and nontrivial gradings. The arithmetic input
will be a maximal-slope inequality. We will also give a test
on valuations alone in which every flattening can retain full
rank modulo the primes under investigation.

Fix a number field $K$, $k\ge2$ labelled sites, $b_i\ge0$ with
$w=\sum_i b_i>0$ and a scale $\lambda>0$. Put $w_e=\sum_{i\in e}b_i$
for $|e|\ge2$ and put $w_e=0$ on singletons. For three planar
points take $b_i=(d_{ij}+d_{il}-d_{jl})/2$ with $i,j,l$ distinct.
These weights give all the required widths on this placement.
Use the geometric functional
\begin{equation}\label{pl14:H}
 H_b(X)=\max_{\pi\in\mathcal E(X)}\sum_i b_i s(\pi_i).
\end{equation}
Here $\mathcal E(X)$ is the closure of the tuples of marginal
spectra of $X$ under invertible complex local changes. For a
unit vector each spectrum is the probability list of the squared
singular values at that site. We use a fixed embedding of $K$
and $s$ denotes entropy with natural logarithms.

The quantum functional theorem of Christandl, Vrana and Zuiddam
\cite[\S3, in particular Theorems~3.29--3.30]{CVZ} gives that
$\exp(H_b/w)$ is an ordinary spectral point. We use the equality
with Strassen's upper support functional \cite{Str91}, proved by
Sakabe, Do\u{g}an and Walter \cite[Theorem~I.1]{pl14:SDW}.
In detail, $H_b(X)$ equals the minimum over bases of the maximum
of $\sum_i b_i s(t_i)$ over distributions on the support in those
bases, with $t_i$ their one-site marginals. There are finitely
many patterns, and a pattern realized over $\C$ is realized over
$\overline K$ by the Nullstellensatz, imposing the nonvanishing
conditions with inverse variables. Thus $H_b$ is independent of
the embedding. In particular $H_b(D_e(q))=w_e\log q$ by the
uniform marginals and the dimension bound for at least two legs.
At a singleton the tensor is a vector and the value is zero.

We state explicitly the external slope input needed below.
On a Hermitian bundle over a number field the degree is the
negative sum of the normalized logarithmic norms of a nonzero
rational determinant vector. The norms are exterior Euclidean
at infinity and exterior lattice norms elsewhere. Divide degree
by rank to get slope and take the supremum over nonzero subspaces
with induced metrics to get maximal slope $\mu_{\max}$.
We use
\begin{equation}\label{pl14:CY}
 \mu_{\max}\left(\bigotimes_j E_j\right)
       \le\sum_j\mu_{\max}(E_j)
\end{equation}
for Hermitian bundles over $K$ and its finite extensions, with Hilbert tensor
metrics and the usual tensor lattices. This is the maximal-slope
consequence of the tensor semistability statement of Chen and
Yuan \cite{hn11:CY} discussed in Section~\mbox{5.6~\cite{companion5}}.
We retain \eqref{pl14:CY} as a hypothesis. Only products with at
most $k-1$ factors occur. For $k=2$ there is no external slope
hypothesis.

\begin{thm}[A simultaneous choice for fixed widths]\label{pl14:main}
Assume \eqref{pl14:CY}. For each finite place $v$ there is a
probability law on local prices on $K$ with the product, integral
monotonicity and scalar rules of Hypothesis~\ref{hyp:atg}.
The prices have the direct sum rule of width $w_e$ for sums on
$e$ with the other sites trivial, using maximum at width zero.
They satisfy \eqref{eq:localdom} with $H=H_b$ on the support.
The same laws work for every nonzero tensor in every format and
every grading with root-of-unity crossings as in Theorem~\ref{D}.
For all $q\in Q_T$,
\begin{equation}\label{pl14:half}
 0\le \mathfrak D_T(q)
 \le\lambda\left(\Bb_T(q)-\frac{h_{H_b}(q)}{2w}\right).
\end{equation}
The coefficient is optimal.
\end{thm}

Here $\mathfrak D_T$ is computed with $H_b$ and the laws
being constructed. There is no restriction to a network presentation. The price
selection follows the local envelope and separation argument of
OpenAI \cite[\S\S A7--A8]{Adelic}. The extra input into that
selection is a strengthened height estimate. It comes from
projecting away subspaces of small dimension while retaining
an exponentially large flattening, and then applying the slope
bound to its image. This proof does not identify these laws with
a prescribed family in \cite{Sim}. In particular the simultaneous
choice in Theorem~\ref{pl14:main} fixes $K,b,\lambda$. It does
not move the sites or vary the scale in the same probability
space.

\subsection{Small slice spaces and robust rank}
Fix $X\ne0$ with $\pi\in\mathcal E(X)$ and put $h_i=s(\pi_i)$.
In $X^{\boxtimes n}$ denote the local spaces by $V_{i,n}$.
We say that a tensor is covered by spaces $L_i\subset V_{i,n}$
if its image under all the quotient maps together is zero.
This means membership in the sum of the tensor subspaces with
one leg in $L_i$.

\begin{lem}\label{pl14:robust}
Fix $\epsilon>0$. If $\dim L_i\le e^{n(h_i-\epsilon)}$ at
every site, then for all sufficiently large $n$ the quotient of
$\pow Xn$ is nonzero and its rank at site $j$ is at least
$\tfrac12 e^{n(h_j-\epsilon/2)}$ for every $j$.
The assertion is uniform over the subspaces, also after arbitrary
algebraic extensions.
\end{lem}
\begin{proof}
Pass to $\C$. Choose a unit vector $Z$ in the invertible local
orbit up to scalar whose marginal entropies differ from $h_i$ by
less than $\epsilon/8$. This is possible by continuity. Transport
each $L_i$ by the corresponding invertible power map. In a singular
basis at site $i$ project $Z^{\otimes n}$ onto the eigenspaces of
its reduced density matrix with eigenvalue at most
$e^{-n(h_i-\epsilon/2)}$. The squared norm removed tends to zero.
Indeed the nonzero eigenvalues are products of probabilities,
and under their own distribution their negative log divided by
$n$ converges in probability to the entropy by the weak law of
large numbers. Project at all sites. The projections commute and
the sum of the removed squared norms bounds the joint removal.
Each flattening of the resulting vector has operator norm at most
$e^{-n(h_i-\epsilon/2)/2}$ since the other projections contract.

Now project off each transported $L_i$ orthogonally. On the
preceding vector a projection to $L_i$ takes squared norm at
most $\dim L_i$ times the square of that operator bound, hence
at most $e^{-n\epsilon/2}$. Again the total removed is $o(1)$.
Thus the resulting projected vector has norm $1-o(1)$.
It differs by $o(1)$ in norm from the projection of the
original $Z^{\otimes n}$ off the same $L_i$, because the first
truncations removed norm $o(1)$. At the chosen site $j$ project
the truncated output further onto the column space of the
untruncated quotient flattening. This last projection fixes the
untruncated quotient, so still leaves norm $1-o(1)$. Its rank
is the rank in question. Bounding squared norm by rank times
squared operator norm gives the claimed estimate. All errors
were independent of the subspaces.
\end{proof}

We also need a converse implication in one direction. This is
the elementary support-cover step of the weighted slice method,
compare \cite{pl14:SDW}.
\begin{lem}\label{pl14:cover}
Suppose $\sum_i b_i h_i=H_b(X)$. If a nonzero tensor $Z$
on the length-$n$ spaces has
$H_b(Z)<n(H_b(X)-2w\epsilon)$, then it is covered over
$\overline K$ by subspaces of dimensions at most
$e^{n(h_i-\epsilon)}$.
\end{lem}
\begin{proof}
Use a support-minimizing basis for $Z$ and a maximizing
distribution $u$. For each $b_i>0$ every coordinate occurring
at site $i$ has $u_i(a)>0$. Otherwise moving mass $t$ towards
a support point involving a missing coordinate gains order
$-t\log t$, whereas losses at the positive probabilities are
$O(t)$. First variation towards any supported tuple $a$ gives
\[
  \sum_{i:b_i>0} b_i(-\log u_i(a_i))\le H_b(Z).
\]
Thus for some positive-weight site,
$u_i(a_i)> e^{-n(h_i-\epsilon)}$. At each such site take the
span of all letters satisfying this strict inequality. The
dimension bound follows by summing their probabilities. Take
zero spaces at the other sites.
\end{proof}

\subsection{A height estimate with independent local exceptions}
The next estimate is useful on its own. The subspaces to be
discarded may vary from prime to prime, and their bases and
coefficients may have arbitrary heights. Only the dimension
bounds and the norms of the remainders enter.

\begin{prop}[Local covers and height]\label{pl14:height}
Assume \eqref{pl14:CY}, take $\pi\in\mathcal E(X)$ and
$h_i=s(\pi_i)$. Let $B$ be a finite set of finite places
outside which $X$ is integral. Suppose for unbounded lengths
$n$, at each $v\in B$ we have
\[
 \pow Xn=Z_{v,n}+E_{v,n},\qquad
 \log m_v(E_{v,n})\le n a_v+o(n),
\]
where $Z_{v,n}$ is covered by spaces of dimensions at most
$e^{n(h_i-\epsilon)}$ for some fixed $\epsilon>0$. We allow a
finite extension at each length and require the estimates at
all places over $v$, with the indicated $a_v$. Then
\begin{equation}\label{pl14:heightbd}
 h_\infty(X)+\sum_{v\in B}n_v a_v
                 \ge \tfrac12\max_i h_i .
\end{equation}
The errors are understood to be uniform over the extensions
at each length.
\end{prop}
\begin{proof}
Use a common number field of definition at each length. Above
$v\in B$, split the standard lattice of each leg in a unimodular
basis adapted to its covering space. Such a basis exists since
the intersection is saturated over a discrete valuation ring.
Multiply the norm on the covering space by $|\varpi|^l$, with
$\varpi$ a uniformizer and $l$ chosen so that
\[
 Cn\le -l\log|\varpi|\le Cn+\log p\qquad(v\mid p).
\]
Use the maximum with the unchanged norm on its complement.
Choose $C>0$ larger than
$\max_{v\in B}(\log m_v(X)-a_v)+1$, omitting this condition for
empty $B$. Every coordinate of $Z_{v,n}$ uses a covering
direction. Its original norm is at most the maximum of
$m_v(X)^n$ and $m_v(E_{v,n})$. The new norm of $\pow Xn$
is therefore at most $e^{n a_v+o(n)}$ there. At other finite
places and at infinity keep the standard metrics.

Write $E_i$ for these bundles. A rank-$r$ subspace of $E_i$
has degree at most
\[
 \sum_{v\in B} n_v(Cn+\log p_v)e^{n(h_i-\epsilon)}
\]
where $p_v$ is the prime below $v$. Indeed before the change
the degree is nonpositive by the product formula on a nonzero
Pl\"ucker coordinate. In the new exterior norm the change in
each coordinate uses at most $\dim L_i$ scaled basis vectors at a place whose covering space is $L_i$. Normalized weights over the
extension sum to $n_v$. This proves the bound without any
dependence on the height of a covering space.

Remove from $E_i$ a subspace of largest dimension among those
of degree at least their dimension, allowing the zero space.
By the bound just proved its dimension is at most
$e^{n(h_i-\epsilon/2)}$ for large $n$. The quotient $F_i$ has
$\mu_{\max}(F_i)\le1$. Otherwise the preimage of a subspace
of slope greater than one contradicts maximality, by degree
additivity for induced and quotient norms. The additivity
follows in local adapted orthonormal or lattice bases by
multiplying determinant norms. The quotient projections are
contractions. By Lemma~\ref{pl14:robust}, with $\epsilon/2$
in place of $\epsilon$, the image $Y$ of $\pow Xn$ in the
tensor product of the $F_i$ has rank at site $j$ at least
$\tfrac12 e^{n(h_j-\epsilon/4)}$. In applying this statement
we can use any smaller positive $\epsilon$ than the initial
one.

For clarity, view $Y$ as a map from $F_j^\vee$ to
$G=\bigotimes_{i\ne j}F_i$. Write $D$ for the quotient by its
kernel and $I$ for its image with the subspace norm. Both have
rank $r=\rk_j Y$. The slope of $D$ is at least $-1$ by
duality, and the slope of $I$ is at most $k-1$ by
\eqref{pl14:CY}. The determinant of the induced isomorphism is
a nonzero vector of $(\det D)^\vee\otimes\det I$. Its total
log norm is $\deg D-\deg I\ge -kr$. Each finite determinant
norm is at most the $r$th power of the local tensor norm of
$Y$ by the minor bound. At infinity the product of its nonzero
singular values is at most $(\|Y\|_{\rm F}/\sqrt r)^r$.
Taking the normalized sum, dividing by $r$, and bounding
the quotient norms by the input norms gives
\[
 -k+\tfrac12\log r
 \le n h_\infty(X)+\sum_{v\in B} n_v(n a_v+o(n)).
\]
Divide by $n$, take the lower limit and then let the smaller
$\epsilon$ decrease to zero. Choose $j$ of largest entropy.
\end{proof}

\subsection{From the height estimate to one law for all inputs}
We prove a little more flexibility in the parameter. Prescribe
one number $\lambda_v>0$ at each finite place. We shall bound
the sum of the defects divided by their respective $\lambda_v$.
This does not require a simultaneous coupling over different
choices of the whole list.

At one place define, for nonzero $Y$,
\[
 \begin{aligned}
 c(Y)&=H_b(Y)+\lambda_v\log m_v(Y),\\
 r(Y)&=w\log\inf_{Y=\sum_j Y_j}\sum_j e^{c(Y_j)/w},\qquad
 p(Y)=\lim_{n\to\infty}n^{-1}r(\pow Yn).
 \end{aligned}
\]
All decompositions are finite in the same format over $K$.
Zero terms contribute zero to the exponential sum. The
ultrametric inequality bounds $r$ below by $\lambda_v\log m_v$
and the one-term decomposition bounds it above by $c$.
Multiplying decompositions gives subadditivity under products,
so the limit exists by subadditivity on powers. We include the
details converting this envelope into linear prices since here
the set of placements is fixed. The construction is adapted from
\cite[\S A7]{Adelic}, with width $w$ available at a finite place.

\begin{lem}\label{pl14:price}
For every nonzero $Y$ the value $p(Y)$ is attained at $Y$
by a price $P$ on all arrays satisfying product additivity,
scalar scaling, integral monotonicity, $P\le p$, and
\[
 P(U+V)\le w\log(e^{P(U)/w}+e^{P(V)/w}).
\]
Moreover $\pow Yn$ has a decomposition with $e^{o(n)}$ terms,
each of $c$-value at most $n p(Y)+o(n)$.
\end{lem}
\begin{proof}
For the short decompositions take a near minimizer for $r$ on a
fixed power and take further powers. Group words of the same
multiplicities. Each type of size $M$ contributes a sum whose
$c$-value is bounded by the common value on a word plus
$w\log M$. Indeed the geometric price obeys the soft sum bound
by folding the direct sum, and the coefficient norm takes a
maximum bound. The claimed estimate follows by the multinomial
expansion of the initial exponential sum. The number of types
is polynomial at fixed initial power. A remainder of bounded
length uses a single term. Let the initial error per letter tend
to zero along a sequence of powers, choosing the intervening
length thresholds so the logarithmic count and remainder errors
divided by the length tend to zero.

For the price assertion, on any finite list of nonzero arrays
write $p(x)$ for the value on the product with multiplicities $x$.
Exact homogeneity on integer multiples extends this function to
nonnegative rational vectors, and subadditivity makes it convex.
It is Lipschitz, since adding an array $A$ increases the value by
at most $p(A)$ and by at least $\lambda_v\log m_v(A)$.
For the latter bound extract a largest coordinate by integral
maps in every decomposition and use scalar scaling. The same
increment bounds with $r$ in place of $p$ hold for $r$ on integer
vectors. Scalar scaling and integral monotonicity of $r$ follow
by applying the maps to all terms, with reverse scaling for
scalars. Thus the convex function extends continuously to the
real orthant. Moreover $r(x_n)/n\to p(x)$ for integer vectors
$x_n/n\to x$. This follows first on rational rays and then by
Lipschitz approximation.

Write $[A]$ for the coordinate direction of $A$. Expanding the
$nu$ copies of $A+B$ and grouping by the number of choices of $A$
gives
\[
 p(x+u[A+B])\le
 \max_{0\le t\le1}
 \left(p(x+ut[A]+u(1-t)[B])+wu s(t,1-t)\right)
\]
whenever the three arrays on the list are nonzero. Indeed for
rational data clear denominators, use the soft sum inequality
for $r$ obtained by concatenation of decompositions, and bound
the number of words of each type by the exponential of $nu$
times its entropy. After division by $n$ the logarithm of the
number of types gives $o(1)$. A convergent subsequence of
maximizing proportions and the preceding limit for $r$ suffice.
Pass to real data by continuity.

At each interior differentiability point the gradient coordinates
give the asserted sum inequality by taking the right derivative
in $u$ at zero. The error of the linearization is uniform on
the compact set of directions, and maximizing the affine function
plus binary entropy gives the soft sum. Integral monotonicity,
scalar scaling and product identities likewise hold for these
coordinates by substituting factors in the mixed product and
differentiating. Each coordinate lies between its extraction
bound and $p(A)$. Differentiability points are dense by
almost-everywhere differentiability of Lipschitz functions.
Take such points tending to $[Y]$. Homogeneity gives
$\nabla p(x)\cdot x=p(x)$, so the $Y$ coordinate tends to
$p(Y)$. Compactness gives the required values on this list.
Taking all finite constraints by compactness in the product
of the closed coordinate intervals yields a price defined on
every tensor. Put $P(0)=-\infty$.
\end{proof}

Write $p_v$ for these envelopes. For $X$ integral outside
a finite set $B$ of finite places we claim that
\begin{equation}\label{pl14:env}
 \sum_{v\in B} n_v\,\frac{H_b(X)-p_v(X)}{\lambda_v}
      \le h_\infty(X)-\tfrac12\max_i h_i
\end{equation}
where $(h_i)$ comes from a maximizer in \eqref{pl14:H}.
Indeed at each $v$ cut the short decomposition of $\pow Xn$
at geometric value $n(H_b(X)-3w\epsilon)$.
By Lemma~\ref{pl14:cover} all terms below that value together
are covered by spaces of dimensions at most
$e^{n(h_i-\epsilon)+o(n)}$, taking sums of their covering
spaces. Enlarge $K$ at each length to accommodate the bases,
using all places over each $v$. The remaining terms together
have log norm at most
\[
 n\frac{p_v(X)-H_b(X)+3w\epsilon}{\lambda_v}+o(n)
\]
by the ultrametric inequality. Apply Proposition~\ref{pl14:height}
with $\epsilon/2$ for the dimension gap. Let $\epsilon$ decrease
to zero, keeping $B$ fixed. This proves \eqref{pl14:env}.

For simultaneous selection replace $\max_i h_i$ in
\eqref{pl14:env} by $\sum_i b_i h_i/w=H_b(X)/w$.
The right hand side is now additive on products. As in
\cite[\S A8]{Adelic}, take probability measures on the compact
price sets of Lemma~\ref{pl14:price}. Impose the inequalities
for all integral $X$ and finite $B$, with expectations replacing
$p_v$. Every finite family of constraints can use the union of
its sets $B$, since the extra losses for integral tensors are
nonnegative. For nonnegative integer weights form the product
of the listed tensors with those multiplicities. At each place
choose a price attaining the envelope there on the product.
By additivity and \eqref{pl14:env} this realizes a nonnegative
weighted sum of the slacks. Scaling and continuity give the same
supremum bound for every nonnegative real weight vector. The
compact convex set of expectation vectors of slacks therefore
meets the nonnegative orthant by separation. Compactness over
all places gives the required laws at once. The pointwise
bound $P_v\le p_v\le H_b+\lambda_v\log m_v$ gives
\eqref{eq:localdom}. The proof works also with the entropy of one specified
site in place of the weighted average, choosing that same site
for every tensor. Indeed products of maximizing orbit limits
are maximizing orbit limits by additivity, so that their
entropy at that site is the sum of the corresponding entropies.

\subsection{Forcing all the subset diagonal prices}
The price construction has so far given only an upper bound
on sums. For a diagonal on all $k$ sites the upper bound on the
expected loss vanishes. By continuity of coordinate evaluation
and pointwise nonnegativity every price in the support therefore
takes $D_{[k]}(q)$ to $w\log q$. The following argument also
forces all the subset prices. It is a special case of the
hypergraph distillation mechanism of Vrana and Christandl
\cite[Theorem~1]{pl14:VC}. We give the restriction explicitly
to keep track of integrality.

\begin{lem}\label{pl14:subsets}
Every supported price has $P_v(D_e(q))=w_e\log q$ for all
nonempty $e$ and $q\ge1$.
\end{lem}
\begin{proof}
For a singleton the value is zero by extraction and reinsertion.
For every other subset write the value as $a_e\log q$. Indeed
it is nondecreasing in the integer $q$ and additive under
multiplication, so comparison of $q^n$ with neighboring powers
of two gives the assertion. We know $a_e\le w_e$. Induct down
from the full set. Fix $|e|=l\ge2$, and let $j$ lie outside $e$.
For integers $M\to\infty$ consider
\[
 D_e\big((2M-1)^{l-1}\big)\bp
             \mathop{\boxtimes}_{i\in e}D_{\{i,j\}}(M).
\]
Site $j$ sees $u\in\{0,\ldots,M-1\}^l$. Site $i\in e$ sees
$u_i$ and a common list of differences $z_a$, $1\le a<l$,
in $[-M+1,M-1]$. Set $z_l=0$. From its data site $i$ forms the
candidate tuple $u^{(i)}_a=u_i-z_i+z_a$ for all $a$.

Take a set $D$ of $M^{1-o(1)}$ integers in $[0,M/2]$ in which
an average of $l$ members equal to another member forces all
equal. Here is the sphere construction of Behrend
\cite{pl14:Behrend} for this fixed number of summands.
Use $m=\lfloor\sqrt{\log M}\rfloor$ digits in base
$lL$, $L=\lfloor(M/2)^{1/m}/l\rfloor$, restricting digits to
$0,\ldots,L-1$. Among the $L^m$ words take a common squared
digit norm of maximum frequency. There are at most $mL^2+1$
values, so the retained size is $M^{1-o(1)}$. No carries occur
in the equation of averages after clearing $l$. Strict convexity
of squared norm forces equality of the words.

Translate $D$ so that the sum of the entries of $u$ lies in
that translate for $M^{l-o(1)}$ tuples $u$. Such a translate
exists by averaging over the $O_l(M)$ possible differences
between an entry sum and a member of $D$. Keep precisely those
tuples at $j$, and keep the same list of candidate tuples at
the other sites, rejecting candidates outside the box. The
average of the $l$ candidate entry sums is the actual entry
sum, since $\sum_a u^{(i)}_a=l(u_i-z_i)+\sum_a z_a$.
Consequently all candidate sums agree. Thus $u_i-z_i$ is
constant in $i$, and the candidates are all the actual tuple.
Conversely each retained tuple has the unique differences
$z_i=u_i-u_l$. We obtain the full diagonal on $e\cup\{j\}$
of size $M^{l-o(1)}$ by coordinate maps with integral entries.

Divide the price inequality by $\log M$ and pass to the limit.
It gives
\[
 l w_{e\cup\{j\}}\le(l-1)a_e+\sum_{i\in e} a_{\{i,j\}}
 \le(l-1)w_e+\sum_{i\in e}w_{\{i,j\}}=l w_{e\cup\{j\}} .
\]
Therefore $a_e=w_e$, proving the induction.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{pl14:main}]
For a direct sum on $e$ take powers and project onto each
multiplicity type. Each type is a product of the summands
with a shared diagonal on $e$ whose size is its multinomial
coefficient, by simultaneous reindexing of the separate blocks.
All maps and their inverses on the used coordinates are integral.
Projecting gives the maximum type price as a lower bound.
The sum inequality of Lemma~\ref{pl14:price} gives that same
bound plus $w$ times the logarithm of the number of types as
an upper bound. Divide by length. Polynomial type count and
the multinomial entropy formula give the soft sum of width $w_e$,
including maximum for zero width.

Exhaust the finite places for integral inputs, using
nonnegative losses. For constant scale this proves
\eqref{eq:globaldom} with $\kappa=1/(2w)$.
Lemma~\ref{l:transfer} now gives \eqref{pl14:half}.
For the prescribed list of scales, apply its Fatou argument
with measure $n_v/\lambda_v$ times the respective probability
law at $v$. This gives the same bound with
$\sum_v n_v\mathbb E_v[(h_{H_b}(q)-h_{P_v}(q))/\lambda_v+c_v(q)]$
on the left and $\Bb_T(q)-h_{H_b}(q)/(2w)$ on the right.
The scalar changes cancel by the product formula as before.
The full neutral diagonal of any size greater than one forces
optimality.
\end{proof}

\subsection{An arithmetic test using only supported coordinates}
Proposition~\ref{pl14:height} can be used before selecting any
prices. This gives a comparison involving finitely many
optimization problems at bad primes. The same entropy constraints
must be met in each problem, while the distribution on the
support and even the local bases can vary with the place.

\begin{cor}[A weighted product of bad primes]\label{pl14:test}
Assume \eqref{pl14:CY}, take $X\ne0$ integral and choose
$\pi\in\mathcal E(X)$ with $h_i=s(\pi_i)$. At each finite
place $v$ in a finite set $B$ use arbitrary bases related to
the given bases by $\mathrm{GL}(\mathcal O_v)$ at each site.
Write $x_{v,a}$ for the resulting coefficients. Define
\[
 \eta_v=\min_{t}
  \sum_{a:x_{v,a}\ne0}t(a)(-\log |x_{v,a}|_v),
 \qquad s(t_i)\ge h_i\quad(1\le i\le k),
\]
where $t$ ranges over probabilities on these nonzero entries.
The problems are feasible and
\[
             \sum_{v\in B} n_v\eta_v
                \le h_\infty(X)-\tfrac12\max_i h_i .
\]
\end{cor}
\begin{proof}
Over the completion we can use the given basis for taking
norms. All spaces occurring in the proof of
Proposition~\ref{pl14:height} that define the modified norms
need only be local. Its subspaces of positive degree are
taken over the global field. In particular the local
decompositions can be made over the completions.

If feasibility fails, compactness gives an $\epsilon>0$ such
that every frequency distribution on the support has at least
one marginal of entropy below $h_i-2\epsilon$. In every power,
cover the words by the corresponding local letter types.
Each such type contributes at most $e^{n(h_i-2\epsilon)}$
basis vectors by the multinomial bound. The number of local
types grows polynomially. Thus the whole tensor would be
covered by spaces of dimensions at most $e^{n(h_i-\epsilon)}$.
This contradicts Lemma~\ref{pl14:robust}. Indeed existence
of such a cover over a completion implies existence over
$\overline K$ by polynomial equations for the spanning vectors
and their tensor coefficients, with those same dimension
bounds.

Now take any $\gamma>0$. By compactness the frequencies with
mean cost at most $\eta_v-\gamma$ have a marginal entropy
below $h_i-2\epsilon$ at some site, with a common $\epsilon>0$
for the finitely many places. Put all such words in $Z_{v,n}$.
The preceding count gives the required covers. The remaining
coordinates have maximum norm at most
$\exp(-n(\eta_v-\gamma))$, unchanged on returning to the
original bases. Apply Proposition~\ref{pl14:height} and let
$\gamma$ decrease to zero.
\end{proof}

As a small example take the integral trilinear tensor
\[
 X=e_{100}+e_{010}+e_{001}+M e_{111},
       \qquad 0\ne M\in\Z ,
\]
where $e_{abc}=e_a\otimes e_b\otimes e_c$. Scaling $e_1$ at
each site by a complex square root of $1/M$ makes all four
coefficients equal. Every marginal is then uniform, since the
two rows are orthogonal and have equal length. Thus one can
take $h_i=\log2$. The marginal constraints force each of the
four masses to be $1/4$. Indeed if the last mass is $z$, each
other mass is $1/2-z$, and summing gives $z=1/4$.
The bound reads
\[
 \frac14\sum_{p\mid M}\operatorname{ord}_p(M)\log p
       \le\tfrac12\log(3+M^2)-\tfrac12\log2.
\]
All flattenings retain a unit minor of order two at every prime.
Their local elementary divisors detect none of the terms on
the left. This particular numerical inequality also follows
by elementary means. The point of the example is the positive
simultaneous marginal cost despite zero losses in all cuts.
The general test uses neither a chosen spectral law nor a
lower bound on the degree of a defining equation for the
exceptional locus.

\subsection{One probability space for all scales at fixed sites}
\label{pl14:paths}
Changing the scale changes the envelope used to select the local
prices. We show how to couple these selections. This gives a first-order
estimate and permits a scale to be chosen after observing prices at
smaller scales. The coupling uses conditional expectation. It does
not assert the samplewise convexity available under the simultaneous
hypotheses of \cite[Theorem~1.3 and Corollary~2.2]{Sim}.

Fix the data of Theorem~\ref{pl14:main} except for the scale.
On a common probability space at each $v$ write $P_{v,t}$ for
the price at scale $t>0$. Define
\[
 Z_{v,t}(T,q)=
 \frac{h_{H_b}(q)-h_{P_{v,t}}(q)}t+c_v(q).
\]
The past up to $t$ consists of the prices of all arrays at that
place and all scales at most $t$. A stopping time taking values
in a finite ordered list of scales allows a decision to stop at
each listed scale on the basis of this past.

\begin{thm}[A first-order estimate with adaptive scales]\label{pl14:path}
Under the assumptions of Theorem~\ref{pl14:main} the laws can be
coupled for all $t>0$ so that each $Z_{v,t}(T,q)$ is a
nonnegative supermartingale in increasing $t$. It has an
$L^1$ limit $Z_{v,0}$ as $t\downarrow0$, also attained almost
surely along $t=1/j$. For a separate finite-valued stopping
time $\tau_v$ at each place,
\begin{equation}\label{pl14:first}
 \sum_v n_v\mathbb E_v Z_{v,\tau_v}
 \le\sum_v n_v\sup_{t>0}\mathbb E_v Z_{v,t}
 =\sum_v n_v\mathbb E_v Z_{v,0}
 \le\Bb_T(q)-\frac{h_{H_b}(q)}{2w}.
\end{equation}
All sums here are over finite places. In particular for any
countable sets $J_v\subset(0,\infty)$ and $u>0$,
\[
 u\sum_v n_v\Pr_v\{\sup_{t\in J_v}Z_{v,t}>u\}
 \le\Bb_T(q)-\frac{h_{H_b}(q)}{2w}.
\]
\end{thm}
\begin{proof}
First fix one place and suppress $v$. Write $H=H_b$.
For $0<t<s$, any price at $t$ from the compact set of
Lemma~\ref{pl14:price} satisfies
\begin{equation}\label{pl14:slope}
 P_t(X)\le (1-t/s)H(X)+(t/s)p_s(X)
\end{equation}
for all nonzero arrays, where $p_s$ is the envelope at $s$.
Indeed use the short decomposition of $\pow Xn$ at scale $s$.
Each nonzero summand $Y$ has
$H(Y)+s\log m_v(Y)\le n p_s(X)+o(n)$. For terms with
$H(Y)\le nH(X)$ interpolation gives the asserted bound on
$P_t(Y)$ multiplied by $n$, up to $o(n)$. Combine all remaining
terms into a single $U$. By the ultrametric inequality
$s\log m_v(U)\le n(p_s(X)-H(X))+o(n)$. On the other hand
$U$ is $\pow Xn$ minus the low terms, so
$H(U)\le nH(X)+o(n)$ by the geometric soft sum bound and the
subexponential number of terms. Thus $U$ satisfies the same
interpolated estimate, with zero terms omitted. The soft sum at
$t$ and division by $n$ prove \eqref{pl14:slope}.

Given $P_t$, there is consequently a probability measure on
prices at $s$ such that for all $X$
\[
 \mathbb E P_s(X)\ge (s/t)P_t(X)-(s/t-1)H(X).
\]
Indeed the right side is additive on products and bounded by
$p_s$. Apply the same integer-product and compact separation
argument as in the proof of Theorem~\ref{pl14:main} at this
one place. If $P_t$ has the correct subset diagonals, the new
law is supported on prices with those diagonals since the
upper bound there is $H$. We henceforth use these smaller
compact price sets.

We detail the coupling to avoid a measurability assumption on
the choice of conditional laws. Take the compact product of
the price sets over scales at each place and use Radon
probability measures on it. For integral $X$ put
$L_t(X)=(H(X)-P_t(X))/t$. Require
\[
 \mathbb E[(L_s(X)-L_t(X))f]\le0\qquad(0<t<s)
\]
for nonnegative continuous functions $f$ of finitely many
coordinates of the past. Also require the ordinary global
bounds of Theorem~\ref{pl14:main} divided by the scale on
every finite set of places at each scale. These are closed
conditions for the product of the weak topologies of the
measures. For finitely many conditions start at their smallest
scale with the laws of Theorem~\ref{pl14:main}. Use only the
finitely many arrays and places appearing in the tests.
At each relevant place the initial distribution can be
replaced by a finite one preserving those arrays' expected
prices, since their joint range is compact in finite dimension
and its convex hull is compact. At each subsequent listed
scale and each atom of the past apply the preceding conditional
construction, again preserving the finitely many expected
prices with finite support. The resulting tree satisfies all
the tests by iterated expectations, including the global bounds
since each expected loss decreases. Fill unused coordinates
arbitrarily. Compactness gives all conditions at once.
Continuous cylinder tests imply the conditional inequalities
for the sigma algebra generated by the past, by approximation
on finite coordinate products followed by the monotone class
argument. Global scalar multiplication extends these conditional
inequalities to nonintegral arrays since it translates $L_t$
by a constant independent of $t$.

For completeness, pass to the profiles. Fix $t<s$ and an
occupied ordinary block $B$ of length $n$. Conditional on the
past $\mathcal F_t$ the inequality already proved gives
\[
 \mathbb E[P_s(B)/n\mid\mathcal F_t]
 \ge (s/t)P_t(B)/n-(s/t-1)H(B)/n.
\]
It holds simultaneously for the countably many blocks.
For a given sample choose blocks tending to $q$ with lengths
tending to infinity and $P_t(B)/n$ approaching $h_{P_t}(q)$.
Their geometric limsup is at most $h_H(q)$. To justify
comparison on the left, bound each $P_s(B)/n$ by the
supremum over the fixed neighborhood of $q$ in the profile
formula as soon as its degree belongs to that neighborhood.
The conditional expectations of these suprema decrease to
$\mathbb E[h_{P_s}(q)\mid\mathcal F_t]$ as the neighborhoods
shrink. Indeed all normalized block prices are bounded
uniformly for fixed $T,v,s$ by the extraction bound on a
nonzero coefficient and the format and norm bounds. This proves
the conditional inequality for $Z$, whose nonnegativity and
global expected bound follow as in Lemma~\ref{l:transfer}.

Here are details at zero. Write $Z_t=Z_{v,t}(T,q)$ and
$M=\sup_t\mathbb E Z_t<\infty$ at this place. For fixed
$a>0$ and $t<a$,
\[
 Z_t\ge\mathbb E[Z_a\mid\mathcal F_t],\qquad
 \|Z_t-\mathbb E[Z_a\mid\mathcal F_t]\|_1
 \le M-\mathbb E Z_a .
\]
The conditional expectations converge in $L^1$ as $t\downarrow0$.
For bounded $Z_a$ this follows by the Pythagorean identity for
nested orthogonal projections in $L^2$, and truncation gives
the general case. Taking $a$ small proves the Cauchy criterion
for $Z_t$ in $L^1$. Along $1/j$ the almost sure convergence
also follows from Doob's upcrossing argument on the finite
sequences $1/N,\ldots,1/2,1$ in increasing order. Fix rational
$0<a<b$ and sum the increments from each visit at or below $a$
until reaching at least $b$, starting afresh after each such
crossing. Each increment is selected using only its past, so the
sum has nonpositive expectation. Each completed crossing contributes
at least $b-a$ and the final incomplete one at least $-a$ by
nonnegativity. Thus the expected number is at most $a/(b-a)$
independently of $N$. The count increases weakly on extending the
list backwards, since the greedy rule counts the maximum possible
number of disjoint upcrossings. Thus a divergent oscillation
has probability zero, and the $L^1$ limit identifies the limit.
Monotone convergence of the expectations along this sequence
in the sum over places gives the last bound of
\eqref{pl14:first}. For a finite stopping rule, sum the
successive conditional inequalities weighted by the indicators
of continuing past each time. The resulting expectation is at
most that at the first time. Stopping at the first exceedance
of $u$, or at the last time if none occurs, gives the final
inequality first on finite lists and then by exhaustion.
\end{proof}

The supremum in \eqref{pl14:first} is outside expectation.
An observer allowed to inspect future prices before choosing
a scale need not obey a stopping rule. The argument gives no
bound with the same constant on the expectation of the
pointwise supremum.

\begin{cor}[A deterministic derivation at the geometric price]
\label{pl14:der}
Under the same assumptions, put $f(X)=e^{H_b(X)/w}$ for ordinary
nonzero arrays and
\[
 d_v(X)=\lim_{t\downarrow0}\mathbb E_v
       [(H_b(X)-P_{v,t}(X))/t],\qquad
 \delta_v(X)=f(X)d_v(X).
\]
Extend $\delta_v$ by zero at zero. For full direct sums and products
one has
\[
 \delta_v(X\oplus Y)=\delta_v(X)+\delta_v(Y),\qquad
 \delta_v(X\bp Y)=f(X)\delta_v(Y)+f(Y)\delta_v(X).
\]
Also $d_v(aX)=d_v(X)-\log|a|_v$ for $a\in K^\times$.
For an integral restriction from $X$ to $Y$ at $v$ with
$H_b(X)=H_b(Y)$ one has $d_v(X)\le d_v(Y)$.
For globally integral $X$,
$\sum_v n_v d_v(X)\le h_\infty(X)-H_b(X)/(2w)$.
\end{cor}
\begin{proof}
Use the neutral grading in Theorem~\ref{pl14:path}. Removing
the fixed content term gives $L^1$ convergence for the ordinary
losses $L_t(X)$, with almost sure convergence along $1/j$.
Products, scalars, integral restrictions at equality and the
global bound follow directly. For direct sums subtract the
soft sums of the two price vectors, geometric and local, and
divide by $t$. Almost surely along $1/j$ the quotient tends
to the weighted average of the two limiting losses with weights
$f(X),f(Y)$ by differentiation. Its absolute value is at most
$|L_t(X)|+|L_t(Y)|$ since the gradient entries of the soft
sum are nonnegative and sum to one. These bounds are uniformly
integrable by $L^1$ convergence, so expectations converge as
well. Multiplication by $f(X)+f(Y)$ proves the assertion.
\end{proof}

\subsection{A comparison independent of the slope conjecture}
The correction and the existence of first-order prices can be
separated. This matters if the maximal-slope estimate is being
assumed only provisionally. Gaudron and R\'emond's absolute
minimum inequality suffices for all the existence assertions.

\begin{thm}[Uncorrected comparison with a prescribed geometric price]
\label{sc14:free}
For every fixed system of additive widths of
Section~\ref{pl14:sec}, the conclusions of
Proposition~\ref{pl14:height}, Theorems~\ref{pl14:main}
and~\ref{pl14:path} and Corollaries~\ref{pl14:test}
and~\ref{pl14:der} hold without \eqref{pl14:CY} if the
half corrections are all set to zero. In particular the
geometric price is still $H_b$, and the laws are common to
all tensors on the fixed sites.
\end{thm}
\begin{proof}
For a Hermitian adelic bundle $F$ let $\Lambda(F)$ denote
the infimum of the multiplicative heights of its nonzero
vectors over finite extensions. By Gaudron and R\'emond
\cite[Theorems~1.1 and~1.3]{sc14:GR},
\[
 \Lambda(F)\ge e^{-\mu_{\max}(F)},\qquad
 \Lambda(E\otimes F)\ge\Lambda(E)e^{-\mu_{\max}(F)} .
\]
These estimates use the normalized weights, Euclidean norms
at infinity and lattice norms at the finite places used here.
Iterating gives a lower bound $e^{-k}$ for the height of every
nonzero vector of the tensor product of the quotients $F_i$
constructed in Proposition~\ref{pl14:height}. The bound is
uniform in the field used to define the covers. Apply this
to the nonzero projected vector $Y$ there. Its logarithmic
height is at most $nh_\infty(X)+\sum_{v\in B}n_v(na_v+o(n))$.
Division by $n$ proves \eqref{pl14:heightbd} with right
side zero.

In \eqref{pl14:env} drop the correction as well. The resulting
right side is additive and the selection argument is unchanged.
For the full diagonal the archimedean norm alone no longer
forces equality. We supply the missing normalization directly.
At each place use, in addition to the integral tensor constraints,
the inequalities $\mathbb E P_v(D_{[k]}(q))\ge w\log q$ for all
$q$. We justify the joint selection in the next paragraph.
Once these hold, the subset argument of Lemma~\ref{pl14:subsets}
and all the subsequent arguments work without any change
other than dropping the corrections.

We claim the following strengthened version of
\eqref{pl14:env}, with $D(Q)=D_{[k]}(Q)$, $Q\ge1$, and $X$
integral outside $B$:
\begin{equation}\label{sc14:pad}
 \sum_{v\in B} n_v
 \frac{H_b(X)+w\log Q-p_v(X\bp D(Q))}{\lambda_v}
              \le h_\infty(X).
\end{equation}
The absence of $\frac12\log Q$ on the right is essential.
Use the argument for \eqref{pl14:env} on $X\bp D(Q)$ with
a maximizing tuple for $X$ tensored by the uniform spectra on
$Q$ labels. Its entropies are $h_i+\log Q$ and it is maximizing
by product additivity. At power $n$ write $L=Q^n$.
In the proof of Proposition~\ref{pl14:height}, stop just after
modifying the finite norms, before removing positive slopes.
At site $i$ the resulting bundle $E_i$ has the direct sum
coordinates of $L$ copies of the power space of $X$.
Its finite norms are at most the standard ones, its infinite
norms are unchanged and, for some $\delta>0$ independent of $n$,
\[
   0\le\deg E_i\le O(n)L e^{n(h_i-\delta)} .
\]
Here $\delta$ can for instance be half the dimension gap used
in the covering argument. The finite norms of the entire
diagonal tensor obey the remainder bounds in that argument.

Choose nonzero integer weights $a_i$ adding to zero, for example
$1,\ldots,1,1-k$. Filter $E_i$ by the spans of label blocks of
weight $a_i l$ at most a given integer, with $1\le l\le L$.
Let $E_{i,l}$ be the successive subquotient at that weight.
Its archimedean norm is the original one, and its finite
norms are at most the original block norms by using coordinate
lifts. In particular $\deg E_{i,l}\ge0$ and
$\sum_l\deg E_{i,l}=\deg E_i$. The component of the diagonal
tensor in each $\bigotimes_i E_{i,l}$ is $\pow Xn$ and its
finite norm is at most the modified norm of the whole tensor.
To verify this last statement use the tensor filtration by
total weight. At each finite place choose bases for the modified
lattices adapted to the flags, extending bases of the saturated
intersections in increasing order of weight. Their tensor basis
is orthonormal for the maximum norm and adapted to total weight.
The diagonal tensor lies in filtration level zero since every
diagonal label has total weight zero. In this basis passing to
the weight-zero quotient and then to the summand of one label
is contractive. The identification of that summand with the
tensor product of the subquotients is canonical, as a change
of lifts involves only lower total weights. The original
coordinate lifts therefore compute its component as asserted.

By averaging $\sum_i e^{-nh_i}\deg E_{i,l}$ over labels,
there is a common $l$ such that for every site
$\deg E_{i,l}\le O(n)e^{n(h_i-\delta)}$. The same upper
bound holds for every subspace of this piece. Indeed the
quotient has nonnegative degree since its norms are bounded
above by the quotient norms from the standard space, for
which every quotient has nonnegative degree by duality and
the product formula. Remove subspaces of slope at least one
of largest dimension, as before. Lemma~\ref{pl14:robust}
applied to $X$ leaves a nonzero vector in the product of the
quotients. Its logarithmic height is at least $-k$, and at
infinity the contribution is at most $nh_\infty(X)$ because
only one label remains. At each $v\in B$ the contribution
before the weight $n_v$ is at most
\[
 n\frac{p_v(X\bp D(Q))-H_b(X)-w\log Q+3w\epsilon}
        {\lambda_v}+o(n)
\]
as in \eqref{pl14:env}. Outside $B$ it is nonpositive.
Divide by $n$ and let $\epsilon$ decrease to zero. This proves
\eqref{sc14:pad}.

In the finite separation argument, let $X$ be the product with
the required integral multiplicities. At each $v\in B$ take
a price attaining the envelope on $X\bp D(Q)$. Use
$Q=\prod_j q_j^m$ for the finite list of diagonal constraints
in that argument. By \eqref{sc14:pad} the desired weighted
bound for $X$ holds and the sum of the individual diagonal
deficits with weights $mn_v/\lambda_v$ is bounded independently
of $m$, since the other summands are nonnegative. Let $m$
tend to infinity and take a cluster point. It has every
required diagonal equality and retains the weighted bound for
$X$. This works for all integral weights on the other
constraints, hence for real nonnegative weights by continuity
of the support function. Compact separation and then
compactness give the stated laws with all diagonal equalities.
The remaining arguments use the correction only through the
global estimate. This proves the theorem.
\end{proof}

\subsection{A quantitative separation on a single triangle}
For the laws just constructed, write
$\mathcal A^*_T(q)=\sum_v n_v\mathbb E_v Z_{v,0}(T,q)$.
These laws allow control of a deterministic scale at each
place. This is enough for a stronger estimate on the two
gradings of Theorem~\ref{ar14:mask}. The construction and
estimate below require neither the simultaneous comparison of
\cite{Sim} nor \eqref{pl14:CY}. They use the quantum functional,
the support theorem and the absolute minimum bound. They
concern these particular laws.

\begin{thm}[Detection with bounded additive error]\label{sc14:gain}
On the unit equilateral triangle take $b_i=1/2$ at each site
and the data of Theorem~\ref{ar14:mask}, $R=n^6$. Put
\[
 U=R^{1/(20(R+1))},\qquad
 C_n=U\left((1+e/n)^2(1+2e/n)\right)^{1/3}
                        +2e^{1/3}/n^2 .
\]
Then
\begin{align*}
 (1-3\log C_n)\log M &\le\mathcal A^*_{T^+}(0)
                \le\tfrac12\log(U^2 n^2(M^2+3)+2),\\
 \max\{\mathcal A^*_{T^0}(0),\mathcal A^*_{T_{\rm ord}}(0)\}
 &\le\frac{4n^2+1}{n^4+4n^2+1}
             \tfrac12\log(n^2(M^2+3)+1).
\end{align*}
In particular for $M=2^n$ the lower estimate is
$\log M-O(1)$. Under \eqref{pl14:CY} the laws can be chosen
so that $\mathcal A^*_{T^+}(0)=\log M+O(1)$.
For $n=216$, $M=2^{216}$ the lower bound exceeds $142.2$ and
the second upper bound is less than $0.01330$ already without
the slope hypothesis.
\end{thm}
\begin{proof}
The hiding estimate follows from the argument of
\eqref{ar14:hide} at each scale, passing to expectations and
using the $L^1$ limit in Theorem~\ref{sc14:free}. Use the
tilt $\theta(a,b,c)=-b\log(R)/L$ with $L=20n(R+1)$ from
the construction. Its exponential on the core is at most
$U$. The two wires contribute at most one each to the
tilted exponential price, and at most one each to the
corresponding sum of tilted squared norms with tilt
$2\theta$. This proves the first upper bound by the ordinary
budget. Under the slope hypothesis the additional subtraction
is at least $\log n$, by the high diagonal restriction in
Theorem~\ref{ar14:mask}.

For $p\mid M$ put $l=\operatorname{ord}_p M$ and choose
$\lambda=wt/(l\log p)$, with $t>0$. To bound the local price
of the core $X_M$ consider its power of length $a$ and group
terms by the numbers $a x_i$ of positions with a low letter
at site $i$. There are polynomially many groups. Each group
has content divisible by $M^{a(1-\sum_i x_i)}$. At site $i$
its dimension is at most
\[
 \binom{a}{a x_i}(c_i n)^{a x_i}n^{2a(1-x_i)},
 \qquad (c_1,c_2,c_3)=(1,1,2).
\]
Indeed a low letter uses at most $c_i n$ choices and all
other letters at that site use at most $n^2$ choices.
By local domination and the entropy bound by log dimension
in \eqref{pl14:H}, its price divided by $aw$ is at most
\[
  2\log n-t+
   \tfrac13\sum_i\big(s(x_i,1-x_i)+x_i\log(c_i/n)+3t x_i\big).
\]
Maximizing each binary entropy expression independently,
folding and passing to the limit give
\[
 \exp(P_{p,\lambda}(X_M)/w)\le
 n^2e^{-t}\prod_i(1+c_i e^{3t}/n)^{1/3}.
\]
All bounds hold for every price in the support. By
\eqref{ar14:tilt} and the estimate for the two wires, at
$t=1/3$ the exponential local profile at mean zero is at most
$n^2e^{-1/3}C_n$. Its geometric counterpart is at least $n^2$
by the equal-frequency words. The roof vanishes. Thus
$\mathbb E Z_{p,0}\ge\mathbb E Z_{p,\lambda}\ge
l\log p(1-3\log C_n)$, by the expectation inequality of
Theorem~\ref{sc14:free}. Summing gives the result.
As $U=1+O(n^{-6}\log n)$, one has $\log C_n=O(1/n)$.
The stated numerical enclosures follow from the rational
estimates below.

For the numerical bounds take
$L_2=2\sum_{j=0}^{14}3^{-2j-1}/(2j+1)$ and
$H_2=L_2+9/(4\cdot3^{31})$. The series for twice the inverse
hyperbolic tangent at $1/3$ gives $L_2<\log2<H_2$. For
$x=1,1/3$ bound $e^x$ by its Taylor polynomial through degree
sixteen plus $x^{17}/(17!(1-x/18))$, by summing a geometric
majorant. Since $R<2^{47}$, one has
$U\le(1-47H_2/(20(R+1)))^{-1}$. Cubing gives
$((1+e/n)^2(1+2e/n))^{1/3}<1016763/10^6$ at $n=216$.
Use these three upper bounds in $C_n$ to get $\bar C$.
With $z=\bar C-1$ we obtain
\[
 (1-3(z-z^2/2+z^3/3))216L_2>142.226,\]
\[
 \frac{4n^2+1}{n^4+4n^2+1}
 \left((n+8)H_2-\tfrac5{32}-\tfrac12(\tfrac5{32})^2
                       +2^{1-2n}\right)<0.013296 .
\]
The first uses the alternating logarithm bound and the second
uses $n=2^8(1-5/32)$ and $\log(1+x)\le x$ on the small
positive remainder. Both comparisons are rational.
\end{proof}

For the triangle we can locate the integer parameters where the constructed laws agree.

\begin{cor}[Integer contacts for the constructed laws]\label{sc14:contact}
On a fixed triangle, with the constructed geometric price and
laws of Theorem~\ref{sc14:free}, the two bounds
\eqref{li14:bounds} hold without assuming \cite{Sim} or
\eqref{pl14:CY}, interpreting $D_v(t)=Z_{v,0}(T(t),q)-c_v(q)$,
where the roof is for the specialized tensor. Under equality
of the outer constants \eqref{li14:lone} holds as well.
\end{cor}
\begin{proof}
The generic comparison and Taylor estimates of
Theorem~\ref{li14:arith} use only the geometric character,
integrality and pointwise domination at each positive scale.
At a positive contact put $\lambda=s/m$ as there. The
deterministic lower bound $m(\tau_\alpha-2\epsilon)$ for the
uncorrected normalized loss at this scale is also a lower
bound almost surely at every smaller scale $1/j$, by
conditioning the loss at $\lambda$ on the earlier prices
in Theorem~\ref{pl14:path}. The deterministic content term
cancels. Pass to the almost sure limit along this sequence.
For a given $t$ there are only countably many places and
finitely many contacts to compare. Thus the same negative
part estimate holds. For the cutoff at infinity the global
estimate at fixed scale holds by Theorem~\ref{sc14:free}.
Along $1/j$ the truncated quotients in the last Fatou step
of Theorem~\ref{li14:arith} converge almost surely to the
uncorrected loss because the second bound tends to infinity.
They are nonnegative by integrality, so Fatou's lemma replaces
monotone convergence and gives the required upper bound.
The absolute-error conclusion follows by the same identity
for positive and negative parts.
\end{proof}

\subsection{The half correction on tight support without a slope hypothesis}
\label{pl14:tight}
The diagonal argument in Theorem~\ref{sc14:free} can be used on
the tensor of interest itself. The labels at different sites need
not coincide. The relevant condition is Strassen's tightness of
a support \cite{Str91,CVZ}. We retain the given coordinate bases,
since changing them can change both the finite norms and the
archimedean budget.

Call an array tight in its given bases if there are injective
integer weights on the letters of each site whose sum on every
supported entry is zero. We first allow several letters at a
site to have the same weight. Group the local letters into blocks
indexed by their distinct integer weights. Suppose that the sum of
the weights is at most zero on the support of $U$, and denote by
$U_z$ its nonzero blocks of total weight zero, indexed by the
tuple $z$ of weights. These blocks are entire arrays in their
respective coordinate spaces. For a probability distribution $p$
on those tuples, with marginals $p_i$, consider the test
\begin{equation}\label{pl14:face}
 \sum_i b_i s(p_i)+\sum_z p_z H_b(U_z)\ \ge\ H_b(U).
\end{equation}
The test is part of the hypothesis for grouped letters. It
allows a proper face of the support and allows the same local
block in different summands.

\begin{thm}[Comparison on a face and on tight supports]\label{pl14:tightthm}
The laws in Theorem~\ref{sc14:free} can be chosen, simultaneously
for all arrays and all scales, to satisfy the following additional
bounds without \eqref{pl14:CY}.
\begin{enumerate}
\item For integral $U\ne0$ and every choice passing
\eqref{pl14:face}, the ordinary derivations of
Corollary~\ref{pl14:der} satisfy
\begin{equation}\label{pl14:blockcost}
 \sum_v n_v d_v(U)\le\sum_z p_z h_\infty(U_z)
          \le h_\infty(U)-\tfrac12 s(p).
\end{equation}
The places on the left are finite.
\item If $T$ is tight in its given homogeneous bases, then at every
prescribed mean, with the crossings of Theorem~\ref{pl14:main},
the entire assertion of Theorem~\ref{pl14:path} holds with its
half correction. In particular
\[
 \sum_v n_v\mathbb E_v Z_{v,0}(T,q)
 \le \Bb_T(q)-\frac{h_{H_b}(q)}{2w}.
\]
\end{enumerate}
For unrestricted arrays the same laws retain the uncorrected
comparison.
\end{thm}
\begin{proof}
First observe that the trivial grouping with a single zero
weight at every site passes \eqref{pl14:face}, with cost
$h_\infty(U)$. Grouped data passing the test are closed under
products. Encode pairs of weights by a positive integer
multiple of the first plus the second, choosing the multiplier
large enough to make the encoding injective on the finite lists.
The sum is still nonpositive and equality holds exactly when
both original sums vanish. Use the product distribution.
The marginal entropies add, the blocks multiply, and both
$H_b$ and the average archimedean cost add. Full diagonals
pass the test with cost zero, using distinct weights on the
labels as in \eqref{sc14:pad} and the uniform distribution.

We prove the ordinary envelope inequality
\begin{equation}\label{pl14:faceenv}
 \sum_{v\in B} n_v\frac{H_b(U)-p_v(U)}{\lambda_v}
                     \le\sum_z p_z h_\infty(U_z)
\end{equation}
for every finite set $B$ and integral $U$. Here $p_v$ still
denotes the price envelope, whereas $p_z$ is a probability.
Choose maximizing marginal spectra for each $U_z$ and let
$h_{i,z}$ be their entropies. Set
\[
 g_i=\sum_z p_z h_{i,z},\qquad h_i=s(p_i)+g_i .
\]
The proof of Lemma~\ref{pl14:cover} uses only
$\sum_i b_i h_i\ge H_b(U)$, which follows from
\eqref{pl14:face}. Thus the short decompositions and the
modified bundles of \eqref{pl14:env} can be formed with these
$h_i$, without requiring that they themselves be entropies
in the orbit closure of $U$. For fixed $\epsilon>0$ the
resulting degree bounds are
\[
 0\le\deg E_i\le O(n)e^{n(h_i-\delta)}
\]
for some $\delta>0$. The log norm of $\pow Un$ above $v\in B$
is at most
$n(p_v(U)-H_b(U)+3w\epsilon)/\lambda_v+o(n)$,
and at the other finite places it is at most zero.

Encode the $n$ weights at a site by a radix expansion, using
the same base at all sites larger than every local weight
range. This distinguishes the local weight words, also for
negative digits by subtraction of a common minimum at each
site when testing injectivity. In the actual weights keep the
original digits. Total weight is at most zero and is zero
exactly on sequences of the designated blocks. The filtration
argument for \eqref{sc14:pad} gives graded pieces $E_{i,u}$,
one per local weight word $u$, of nonnegative degrees summing
to $\deg E_i$. The image of $\pow Un$ at any sequence of
zero-weight tuples $(z_1,\ldots,z_n)$ is
$U_{z_1}\bp\cdots\bp U_{z_n}$ with all the stated finite upper
bounds on its norms. In particular taking this component is
contractive even though the finite metrics were changed before
the filtration was formed.

Take types $p^{(n)}$ approaching $p$, supported on its positive
entries, and choose a uniformly random word of that type.
Its $i$th local word is uniform on its entire marginal type,
since permutations of the positions act transitively there.
The number of such local words is
$\exp(n s(p_i)+o(n))$ by the multinomial formula. Thus the
expectation of
$\sum_i e^{-ng_i}\deg E_{i,u_i}$ is at most
$e^{-n\delta+o(n)}$. Fix a word attaining at most that bound.
Each chosen graded piece has every subspace degree at most
$e^{n(g_i-\delta/2)}$ for large $n$, by the quotient-degree
argument in \eqref{sc14:pad}. Remove subspaces of largest
dimension with degree at least dimension. The remaining
bundles have maximal slope at most one.

The chosen component is still nonzero after these quotients.
Here is the product version of Lemma~\ref{pl14:robust} needed
for this step. For each of the finitely many $z$ approximate
the chosen spectra by a unit orbit vector for $U_z$ with
entropies within $\delta/16$. Take the tensor product in the
selected order. At site $i$ the negative log of a random
nonzero eigenvalue, sampled with its own probability, is a sum
of independent variables with total variance $O(n)$, since
only a fixed finite list of distributions occurs. Its expected
value divided by $n$ is at least $g_i-\delta/8$ for large $n$.
By Chebyshev's inequality, truncating to eigenvalues at most
$e^{-n(g_i-\delta/4)}$ at all sites removes squared norm $o(1)$.
In this truncated vector the squared mass on any removed
subspace transported by the orbit maps is at most
$e^{n(g_i-\delta/2)}e^{-n(g_i-\delta/4)}$ at site $i$.
Projecting away those subspaces therefore leaves norm
$1-o(1)$, also for the original orbit vector by contraction.
This proves nonvanishing over any of the number fields used.

By the absolute minimum inequality of Gaudron and R\'emond
as used in Theorem~\ref{sc14:free}, the projected vector has
logarithmic height at least $-k$. Its archimedean contribution
is at most $n\sum_z p_z^{(n)}h_\infty(U_z)$. Combining with
the finite upper bounds, dividing by $n$ and then sending
$\epsilon$ to zero proves \eqref{pl14:faceenv}.
The product observation at the start allows every choice
of passing data to be included as a separate constraint in
the compact separation argument. In particular it includes
full diagonal normalization. The conditional construction
of Theorem~\ref{pl14:path} preserves these ordinary upper
bounds in expectation at subsequent scales. Passing to the
first-order limit gives the first inequality in
\eqref{pl14:blockcost}. For the second, at each embedding
apply concavity of the logarithm to
$\|\sigma U_z\|_{\rm F}^2/p_z$ on the positive entries of
$p$. The blocks have disjoint coordinates and the sum of
their squared norms is at most $\|\sigma U\|_{\rm F}^2$.

For a tight support choose a distribution maximizing
$\sum_i b_i s(p_i)$ on that support. By the support upper
bound for $H_b$ this passes \eqref{pl14:face} with scalar
blocks. Since $s(p)\ge s(p_i)$ for each $i$, the saving is
at least $H_b(U)/(2w)$. Every occupied block of a power of
a tight tensor is still tight. Encode the local letters of
the word by the same radix construction, and note that a
degree projection only deletes entries while the crossings
multiply retained entries by units. The ordinary inequalities
with the saving apply to all these blocks at all scales.
Lemma~\ref{l:transfer} and the proof of Theorem~\ref{pl14:path}
now give the asserted profile inequalities. Global scaling
removes any integrality assumption on $T$.
\end{proof}

\subsection{Reading a valuation from the first-order price}
A unique maximum gives more than an upper bound. It determines
the local arithmetic loss even before averaging over the price
law. The following statement concerns ordinary tensors with
the neutral grading.

\begin{cor}[A local formula]\label{pl14:read}
Let $U$ be tight in its given bases with nonzero coefficients
$x_a$ indexed by the support. Suppose the maximizer $p$ of
$\sum_i b_i s(p_i)$ on this support is unique. For the laws
of Theorem~\ref{pl14:tightthm} at every finite place,
almost surely,
\[
 \lim_{j\to\infty} j\big(H_b(U)-P_{v,1/j}(U)\big)
       =d_v(U)=-\sum_a p_a\log |x_a|_v .
\]
The normalized loss $Z_{v,0}$ adds $\log m_v(U)$ to this value.
\end{cor}
\begin{proof}
We recall the entropy equality for tight support, in the setting
of the support and quantum functionals \cite{Str91,CVZ}.
Distinct entries cannot differ at just one site by injectivity
of its weights. Therefore every marginal density matrix of
a diagonal scaling is diagonal in the given basis. To realize
the desired marginal distributions in the limit, mix $p$ with
a small positive proportion of the uniform distribution on
the support. Among all distributions $r$ having the resulting
marginals minimize
$\sum_a r_a\log(r_a/|x_a|^2)$ in the chosen embedding.
There is a strictly positive feasible distribution, so a
minimizer is positive by the one-sided derivative at zero.
The gradient is orthogonal to the kernel of the marginal map.
It follows that $\log(r_a/|x_a|^2)$ is a sum of functions of
the individual letters, since the constant vector also belongs
to the row span. Scaling by the exponentials of half these
functions realizes the prescribed marginals. Passing to the
limit and using the support upper bound proves
$H_b(U)=\sum_i b_i s(p_i)$.

For $t>0$ group $\pow Un$ by joint types $r$ on the support.
Each such term has at most $\exp(n s(r_i))$ local words at
site $i$ and coefficient log norm $n\sum_a r_a\log|x_a|_v$.
Local domination, the entropy bound by log dimension and soft
addition over polynomially many types give
\[
 P_{v,t}(U)\le\max_r\left\{\sum_i b_i s(r_i)
                 +t\sum_a r_a\log |x_a|_v\right\}
\]
after division by $n$ and passage to the limit. The maximizing
distributions tend to $p$ as $t\downarrow0$ by compactness
and uniqueness. Dropping the nonnegative geometric gap thus
bounds the displayed limit of losses below by
$-\sum_a p_a\log |x_a|_v$ almost surely.

Assume first that $U$ is integral. The weighted sum of these
lower bounds is exactly $\sum_a p_a h_\infty(x_a)$ by the
product formula, which is the upper bound
\eqref{pl14:blockcost} for scalar blocks. The limit has
expectation $d_v(U)$ by $L^1$ convergence. All discrepancies
are nonnegative, so equality holds almost surely at each
place. Scalar multiplication gives the general case.
\end{proof}

For instance take an equilateral triangle over $\Q$ and
\[
 U=x e_{100}+y e_{010}+z e_{001},\qquad xyz\ne0.
\]
This is the weighted $W$ tensor. Its support is tight by
assigning weights $-1,2$ to the two local letters at every
site. The strictly concave sum of the three binary entropies
has unique maximum at the uniform distribution by symmetry.
For a prime $\ell$ we obtain
\[
 d_\ell(U)=\tfrac13\operatorname{ord}_\ell(xyz)\log\ell .
\]
If $(x,y,z)$ is a primitive integer triple, this is the
normalized first-order loss as well.

This tensor is outside the injective network class of
Theorem~\ref{F}. All three local ranks equal two. In an
injective network each such rank is the product of incident
edge sizes. Thus the nontrivial edges would have to partition
the three sites into sets of size at least two, leaving only
a shared diagonal of size two. That diagonal has tensor rank
two. Here the first-site slice space consists of matrices
\[
 \begin{pmatrix} b x & a z\\ a y & 0\end{pmatrix}.
\]
There is only one projective rank-one direction since the
determinant is $-a^2 yz$. A two-term rank decomposition would
span this two-dimensional space by two rank-one matrices, a
contradiction. Theorem~\ref{F} has a different strength. It
permits general injective changes of basis with their flag
heights and applies to every admissible price choice. The
present result fixes the coordinate support and constructs
one family of laws.

\section{A direct prime bound and the value of a prescribed degree}\label{sv14:sec}
We revisit the prime product of Section~\ref{ar14:sec}. It is
important to compare the strongest bounds obtainable by the
different methods. The unrestricted-scale price calculation
has a direct competitor over $\Z$. We obtain a bound for every
exponent $b<1$, with no simultaneous comparison assumption, by
combining subrank with a lattice argument. The grading can still
save the part of the height carried by unwanted degrees. We state
separately exactly where the extra factor coming from the half
correction requires a slope hypothesis.

\subsection{A determinant estimate for three Euclidean lattices}
For a Euclidean lattice $E$ put $\deg E=-\log\operatorname{covol} E$
in its real span and use primitive sublattices in the definition
of maximal slope. Give quotients the quotient Euclidean norm and
tensor products the Hilbert tensor norm. The following proof is
the rank correction of Bost and Chen \cite[Proposition~4.2]{BC}
combined with the cube form of Minkowski's first theorem. We
give the details to keep track of the rank which cancels.

\begin{lem}\label{sv14:lattice}
Let $\mu_{\max}(F_i)\le1$ for three such lattices. If
$0\ne Z\in F_1\otimes F_2\otimes F_3$ has first flattening rank
$r$, then
\[
  \log\|Z\|\ge -3.
\]
Under \eqref{pl14:CY} for the last two lattices the lower bound
improves to $-3+\tfrac12\log r$.
\end{lem}
\begin{proof}
View $Z$ as an integral map $F_1^\vee\to F_2\otimes F_3$.
Let $D$ be the quotient of the domain by its kernel, and $I$
the saturated image with induced metric. Then $\deg D\ge-r$
because $D^\vee$ is a sublattice of $F_1$. The determinant has
nonzero integer index in lattice bases, so its logarithmic norm
is at least $\deg D-\deg I$. It is at most
$r\log\|Z\|-\tfrac r2\log r$ by the arithmetic--geometric mean
inequality for the nonzero squared singular values.

Every nonzero integral vector $v$ in $F_2\otimes F_3$ itself
gives a map $F_2^\vee\to F_3$. Applying the same determinant
argument at its rank $s$ bounds $\log\|v\|$ below by
$-2+\tfrac12\log s$, since the saturated image in $F_3$ has
slope at most one. In particular the shortest length of $I$
is at least $e^{-2}$. A cube in orthonormal coordinates of
side greater than $\operatorname{covol}(I)^{1/r}$ has two points
congruent modulo $I$. Indeed integrating the sum of its
translated indicators over a fundamental domain gives volume
larger than that of the domain. Their nonzero difference has
norm at most $\sqrt r$ times the side. Taking the infimum of the
sides gives $\deg I/r\le 2+\tfrac12\log r$. Substitution in
the first determinant estimate proves the claim. The extra
hypothesis bounds $\deg I/r$ by $2$ directly.
\end{proof}

\subsection{Separate cover dimensions at all primes}
Let $T\ne0$ be an integral three-tensor of local dimensions at
most $N$. We may either use its ordinary powers, or specify
integer or abelian degrees in the chosen integral bases with
ordinary crossings. In the latter case take occupied blocks
$B_n=(\pow Tn)_{a_n}$ along an unbounded sequence with means
tending to $q$. In the ungraded case take $B_n=\pow Tn$.
Assume, with $1<D\le N$,
\begin{equation}\label{sv14:Q}
        \liminf_n n^{-1}\log Q_\C(B_n)\ge \log D .
\end{equation}
Write $H_*=\limsup_n n^{-1}\log\|B_n\|_{\rm F}$.
It is $\log\|T\|_{\rm F}$ for ordinary powers and at most
$\log\|T\|_{\rm F}-I(q)/2$ in the graded case by
Lemma~\ref{l:norm}. In particular this last expression equals
$\Bb_T(q)$ if every finite roof is zero. The uncorrected version
here also applies when scalar content is present.

For $0\le x\le1$ define $z_c(x)$, $c=D/N$, to be the largest
$y\in[x,1]$ with
\[
  K(y,x)=y\log(y/x)+(1-y)\log((1-y)/(1-x))\le\log(1/c).
\]
Use continuity at the endpoints in $y$ and infinite cost for
positive mass outside the support. Thus $z_c(0)=0$,
$z_c(1)=1$ and $z_1(x)=x$. The function is nondecreasing and
concave. Indeed the log-sum inequality gives joint convexity
of $K$ by applying it separately to the two mass coordinates.
The upper boundary of the convex sublevel set with $y\ge x$
is concave, and its endpoint at one is the largest possible
value, proving monotonicity.

\begin{thm}[Exceptional slice decompositions over the integers]\label{sv14:main}
For each prime $p$ in any collection choose one $l_p\ge1$.
Suppose $T\bmod p^{l_p}$ admits a sum of $s_p\le N$ slices.
Under \eqref{sv14:Q},
\begin{equation}\label{sv14:bound}
 \sum_p l_p\log p\,
      [1-3z_c(s_p/(3N))]_+
             \le H_* .
\end{equation}
Under \eqref{pl14:CY} over $\Q$ one may subtract
$\tfrac12\log D$ on the right. In particular for $D=N$ the
weight is exactly $1-s_p/N$.
\end{thm}
\begin{proof}
It suffices to consider a nonempty finite selection with positive
weights. At each selected prime write $s_p=\sum_i s_{p,i}$
according to the singled-out site. Pad each site to dimension
$N$. Lift the slices integrally so that
$T=Y_p+p^{l_p}Z_p$ over $\Z$. At site $i$ the singled-out
vectors span a rational space of dimension at most $s_{p,i}$.
Enlarge it to a space of dimension exactly $s_{p,i}$.

For every positive $s_{p,i}$ choose a threshold
$u_{p,i}>z_c(s_{p,i}/N)$ so close that $\sum_i u_{p,i}<1$.
This is possible by concavity and the positive weight.
For zero $s_{p,i}$ set $u_{p,i}=0$ and omit that site from
the covering construction. Consider the sum of the tensor
subspaces with a vector from the chosen space at at least
$\lceil n u_{p,i}\rceil$ positions of site $i$. In a basis
adapted to that space its dimension is
\[
 N^n \Pr\{\operatorname{Bin}(n,s_{p,i}/N)\ge n u_{p,i}\}
 \le N^n\exp(-nK(u_{p,i},s_{p,i}/N)).
\]
The inequality follows by applying Markov's inequality to the
exponential with parameter
$\log(u(1-x)/(x(1-u)))$ for $u=u_{p,i}$ and $x=s_{p,i}/N$.
Apply the total-degree projection at that site. The image
$L_{p,i}$ has no larger dimension. By taking a common $\epsilon>0$
over the finite list we have $\dim L_{p,i}\le D^n e^{-n\epsilon}$.

Expand $(Y_p+p^{l_p}Z_p)^{\boxtimes n}$ before projection,
choosing a particular slice in each occurrence of $Y_p$.
Every term with sufficiently many singled-out factors at any
site is covered by the corresponding $L_{p,i}$ after projection.
All remaining terms have at least $n(1-\sum_i u_{p,i})$
error factors. Consequently, with
$k_p=\lfloor n l_p(1-\sum_i u_{p,i})\rfloor$, the projected
array is a sum of an integral covered tensor and a tensor
divisible by $p^{k_p}$. To see integrality of the former
decomposition, take the saturated integral lattice of each
$L_{p,i}$ and extend a basis to a unimodular basis of the ambient
site. The entries outside the indicated union of coordinate
subspaces vanish rationally and hence integrally.

Enlarge the ordinary lattice at each site to
\[
 E_i=\Z^{N^n}+\sum_p p^{-k_p}
                (L_{p,i}\cap\Z^{N^n})
\]
with the original Euclidean metric, where omitted spaces are
zero. At the prime $p$ this admits the factor $p^{-k_p}$ on
its covering directions and makes no change elsewhere.
The preceding decomposition shows that
$B_n/\prod_p p^{k_p}$ lies in $E_1\otimes E_2\otimes E_3$,
by testing its coordinates in a lattice basis at every prime.
Each sublattice of $E_i$ has degree at most
$\sum_p k_p(\dim L_{p,i})\log p$. Indeed its intersection with
the standard lattice has covolume at least one by an integral
minor, and the index of that intersection is bounded by
$[E_i:\Z^{N^n}]$, at most the product of the indicated prime
powers.

Quotient $E_i$ by a primitive sublattice of greatest possible
rank with degree at least its rank, allowing rank zero. The
quotient $F_i$ has maximal slope at most one, since otherwise
the preimage of a sublattice of larger slope increases that
rank. Degrees add by orthogonal projection of a basis. The
dimensions removed are bounded by $O(n)D^n e^{-n\epsilon}$.
The image of $B_n$ in the triple quotient has first flattening
rank at least $D^{n-o(n)}$. Here is a direct justification.
Take a complex restriction to a diagonal of size $d_n=Q_\C(B_n)$.
On each output of that restriction quotient out the image of
the removed space. The resulting maps factor through the input
quotients. On a diagonal, quotienting its first space by $a$
dimensions leaves a row space of dimension at least $d_n-a$.
In its dual description one can choose a vector with at least
$d_n-a$ nonzero entries by avoiding the finitely many kernels
of coordinates which do not vanish identically. The corresponding
matrix slice has rank at least $d_n-a$, so quotienting the other
two spaces by $b',c'$ leaves a slice of rank at least
$d_n-a-b'-c'$. Applying this argument with the slicing site
chosen as the second site gives the required first-site rank.
All three removed dimensions together are $o(d_n)$ by
\eqref{sv14:Q}.

The quotient maps contract the real norms. Apply
Lemma~\ref{sv14:lattice} to the image of
$B_n/\prod_p p^{k_p}$. After division by $n$ and passage to
the limit this gives
\[
 \sum_p l_p(1-\sum_i u_{p,i})\log p\le H_*
\]
with the indicated improvement under the slope hypothesis.
Let the thresholds decrease to their endpoints and use the
concavity inequality $\sum_i z_c(s_{p,i}/N)\le3z_c(s_p/(3N))$.
For an empty selection the ordinary norm lower bound is zero.
The improved one follows by the same argument without any
covering spaces. This finishes the proof.
\end{proof}

A large bias permits a uniform choice of exponent across the stated parameter range.

\begin{cor}[A uniform exponent for large bias]\label{sv14:bias}
For fixed $0<c\le1$, $0\le b<1$, and integer trilinear forms
of dimensions at most $N$ and complex asymptotic subrank at
least $cN$, one has unconditionally for all sufficiently large $N$
\[
 \prod_{\substack{p\ {\rm prime}\\
 \operatorname{bias}_p(T)\ge p^{-N^b}\ \text{or}\
 \operatorname{GR}_p(T)\le N^b}}p
 \ \le\ \|T\|_{\rm F}^{1+O_{b,c}(1/\log N)} .
\]
The limiting exponent one cannot be decreased uniformly even
for $c=1$.
\end{cor}
\begin{proof}
By the two external slice bounds used in
Corollary~\ref{ar14:bias}, all indicated primes have
$s_p\le38 N^b$. For $x=38N^{b-1}/3<1$,
$K(y,x)\ge y\log(1/x)-\log 2$ by the binary entropy bound.
Thus $z_c(x)\le\log(2/c)/\log(1/x)$. For all sufficiently large
$N$, Theorem~\ref{sv14:main} gives the explicit exponent
\[
 \left(1-\frac{3\log(2/c)}
               {(1-b)\log N-\log(38/3)}\right)^{-1}.
\]
For $c=1$ one can instead take $(1-38N^{b-1})^{-1}$ when
positive. For sharpness take the primitive diagonal of size
$N$ with first entry one and all the others equal to a prime
$p_N>e^N$. Its subrank over $\C$ is $N$. At $p_N$ the reduction
has a single nonzero term and geometric rank one. The logarithm
of its Frobenius norm is $\log p_N+O(\log N)$, giving the
claimed obstruction to any smaller limiting exponent.
\end{proof}

This sharper integer result puts the role of the simultaneous
comparison in perspective. The direct lattice argument controls
low slice rank by dimension and uses a high-subrank hypothesis.
Section~\ref{ar14:sec} instead controls the actual first-order
prices and permits arbitrary certified approximants at each
place. The difference in Theorem~\ref{ar14:mask} concerns those
prices. It is not a consequence of knowing the product of primes
of low slice rank.

\subsection{An ideal estimate from entropies of the prescribed block}
We can relax the input on the complex subrank and work over a
number field. The input is the entropy of each site in
the blocks that we actually keep. The point of using the joint
entropy region is that one needs all the sites at once. High
ranks of separate flattenings do not supply the probability
distributions in the next statement.

Let $T$ be an integral tensor on $k\ge2$ sites over $K$ with
local dimensions at most $N$, ordinary crossings and graded
blocks $B_m$ along a sequence as in \eqref{sv14:Q}, now with
no subrank assumption. Write $d=[K:\Q]$. At each finite place
$v$ in a set $B$ assume $c_v(q)=0$ and choose a decomposition
of $T$ modulo $\mathfrak p_v^{l_v}$ into slices. At site $i$
there are $s_{v,i}$ slices with this distinguished site.
They use a vector on that site and an arbitrary tensor on the
complement. Combine terms in a basis at a site if necessary
so $0\le s_{v,i}\le N$.

\begin{thm}[Exceptional ideals from joint marginals]\label{nf14:main}
For each $m$ take $\pi^{(m)}\in\mathcal E(B_m)$. Suppose
\[
 \liminf_m s(\pi^{(m)}_i)/m\ge\log D_i,\qquad 1\le D_i\le N.
\]
Then without the simultaneous comparison or the slope hypothesis
one has
\[
 \frac1d\sum_{v\in B} l_v\log\operatorname N\mathfrak p_v
       \left[1-\sum_i z_{D_i/N}(s_{v,i}/N)\right]_+
          \le\Bb_T(q).
\]
Under \eqref{pl14:CY} the right side can be reduced by
$\frac12\max_i\log D_i$. In particular, for equal weights
$b_i=1/k$, if $h_{H_b}(q)\ge\log(cN)$ for $0<c\le1$ with
$c^kN\ge1$, one may take $D_i=c^kN$ at every site.
\end{thm}
\begin{proof}
Fix a finite list of positive-weight places. At each site with
$s_{v,i}>0$ choose $u_{v,i}>z_{D_i/N}(s_{v,i}/N)$ so close
that $\sum_i u_{v,i}<1$, and otherwise set $u_{v,i}=0$.
Lift the slices in the local lattices and repeat the binomial
count of Theorem~\ref{sv14:main} on $mn$ letters, projecting
separately to the chosen block in each group of $m$ letters.
The resulting tensor is $B_m^{\boxtimes n}$. The projections
are products of local coordinate projections, so the covering
spaces have dimensions at most
$\exp(mn(\log D_i-\epsilon))$ for some common $\epsilon>0$
independent of $m,n$. Zero sites use zero spaces. The remainder
has coefficients divisible by
$\mathfrak p_v^{\lfloor mn l_v(1-\sum_i u_{v,i})\rfloor}$.
This follows by counting terms in which the singled-out
letters never meet any of the thresholds, exactly as in the
proof over $\Z$.

Fix $m$ sufficiently large. The preceding dimensions are at
most $\exp(n(s(\pi_i^{(m)})-m\epsilon/2))$. Include all other
places where $c_v$ is not identically zero, a fixed finite
set. At these places take the entire tensor as remainder and
the zero cover, so the log norm bound is $n\log m_v(B_m)$.
Proposition~\ref{pl14:height} with zero correction, as in
Theorem~\ref{sc14:free}, now applies with the limit in $n$
taken first. The total loss at the selected places times $m$
is bounded by
\[
 h_\infty(B_m)+
    \sum_{v\ {\rm outside\ the\ list}}n_v\log m_v(B_m).
\]
Here the total loss means the left side of the theorem on
the finite list with $u_{v,i}$ in place of the $z$ values.
Under \eqref{pl14:CY} subtract $\frac12\max_i s(\pi_i^{(m)})$.
Divide by $m$. The archimedean block estimate of
Lemma~\ref{l:norm} gives the archimedean terms of
\eqref{eq:budget} in the upper limit. At each remaining finite
place the log norm divided by $m$ is bounded above by the roof
at the current mean, tending to $c_v(q)$. The selected roofs
vanish by assumption. Let the thresholds decrease and take
the supremum over finite lists. With no positive weights the
same height estimate with zero covers suffices.
For the last assertion take maximizing tuples on the blocks.
The convergence of normalized prices in Theorem~\mbox{D~\cite{companion1}}
and the upper bound $m\log N$ at each of the other $k-1$
sites give the lower bound $\log N+k\log c$ at each site.
\end{proof}

For three sites and a common subrank lower bound $cN$, the
direct estimate using subrank retains $c$ in place of $c^3$.
The entropy version also applies when only the joint
marginals have been certified. At full entropy $D_i=N$
the weight is exactly $[1-\sum_i s_{v,i}/N]_+$.
In this case \eqref{pl14:CY} would replace the exponential
of the budget by that quantity divided by $\sqrt N$.

\section{Every prescribed law on a line with a distinguished record}
\label{line15:sec}

The price selection in Section~\ref{pl14:sec} can be avoided for
a different class of tensors. On a line, a site that records the
whole assignment may have observers on both sides. Their records
can be arbitrary functions. In particular two records need not
be independent, nested, or related by a group law. The formulas
below hold for every prescribed family satisfying the stated
wire rules. They give both the sharp half and a stronger entropy
correction, without a slope assumption. We then treat injective
local changes of basis and compute the losses for a weighted
assignment problem over a number field.

Fix a nontrivial finite subset of a line in the plane, with a
distinguished site at $0$. List the sites on each of the two
open rays in order of decreasing distance
$d_{\epsilon,1}>\cdots>d_{\epsilon,k_\epsilon}>0$, where
$\epsilon$ denotes the sign of the ray. Put
$d_{\epsilon,k_\epsilon+1}=0$. An empty ray contributes zero.
Write $w$ for the length of the convex hull. We use the product,
direct sum, integral restriction and scalar rules of
Section~\ref{s:prof} at every finite list of positions on this
line. We require translation invariance and the distance rule on
wires at all scales, as in \cite[Definitions~1.1--1.2 and
Lemma~2.1]{Sim}. The geometric price allows all linear maps.
These are separate hypotheses on each price. Their joint use
does not require a global height bound.

Let $E$ be a finite set, let $f_i:E\to X_i$ be one function
per observer, and take $c_e\in K^\times$. Consider
\begin{equation}\label{line15:U}
 U=\sum_{e\in E} c_e\,e_e\otimes\bigotimes_{i\ne0} e_{f_i(e)} .
\end{equation}
Here the first leg is at the distinguished site. Its letters
are distinct even if all the observers give the same readings.
Choose homogeneous letters making each summand balanced and
write $\bar a(e)$ for the corresponding real degree tuple.
For a probability $p$ on $E$ let $F_{\epsilon,j}$ be the tuple
of the first $j$ observations on that ray, with the empty tuple
constant. Entropies use the distribution induced by $p$. Put
\[
 \begin{aligned}
 \mathcal F(p)
  &=\sum_{\epsilon,j}
     (d_{\epsilon,j}-d_{\epsilon,j+1})s_p(F_{\epsilon,j})\\
  &=\sum_{\epsilon,j}d_{\epsilon,j}
       s_p(f_{\epsilon,j}\mid F_{\epsilon,j-1}),\\
 \mathcal P(q)&=\{p\ \text{a probability on }E:
                       \sum_e p_e\bar a(e)=q\}.
 \end{aligned}
\]
The second expression uses the chain rule for entropy. The first
one proves $\mathcal F(p)\le w s(p)$. The entropy and type
arguments below use the standard method of types \cite{CT}.
The use of copies translated along the line is related to the
matching construction of \cite[Appendix~A]{Adelic}. We will use
the translations to evaluate a fixed law even for a relation with
missing tuples.

\begin{thm}[Suffix entropies and finite prices]\label{line15:price}
For every $q$ in the degree polytope of \eqref{line15:U}, with
the allowed root-of-unity crossings, one has
\[
 \Hh_U(q)=\max_{p\in\mathcal P(q)}\mathcal F(p),\qquad
 \Pp_{v,\lambda,U}(q)=\max_{p\in\mathcal P(q)}
 \left(\mathcal F(p)+\lambda\sum_e p_e\log|c_e|_v\right).
\]
These values are forced pointwise by the rules above. In
particular they are independent of the sample above a given
place. No choice of a new law is involved.
\end{thm}

\subsection{An exact evaluation for partial bijections}
We first prove the step where a simple wire pays for all the
readings. The two lists of observer alphabets are denoted by
$(A_j)$ on the left and $(B_j)$ on the right. Let
$A=\prod_j A_j$, $B=\prod_j B_j$ and suppose $|A|=|B|$.
Let $\pi:A\to B$ be a bijection, with a subset $A'\subset A$
of retained letters. The tensor has one letter at the distinguished
site for each $a\in A'$. On the left it records the individual
coordinates of $a$, and on the right those of $\pi(a)$, all
coefficients one. Call this tensor $V$.

\begin{lem}[Transmission through a partial bijection]\label{line15:partial}
For integer distances let $D$ be the largest distance and put
\[
 C=\sum_j d_{-,j}\log|A_j|+\sum_j d_{+,j}\log|B_j|,
 \qquad \delta=1-|A'|/|A|.
\]
For any positive integer $m$ with $(m+2D)\delta<1$, every
one of the prices $\Pi$ under consideration satisfies
\[
 \Pi(V)\ \ge\
 \frac{m+1}{m+2D}\left(C+\log(1-(m+2D)\delta)\right)
       -\frac{24D^2\log|A|}{m+2D}.
\]
For rational distances with denominator $b$, apply the bound
with the integer distances $b d_{\epsilon,j}$ and divide its
right side by $b$.
\end{lem}
\begin{proof}
Initially keep the entire bijection. Put copies with distinguished
sites at $1-D,\ldots,m+D$, using inter-copy products without
crossing factors. At an interior integer $u$ from $1$ through
$m$, the readings from the right arms of earlier copies form a
tuple in $B$. Indeed the coordinates for $B_j$ come from the
copy at $u-d_{+,j}$. The readings from the left arms of later
copies form a tuple in $A$ by the analogous rule. Choose a
bijection from $B$ to $A$ and impose this equality by a
zero-one contraction. Sum the distinguished letter at this site
with coefficient one. This enforces the original relation $\pi$
between the two complete lists of that copy. These maps are
integral at every place.

View a right reading of copy $t$ as a variable travelling from
$t$ to $t+d_{+,j}$. View a left reading of copy $t$ as travelling
from $t-d_{-,j}$ to $t$. The state across a cut between
consecutive integers consists of all the travelling variables
crossing it. For the cuts just after $0,1,\ldots,m$, each of the
letters $A_j,B_j$ occurs as a variable exactly its distance
many times. The state set has size $\exp C$. Passing an interior
site permutes the states bijectively. The arriving $A$ tuple
is replaced by its $\pi$ image, the arriving $B$ tuple is
replaced using the chosen bijection, and the remaining variables
continue unchanged. Consequently a uniformly random state at
the first cut is uniform at every subsequent cut. In particular
each interior copy uses a uniformly distributed complete $A$
tuple.

At the first cut a boundary copy rooted at $t\le0$ has a
specified subtuple of its $B$ readings. Complete it to a full
$B$ tuple by uniform independent choices of the missing
coordinates and use $\pi^{-1}$ to specify its $A$ tuple.
Similarly at the last cut complete each remaining subtuple of
$A$ from a copy rooted at $t>m$, and use $\pi$. These are
uniform complete letters for each boundary copy since the
corresponding state is uniform. All boundary variables lying
entirely outside the interval are then specified. No independence
between copies is needed. The union bound shows that at least
$(1-(m+2D)\delta)\exp C$ initial states have a completion with
every copy retained. Fix one such completion for each of these
states.

Group all remaining sites on the left at $0$, and all those
on the right at $m+1$. This costs at most
$24D^2\log|A|$ by the wire rule. In fact a copy has total log
dimension at most $3\log|A|$, and only copies within distance
$D$ of an end have exterior data. There are at most $4D$ of
these and no exterior leg travels farther than $2D$. Project
onto the chosen complete exterior words on each side. The left
word determines the entire first state, since the distinguished
letters there specify the data sent to the right and the
observer letters specify the incoming left readings. The right
word determines the entire last state in the same way. The
bijections imply that just the matched pairs survive, each
with coefficient one. In particular summation at the interior
sites has introduced no multiplicity. This gives a wire of the
stated minimum size across distance $m+1$. Apply additivity and
translation invariance to the $m+2D$ input copies and divide.
For rational distances use the same construction with step
$1/b$. Every geometric distance in the wire comparison is then
divided by $b$.
\end{proof}

\subsection{Simultaneous binning on two rays}
The alphabets in the preceding lemma need not be independent
in the original state. Binning first makes the marginal law
on each ray nearly uniform. A large matching then suffices for
the partial bijection. The matching uses the usual integral
matching theorem for a bipartite graph \cite{HallMatching}, for which we include
the short argument.

Fix a type $p$ of length $n$ on $E$ and let $U_{n,p}$ be
the array of all words of that type in \eqref{line15:U},
with coefficients one. We prove
\begin{equation}\label{line15:type}
           \Pi(U_{n,p})/n=\mathcal F(p)+o(1)
\end{equation}
uniformly over these types at the fixed placement. For the
upper bound send on each consecutive segment from the
distinguished site the complete tuple of words still needed
beyond that segment. A tuple of the first $j$ observer words
has type determined by $p$ and at most $\exp(n s_p(F_{\epsilon,j}))$
possibilities. Each intermediate observer retains its own
word and transmits the rest. At the distinguished site
the two outgoing tuples and the original word are related by
a zero-one map. This construction requires only the indicated
wires and gives the stated upper bound without an error.

For the lower bound work first at rational distances. For
each observer $i=(\epsilon,j)$ write
$h_i=s_p(f_{\epsilon,j}\mid F_{\epsilon,j-1})$ and choose
\[
       M_i=\max\{1,\lfloor\exp(nh_i-\sqrt n)\rfloor\}.
\]
On each ray, conditional on any possible tuple of earlier
words in its list, the next word under a uniform type word
is uniform on a set of size at least
$\exp(nh_i-O(\log(n+1)))$. Indeed the next word is chosen
with prescribed letter counts separately on each fiber of
the earlier tuple. The number is a product of multinomial
coefficients, and the coordinate permutations within these
fibers are transitive on the possible next words. The constant
in the error depends only on the fixed alphabets.

Map each observer word independently to a uniform bin among
$M_i$ choices, using the same map for every conditioning tuple.
For $M_i>1$ the expected count in a particular bin of any
one conditional set is at least
$\exp(\sqrt n-O(\log(n+1)))$. For a sum of independent
indicator variables of mean $\mu$ the probability of a relative
error greater than $0<\delta<1$ is at most
$2\exp(-\delta^2\mu/3)$. This follows by bounding the exponential
moment by $\exp(\mu(e^t-1))$, choosing $t=\log(1\pm\delta)$
for the two tails, and using the elementary quadratic bounds
on $(1\pm\delta)\log(1\pm\delta)\mp\delta$.
Use $\delta=\exp(-\sqrt n/4)$. There are at most exponentially
many bins and conditioning tuples, so the union bound gives
simultaneous relative error at most $\delta$ for some maps.
A singleton bin has no error. Conditioning on just the earlier
bins averages these conditional probabilities. Hence the
induced marginal on each whole ray assigns at most
$(1+\delta)^{k_-+k_+}$ times the uniform mass to any tuple.

Let the two bin products have sizes $a,b$. To balance them
adjoin independent wires, one of size $b$ to the left and one
of size $a$ to the right. Use observers at the largest distance
on each side, using the same positive rational distance on
both sides and allowing new sites. The new letters are taken
independently and uniformly. Both product alphabets have size
$ab$. The joint distribution of the enlarged tuples, multiplied
by $ab/(1+\delta)^{k_-+k_+}$, is now a fractional matching on
their bipartite support, since all row and column sums are at
most one. A maximum ordinary matching has at least that size.
Indeed start from its unmatched left vertices and follow
alternating paths along unmatched edges to the right and matched
edges to the left. No unmatched right vertex is reached, since
this would give an augmenting path. The unreached left vertices
and reached right vertices cover every edge and have total
cardinality the matching size. Their capacities bound the
weight of every fractional matching.

At the distinguished site keep one original word and auxiliary
letters for each edge of this matching and discard all other
terms. Thus the local bin maps and a coordinate restriction at
the distinguished site give exactly the partial bijection of
Lemma~\ref{line15:partial}, extending the matching arbitrarily
to a bijection. The missing fraction is at most
$1-(1+\delta)^{-k_--k_+}$. Take $m=n$ in that lemma.
All log dimensions are $O(n)$, so the loss divided by $n$
tends to zero. The two auxiliary wire costs cancel their
contributions to $C$, after rescaling distances. The remaining
quantity divided by $n$ is $\sum_i d_i h_i+o(1)$, uniformly in
the type. This proves \eqref{line15:type} at rational distances.
For real distances approximate by rational positions preserving
the order. The wire movement bound in both directions divided
by $n$ is at most the sum of the displacements times the logs
of the original alphabet sizes. The entropy expression is
likewise uniformly continuous in these distances. Approximation
therefore proves \eqref{line15:type} in general.

\begin{proof}[Proof of Theorem~\ref{line15:price}]
The distinguished site can project to any full type in a
degree block of any power. It can also remove the crossing
factors by diagonal units, since its word determines the entire
word of letters at all other sites. In that type the scalar
is $\prod_e c_e^{n p_e}$. Thus \eqref{line15:type} and
the scalar rule compute the normalized geometric and finite
prices of every type up to uniform $o(1)$. Folding the polynomial
number of types adds $o(1)$ to their maximum after division by
$n$. The profile is obtained by taking means approaching $q$.
Compactness and continuity give the upper bound and rounding any
distribution of mean $q$ to nearby types gives the reverse one.
For precision, finite occupied blocks in the profile supremum
can always be repeated by projection out of a larger power
with the same mean, so arbitrarily large lengths suffice.
\end{proof}

\subsection{The exact first variation and the half correction}
The following result specifies which optimization is common
to all places and where a local optimization is still necessary.
Let $\mathcal M(q)$ be the set of maximizers of $\mathcal F$
on $\mathcal P(q)$, a nonempty compact set, and put
$S_*(q)=\max_{p\in\mathcal M(q)}s(p)$. The normalized loss
includes the content term. The resulting first-order formula also
applies if the geometric optimization has many maximizers.

\begin{cor}\label{line15:half}
For \eqref{line15:U} let
\[
 D_v(q)=\lim_{\lambda\downarrow0}
       \frac{\Hh_U(q)-\Pp_{v,\lambda,U}(q)}{\lambda}+c_v(q).
\]
Then
\[
 D_v(q)=c_v(q)+\min_{p\in\mathcal M(q)}
          \sum_e p_e(-\log |c_e|_v),
\]
and for any choice of positive scales $\lambda_v$,
\begin{align*}
 0&\le\sum_v n_v\left(
    \frac{\Hh_U(q)-\Pp_{v,\lambda_v,U}(q)}{\lambda_v}+c_v(q)\right)\\
 &\le\sum_v n_v D_v(q)
   \le\Bb_U(q)-\tfrac12 S_*(q)
   \le\Bb_U(q)-\Hh_U(q)/(2w).
\end{align*}
All sums are over finite places. The same statements hold if
one takes a supremum in each normalized summand before taking
expectations. The coefficient $1/2$ on $S_*$ is optimal.
\end{cor}
\begin{proof}
At a place write $l(p)=\sum_e p_e\log |c_e|_v$. Then
$c_v(q)=\max_{\mathcal P(q)}l(p)$, by choosing at each degree
an entry of largest norm. The finite profile in
Theorem~\ref{line15:price} is convex in $\lambda$, with
right derivative at zero $\max_{\mathcal M(q)}l(p)$. Indeed
each geometric maximizer gives the lower bound for the
quotient of increments. A maximizer at $\lambda>0$ bounds
the same quotient above by its value of $l$, and every limit
point as $\lambda$ tends to zero maximizes the geometric
objective. This proves both the asserted local formula and
the scale comparison by monotonicity of secant slopes. Away
from the finitely many places of nonunit coefficients these
losses are zero.

For any common $p\in\mathcal M(q)$, a type approaching $p$ at
infinity has multinomially many coefficients of equal modulus.
Lemma~\ref{l:norm}, lower semicontinuity of $I_\sigma$, and
the type count give
\[
 J_{\sigma,U}(q)\ge \tfrac12 s(p)+\sum_e p_e\log|\sigma c_e| .
\]
Use a maximizer of $s(p)$ in $\mathcal M(q)$, bound each finite
minimum by that very $p$, and cancel the weighted logarithms
of the $c_e$ by the product formula. Finally $\mathcal F(p)\le
w s(p)$. A shared diagonal with unit coefficients and neutral
degrees has $s(p)=\log|E|$ at the uniform optimizer, zero loss
and budget $\frac12\log|E|$, proving sharpness.
\end{proof}

\subsection{Changes of basis and independent columns}
The equality of prices on a relation extends to a height
inequality when its columns are changed independently. We include
a case in which even the distinguished record may undergo an
arbitrary injective change. Write $f_0(e)=e$ and
$\mu_i=(f_i)_*p$. For degree-preserving injections $g_i$ at
every site, put $T=(\bigotimes_i g_i)U$. Use $L_g(p)$ of
\eqref{eq:flagheight}, with the present marginal weights
$\mu_i$ and the same convention of decreasing weight within
each degree.

\begin{thm}[A line with arbitrary reading maps]\label{line15:flags}
Suppose that at least one of the following holds.
\begin{enumerate}
\item The distinguished letters remain coordinate vectors,
up to nonzero scalars and reindexing.
\item There are at most two observers and their combined
tuple distinguishes all $e$.
\end{enumerate}
In both cases the observer maps are arbitrary degree-preserving
injections. In the second case the injection at the distinguished
site is arbitrary as well. For $p$ maximizing $s$ on
$\mathcal M(q)$ one has $\Hh_T(q)=\mathcal F(p)$ and
\[
 0\le
 \sum_v n_v\sup_{\lambda>0}
   \left(\frac{\Hh_T(q)-\Pp_{v,\lambda,T}(q)}{\lambda}
                     +c_{v,T}(q)\right)
 \le\Bb_T(q)-\tfrac12 s(p)-L_g(p).
\]
Here one assumes local domination \eqref{eq:localdom}. The upper
bound is pointwise for any selections of the prices at the
places, hence applies to expectations as well.
\end{thm}

\begin{proof}
The injections admit left inverses over the field in every degree,
so the geometric profiles agree. In case (i) absorb the nonzero
scalars into $c_e$. All flags at the distinguished site have
height zero in this case. Its role will be to project to a
full joint type. At the other sites order the columns by
decreasing marginal weight within degree and use triangular
elimination with pivots $r^\nu_{i,x}$ as in the proof of
Theorem~\ref{F}. In a power restrict the distinguished site
to one joint type and the observer rows to the induced
marginal types. Since a triangular change can only decrease
a row index in each degree, the unchanged marginal counts
force the diagonal term at every position.

For case (ii), the geometric objective can be written
\[
                 b_0 s(p)+\sum_{i\ne0}b_i s(\mu_i)
\]
with nonnegative $b_i$. Indeed with observers on opposite
sides the coefficients at the observers are their distances
and $b_0=0$. On one ray the complete tuple has entropy
$s(p)$, so the last prefix term uses that entropy. We claim
there are codes $u_i$ on the letters, injective within degree,
increasing when the weight strictly decreases in a degree,
with $\sum_i u_i(f_i(e))$ constant on $E$. Here the
distinguished letters also have to be ordered.

To justify the claim, first suppose all $b_i$ and all $p_e$
are positive. At a constrained maximum the derivative
annihilates the common kernel of total mass and degree. Thus
for some linear form $\ell=\sum_i\ell_i$ on the degree space
and some constant $C$ one has
\[
     \sum_i b_i\log\mu_i(f_i(e))=C+\ell(\bar a(e)).
\]
Use $u_i(x)=-b_i\log\mu_i(x)+\ell_i(\bar a_i(x))$.
Unused observer letters can be placed last within each degree.
Break ties by perturbing the codes on observers by generic
real values and subtracting the sum of these perturbations on
the distinguished site of each tuple. Distinct $e$ differ on
some observer, so each forbidden equality is a proper affine
hyperplane. A sufficiently small perturbation preserves all
strict comparisons.

For the general situation we specify the order of limits to
retain the intended maximizer $p$. At the \emph{same} mean
add $\eta s(p')+\eta^2\sum_{i\ne0}s((f_i)_*p')$ to the
objective on distributions $p'$, with $\eta>0$. Strict
concavity gives a unique maximizer. As $\eta\downarrow0$,
every limit maximizes the initial objective and then its
joint entropy, by comparison with $p$ and division by $\eta$.
Strict concavity on the convex optimal set identifies the
limit as $p$. At fixed $\eta$, mix the prescribed mean by
a small positive fraction with the mean of the uniform law
on $E$. The new constraint has a strictly positive feasible
point, so the optimizer is positive by the one-sided entropy
derivative. As the fraction goes to zero, comparison with
the corresponding mixture of the previous optimizer proves
convergence to that optimizer. Choose the two parameters
successively so every strict comparison at $p$ holds for the
approximant. The preceding codes now give the claim.

Use these orders at all sites for triangular elimination.
Project all output rows to the marginal types of a prescribed
joint type $p^{(n)}$ approaching $p$. The total code on
the projected rows equals $n$ times the constant above.
Every possible input word has this same total code. A strict
decrease at any position is impossible, so only the diagonal
pivots contribute. The distinguished output now forces the
joint type $p^{(n)}$ itself. This argument does not assume
that the marginal counts at the observers determine the joint
type.

In either case put
\[
 A_\nu(p)=\sum_e p_e\log|c_e|_\nu+
           \sum_{i,x}\mu_i(x)\log|r^\nu_{i,x}|_\nu ,
\]
using the identity pivots at the distinguished site in case
(i). As usual a complex absolute value uses the chosen
embedding. All coordinates of the extracted type have the
same absolute value $\exp(n A_\nu(p^{(n)}))$, with their
phases removable by the distinguished site. Formula
\eqref{line15:type} and integrality of the projections and
finite row operations imply
\[
 \Pp_{v,\lambda,T}(q)\ge \Hh_T(q)+\lambda A_v(p).
\]
At infinity the operations are unitary followed by orthogonal
projections. The same multinomial estimate as in
Corollary~\ref{line15:half} gives
$J_{\sigma,T}(q)\ge s(p)/2+A_\sigma(p)$.
By \eqref{eq:allflags} and the product formula on each
$c_e$, the weighted sum of the $A_\nu$ is exactly $L_g(p)$.
Using \eqref{eq:localdom} on blocks gives nonnegativity as
in Lemma~\ref{l:transfer}. The upper bound by
$c_{v,T}(q)-A_v(p)$ vanishes outside finitely many places.
Summing proves the result.
\end{proof}

In particular, for three sites this includes every tensor for
which, in fixed homogeneous bases at the observers, the nonzero
coefficient vectors at the distinguished site are linearly
independent. To see this, label the nonzero vectors by their
pairs of observer coordinates and map the distinguished basis
onto those vectors. The hypothesis of homogeneous balancing
puts each such vector in a single degree. No assumption on the
pattern of missing pairs is needed.

\subsection{A number field application to assignment ideals}
The local maximization can have different solutions at different
primes. We give an arithmetic case where every first variation is
determined by a single ideal. Let $C=(c_{ij})$ be a square
$m$ by $m$ matrix over $\mathcal O_K$ whose support $E$ contains
a perfect matching. Use neutral degrees in \eqref{line15:U} and
two observers, on opposite sides, recording $i$ and $j$. Put
\[
 \mathfrak a=(c_{ij}: (i,j)\in E),\qquad
 \mathfrak b=\left(\prod_i c_{i,\tau(i)}:\tau\in S_m\right).
\]
Thus $\mathfrak b\mathfrak a^{-m}$ is a nonzero integral ideal.
Write $|I|_v$ for the largest norm of an element of an integral
ideal $I$ at a finite place. Set
\[
 s_* = \max_R -\frac1m\sum_{ij}R_{ij}\log R_{ij}
\]
over doubly stochastic matrices supported on $E$, with zero
summands interpreted by continuity.

\begin{cor}[An ideal for the simultaneous first variations]\label{line15:ideal}
One has $\Hh_U(0)=w\log m$ and
\begin{align*}
 D_v(0)&=-\frac1m\log|\mathfrak b\mathfrak a^{-m}|_v,\\
 \sum_{v\nmid\infty}n_v D_v(0)
 &=\frac1{md}\log N_{K/\mathbb Q}(\mathfrak b\mathfrak a^{-m})
 \le \Bb_U(0)-\tfrac12(\log m+s_*).
\end{align*}
If the bipartite support is $t$-regular, $s_*=\log t$.
\end{cor}
\begin{proof}
The geometric objective is the sum of the two marginal entropies
weighted by the two positive distances. A uniform distribution
on a perfect matching realizes both upper bounds. Thus the
maximizing distributions are precisely $R/m$, and their maximum
entropy is $\log m+s_*$. On $t$-regular support the row entropy
bound $\log t$ is attained by putting $1/t$ on every edge.

We recall the Birkhoff--von Neumann argument. The positive entries
of $R$ meet Hall's condition, since the total mass in any set of
rows is its cardinality and every neighboring column receives at
most one. Choose a perfect matching by \cite[Theorem~1]{HallMatching},
subtract the smallest selected entry times its permutation
matrix, and, if mass remains, renormalize the common row sum
to one. At least one positive entry disappears at each step.
Consequently every such $R$ is a convex combination of supported
permutations. The minimum of the linear cost in
Corollary~\ref{line15:half} is therefore
$-m^{-1}\log|\mathfrak b|_v$. Adding the content
$\log|\mathfrak a|_v$ proves the first formula. The normalized
finite places give the ideal norm in the second, and
Corollary~\ref{line15:half} supplies the bound.
\end{proof}

For example over $\mathbb Q$ take rows $(1,2^r)$ and
$(3^s,2^r3^s)$, with $r,s>0$. The determinant vanishes but the
two nonzero losses are $r\log(2)/2$ and $s\log(3)/2$.
Taking instead rows $(2^r,1)$ and $(5^s,3^u)$ with $u>0$
gives coprime permutation products and zero losses at every
scale by Corollary~\ref{line15:half}. Neither individual
permutation works at all primes. The norm inequality in isolation
also follows by the weighted arithmetic--geometric mean inequality
at infinity and the assignment minimum at each prime. The price
calculation identifies exactly which ideal occurs for every
prescribed law.

\subsection{Intersecting lines with coupled coefficients}
The preceding argument also gives a planar theorem. There may be
arbitrarily many lines and no angle condition. Coefficients can
couple the lines, and one can also allow missing tuples under an
explicit entropy condition.

Fix a distinguished site $0$ and group the other sites according
to the unoriented lines through $0$ on which they lie. Index these
lines by $a$. For each line use a record alphabet $E_a$ and any
observations $f_i$ of that record, as above. Use a subset
$E\subseteq\prod_a E_a$ as the alphabet at $0$. On this subset
use arbitrary coefficients $c_e\ne0$ in \eqref{line15:U}, with
each observer reading only its corresponding component. For
a joint distribution $p$ denote its line marginals by $p_a$.
Write
\[
     B(q)=\max_{p\in\mathcal P(q)}\sum_a\mathcal F_a(p_a),
     \qquad w=W(S).
\]
Here $\mathcal F_a$ uses the two rays of line $a$. Assume the
same price rules on the plane, including the direct sum cost
$W(S)$ per logarithmic unit.

\begin{thm}[A product maximizer on intersecting lines]\label{line15:plane}
Suppose that some maximizer in $B(q)$ has the form
$p=\bigotimes_a p_a$ with support contained in $E$. This holds
at every mean for $E=\prod_a E_a$. Allow arbitrary homogeneous
injections at the observers, leaving the distinguished letters
in coordinate form. Write $T$ for the resulting tensor and
assume \eqref{eq:localdom}. Then $\Hh_T(q)=B(q)$ and
\begin{align*}
 0&\le\sum_{v\nmid\infty}n_v\sup_{\lambda>0}
   \left(\frac{\Hh_T(q)-\Pp_{v,\lambda,T}(q)}{\lambda}
                                  +c_{v,T}(q)\right)\\
 &\le \Bb_T(q)-\tfrac12\sum_a s(p_a)-L_g(p)
 \le \Bb_T(q)-\frac{\Hh_T(q)}{2w}.
\end{align*}
For full product support the first bound holds with the largest
joint entropy among all maximizers in $B(q)$, using the marginals
of that maximizer in $L_g$.
\end{thm}
\begin{proof}
For full support, replacing a law by the product of its line
marginals preserves the objective and the mean. Indeed all
observer degrees are unchanged in expectation, and balance
determines the distinguished degree as the negative sum of
the others. Entropy can only increase, by subadditivity.
This proves both assertions about the choice of product law.

For the geometric upper bound first undo the injections over
the field. Project to individual joint types at the distinguished
site. The consecutive wires on each ray in the upper bound for
\eqref{line15:type} prepare every type at cost at most $n$
times the sum of its line objectives. The distinguished site
imposes the full joint relation, including all coefficients.
Folding types and passing to limits gives $\Hh_T(q)\le B(q)$.

For the reverse inequality choose length $n$ types $p_a^{(n)}$
converging to $p_a$ within their supports. Keep at the distinguished
site all combinations of these line words. These combinations
are allowed since the product of the chosen supports lies in
$E$. They all have the same total degree tuple by balance, and
their mean tends to $q$. Remove the crossing phases at this
site. After removing coefficients over the field the tensor
is exactly the product of the unit type tensors of the lines,
since once the line words are chosen every observer word is
fixed. Formula~\eqref{line15:type} and additivity give the
reverse inequality.

At a finite place perform the observer eliminations and
projections of Theorem~\ref{line15:flags}(i). The selected
line types have fixed observer counts. Hence only the diagonal
pivots remain and their product is a scalar. On the distinguished
alphabet of tuples of words $y=(y_a)_a$, the extra diagonal
weight is
\[
               r_y=\prod_{j=1}^n c_{(y_a(j))_a}.
\]
This need not be constant. Nevertheless the product of the
permutation groups of the $n$ positions, acting independently
on the different lines, preserves the unit type product. It
is transitive on the distinguished alphabet, and also on each
observer alphabet after unused coordinates are removed. Thus
Lemma~\ref{l:average} applies. In the uniform average over $y$
the tuple at each fixed position has distribution
$\bigotimes_a p_a^{(n)}$, so
\[
    \frac{1}{n}\operatorname{avg}_y\log|r_y|_v
       \longrightarrow\sum_e p_e\log|c_e|_v .
\]
The finite price of the unit type product divided by $n$
tends to $B(q)$ by \eqref{line15:type}. This proves
$\Pp_{v,\lambda,T}(q)\ge B(q)+\lambda A_v(p)$
with the pivots and coefficient term of
Theorem~\ref{line15:flags}.

At infinity the selected entries are orthogonal because
their distinguished coordinates are distinct. After unitary
elimination the same projections keep only the diagonal pivots.
The arithmetic--geometric mean inequality for $|\sigma r_y|^2$
gives the same averaged logarithm and half the log cardinality
of the distinguished alphabet in the lower bound for the log
norm. The latter term divided by $n$ tends to
$\tfrac12\sum_a s(p_a)$ by the multinomial estimate. The
product formula and \eqref{eq:allflags} now prove the first
upper bound exactly as in Theorem~\ref{line15:flags}. Each
line hull has length at most $W(S)$ by monotonicity, giving
the last inequality.
\end{proof}

For a concrete noncollinear example take the four observers at
$(\pm1,0),(0,\pm1)$ and the distinguished site at the origin.
On each line use the six ordered pairs of distinct letters in
$\{1,2,3\}$, reading one letter at each end. Use the full
product of the two line alphabets with arbitrary nonzero
coefficients and neutral degrees. Uniform line laws simultaneously
maximize all four observer entropies and both record entropies.
The geometric price is $4\log 3$ and the entropy correction
is $\log 6$, compared with $\log(3)/\sqrt2$ from $W(S)=2\sqrt2$.
The five flattening ranks are $36,3,3,3,3$, since the four
readings together distinguish the full record. An injective
image of an ordinary product of independent shared indices on
these sites cannot have these ranks. Indeed each nontrivial
index meeting the origin must also meet an observer and its
size must divide that observer's rank. The origin rank would
then be a power of three. This gives a planar class outside
the direct network hypothesis of Theorem~\ref{F}.

The method leaves a concrete gap for general tensors. When
maximizing line marginals cannot be coupled by a product law
on the allowed support, keeping all combinations of line words
is no longer a valid restriction. For a general tensor there
may not even be a distinguished site that separates the terms.
The argument gives no universal assertion for a prescribed
simultaneous law in these cases.

\subsection{Middle slices of full noncommutative rank}\label{line15:free}
Here we remove the requirement of a distinguished record for a
different class on three collinear sites. The middle slices can
overlap arbitrarily and every scalar linear combination can be
singular. The key is to substitute permutation matrices into a full
linear pencil. They preserve the required Euclidean norm exactly
after normalization. Generic matrix substitutions giving a large
rank need not have this norm property.

Fix an ordinary tensor $Y$ on three sites at $-L,0,R$ with $L,R>0$,
$w=L+R$. Write its middle slices as $m$ by $m$ matrices
$M_1,\ldots,M_h$ over $K$. Assume that for one embedding into
$\mathbb C$ one has
\begin{equation}\label{line15:full}
 \dim\sum_i M_i V\ge\dim V
 \qquad (V\subseteq\mathbb C^m\text{ a linear subspace}).
\end{equation}
This is the classical criterion for full noncommutative rank, by
Cohn's zero block criterion as recorded in
\cite[Theorem~2.9]{line15:MSY}. Indeed a failure gives a common
zero rectangle with row and column sizes summing to more than $m$
after invertible basis changes, and conversely.

\begin{lem}[Disjoint permutations]\label{line15:perm}
Under \eqref{line15:full} there are $h$ permutation matrices
$Q_i$ of a common size $r$ with pairwise disjoint supports, along
a sequence $r\to\infty$, such that
\[
       X_r=\sum_i M_i\otimes Q_i,\qquad
       k_r=\operatorname{rank}X_r=mr-o(r).
\]
At every embedding $\|\sigma X_r\|_{\rm F}^2
=r\|\sigma Y\|_{\rm F}^2$.
\end{lem}
\begin{proof}
We use Linnell's free field theorem \cite{line15:Lin} in the free Haar unitary
form explained and reproved by Mai, Speicher and Yin
\cite[Theorem~1.1 and the discussion of free Haar unitaries]{line15:MSY}.
For the left translations $U_i$ by the free generators of the
free group on $h$ letters, a full linear pencil in these variables
has trivial kernel on the direct sum of $m$ copies of the regular
Hilbert space. Thus $X=\sum_i M_i\otimes U_i$ has trivial
kernel. With one generator this also follows immediately from
invertibility of $M_1$.

For each radius $j\ge2$ take a finite quotient of the free group
in which no nonempty reduced word of length at most $j$ becomes
the identity. To construct it take the ball of radius $j$, extend
each generator's partial translation within the ball to a
permutation, and use the finite group these permutations generate.
The path from the identity for each tested word is preserved.
In the regular action of this quotient, of order $r$, take the
permutation matrices $Q_i$ for its generators. The generators
are distinct, so the supports are disjoint. This proves the norm
identity. The orders tend to infinity since the powers up to
$j$ of the first generator remain distinct.

For clarity we include the direction of rank approximation
needed here. The normalized trace of each fixed polynomial in
$X_r^*X_r$ tends to the trace of the same polynomial in $X^*X$,
using normalized matrix trace and the group trace at the
identity. Indeed the trace of a group translation is its
identity indicator in either regular representation, and each
test involves only finitely many words. Take a real number
$C>(\sum_i\|M_i\|_{\rm op})^2$. For each positive integer $l$,
the normalized nullity of $X_r$ is bounded above by the
normalized trace of $(1-X_r^*X_r/C)^l$. Pass first to the limit
superior in $r$ and then send $l$ to infinity. By the spectral
theorem and bounded convergence the limiting upper bound is the
trace of the kernel projection of $X$, which is zero.
\end{proof}

We examine whether the half correction survives when the record site is removed.

\begin{thm}[The half correction without a record]\label{line15:ncrank}
For every prescribed choice of the prices under the line rules
and \eqref{eq:localdom}, condition \eqref{line15:full} implies
$H(Y)=w\log m$ and
\[
 0\le\sum_{v\nmid\infty} n_v\sup_{\lambda>0}
 \left(\frac{H(Y)-P_{v,\lambda}(Y)}{\lambda}
                          +\log m_v(Y)\right)
 \le h(Y)-\tfrac12\log m .
\]
Here $h(Y)=h_\infty(Y)+\sum_v n_v\log m_v(Y)$ with finite
places in the sum.
\end{thm}
\begin{proof}
Two wires of size $m$ from the middle to the two ends prepare
$Y$ over the field, giving $H(Y)\le w\log m$. In the other
direction adjoin two wires of size $r$ from the middle to the
ends. At the middle contract slice coordinate $i$ and the two
new letters against the entries of $Q_i$. This gives exactly
$X_r$ at the ends by an integral operation. Hence
$H(Y)+w\log r\ge w\log k_r$. Let $r$ tend to infinity.

Choose one nonzero minor $D_r$ of size $k_r$ over $K$. At any
finite place project to this square minor and apply the
two-site determinant estimate of Lemma~\ref{l:smith}. Explicitly,
integral row and column equivalences produce a diagonal with
product of diagonal norms $|D_r|_v$. The direct sum rule and
the arithmetic--geometric mean inequality give
\[
 P_{v,\lambda}(Y)+w\log r
 \ge w\log k_r +\frac{\lambda}{k_r}\log|D_r|_v.
\]
Normalize $Y$ to be integral by a common scalar, which does not
affect either side of the desired inequality. Fix any finite
set $B$ of finite places and choose an arbitrary scale
$\lambda_v>0$ at each. Since $D_r$ is integral the product
formula gives
\begin{align*}
 \sum_{v\in B}n_v\frac{H(Y)-P_{v,\lambda_v}(Y)}{\lambda_v}
 &\le w\log(mr/k_r)\sum_{v\in B}\frac{n_v}{\lambda_v}
       +\frac1{dk_r}\sum_\sigma\log|\sigma D_r|\\
 &\le w\log(mr/k_r)\sum_{v\in B}\frac{n_v}{\lambda_v}
       +h_\infty(Y)-\tfrac12\log(k_r/r).
\end{align*}
The second line uses the arithmetic--geometric mean inequality
for the squared singular values of the chosen submatrix and
Lemma~\ref{line15:perm}. Let $r$ tend to infinity with $B$ and
the scales fixed. Each uncorrected loss for integral $Y$ is
nonnegative by \eqref{eq:localdom}, so we can now take the
separate suprema and exhaust the places. Adding the finitely
supported content terms and using the same local domination for
the corrected losses finishes the proof.
\end{proof}

For example take the three elementary skew-symmetric slices of
size three. Every scalar combination is singular. For a nonzero
vector $x$ their images span the plane $x^\perp$ for the
nondegenerate bilinear dot product, as follows by solving the
three coordinate equations or using the cross product. Two
independent vectors give distinct planes and together span
the full space. This verifies \eqref{line15:full}. In any
observer bases there must be at least four nonzero middle
coefficient vectors. Otherwise the two full endpoint ranks
force precisely three supported pairs forming a permutation,
and a generic middle contraction would be invertible. Thus
the independent-column argument cannot give this example.

The same conclusion at a prescribed mean follows for graded
tensors whenever there is a sequence of ordinary occupied blocks
$B_j$ of lengths $n_j$ approaching that mean, with
$H(B_j)/n_j\to\Hh_T(q)$, each satisfying
\eqref{line15:full} for its own square endpoint size. Indeed on
any fixed finite set of places choose scales individually and
apply the ordinary bound to each block. The limsup of its
normalized local price is at most the corresponding local
profile. The normalized archimedean term is bounded above in
the limit by the average of $J_{\sigma,T}(q)$ by
Lemma~\ref{l:norm}. As in Lemma~\ref{l:transfer}, scale $T$
to be integral first, use nonnegative uncorrected losses,
then exhaust the places and add back the content. This gives
the half correction $\Hh_T(q)/(2w)$. The square fullness
assumption is substantive. The argument has no such conclusion
for a general rectangular pencil.

\section{Prescribed adelic laws beyond rectangular kernels}\label{new:half}

We retain the simultaneous law of Hypothesis~\ref{hyp:atg},
including the subset normalizations of Theorem~\ref{F}. We separate
one part of a network, whose geometric price can be estimated,
from a family of independent edges. The argument discards possible
local savings from the first part. No finiteness assumption is
made about the set of primes at which its losses are positive.

\subsection{A test using a face of the support}

Let $X\ne0$ be a graded tensor on $S$, with homogeneous letters
$j\in J_i$ of degrees $c_i(j)$ at site $i$. Let $R$ consist of
the independent edges of Theorem~\ref{F}, allowing also the empty
product. Consider
\[
 T=(\otimes_i g_i)(X\bp R)
\]
with arbitrary degree-preserving injections. Thus $g_i$ may mix
the letters $j$ of $X$ with all incident edge labels
$x=(x_e)_{e\ni i}$ of $R$ in a common total degree.
Write $w=W(S)$ and $w_e=W(e)$.

Give the letters of $X$ real weights $a_i(j)$ whose sum is
nonpositive on its support. Retain in $X^0$ exactly the coordinates
with sum zero. We assume $X^0\ne0$. This includes tight supports
in the sense of Strassen \cite{Str91,CVZ} by taking the sum
identically zero and the weights injective. We will need separation
only within each final local degree. For $n$ copies of $X^0$, fix
the counts of each letter at each site. Write $p_{i,n}$ for the
resulting frequency vectors and $Y_n$ for the projected tensor,
viewed as an ordinary tensor. It already has a single degree tuple.

\begin{thm}[A correction from the independent edges]\label{half:face}
Fix $q\in Q_T$. Suppose that along some sequence $n\to\infty$,
the tensors $Y_n$ are nonzero, $p_{i,n}\to p_i$ and
$n^{-1}H(Y_n)\to h_0$. Take edge distributions $t_e$ satisfying
\begin{align}
 q_i&=\sum_j p_i(j)\overline{c_i(j)}
       +\sum_{e\ni i,z} t_e(z)\overline{a_{e,i}(z)},\notag\\
 \Hh_T(q)&=h_0+\sum_e w_e s(t_e). \label{half:optimal}
\end{align}
For each edge choose functions $u_{ie}(z)$ whose sum over $i\in e$
is constant in $z$. Assume that within each local degree the codes
\[
 a_i(j)+\sum_{e\ni i}u_{ie}(x_e)
\]
are distinct. Order the columns there by increasing code. Compute
$L$ by \eqref{eq:flagheight} in this order with weights
$\mu_i(j,x)=p_i(j)\prod_{e\ni i}t_e(x_e)$. Then
\begin{equation}\label{half:bound}
 0\le\mathfrak D_T(q)\le
 \lambda\left(\Bb_T(q)-\tfrac12\sum_e s(t_e)-L\right).
\end{equation}
The coefficient of each flag height is nonnegative when these
weights are nonincreasing within each degree. For any of the
allowed orders the half correction follows if
\begin{equation}\label{half:test}
 \sum_e(w-w_e)s(t_e)+2wL\ge h_0 .
\end{equation}
\end{thm}

\begin{proof}
Scale $X$ so both $X$ and $T$ are integral. This preserves the
hypotheses, the defect and the budget by the scalar invariance in
Lemma~\ref{l:transfer}. Order the columns as stipulated. Perform
the integral or unitary elimination of Theorem~\ref{F} separately
in each degree at every place or embedding $\nu$, with pivots
$r^\nu_{i,j,x}$. For each $n$ in the sequence take edge counts
of length $n$ with frequencies $t_{e,n}\to t_e$ as in
Lemma~\ref{l:edge}. Write $M_{e,n}$ for their multinomial coefficients,
$W_n=\sum_e w_e\log M_{e,n}$ and put
\[
 A_{\nu,n}=\sum_{i,j,x}p_{i,n}(j)
       \prod_{e\ni i}t_{e,n}(x_e)\log|r^\nu_{i,j,x}|_\nu,
 \qquad A_\nu=\lim_n A_{\nu,n}.
\]
Only finitely many places have a nonunit pivot. The prefix-minor
identity \eqref{eq:allflags} gives
$d^{-1}\sum_\sigma A_\sigma+\sum_{v\nmid\infty}n_v A_v=L$.
Its telescoping calculation works for signed differences.

Let $B_n$ be the block of $T^{\bp n}$ whose degree is the sum of
the prescribed core and edge degrees. Its normalized degree $q_n$
converges to $q$. After triangularization, keep the pivot rows
with the prescribed marginal counts for the core letters and each
incident edge. Write $C_e=\sum_{i\in e}u_{ie}(z)$. The sum of all codes
on any input coordinate is at most $n\sum_e C_e$. On every surviving
row tuple it is exactly this number, since the core counts come from
a word of $X^0$ and edge counts agree at all ends. Triangularity can
only lower a code. Thus each letter is unchanged, and every input
copy belongs to the face. This argument allows arbitrary mixing
of the core and edge letters before elimination.

The projected tensor is therefore the product of $Y_n$ and the
edge word diagonals of sizes $M_{e,n}$, weighted at each site by
the product of the $n$ pivots. Indeed regrouping the factors
as in Lemma~\ref{l:edge} uses only local permutations with unit
phases, since the prescribed counts fix the total degrees of the
groups. Before including the pivots the tensor admits a simultaneous
permutation of core positions and independent permutations of
positions on each edge, up to local unit phases. For the core,
swapping copies preserves the tensor by naturality of the
symmetry and both copies having total degree zero. These actions
are transitive on the local word alphabets. In a uniform local
word the core and the incident edge words are independent.
Consequently Lemma~\ref{l:average} yields
\begin{equation}\label{half:finite}
 P_v(B_n)\ge P_v(Y_n)+W_n+\lambda n A_{v,n}.
\end{equation}
At an embedding use the probability distribution proportional
to the squared coefficients before multiplying by pivots. The
same permutation actions make each local marginal uniform.
The unweighted squared norm is
$\|\sigma Y_n\|_{\rm F}^2\prod_e M_{e,n}$. Jensen's inequality
applied to the exponential of twice the pivot logarithm and
Lemma~\ref{l:norm} give
\begin{equation}\label{half:arch}
 \log\|\sigma T\|_{\rm F}-\tfrac12 I_\sigma(q_n)
 \ge n^{-1}\log\|\sigma Y_n\|_{\rm F}
     +(2n)^{-1}\sum_e\log M_{e,n}+ A_{\sigma,n}.
\end{equation}

By \eqref{half:optimal}, $(H(Y_n)+W_n)/n\to\Hh_T(q)$.
Use \eqref{half:finite} and
$\limsup_n P_v(B_n)/n\le\Pp_{v,T}(q)$ to obtain
\[
 0\le\Hh_T(q)-\Pp_{v,T}(q)
 \le\liminf_n\frac{H(Y_n)-P_v(Y_n)}n-\lambda A_v .
\]
The first inequality follows from integrality of $T$ and local
domination. The losses of $Y_n$ are nonnegative. Fatou's lemma
as in Lemma~\ref{l:transfer} and the simultaneous comparison
bound the sum of expected differences by
\[
 \lambda\bigl(\liminf_n h_\infty(Y_n)/n-
                     \sum_{v\nmid\infty} n_v A_v\bigr).
\]
Use \eqref{half:arch}, lower semicontinuity of $I_\sigma$ and
$n^{-1}\log M_{e,n}\to s(t_e)$. Adding the roof terms gives
\eqref{half:bound}. The lower bound is the normalized local
domination of Lemma~\ref{l:transfer}. Substitution of
\eqref{half:optimal} gives \eqref{half:test}.
\end{proof}

One choice of marginals for several comparisons requires simultaneous control of the optimizing weights.

\begin{cor}[Uniform maximizing marginals]\label{half:uniform}
Suppose $X$ is neutral, admits injective real weights at the sites
whose sum on the support is zero, and has count projections
with $H(Y_n)/n\to H(X)$ and all limiting marginals uniform.
For the independent edges take either hypothesis of Theorem~\ref{F}
and its optimizer $t$ at $q$. Then \eqref{half:bound} holds with
$L\ge0$ and $h_0=H(X)$ in \eqref{half:test}.
\end{cor}
\begin{proof}
Each degree block before the injections is a product of the
ordinary power of $X$ and the corresponding edge block, up to
local permutations and unit phases. The injections have graded
left inverses over the field. Thus the geometric profile is the
sum of $H(X)$ and the edge profile. Add a sufficiently small
positive multiple of the weights of $X$ to the edge codes in
Lemma~\ref{l:order}. Since the degree depends only on the edge
letters, this separates all ties that remain, preserving the order
of distinct edge codes. Uniformity on the core leaves the product
weights nonincreasing. Apply Theorem~\ref{half:face}.
\end{proof}

\subsection{Forcing uniform counts at one site}

The next lemma uses translated projections on a single site.
The translates cover the whole space of words with a bounded
number of projections for each fixed tolerance. This permits a
geometric argument with no invariance requirement on the finite
prices.

\begin{lem}[Translated projections]\label{half:translate}
Let $X$ be a nonzero ordinary tensor over a number field $K$.
Fix a site $A$ of dimension $D$ with a basis over $K$. Under
an embedding $K\subset\C$ assume that the closure of the
projection to $A$ of the $K$-linear stabilizer contains a compact
group acting irreducibly and unitarily in a Hermitian metric in
which this basis is orthogonal. Then there are count projections
$Y_n$ at all sites with $H(Y_n)/n\to H(X)$ and limiting marginal
uniform at $A$. If, in addition, a finite group acts by simultaneous
monomial symmetries of $X$ over $K$ transitively on the letters
at each site other than $A$, the limiting marginals can all be
taken uniform. The finite group may permute the letters at $A$
without acting transitively there.
\end{lem}
\begin{proof}
Fix $\epsilon>0$. Write $P$ for projection onto basis words with
every frequency within $\epsilon$ of $1/D$. The ratio $\delta_n$
of the discarded dimension to $D^n$ is exponentially small.
Indeed the type bound in Lemma~\ref{l:edge} gives at most
$(n+1)^D e^{-cn}$ for some $c>0$, by the strict entropy gap off
the given neighborhood. Empty discarded sets cause no problem.
Conjugating $1-P$ independently in the $n$ factors by the compact
group and taking normalized Haar averages gives $\delta_n I$.
Averaging in one factor replaces each matrix block on that factor
by its normalized trace times the identity, by irreducibility.
Iteration proves the formula.

For any subspace $U$, the mean trace of the product of its
orthogonal projector and a translated $1-P$ is
$\delta_n\dim U$. This trace dominates the dimension of their
common image intersection, by extending an orthonormal basis of
that intersection to one of $U$. Some translate therefore cuts
the dimension of $U$ by a factor at most $\delta_n$ upon intersecting
with the kernel of the translated $P$. Starting from the full
space, choose an integer $M$ with $Mc>\log D$. For large $n$
we obtain $M$ translated projections with zero common kernel,
since $D^n\delta_n^M<1$.

Injectivity of the stacked map is witnessed by a nonzero minor.
By continuity choose the translates from the actual projected
stabilizer over $K$. A left inverse over $K$ expresses the
identity at $A$ as the sum of $M$ maps each factoring through a
translated projection. Applied to $X^{\bp n}$ each resulting
term is a restriction of $(P\otimes I)X^{\bp n}$, since the
inverse change at $A$ can be moved to the other sites by the
stabilizer identity in each copy. Folding gives a loss at most
$w\log M$ for this projection. Splitting further by all letter
counts costs only $O(\log(n+1))$ in the largest piece, as in
Lemma~\ref{l:edge}. Taking $\epsilon$ to zero along a diagonal
sequence proves the first assertion.

For the last assertion take the product of all translates of the
chosen count piece under the finite group. This product is a
restriction of the single count piece obtained by adding the
translated counts, since projecting separately on consecutive
subwords recovers it. Its geometric price is the sum of the
individual prices. At each other site the averaged frequency is
exactly uniform by transitivity. At $A$ it stays within the given
tolerance. Divide by the enlarged length and take the limit.
\end{proof}

\subsection{A triangle with a kernel generated by a rank-two matrix}
The missing direction can now have full matrix rank. In the
notation of Section~\ref{s:quotients} put $m=n=2$ and keep
the edge $BC$ separate. Let $V=K^2$ and put
\begin{equation}\label{half:trace}
 X=\sum_{i,j=1}^2(e_i e_j)\otimes e_i^\vee\otimes e_j^\vee
       \ \in\ \operatorname{Sym}^2 V\otimes V^\vee\otimes V^\vee .
\end{equation}
Here $e_i e_j$ denotes the class of $e_i\otimes e_j$. The kernel
at $A$ is the alternating line. Independent changes of basis on
the two factors take any invertible matrix to the alternating
matrix. The opposite changes at the leaves can be absorbed into
the injections by invariance of the wires.

\begin{prop}\label{half:traceprop}
For $X$ of \eqref{half:trace} the core hypotheses of
Corollary~\ref{half:uniform} hold, and
\begin{equation}\label{half:upper}
 H(X)\le\min\{w\log 3,(w+b_A)\log 2\}.
\end{equation}
\end{prop}
\begin{proof}
Assign weights $0,1$ at each leaf and the negative sum at the
centre. At the centre the resulting three weights are distinct.
The stabilizer contains the symmetric-square action of
$\mathrm{GL}_2(K)$ with the contragredient action at each leaf.
To avoid a field-of-definition condition we use the following
algebraic observation. The stacked full-rank condition in the
proof of Lemma~\ref{half:translate} is the nonvanishing of a
rational function of the independent changes of basis on all
copies, with coefficients in $K$. A witness over $\C$ implies one
over the infinite field $K$ by clearing determinants and specializing
a nonzero polynomial. Thus it suffices to carry out the averaging
over $\mathrm U(2)$ on the complexified standard representation.
In the induced metric the monomials are orthogonal. They are
distinct weight lines for the diagonal torus, and a real rotation
mixing the two coordinates connects all three lines. Thus the
representation is irreducible. Apply the translated-projection
proof and average the two coordinate permutations at the leaves.

The two wires give the upper bound $(d_{AB}+d_{AC})\log2$.
Alternatively the three squares of the linear forms with
coefficient rows $(1,0),(0,1),(1,1)$ span the symmetric bilinear
forms. Expanding the three slices at $A$ in this basis gives a
sum of three decomposable tensors and hence the other bound.
\end{proof}

On a triangle the rank-two case gives a concrete test of the compatibility of maximizing marginals.

\begin{cor}[A rank-two generator]\label{half:triangle}
For a neutral triangle as above, with a one-dimensional kernel
at $A$ generated by an invertible matrix and all remaining maps
injective, the prescribed laws satisfy
$\mathfrak D_T\le\lambda(\Bb_T-H(T)/(2w))$ whenever
\begin{equation}\label{half:threshold}
 b_A\log k\ \ge\ \min\{w\log3,(w+b_A)\log2\}.
\end{equation}
In particular $k\ge16$ suffices on an equilateral triangle.
\end{cor}
\begin{proof}
The remaining edge has entropy $\log k$ and width $w-b_A$.
Use Corollary~\ref{half:uniform}, dropping the nonnegative $2wL$
in \eqref{half:test}. For an equilateral triangle $w=3b_A$,
so the smaller requirement is $\log k\ge4\log2$.
\end{proof}

\subsection{Symmetric and alternating quotients of stars}

The argument extends to higher valencies. Here the single-site
step handles a representation whose monomial basis need not be
permuted transitively by permutations of the underlying coordinates.

\begin{cor}[Star quotients]\label{half:star}
Join $A$ to $\ell\ge2$ distinct leaves $B_j$ by independent
neutral wires of size $D$. Project the centre by the canonical
quotient onto $\operatorname{Sym}^{\ell}K^D$ or
$\bigwedge^\ell K^D$ (with $\ell\le D$ in the latter case),
forming $X$. Append an arbitrary graded edge network as in
Corollary~\ref{half:uniform}, then apply arbitrary graded
injections. Put $M=\sum_j W(\{A,B_j\})\log D$. At an admissible
mean with optimizing edge laws $t_e$ the half correction follows
whenever
\[
 \sum_e(w-w_e)s(t_e)+2wL\ \ge\
 \begin{cases}
 \min\{M,w\log\binom{D+\ell-1}{\ell}\}&\text{in the symmetric case},\\
 M&\text{in the alternating case}.
 \end{cases}
\]
Here $L$ is computed in the order of Corollary~\ref{half:uniform}.
\end{cor}
\begin{proof}
Give letter $i$ at each leaf the weight $(\ell+1)^i$ and the
centre monomial the negative sum with multiplicities. The base
expansion separates monomials and the sum vanishes on the support,
including the alternating signs. Coordinate permutations permute
the leaf letters transitively and act by monomial matrices at the
centre. The diagonal change of basis on $K^D$ acts at the centre
by the corresponding quotient representation, with dual actions
at the leaves. Use the specialization argument of
Proposition~\ref{half:traceprop}. The unitary group acts irreducibly
on each complex quotient. Indeed the diagonal torus separates the
monomials into orthogonal weight lines. An invariant subspace is
a sum of these lines by torus averaging. In the alternating case
permutations connect all lines. In the symmetric case the derivative
of a rotation in coordinates $i,j$ moves one occurrence of $i$
to $j$ with nonzero coefficient whenever $i$ occurs. Torus projection
isolates that term, and successive moves reach all monomials.
Lemma~\ref{half:translate} with this specialization thus gives
the required uniform counts.

The wire presentation bounds $H(X)$ by $M$. In the symmetric
case pure powers of linear forms span the symmetric multilinear
forms since a degree-$\ell$ polynomial vanishing on $K^D$ is
zero and the multinomial coefficients are nonzero in characteristic
zero. A basis of such powers therefore gives a decomposition with
$\binom{D+\ell-1}{\ell}$ terms. Apply \eqref{half:test}.
\end{proof}

\section{Combining balanced components at the same sites}\label{r18:product}
We retain the simultaneous law of Hypothesis~\ref{hyp:atg}.
Two maximizing count pieces need not have fixed joint counts.
A bounded covering by permutations of copies resolves this issue.
The proof concerns the geometric price and requires no group of
isometries at the finite places.

Call a neutral nonzero tensor balanced in chosen bases if there
are count projections as in Corollary~\ref{half:uniform} with
uniform limiting marginals and full limiting geometric price.
This term imposes no tightness condition. Missing legs are
filled by one-dimensional spaces.

\begin{thm}[Product rule for maximizing marginals]\label{r18:balance}
A finite sitewise product of balanced tensors is balanced in
the product bases, even when the sets of nontrivial sites overlap.
If each support has injective site weights summing to zero, the
product admits such weights too.
\end{thm}
\begin{proof}
Two factors $U,V$ suffice. Choose count projections for both
with increasingly accurate marginals and normalized prices.
Repeat each on disjoint sets of positions to bring the two
lengths to a common multiple $n$ tending to infinity.
The projection on the accumulated counts restricts to the
product of the original pieces by imposing their counts separately
on the subwords, so the price per copy does not decrease.
Write $Z$ for the product of the two accumulated pieces. Its price
is $n(H(U)+H(V)-o(1))$.

At every site record a pair of words with the prescribed separate
counts. Permute the positions of the second word by one uniform
permutation common to all sites. For each pair of letters the
expected joint frequency is the product of the two frequencies.
For fixed $\epsilon>0$, the probability that any joint frequency
at any site differs from this product by more than $\epsilon$
is at most $\exp(-cn)$ for some $c>0$ and large $n$.
Indeed for marginals $p,q$ and a joint table $r$, the probability
of that table is
\[
 \frac{\prod_i(np_i)!\prod_j(nq_j)!}{n!\prod_{ij}(nr_{ij})!}.
\]
Its logarithm is $-n(s(p)+s(q)-s(r))+O(\log(n+1))$ by the
multinomial estimate. The entropy difference is positive away
from the product uniformly by compactness. There are polynomially
many tables and finitely many sites.

There are at most $D^n$ tuples of word pairs, with $D$ the product
of all local dimensions of $U\bp V$. For fixed $\epsilon$ take
an integer $M$ with $Mc>\log D$. By independent sampling there
exist $M$ permutations such that every tuple passes the joint test
at all sites for at least one of them. Each permutation defines a
product of local diagonal projections on the original words.
Their union covers the whole coordinate set.
Inclusion and exclusion express $Z$ as a sum of at most $2^M-1$
terms. Each intersection is a further restriction of any one
test in it, with signs absorbed at one site. After reordering the
second words the selected test gives the same near-product
projection, since simultaneous permutations preserve the second
power and its separate count projection.

Folding and then splitting by the polynomially many joint counts
costs at most $wM\log 2+O(\log(n+1))$ in the price of the
largest piece. Each such joint count already determines the two
separate counts, hence it is a count piece of the full power.
Choose $\epsilon$ decreasing to zero and lengths large enough for
the loss divided by $n$ to tend to zero. The reverse price bound
is monotonicity. Finally add a generic multiple of the second
weight system to the first on each pair of letters. Each collision
excludes at most one scalar and support sums remain zero.
\end{proof}

The joint choice of marginals is particularly useful when several projected stars share positions.

\begin{cor}[Several projected stars]\label{r18:stars}
Use any finite number of the neutral stars of
Corollary~\ref{half:star}, the cores of \eqref{half:trace}, or
other balanced tensors with injective zero-sum weights, with
arbitrary overlap of sites. For the $j$th factor let $h_j$
bound its geometric price from above. With the independent
graded edges and injections of Corollary~\ref{half:uniform},
the half correction holds at the prescribed mean whenever
\[
               \sum_e(w-w_e)s(t_e)+2wL\ge\sum_j h_j .
\]
In particular the factors need not satisfy separate inequalities.
\end{cor}
\begin{proof}
Theorem~\ref{r18:balance} supplies a single balanced core.
Geometric prices add, so \eqref{half:test} applies with the
stated upper bound and the common ordering in
Corollary~\ref{half:uniform}.
\end{proof}

The class includes stars with unequal exterior powers at the
leaves. Take positive integers $a_i$ with $a=\sum_i a_i\le D$
and the multiplication
$\bigotimes_i\bigwedge^{a_i}K^D\to\bigwedge^a K^D$ at the centre,
with dual spaces at the leaves. Give each leaf subset the sum
of distinct binary place values of its letters and the centre
the negative subset sum. Nonzero products have disjoint subsets,
so the weights work. Simultaneous coordinate permutations act
transitively on the basis letters at every site, up to signs.
Taking a maximizing count piece and multiplying all its translates
as in Lemma~\ref{half:translate} gives uniform marginals. Such
a piece exists up to logarithmic loss by splitting the power
according to counts. The wire bound is
$\sum_i W(\{A,B_i\})\log\binom{D}{a_i}$. The result retains the
prescribed law and does not optimize the single-triangle threshold.

\section{Filtered lattices and integral comparison}\label{r19:integral}
A filtered comparison may lower degrees even when it preserves
the lattice. The diagonal blocks in Theorem~\ref{E} then miss part
of the map. We extend Proposition~\ref{p:flags} to integral maps
and compute the exact cost of allowing all blocks. In this section
we compare tilted prices. An individual degree block, or its profile
at a prescribed mean, need not survive a change of splitting.

\subsection{Characters for increasing filtrations}
Let $K$ have a nonarchimedean absolute value and valuation ring
$\mathcal O$. At each of the $k$ sites take a finite free lattice
$M$ with a finite increasing filtration $F_jM$, zero for $j\ll0$
and equal to $M$ for $j\gg0$. Require each
$F_jM/F_{j-1}M$ to be finite free over $\mathcal O$. Arrays are
arbitrary elements of the tensor product over $K$ of the generic
fibers. We use ordinary symmetry, direct sums, convolution of
filtrations on products, and local $\mathcal O$-linear maps
preserving the filtrations. In particular the sum of the degrees
of the legs of an array is unrestricted.

Write $\Delta_{\mathcal O}$ for the characters on unfiltered
lattices with these integral maps, and $\Delta_{\mathcal O,F}$
for their filtered counterparts. Here a character preserves zero,
one, direct sum and grouped product, is nonnegative and monotone,
and satisfies
\[
                       Q(zT)=|z|Q(T)\qquad(z\in K).
\]
Coordinate extraction gives positivity on every nonzero unfiltered
array. The scalar rule fixes the normalization of the logarithmic
price throughout this section.

\begin{thm}[Integral filtered characters]\label{r19:integralclass}
With pointwise convergence there is a homeomorphism
\[
 \Delta_{\mathcal O}\times\R_{\ge0}^{k}
       \ \longrightarrow\ \Delta_{\mathcal O,F},
                  \qquad (Q,t)\longmapsto\Phi_{Q,t}.
\]
Choose any integral splitting $M_i=\bigoplus_j M_{i,j}$ with
$F_cM_i=\bigoplus_{j\le c}M_{i,j}$. On taking grouped powers,
let $B_{n,a}(T)$ be the block of total local degrees $a\in\Z^k$,
with its lattice retained and the degrees forgotten. Then
\begin{equation}\label{r19:integralprice}
 \Phi_{Q,t}(T)
 =\lim_{n\to\infty}\left(\max_{a}
        e^{t\cdot a}Q(B_{n,a}(T))\right)^{1/n}.
\end{equation}
The value is independent of all integral splittings.
\end{thm}
\begin{proof}
The successive quotient maps admit sections by freeness.
For a fixed splitting let $M_n(T)$ and $Z_n(T)$ denote the maximum
and sum of the weighted values in \eqref{r19:integralprice}.
Use zero for both on a zero array. Projecting a block at length
$n+m$ onto a particular pair of partial degrees gives the grouped
product of the two corresponding blocks. Conversely, each block
is a sum of the images of those products with the prescribed
total degree. This sum is obtained from an external direct sum
by integral inclusions and folds at all sites. Hence
\[
 M_nM_m\le M_{n+m}\le Z_{n+m}\le Z_n Z_m,\qquad
 Z_n\le(n+1)^{|\supp T|}M_n,
\]
where $\supp T$ here consists of the nonzero degree tuples.
The polynomial counts possible lists of multiplicities in a word.
For $T\ne0$ superadditivity and subadditivity of the respective
logarithms give a common limit of the roots, equal to
$\sup_n M_n^{1/n}=\inf_n Z_n^{1/n}$.

For a product of two arrays, separating the two total degrees
by projection gives $M_n(T\bp U)\ge M_n(T)M_n(U)$, and the
reverse construction by folds gives $Z_n(T\bp U)\le Z_n(T)Z_n(U)$.
Thus the limit is multiplicative. At length $n$ the direct sum
expands into disjoint word summands. Grouping words by the number
of copies of $T$ gives
\[
 Z_n(T\oplus U)=\sum_{j=0}^n\binom nj Z_j(T)Z_{n-j}(U),
                         \qquad Z_0=1 .
\]
Indeed each degree block is itself an external sum over words,
and permuting the copies is an integral isomorphism. Each
$Z_j(T)$ is at least $\Phi_{Q,t}(T)^j$ and at most
$C_\epsilon(\Phi_{Q,t}(T)+\epsilon)^j$ for every fixed $\epsilon>0$,
with the analogous bounds for $U$. The binomial formula and passage
to roots give additivity. The scalar and unit rules follow directly.

For a filtered local map the block from $c$ to $a$ vanishes
unless $a\le c$. This triangularity also holds at each site of
a power, with degrees added. Each output block of the power
is therefore a fold of integral images of blocks with
coordinatewise larger or equal degrees. Since $t_i\ge0$, the
weighted maximum on the output is bounded by $Z_n$ on the input.
Taking roots gives monotonicity. Applying this argument to the
identity between two splittings in both directions proves independence.

Conversely a filtered character restricts in degree zero to $Q$.
Its values on unit arrays of lines of degrees $a$ are positive
and multiplicative under addition of $a$, hence equal $e^{t\cdot a}$.
Lowering one degree by the identity on a line forces $t_i\ge0$.
For every power, projection to a block in its own degrees and
reassembly from the external sum are filtered integral maps.
The character of the power thus lies between $M_n$ and $Z_n$,
giving uniqueness. The supremum and infimum of continuous
finite-level evaluations yield continuity, and degree zero and
the coordinate lines recover the parameters continuously.
\end{proof}

\subsection{The sharp comparison bound}
The price has a precise response to a change of lattice or to a
comparison defined only on generic fibers. For a $K$-linear map
$g_i$ between two such fibers, with possibly different filtrations,
write $g_{i,ac}$ for its block from degree $c$ to degree $a$ in
integral splittings of the two lattices. Let $\|\cdot\|$ denote
the maximum absolute value of the matrix entries in lattice bases,
zero on a zero block. Define
\[
 C_i(g_i)=\max_{a,c} e^{t_i(a-c)}\|g_{i,ac}\|,\qquad
 C(g)=\prod_i C_i(g_i),\qquad gT=(\bigotimes_i g_i)T.
\]

\begin{thm}[Exact comparison constant]\label{r19:integralbound}
The constants $C_i$ are independent of integral splittings and
bases. For nonzero source lattices and every $Q\in\Delta_{\mathcal O}$,
\[
 \sup_{T\ne0}\frac{\Phi_{Q,t}(gT)}{\Phi_{Q,t}(T)}=C(g).
\]
For isomorphisms on generic fibers, put $P=\log\Phi_{Q,t}$. Then
\begin{equation}\label{r19:integrallog}
 -\sum_i\log C_i(g_i^{-1})
 \ \le\ P(gT)-P(T)\ \le\ \sum_i\log C_i(g_i)
                         \qquad(T\ne0).
\end{equation}
Both endpoints are attained, possibly at different pure tensors.
\end{thm}
\begin{proof}
The ultrametric inequality gives $C_i(h_i g_i)\le
C_i(h_i)C_i(g_i)$ by inserting the intermediate degree and
factoring the exponential. An integral filtered map has constant
at most one by triangularity. Changes of integral splitting and
lattice bases within the graded pieces are of this kind in both
directions, proving invariance.

On unfiltered arrays a matrix $h$ at a single site costs at most
$\|h\|$ in $Q$. For a nonzero matrix divide by an entry attaining
its norm, apply integral monotonicity and restore the scalar.
At length $n$ let $G_{i,ac}$ be the total degree block of
$g_i^{\otimes n}$. In word bases each entry is a product of
$n$ entries with total shift $a-c$, whence
\[
                 e^{t_i(a-c)}\|G_{i,ac}\|\le C_i(g_i)^n .
\]
Equivalently, intermediate sums in integral bases cannot increase
the entry bound by the ultrametric inequality. For tuple degrees
$a,c$ the output block is the sum over $c$ of the images under
$\bigotimes_i G_{i,a_i c_i}$. Folding these images gives
\[
 e^{t\cdot a}Q(B_{n,a}(gT))
 \le C(g)^n\sum_c e^{t\cdot c}Q(B_{n,c}(T)).
\]
Taking maxima and roots removes the polynomial number of total
degrees. This uses no ultrametric triangle inequality for $Q$.

If all maps are nonzero, choose at each site a source basis
vector and an output coordinate realizing the weighted maximum.
Their source tensor has value $e^{t\cdot c}$. In the output,
projection to degree $a$ followed by extraction of the chosen
coordinate gives a line of value $e^{t\cdot a}$ times the product
of the absolute values of those entries. The ratio is at least
$C(g)$. A zero map gives equality trivially. Apply the same
argument to the inverses for the lower endpoint.
\end{proof}

In particular a rational comparison is contractive on all arrays
exactly when $C(g)\le1$. A single block lowering the degree by
$r$ can have norm as large as $e^{t_i r}$ without violating
the individual contraction bound. At $t_i=0$ that allowance
disappears.

\begin{ex}[The choice of a rational section]\label{r19:integralexample}
Take $0<|\pi|<1$ and $M=\mathcal O e_1\oplus\mathcal O e_2$
at the first site, with $F_0M=\mathcal O\pi e_1$, $F_1M=M$
and $F_{-1}M=0$. The quotient in degree one has torsion.
After passage to $K$, keep the degree-zero lattice generated by
$\pi e_1$ and the free degree-one quotient lattice generated by
the class of $e_2$. Two rational sections lift that class to
$e_2$ and to $e'_2=e_2+\pi^{-N}e_1$. Use the indicated lattices
on the split pieces in each case. With neutral unit lines at the
other sites, the two evaluations of $T=e_2$ are
\[
                   e^{t_1},\qquad
                   \max\{e^{t_1},|\pi|^{-N-1}\}.
\]
Indeed $e_2=e'_2-\pi^{-N-1}(\pi e_1)$. In a one-site vector a
block has $Q$ equal to the maximum entry norm, by extraction and
integral insertion after scaling. The maximum in the power formula
is therefore the power of the largest weighted entry. The ratio
is unbounded as $N$ grows. These rational sections do not give
integral splittings of $M$. Even with the saturated step
$\mathcal O e_1$, allowing the same arbitrary rational sections
gives the second term $|\pi|^{-N}$ in the maximum.
\end{ex}

There is also a canonical way to retain the ambient lattice and
discard torsion in the filtration. It changes the data being priced.

\begin{cor}[Saturating a flag]\label{r19:integralsat}
For an arbitrary finite filtration on a finite free lattice, set
$F_j^{\rm sat}M=M\cap (K F_jM)$ inside $K\otimes_{\mathcal O}M$.
Pricing this new filtration gives a character on the larger class
of lattices. All characters there that are unchanged by saturation
arise uniquely in this way from Theorem~\ref{r19:integralclass}.
\end{cor}
\begin{proof}
For a $K$-subspace $W$ of the generic fiber, $W\cap M$ is a free
direct summand. If $W\ne0$, scale a nonzero vector by the inverse
of a largest coordinate in a lattice basis. The result has a unit
coordinate, so it extends to a lattice basis. Split off this line
and repeat on the intersection with the complementary generic
fiber. Applying this fact inside successive saturated steps proves
freeness of all graded quotients. Every integral filtered map
preserves the saturated steps. Saturation commutes with direct sum
and convolution, since both sides have the same generic flags and
the convolution of saturated flags is split by tensor products
of integral splittings. Thus pulling a character back along
saturation preserves all its rules. Restriction to split flags
gives the inverse on the asserted subclass.
\end{proof}

\subsection{Specialization of a filtered comparison}
The following consequence spells out the hypotheses needed to use
a comparison over a coefficient ring. There is no requirement of
a common choice of complements for two realization functors.

\begin{cor}[Projective graded pieces]\label{r19:integralspec}
Let $B$ be a commutative ring with a specified unital map
$B\to\mathcal O$. Suppose both families of filtered $B$-modules
have finite increasing exhaustive separated filtrations with
finite projective successive quotients. After specialization to
$\mathcal O$, the filtered characters above are independent of
the chosen $B$-linear splittings. A filtered isomorphism with
filtered inverse over $B$ preserves these values. For a comparison
given only as an isomorphism over $K$ between the specialized
generic fibers, \eqref{r19:integrallog} holds in any such splittings.
\end{cor}
\begin{proof}
Each filtration sequence splits by projectivity, hence remains
split under arbitrary base change. The specialized graded pieces
are finite projective over the local ring $\mathcal O$, hence free.
The induced filtrations are therefore of the required form.
Specialized filtered maps are integral and triangular. Apply
Theorems~\ref{r19:integralclass} and~\ref{r19:integralbound}.
\end{proof}

This applies to a period ring equipped with the stated map and
modules. It supplies neither such a specialization for an arbitrary
period ring nor a comparison independent of the specialization
or the underlying lattices.

\section{How common changes of degree affect the adelic defect}\label{tilt20:sec}
The coefficient rule of \cite[Proposition~2.5]{Sim} and the
fixed-mean rule \eqref{eq:dual} permit a comparison using exactly
the same functional at all stages. No new choice of a local law is
needed. Our question is which arithmetic losses remain detectable
if the observer can use any common change of grading up to a given rank.

\subsection{A formula for the largest loss}
Use ordinary symmetry on a free finite-rank grading and suppose
that every occupied block has coordinate maximum one at the finite
place under study. This assumption gives zero roof also after
each regrading, because different coordinate positions remain
different. At fixed $v$ and fixed realization of the price write
$D_P$ for the supremum of $\Hh-\Pp_v$ over the mean polytope
of $P_*T$. The notation $P_*$ means direct sum of the components
that receive the same new degree. Write $P_L$ for the corresponding
linear map on balanced degree tuples.

\begin{prop}[Restriction of the tilt]\label{tilt20:duality}
For every common regrading $P$ one has
\[
 D_P=\sup_{\eta}\{H_{\eta\circ P_L}(T)
                          -(P_v)_{\eta\circ P_L}(T)\},
\]
with $\eta$ ranging over real linear forms on the new degree space.
Consequently the supremum of $D_P$ over changes to $\Z^r$ equals
the full maximum loss for every such tensor if
$r\ge\min(d,k-1)$, where $d$ is the original grading rank.
\end{prop}
\begin{proof}
For either price, the tilted value after a change equals the value
at the pulled-back tilt. Indeed for each power, every fine block
is obtained from its coarse block by coordinate projection.
Conversely the coarse block is obtained from a direct sum of the
fine blocks by coordinate inclusions and folds. All maps are
integral. The tilt is constant on those blocks. The logarithmic
difference between the two maxima is therefore between zero and
$w|\supp T|\log(n+1)$ at length $n$, which vanishes after
normalization and passage to the limit.
For a constant $C$, the inequality $\Hh\le\Pp_v+C$ at every mean
implies the same inequality between tilted values by maximization.
The converse follows by taking the infima in \eqref{eq:dual}.
The least admissible constant gives the formula. Each tilted price
is continuous because it is a maximum of affine functions with
slopes in a bounded polytope. The density calculation of
\mbox{Corollary~12.2~\cite{companion1}} gives the last assertion.
\end{proof}

The formula concerns the best loss at one place at a time. In general,
supremum over a mean does not commute with adding local contributions.
The next construction uses one common maximizing mean at all primes.

\begin{proof}[Proof of Theorem~\ref{CQ}]
Write $L=(\Z^d)^{k-1}$ by completing each tuple with its negative
sum. By the cone construction in the proof of
\mbox{Theorem~12.1~\cite{companion1}}, there are a nonempty finite list
$A\subset L$ and a form $u$ such that
\[
 u(a)<0\ (a\in A),\qquad
 \max_{a\in A}\eta(P_L a)\ge0
\]
for every $P:\Z^d\to\Z^r$ and every $\eta$. Indeed the closed set
of matrices of rank at most $r$ misses a rational full-rank direction.
The same argument works for any collection of common maps whose
pulled-back directions fail to be dense.

Give each letter a separate basis vector at every site. In degree
zero take one letter with coefficient one and $R-1$ letters with
coefficient $M=(\prod_{p\in S}p)^m$. In each degree $a\in A$ take
$J$ letters of coefficient one. This diagonal has the required
roof and is primitive. For a tilt $\beta$ put
$Z=J\sum_{a\in A}\exp(\beta(a)/w)$. At $p\in S$ the loss is
\[
 H_\beta-(P_p)_\beta
 =w\log\frac{R+Z}{1+(R-1)p^{-m\lambda/w}+Z}.
\]
Indeed a letter of coefficient $c$ contributes $1$ geometrically
and $|c|_p^{\lambda/w}$ locally before the exponential tilt.
For the power formula, summing the tilted exponential values of
all degree blocks gives the $n$th power of the corresponding sum
by the word expansion. Its maximum differs by at most a polynomial
factor, proving the expression. At other primes the loss vanishes.

The full supremum occurs in the limit $\beta=t u$ as $t\to\infty$.
The same value is achieved at mean zero. To see this, the tilt
formula for either price tends to the price of the zero block,
so \eqref{eq:dual} bounds the profile there from above by this
value. The block itself supplies the reverse bound. First choose
$R$ with $w\log R>B$, then $m$ large enough to make all those
losses greater than $B$. For a pulled-back tilt one has $Z\ge J$,
so each such loss is bounded by
\[
 w\log(1+(R-1)/(1+J))\le w(R-1)/(1+J).
\]
Take $J>|S|w(R-1)/\epsilon$. Proposition~\ref{tilt20:duality}
proves the claim, including all projected means. The estimates
are pointwise and pass to any expectations of the given laws.
\end{proof}

\subsection{A fixed numerical example}
For three sites and $d=2$ take the six matrices
$u e_i^{\mathsf t}$ with $u_i=1$ and the other entry in
$\{-1,0,1\}$. The negative trace exposes zero. Under every
integer row projection there is a nonempty zero word, as in
\mbox{Theorem~12.3~\cite{companion1}}. Thus the largest projected
weight is nonnegative. With $w=\lambda=1$, $S=\{2,3\}$,
$R=1024$, $m=20$, $J=10^6$ the full loss at zero is greater
than $6.92$ at each prime, since
$10\log2-1023/2^{20}>6.92$. Every rank-one regrading gives
total loss below $0.002046$, even allowing a different maximizing
mean at each prime.

The example compares the losses measured on a single array.
A full multivariable coefficient calculation can retain all the
degrees. The result identifies the precise limitation of restricting
the common rank, without comparing the strength of different global
height theorems.

\section{Optimal size of a diagonal with small projected losses}\label{ad21:sec}
We separate two size constraints. A support too small forces every
loss to be detected by a projection. Even with enough degrees, a
diagonal needs enough letters to dilute its loss after all degrees
are forgotten. Both obstructions can be attained together.

\subsection{The support obstruction}
Use the hypotheses of Theorem~\ref{ad21:CY}, with $w,\lambda>0$,
$0\le r<\min(d,k-1)$, $s=|S|$ and $B\ge\epsilon>0$.
We use nonzero integral coefficients on disjoint diagonal letters.
Zero roof here requires coordinate maximum one in each occupied
block at each finite prime, as in Theorem~\ref{CQ}. Put
$h=r+1$ and $q=h(h+1)/2$. Represent a balanced degree by its
first $k-1$ columns in $\Z^d$, using the entrywise dual pairing.

\begin{lem}[Detection on small supports]\label{ad21:support}
For a tensor with the indicated block normalization whose support
has affine dimension less than $q$, the supremum of the largest
loss over all common regradings to $\Z^r$ is the full largest
loss at each prime. In particular Theorem~\ref{CQ} requires at
least $q+1$ degrees.
\end{lem}
\begin{proof}
By Proposition~\ref{tilt20:duality} it suffices to approximate each
tilt on the differences of occupied degrees. A common additive
constant on the support shifts both tilted prices equally.
The affine space of matrices taking prescribed tilt values on
a basis of the differences has codimension less than $q$. By the
real affine lower-rank bound \cite{ad21:Mesh,ad21:Paz} it contains
a matrix of rank at most $r$. Indeed put a matrix of least rank
$u$ in the space into the form with a leading identity block and
zeros elsewhere by row and column operations. If $u\ge h$, the
direction space meets the symmetric matrices on this block in a
nonzero element by dimension. Its nonzero real eigenvalue allows
one to subtract a multiple and lower the rank. Finally, approximate
a rank factorization by rational factors and clear denominators in
the factor defining the common regrading. Continuity gives the
claim. A loss greater than $B$ at even one prime would therefore
contradict the required projected bound.
\end{proof}

\subsection{The ordinary measurement and the letter count}
Write $E=\exp(B/w)$, $R=\lfloor E\rfloor+1$, $c=1-1/E$, and
$\alpha_p=p^{-\lambda/w}$. Define
\[
 d_p=\min\left\{\sum_{j=1}^R(1-\alpha_p^{n_j}):
   n_1=0,\ n_j\in\Z_{\ge0},\
                 \sum_{j=1}^R(1-\alpha_p^{n_j})>Rc\right\}.
\]
This is the least mass removed at the prime $p$ in an $R$-letter
block whose own logarithmic loss exceeds $B$. We first check that
allowing a longer block cannot lower this cost.

\begin{lem}[Local minimum across all block sizes]\label{ad21:local}
The minimum defining $d_p$ is attained. If a block of $u$ letters
has at least one unit at $p$ and its removed mass exceeds $uc$,
then $u\ge R$ and the removed mass is at least $d_p$.
\end{lem}
\begin{proof}
The required mass is at most $u-1$, so $u>E$. For $u=R$ the
inequality $Rc<R-1$ gives feasibility by taking all noninitial
exponents sufficiently large. In a minimizing sequence pass to a
subsequence in which each exponent is constant or tends to infinity.
If any exponent tends to infinity, the corresponding finite
sums are eventually strictly below their limiting value, impossible
for an infimum. Thus the minimum occurs.

Suppose first that $E\ge2$ and $u\ge R+1$. Then $R+1\le2E$, so
$(R+1)c\ge R-1\ge d_p$. For $1<E<2$ we have $R=2$ and $2c<1$.
Put $\delta_j=1-\alpha_p^j$ and choose $j\ge0$ with
$\delta_j\le2c<\delta_{j+1}$. Then $d_p=\delta_{j+1}$.
If any letter removes more than $2c$, we are done. Otherwise
$j=0$ is impossible. For $j=1$, at least two letters remove
$\delta_1$, giving more than $\delta_2$. For $j\ge2$, decreasing
successive increments give
$\delta_{j+1}\le(1+1/j)\delta_j\le3c$.
This proves the assertion for all $u\ge3$.
\end{proof}

The minimum can also be evaluated by a finite search with exact
real comparisons. Maximize $\sum_{j=2}^R\alpha_p^{n_j}$ strictly
below $R/E-1$ with exponents in nondecreasing order. At each
stage, for $u$ remaining terms and a positive remaining bound,
some common sufficiently large exponent gives a feasible sum
$y>0$. The first remaining exponent $n$ of an optimal list has
$u\alpha_p^n\ge y$. This leaves finitely many choices. Continue
with each feasible smaller problem. This description concerns
exact comparisons and assumes no uniform decision procedure
for equality of unspecified real inputs.

\begin{thm}[Exact minimum number of letters]\label{ad21:exact}
The minimum in Theorem~\ref{ad21:CY} is
\begin{equation}\label{ad21:min}
 L_*=\min\left\{L\in\Z:\ L\ge R+q,\quad
               -w\sum_{p\in S}\log(1-d_p/L)<\epsilon\right\}.
\end{equation}
The minimum is attained on $q+1$ degrees with the simultaneous
loss at an exposed vertex.
\end{thm}
\begin{proof}
For each occupied degree $a$ let $u_a$ denote its number of letters
and $\Delta_{a,p}$ the sum of $1-|z|_p^{\lambda/w}$ over the
coefficients $z$ at $a$. At tilt $\beta$ the difference of prices is
\[
 w\log\frac{\sum_a u_a\exp(\beta(a)/w)}
                 {\sum_a(u_a-\Delta_{a,p})\exp(\beta(a)/w)}
\]
by the diagonal computation in Section~\ref{tilt20:sec}.
If a mean has defect greater than $B$, the same is true of some
tilt by Proposition~\ref{tilt20:duality}. At least one block then
has $\Delta_{a,p}>u_a c$. Lemma~\ref{ad21:local} gives a block
of size at least $R$ and total mass removed at least $d_p$ for
each $p\in S$. The other degrees cost at least $q$ more letters
by Lemma~\ref{ad21:support}. Taking the zero tilt, available under
every regrading, proves the lower bound \eqref{ad21:min}.

For the converse put $L=L_*$. Use $R$ letters at zero, choosing
minimizing exponents $n_{p,j}$ from Lemma~\ref{ad21:local} and
coefficient $\prod_{p\in S}p^{n_{p,j}}$ for the $j$th letter.
The first coefficient is one. Put the remaining letters, with
coefficient one, in $q$ groups of positive sizes $m_i$ with
$\sum_i m_i=L-R$. Work on the leading $h$ by $h$ degree block.
Choose integral traceless symmetric matrices $C_1,\ldots,C_q$
spanning that space with $\sum_i m_iC_i=0$.
For instance multiply the members of an integral basis by $m_q$
and take $C_q$ to be the negative of their weighted sum divided
by $m_q$. For $q=1$ take $C_1=0$.
Use degrees $a_i=I_h+tC_i$ for integer $t>0$. These are distinct
and the negative trace exposes zero. Thus at mean zero the loss is
$-w\log(1-d_p/R)>B$ simultaneously for all $p\in S$.

For a pulled-back tilt let $Y$ be its leading block divided by $w$,
of rank at most $r$. We show that, uniformly in $Y$,
\[
 Z_t(Y)=\sum_i m_i\exp\langle Y,I_h+tC_i\rangle
                    \ \ge\ (L-R)(1-o(1))\qquad(t\to\infty).
\]
For $h=1$, $Y=0$. Otherwise write the symmetric part of $Y$ as
$Z+bI_h$ with $Z$ traceless. A unit vector in the kernel of $Y$
gives $|b|\le\|Z\|_{\rm F}$. On the traceless symmetric unit
sphere the continuous function $\max_i\langle Z,C_i\rangle$ has
positive minimum $\gamma$, since the $C_i$ span and their weighted
sum vanishes with all weights positive.
If $\|Z\|_{\rm F}\le t^{-1/2}$, Jensen's inequality gives
$Z_t(Y)\ge(L-R)e^{-h/\sqrt t}$. Otherwise its largest summand
is at least $\exp((t\gamma-h)/\sqrt t)$ for large $t$.
This proves the uniform inequality.

The projected tilted loss is $-w\log(1-d_p/(R+Z_t(Y)))$.
The strict margin in \eqref{ad21:min} therefore works for all
sufficiently large $t$, even with a separate maximizing tilt at
each prime. All other primes have zero loss.
Proposition~\ref{tilt20:duality} completes the proof.
\end{proof}

Writing $\theta=1-\exp(-\epsilon/(sw))$, we obtain
\[
 \frac{E-1}{\theta}<L_*\le
 \max\left\{R+q,\left\lfloor\frac{R-1}{\theta}\right\rfloor+1\right\}.
\]
Indeed $E-1<Rc<d_p\le R-1$. These estimates prove the stated
uniform asymptotic. They also make the dependence on the number
of prescribed primes explicit.

An eight-letter example illustrates the exact threshold. Take
$d=2$, $k=3$, $r=1$, $S=\{2,3\}$, $w=\lambda=1$, $B=\log 2$ and
$\epsilon=\log(8/5)$. Then $R=3$. The largest sum of two
nonnegative integral inverse powers strictly below $1/2$ is
$1/4+1/8$ for base two and $1/3+1/9$ for base three, by taking
the larger term first. Thus $d_2=13/8$ and $d_3=14/9$.
The product $(1-d_2/L)(1-d_3/L)$ equals $43/72$ at seven letters
and $493/768$ at eight, on opposite sides of $5/8$. Use
coefficients $1,12,72$ at zero. For the remaining five unit
letters take $m_1=m_2=2$, $m_3=1$, $t=203$ and
\[
 C_1=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 C_2=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 C_3=-2(C_1+C_2).
\]
Indeed for $\rk Y\le1$ put $u_i=\langle Y,C_i\rangle$,
$U=\max_i u_i\ge0$. Then $-3U/2\le u_1,u_2\le U$, and the
zero determinant gives $(\operatorname{tr}Y)^2\le u_1^2+u_2^2$.
Thus $|\operatorname{tr}Y|\le3U$. If $U\le1/100$, Jensen gives
$Z_t\ge5e^{-3/100}\ge4.85$. Otherwise $Z_t\ge e^{200U}>5$.
At $L=7.85$ the same product is $94039/147894>5/8$, so this
choice of $t$ suffices for all projected tilts and means.

\subsection{Loss in the relative interior with all vertices exact}
A separate example is needed if all vertices must have zero
defect. In this version even the set of occupied degrees can
be held fixed as the separation increases.

\begin{thm}[Minimum with defect-free vertices]\label{ad21:interior}
The minimum support size with this extra condition is $q+2$.
The example works with a fixed simplex and its barycenter, with
zero loss at every boundary point relative to that simplex.
\end{thm}
\begin{proof}
With at most $q+1$ occupied degrees, Lemma~\ref{ad21:support}
leaves only the case of $q+1$ affinely independent points.
Here every degree is a vertex. The loss at that vertex is the
loss on its block by exposure. If it vanishes, all coefficients
there are units at that prime. Applying this argument to all
vertices rules out a positive local loss anywhere.

In the symmetric $h$ by $h$ block take a basis $a_1,\ldots,a_q$
of integral matrices spanning the real symmetric space and put
$a_{q+1}=-\sum_{i=1}^q a_i$. Use these degrees and zero.
Let $v(a)=\operatorname{tr}(a)$ on the block. There exists a
constant $\eta>0$ such that every real matrix $Y$ of rank at most
$r$ satisfies
\[
               \max_i\{\langle Y,a_i\rangle-v(a_i)\}\ge\eta .
\]
Indeed the symmetric part of $Y$ differs from $I_h$ in Frobenius
norm by at least one, on evaluating on a unit kernel vector.
For any nonzero symmetric difference the maximum is positive
by spanning and the zero sum. Compactness on the unit sphere
gives the uniform bound.

Choose an integer $J>\max_i |v(a_i)|+1$ and a positive integer $t$.
At $a_i$ take $2^{t(J-v(a_i))}$ copies of coefficient one.
At zero take $R_t=2^{tJ+\lfloor t\eta/2\rfloor}$ letters, one
of coefficient one and the others of coefficient
$(\prod_{p\in S}p)^{m_t}$. Choose $m_t$ large enough that their
combined local mass at each prescribed prime is at most one.
The full tilt $w t(\log2)v$ gives exactly $2^{tJ}$ at each vertex.
Both tilted sums have mean zero since $\sum_i a_i=0$. Thus their
logarithmic difference equals the defect at mean zero by
\eqref{eq:dual}, because the gradient there with respect to the
tilt vanishes for each log sum. The defect is at least
\[
             w\log\frac{R_t+(q+1)2^{tJ}}{2+(q+1)2^{tJ}},
\]
which tends to infinity. Each proper face contains only unit
letters. To compute the prices there, add a large positive multiple
of an exposing functional to any tilt and subtract its value at the
prescribed mean. In the limit only the face remains, giving the
upper bound by the face price. Keeping just the face terms gives
the lower bound in the infimum. Hence all relative boundary
defects vanish.

For a pulled-back tilt take $Y$ to be its leading block divided by
$wt\log2$. At least one vertex contributes at least $2^{t(J+\eta)}$.
The tilted loss is at most $wR_t/2^{t(J+\eta)}$ at each prescribed
prime, and vanishes at all others. The sum tends to zero uniformly.
Apply Proposition~\ref{tilt20:duality}. This completes the proof
of Theorem~\ref{ad21:CY}.
\end{proof}

\subsection{One regrading shared by several places}
There is another threshold when one must choose the same projection
for all primes. Take $s=|S|\ge1$, $m=k-1$, $0\le r\le d$, and the
block normalization of Proposition~\ref{tilt20:duality}. Fix one
realization of the price at each prime with a common geometric price,
assuming local domination \eqref{eq:localdom} and the usual sum,
product, projection and scalar rules as in Section~\ref{tilt20:sec}.
Define
\[
 D^{\rm sep}=\sum_{p\in S}\sup_x(\Hh(x)-\Pp_p(x)),\qquad
 D^{\rm com}=\sup_x\sum_{p\in S}(\Hh(x)-\Pp_p(x)).
\]
For either quantity put a subscript $r$ on it to denote its supremum
after a single common change to $\Z^r$.

\begin{thm}[Simultaneous rank requirement]\label{ad21:joint}
For each of the two quantities the least $r$ guaranteeing equality
with its full value for every tensor is $\min(d,sm)$. Moreover
\[
 D^{\rm sep}_r\ \ge\
 \begin{cases}
 D^{\rm sep}, & r=d,\\
 \min(1,\lfloor r/m\rfloor/s)\,D^{\rm sep}, & r<d,
 \end{cases}
\]
and the coefficient is best possible, even for integral diagonals.
\end{thm}
\begin{proof}
Write $L_p(\beta)=(P_p)_\beta(T)$ for the tilted local price and
$G(\beta)=H_\beta(T)$. For the common mean, \eqref{eq:dual} gives
\[
 D^{\rm com}=\sup_{(\beta_p)}
 \left\{sG\left(s^{-1}\sum_p\beta_p\right)-\sum_p L_p(\beta_p)\right\}.
\]
Indeed write each negative local profile as a supremum and take
the supremum over $x$ inside. For separate means replace the
first term by $\sum_p G(\beta_p)$. The projection argument of
Proposition~\ref{tilt20:duality} restricts each tilt to the same
pullback space. The closure of the resulting tuples consists of
those for which the $d$ by $sm$ matrix of concatenated tilts has
rank at most $r$, by rational approximation of a rank factorization.
Continuity proves equality at the asserted threshold.
For separate means choose the $\min(s,\lfloor r/m\rfloor)$ largest
losses. Their nearly optimal tilts fit in this rank budget, setting
the other tilts to zero. The latter losses are nonnegative by local
domination. This proves the inequality.

To see its sharpness below threshold, take $s$ integral $d$ by $m$
matrices $V_p$ whose concatenation has every set of at most $d$
columns independent, using distinct Vandermonde columns. Put
$j=\lfloor r/m\rfloor<s$. No space of dimension at most $r$
contains all the columns of any $j+1$ of the matrices. By
compactness of the Grassmannian there is a common $\delta>0$ such
that at most $j$ matrices have all their columns at distance
less than $\delta$ from any one such space.

Use the interior construction of Theorem~\ref{ad21:interior}
separately for each prime $p$, now with a simplex spanning the
whole matrix space. Take the coordinate basis and its negative
sum. In the construction use $v(a)=\langle V_p,a\rangle$.
The positive minimum on the unit sphere of the maximum over the
simplex vertices, multiplied by $\delta$, gives a common $\eta>0$.
Take $J$ large enough for all $p$, and take the product of these
graded diagonals. Only the factor for $p$ contributes a tilted
difference at $p$, by the product formula for diagonal sums.
At that prime the full largest loss is
$w\lfloor t\eta/2\rfloor\log2+O(1)$.
Indeed the centered tilt gives this lower bound and the vertex sum
at any tilt is at least its centered value by the arithmetic and
geometric mean inequality. If any column of $V_p$ has distance at
least $\delta$ from the common space, the final estimate in the
interior construction makes the entire projected loss $o(1)$,
uniformly. At most $j$ full-sized losses remain. Division by
$D^{\rm sep}$ and passage to the limit prove optimality.

It remains to show necessity for the common mean, for which the
maximizing tilts in different factors cannot simply be prescribed.
We give a separate construction. Choose a set of $\min(d,sm)$
distinct pairs $(p,a)$ with $p\in S$, $1\le a\le m$, and assign
each to a different row $i$ of the degree matrix. Mark entry
$(i,a)$ with $p$. Each marked row has just one mark. Take a
product over all $dm$ coordinates. The factor for a coordinate
has letters at $-1,0,1$ along that axis with multiplicities
$4,12,4$. We first calculate with limiting local masses, then
realize them to arbitrary accuracy with integral coefficients.
At a coordinate marked $p$, use local masses $4,2,1$ at $p$ and
$4,4,4$ at every other prescribed prime. At unmarked coordinates
use $4,4,4$ everywhere. These masses are limits as $n\to\infty$.
Take all four negative letters to be units. On the positive side
use one unit and three copies of $p^n$ for a mark $p$, or four
units when unmarked. At zero take eight copies of
$(\prod_{\ell\in S}\ell)^n$. Of the remaining four take two units
and two copies of $p^n$ at a mark $p$, or four units otherwise.
Every degree has a unit, also in the product.

Divide the prices and tilts by $w$. For a partition sum
$e^{-z}+\gamma+e^z$ the minimizing tilt at mean $x\in(-1,1)$ is
\[
 b_\gamma(x)=\operatorname{arctanh} x+
 \operatorname{arsinh}\!\left(\frac{\gamma x}{2\sqrt{1-x^2}}\right).
\]
This follows by solving $x=2\sinh z/(\gamma+2\cosh z)$.
The derivative of its mean profile is $-b_\gamma(x)$.
The geometric parameter is $\gamma=3$. All local parameters are
$\gamma=1$, with minimizing tilt $b_1(x)$ except for the marked
prime at a marked coordinate, where it is $b_1(x)+\log2$ since
$4e^{-z}+2+e^z=2(2\cosh(z-\log2)+1)$.
The difference $b_3-b_1$ increases strictly from $-\log3$ to
$\log3$, as follows by differentiating the difference of the
two inverse hyperbolic sines. The common objective therefore has
a unique maximizing mean. It is zero on unmarked coordinates
and the same $x_*>0$ at every mark, determined by
$(b_3-b_1)(x_*)=(\log2)/s$.

The concatenated optimal local tilts have full possible rank.
For each $a$, the marked rows assigned to that column, restricted
to the columns $(p,a)$, are distinct rows of the invertible matrix
\[
               (\log2)I_s+b_1(x_*)\mathbf1\mathbf1^{\mathsf t},
\]
where $\mathbf1$ is the all-ones column. They vanish on the other
column groups. The unique optimum cannot even be approached at
lower rank. Indeed for a maximizing sequence of tilt tuples choose
means attaining the geometric supremum in the common formula.
The common objective at those means tends to its maximum, and
all nonnegative local duality gaps tend to zero. By continuity
of the profiles on the closed cube, the means tend to the unique
interior optimizer. The tilts then remain bounded, since the
logarithmic sums minus the mean pairings grow at least linearly
in the absolute values of the tilts on any compact interior box.
A convergent subsequence gives the unique optimal local tilts,
contradicting closedness of the lower-rank set.

Finally the positive coefficients of the limiting partition sums
are approached with relative errors tending to zero. Their logs
therefore converge uniformly in all tilts, and both suprema in
the strict gap converge. A sufficiently large finite $n$ proves
necessity with genuine integral diagonals.
\end{proof}

\section{A correction using whole blocks of columns}\label{ade26:sec}

In Theorem~\ref{half:face} an order separates the letters of
the core as well as the edge labels. We now separate only the
incident labels. The resulting diagonal blocks are matrices on
the core. At finite places one can undo each matrix at the
cost of its smallest absolute elementary divisor. At infinity
one can retain the exact norm of the transformed core. The
method applies to dense supports, and it preserves any known
saving on the original core for the prescribed law.

\subsection{The contribution of a neutral tensor}

Keep the hypotheses on the law and edges of
Theorem~\ref{ade26:main}. Let $X$ be an arbitrary nonzero
neutral tensor with local dimensions $D_i$. Set
$T=(\otimes_i g_i)(X\bp R)$ for the independent edge product
$R$ and degree-preserving injections $g_i$. Write $w=W(S)$,
$w_e=W(e)$, and take the optimizing distributions $t_e$ of
Theorem~\ref{F} for $q$. For a full edge assignment $z$, write
$x_i(z)$ for its tuple of incident labels at $i$. Put
$\pi(z)=\prod_e t_e(z_e)$ and
$\mu_i(x)=\prod_{e\ni i}t_e(x_e)$.

Within each degree put the columns of $g_i$ in blocks of $D_i$
columns, one per incident tuple $x$, using the order of
Lemma~\ref{l:order}. Within a block take any fixed ordering
of the core basis. Apply the row operations of
Theorem~\ref{F} at each place or embedding $\nu$. Denote by
$R^\nu_{i,x}$ the invertible square diagonal block for $x$.
At a finite place set
\[
 b^v_{i,x}=-\log m_v((R^v_{i,x})^{-1}),\qquad
 B_v=\sum_{i,x}\mu_i(x)b^v_{i,x}.
\]
At an embedding define
\[
 B_\sigma=\sum_z\pi(z)\log
 \frac{\|(\otimes_i R^\sigma_{i,x_i(z)})\sigma X\|_{\rm F}}
      {\|\sigma X\|_{\rm F}},\qquad
 B=\frac1d\sum_\sigma B_\sigma+
                    \sum_{v\nmid\infty}n_v B_v.
\]
Outside finitely many places all matrices $g_i$ are integral
with integral left inverses. Their triangular forms there have
unit pivots, so all $b^v_{i,x}$ vanish.

\begin{thm}[Retention of the core saving]\label{ade26:keep}
Define the ordinary saving
\[
 C_X=h_\infty(X)-\lambda^{-1}
       \sum_{v\nmid\infty}n_v\E_v[H(X)-P_v(X)] .
\]
It is nonnegative by Hypothesis~\ref{hyp:atg} and scalar
invariance. Then
\begin{equation}\label{ade26:bound}
 0\le\mathfrak D_T(q)\le
 \lambda\left(\Bb_T(q)-\tfrac12\sum_e s(t_e)-B-C_X\right).
\end{equation}
Consequently the half correction holds if
\[
        \sum_e(w-w_e)s(t_e)+2w(B+C_X)\ge H(X).
\]
One may always substitute zero for $C_X$ in this sufficient
test. In particular, if the core itself has the half correction
for the prescribed law, $B\ge0$ suffices regardless of the
edge entropies.
\end{thm}

\begin{proof}
Before the injections the neutral factor adds $H(X)$ to the
geometric edge profile. The graded left inverses over the field
give
$\Hh_T(q)=H(X)+\sum_e w_e s(t_e)$.
Choose length-$n$ edge counts converging to the prescribed
distributions as in Lemma~\ref{l:edge}. Write $t_{e,n}$ for the
frequencies, $M_{e,n}$ for the multinomial counts and $q_n$
for the resulting normalized degree. Append $n$ as an index to
$\pi,\mu_i,B_\nu$ when computed with these frequencies.

Triangularize in each degree and project the block of this
degree in the power to rows having the chosen edge counts at
each site, keeping all the core rows. The sum of the edge codes
on any input is constant. It has this value on the chosen
outputs, since the counts match at the ends of each edge.
A change to an earlier block would strictly decrease a code
and no code can increase. Thus only diagonal blocks act.
After the unit phases and permutations of Lemma~\ref{l:edge}
are removed, the resulting array is the product of the core
power with the edge word diagonals, acted upon at site $i$
over the incident word $x(1),\ldots,x(n)$ by
$\bigotimes_{j=1}^n R^\nu_{i,x(j)}$. The removal of phases
commutes with the core maps because all core degrees are zero.

At $v$ choose a scalar of absolute value $\exp b^v_{i,x}$
by taking the reciprocal of a largest entry of the inverse
block. Multiplying the inverse by this scalar gives an integral
matrix. Apply their tensor products separately on the incident
words. This recovers the full core power and the word diagonals
with scalar weights on their local words. On those diagonals
permutations of the positions independently for each edge
act transitively on each incident word alphabet.
Lemma~\ref{l:average} on the diagonals gives a price lower
bound for the original degree block of
\[
 nP_v(X)+\sum_e w_e\log M_{e,n}+\lambda n B_{v,n}.
\]
Indeed the expected logarithm of a local word weight sums
the one-position means over $n$ positions. The profile limit
therefore gives
\[
 \Pp_{v,T}(q)\ge P_v(X)+\sum_e w_e s(t_e)+\lambda B_v .
\]

At infinity distinct full edge words occupy disjoint coordinate
blocks. Their squared norms add. For a uniform independent
choice of one word of the specified type on each edge, the
assignment at any fixed position has law $\pi_n$. The norm
of the transformed core power for those words is the product
of the one-position norms. By averaging their logarithms,
the logarithm of the norm of the projected block is at least
\[
 n\log\|\sigma X\|_{\rm F}+nB_{\sigma,n}
                          +\tfrac12\sum_e\log M_{e,n}.
\]
Projection cannot increase the norm. Lemma~\ref{l:norm} and
lower semicontinuity of the rate function therefore give
\[
 J_{\sigma,T}(q)\ge\log\|\sigma X\|_{\rm F}
                          +B_\sigma+\tfrac12\sum_e s(t_e).
\]
Combine the two inequalities in \eqref{eq:slack}. The only
additional finite terms have finite support, and the original
comparison after integral scaling makes the core loss summable.
This gives \eqref{ade26:bound} and the sufficient condition.
\end{proof}

\subsection{Determinants and the loss at finite places}

Let $L$ denote \eqref{eq:flagheight} with each column in the
block $x$ assigned weight $\mu_i(x)/D_i$. The order makes
$L\ge0$. Define
\begin{equation}\label{ade26:spread}
 \eta=\sum_{v\nmid\infty} n_v
 \sum_{i,x}\mu_i(x)\left(
 \frac{\log|\det R^v_{i,x}|_v}{D_i}-b^v_{i,x}\right).
\end{equation}
Each difference compares the logarithmic mean of the absolute
elementary divisors with the logarithm of their minimum and
is nonnegative. It vanishes when all the elementary divisors
in that block have the same absolute value. This includes
simultaneous scalar multiples of integral isomorphisms.

\begin{proof}[Proof of Theorem~\ref{ade26:main}]
For $U=\sigma X$ the hypothesis on site $i$ says that its
flattening $U_i$ satisfies
$U_i U_i^*=\|U\|_{\rm F}^2 I_{D_i}/D_i$.
For arbitrary invertible complex matrices $A_i$ we claim
\[
 \log\frac{\|(\otimes_i A_i)U\|_{\rm F}}{\|U\|_{\rm F}}
             \ge\sum_i D_i^{-1}\log|\det A_i|.
\]
Take singular value decompositions. The right unitary factors
preserve the scalar Gram conditions and the left ones do not
change the norm. In the resulting basis the normalized squared
coefficients of $U$ have uniform one-site marginals. Jensen's
inequality for the logarithm of the weighted sum of squared
products of singular values gives the claim.

Applying this inequality to each assignment and averaging
bounds $B_\sigma$ below by the weighted logarithmic determinants
with weights $\mu_i(x)/D_i$. The prefix calculation
\eqref{eq:allflags} at the ends of the blocks gives exactly $L$
for the global sum of these determinants, since each prefix
determinant is the product of the determinants of its diagonal
blocks. At the finite places one subtracts exactly $\eta$.
Hence $B\ge L-\eta$. An integral injection with integral
left inverse has a unit maximal minor and all its triangular
pivots are integral, hence units. Then $\eta=0$. Apply
Theorem~\ref{ade26:keep}.
\end{proof}

In particular, for a core already satisfying the half correction
and having scalar Gram matrices at every embedding, arbitrary
integrally split mixing with the independent edge labels
preserves the half correction under the stated ordering
hypotheses. Neither simultaneous optimizing letter counts for
the core nor a tight support is required. If a finite diagonal
block has unequal elementary divisors, replacing its minimum
by its geometric mean in the inverse construction would require
a nonintegral map. Formula~\eqref{ade26:spread} records precisely
the loss of that construction.

\subsection{A rectangular saving for the core on a line}

The comparison without a distinguished record in
Theorem~\ref{line15:ncrank} requires square slices. We derive
a saving for unequal end dimensions. A sparse auxiliary tensor
avoids paying the entropy of a full rectangle.

\begin{thm}[Rectangular middle slices]\label{ade26:rect}
On the three sites $-L,0,R$ of Theorem~\ref{line15:ncrank},
let the middle slices $M_i$ of $X$ have $m$ rows on the left
and $n$ columns on the right. At one complex embedding suppose
\[
      \dim\sum_i M_i V\ge(m/n)\dim V
                        \qquad(V\subseteq\C^n).
\]
Under the same prescribed line rules and local domination,
$H(X)=L\log m+R\log n$ and
\[
  \sum_{v\nmid\infty} n_v\sup_{\lambda>0}
    \frac{H(X)-P_{v,\lambda}(X)}{\lambda}
        \le h_\infty(X)-\tfrac12\log\min(m,n).
\]
Equivalently one may add the local content inside each supremum
and use $h(X)$ on the right. In particular
$C_X\ge\tfrac12\log\min(m,n)$ for the prescribed simultaneous
law of Theorem~\ref{ade26:keep} when it obeys these line rules.
\end{thm}

\begin{proof}
The dimension inequality persists on replacing every $M_i$ by
$M_i\otimes I_r$. Indeed filter the auxiliary space by the first
$j$ coordinate lines, and the input subspace by intersection
with the induced filtration. In each successive quotient the
output contains the images of the corresponding input quotient
under all $M_i$. Sum the dimension inequalities. Applying two
such amplified families in succession on different factors
multiplies the dimension ratios. Hence the condition passes to
tensor products and powers.

For a positive integer $N$ put $a=n^N$, $b=m^N$.
Partition the unit interval separately into $a$ and $b$ equal
half-open intervals. Use the matrix units $E_{ij}$ of size
$a\times b$ whose two corresponding intervals meet in positive
length, one per middle letter of an auxiliary tensor $U$.
Their number $l$ is at most $a+b-1$, by counting breakpoints.
A set of $j$ column intervals has at least $aj/b$ neighboring
rows by measure. For a subspace supported on exactly these
columns the span of its images is the full neighbor coordinate
space, and the input dimension is at most $j$. This proves
the required dimension inequality for $U$ with ratio $a/b$.

The tensor $X^{\bp N}\bp U$ has square slices of size $(mn)^N$
satisfying \eqref{line15:full}. Its geometric price is therefore
$N(L+R)\log(mn)$. Each factor has a two-wire presentation,
giving upper bounds $N(L\log m+R\log n)$ and
$L\log a+R\log b$ respectively. Their sum is the attained
price, proving equality for both factors. Scale $X$ to be
integral. Because $U$ is integral, its loss at every finite
place and scale is nonnegative. Apply
Theorem~\ref{line15:ncrank} to the product with the content
terms cancelled. Dropping the auxiliary loss and dividing by
$N$ bounds the displayed sum by
\[
 h_\infty(X)+\frac{\log l}{2N}-\tfrac12\log(mn).
\]
Here $\|U\|_{\rm F}^2=l$ at every embedding. Since
$\max(a,b)\le l\le a+b-1$, passage to the limit gives the
claim. The product formula removes the integral normalization.
\end{proof}

Scalar Gram matrices on the two ends alone imply the dimension
inequality. Indeed for the orthogonal projection onto $V$ the
sum of the squared Frobenius norms of the restricted slices is
$\|X\|_{\rm F}^2\dim V/n$. Projecting all outputs onto the sum
of their images gives the upper bound
$\|X\|_{\rm F}^2\dim(\sum_i M_iV)/m$.

For example, with scalar Gram matrices at all sites and integrally
split injections the half correction follows on the line if
\[
 \sum_e(w-w_e)s(t_e)+2wL_g(t)
  \ge L\log\frac{m}{\min(m,n)}+
          R\log\frac{n}{\min(m,n)} ,
\]
where $L_g(t)$ is the expanded flag height of
Theorem~\ref{ade26:main}. Here $L$ denotes the left distance.
This includes arbitrary mixing subject to these hypotheses,
and for $m=n$ the right hand side vanishes.

\section{The expansion filtration of an arbitrary pencil on a line}
\label{r30fxi:line}

The square pencil test in Theorem~\ref{line15:ncrank} can fail
even for a concise square tensor. We give a formula for the
geometric price without any rank hypothesis. For the arithmetic
bound, rectangular factors of opposite aspect ratios can cancel
one another. We use the price rules of that theorem, including
\eqref{eq:localdom}, at the three positions $-L,0,R$. No choice
of new local prices or global height inequality is required.

\subsection{A filtration and an exact geometric formula}

Let $X\ne0$ be an ordinary tensor over the number field $K$.
Compress its two ends to their flattening ranks by selecting
independent coordinate rows at each end. The discarded rows are
linear combinations over $K$ of those retained. This preserves $H$,
can only decrease $P_{v,\lambda}$, and does not increase any
Frobenius norm. Write $M_a:V\to U$ for the middle slices after
compression, so the right physical space is $V^*$. For
$D\subset V$ put $M(D)=\sum_a M_aD$. There is no common kernel
and $M(V)=U$.

\begin{lem}[Successive minimum expansion]\label{r30fxi:flag}
For some integer $r_*\ge1$ there are flags $0=V_0<\cdots<V_{r_*}=V$ and
$0=U_0<\cdots<U_{r_*}=U$ over $K$ with $M(V_j)=U_j$.
Put $n_j=\dim(V_j/V_{j-1})$, $m_j=\dim(U_j/U_{j-1})$.
The ratios $r_j=m_j/n_j$ are strictly increasing, and on each
successive quotient the induced family $M^{(j)}$ satisfies
\[
  \dim M^{(j)}(D)\ge r_j\dim D
\]
for every complex subspace $D$ of the corresponding source.
\end{lem}
\begin{proof}
Over an algebraic closure minimize $\dim M(D)/\dim D$ on
nonzero subspaces. The finitely many possible dimensions ensure
attainment. Let $r_1$ be this minimum. The function
$\psi(D)=\dim M(D)-r_1\dim D$ is submodular. Indeed,
$M(D+E)=M(D)+M(E)$ and $M(D\cap E)\subseteq M(D)\cap M(E)$,
while dimensions in the source satisfy the modular identity.
If $\psi(D)=\psi(E)=0$, then
$0\le\psi(D+E)+\psi(D\cap E)\le0$. Thus its zero spaces are
closed under sums, and their sum is already a finite sum since
the ambient space is finite-dimensional.
Thus the largest minimizer $V_1$ is unique and descends to $K$,
as is seen by applying Galois automorphisms to its reduced
echelon basis. Put $U_1=M(V_1)$. For any strictly larger
subspace containing $V_1$ subtract the dimensions of $U_1,V_1$
in the quotient. Its quotient ratio strictly exceeds $r_1$ by
maximality. Iteration gives the flags. A smaller ratio over
$\C$ would give a solution of the corresponding rank conditions
on a Grassmannian chart over the algebraic closure of $K$,
by the Nullstellensatz. Thus the asserted inequalities hold
over $\C$ as well.
\end{proof}

Set
\[
 w=L+R,\quad \alpha=L/w,\quad \beta=R/w,\qquad
 Z=\sum_{j=1}^{r_*}m_j^\alpha n_j^\beta,\qquad
 p_j=m_j^\alpha n_j^\beta/Z .
\]
For a probability vector $u$ put
$A(u)=s(u)+\sum_j u_j\log m_j$ and
$B(u)=s(u)+\sum_j u_j\log n_j$, using $s(u)$ for entropy.

\begin{thm}[Price of a three-site pencil]\label{r30fxi:price}
For every such tensor,
\[
             H(X)=w\log Z=L A(p)+R B(p).
\]
\end{thm}
\begin{proof}
Work in bases adapted to the flags. A nonzero entry with row
block $i$ and column block $j$ has $i\le j$. Split the $N$th
power by the empirical distributions $u,v$ of its row and
column blocks. A nonzero piece has a coupling supported on
$i\le j$. Two wires from the middle prepare the piece, of
logarithmic cost at most $N(LA(u)+RB(v))$ by the multinomial
bound on its two end dimensions. For a probability vector $u$
put $\mathcal K(u,p)=\sum_{i:u_i>0}u_i\log(u_i/p_i)$.
Using $\log p_i=\alpha\log m_i+\beta\log n_i-\log Z$ gives
\[
 \begin{aligned}
 A(u)&=\log Z+\beta\sum_i u_i\log r_i-\mathcal K(u,p),\\
 B(v)&=\log Z-\alpha\sum_i v_i\log r_i-\mathcal K(v,p).
 \end{aligned}
\]
The inequality $\log x\le x-1$ applied to $p_i/u_i$ implies
$\mathcal K(u,p)\ge0$, and similarly for $v$. Hence
\[
 \alpha A(u)+\beta B(v)
 \le \log Z+\alpha\beta\Big(\sum_i u_i\log r_i-
                                      \sum_j v_j\log r_j\Big)
 \le \log Z .
\]
The last inequality uses the coupling and increasing ratios.
Folding the polynomial number of pieces costs $O(\log(N+1))$.

For the lower bound take a common type $p^{(N)}\to p$ at
both ends. Only identical block words can survive, since the
sum of their indices agrees. Write $Y_N$ for the resulting
tensor in the adapted coordinates. Its slices are block diagonal
with one block for each such word, with end dimensions in total
\[
 a_N=\binom{N}{Np^{(N)}}\prod_j m_j^{Np_j^{(N)}},
 \qquad b_N=\binom{N}{Np^{(N)}}\prod_j n_j^{Np_j^{(N)}} .
\]
Each diagonal family has expansion at least $a_N/b_N$ by the
tensor product argument of Theorem~\ref{ade26:rect}. The same
holds on the whole sum even though the middle letters are shared.
Filter the source by successive word summands, intersect a test
subspace with this filtration, and pass to each quotient. Its
image there lies in the corresponding quotient of the image
filtration and has at least the indicated dimension ratio.
Adding proves the claim. Thus
$H(Y_N)=L\log a_N+R\log b_N$ by
Theorem~\ref{ade26:rect}. Divide by $N$ and use the
multinomial limit.
\end{proof}

\subsection{Tracking rational flags at all places}

We record a determinant estimate allowing different changes of
basis at different places. This is needed because bases adapted
to the rational flags need not be orthonormal or integral.

\begin{lem}[Local changes on two ends]\label{r30fxi:local}
Let $Y$ have end sizes $a,b$ and expansion at least $a/b$.
For each finite place in a finite list $F$ and each embedding
$\nu=\sigma$, change the two physical ends by invertible
matrices $C_\nu,D_\nu$ over the corresponding field, writing
$Y_\nu$ for the result and
\[
 d_\nu=a^{-1}\log|\det C_\nu|_\nu+
                   b^{-1}\log|\det D_\nu|_\nu .
\]
At finite places use matrices over $K$ and write $Y_v$ for
the changed tensor there. Assume $Y$ integral away from $F$.
For arbitrary $\lambda_v>0$ one has
\begin{align*}
 \sum_{v\in F} n_v\frac{H(Y)-P_{v,\lambda_v}(Y_v)}{\lambda_v}
 &\le \frac1d\sum_\sigma(\log\|Y_\sigma\|_{\rm F}-d_\sigma)
       -\sum_{v\in F} n_v d_v
       -\frac12\log\frac{ab}{a+b-1}.
\end{align*}
\end{lem}
\begin{proof}
Use the interval construction of Theorem~\ref{ade26:rect}
once, with end sizes $b,a$, to get an integral auxiliary $U'$
with $l\le a+b-1$ nonzero unit entries and expansion $b/a$.
Thus $Y\bp U'$ is square of full expansion, and
$H(Y)+H(U')=w\log(ab)$. Apply Lemma~\ref{line15:perm}
to this rational product. The resulting matrices $E_h$ have
size $t=abh$, rank $k=t-o(t)$ and a nonzero $K$-valued
minor $\delta_h$ of size $k$, integral away from $F$.
Changing the ends gives $E_{h,\nu}$ by multiplying on the left
and right by the corresponding amplified matrices (with a
transpose on the right). Their determinant logarithms sum to
$t d_\nu$.

Let $M_{h,\nu}$ be the operator norm of
$\bigwedge^k E_{h,\nu}$, with the maximum coordinate norm at
finite places and the Euclidean norm at infinity. We have
\[
 \frac1k\log M_{h,\nu}\ge
       \frac1k\log|\delta_h|_\nu+d_\nu-o(1).
\]
Indeed, recover $E_h$ by the two inverse matrices. The log
norm of the $k$th exterior power of each inverse is at most its
log absolute determinant plus $O_\nu(t-k)$ by complementary
minors, or by the singular values at infinity. The constants are
uniform in $h$ because these are repeated copies of fixed
matrices. At a finite place $M_{h,v}$ is the largest minor norm.
The contraction and Smith argument of
Theorem~\ref{line15:ncrank}, using
$P_{v,\lambda_v}(U')\le H(U')$, now gives
\[
 \frac{H(Y)-P_{v,\lambda_v}(Y_v)}{\lambda_v}
 \le \frac{w}{\lambda_v}\log(t/k)-\frac1k\log M_{h,v}.
\]
At infinity the product of the largest $k$ singular values
is at most $(\|E_{h,\sigma}\|_{\rm F}/\sqrt{k})^k$, where
$\|E_{h,\sigma}\|_{\rm F}^2=hl\|Y_\sigma\|_{\rm F}^2$
by disjoint permutation supports. Sum the bounds, use the
product formula on $\delta_h$ and let $h$ tend to infinity
with $F$ and the scales fixed. This gives the claim.
\end{proof}

Both endpoint types enter the correction. Keeping their contributions together avoids incompatible local choices.

\begin{thm}[A simultaneous correction from both endpoint types]
\label{r30fxi:correction}
At each embedding use the compressed tensor and take orthonormal
coordinates adapted to the row flag and the reversed annihilator
flag at the right end. For clarity the denominator of the following
normalization uses the tensor before compression.
Let $q_{\sigma,j}$ be the squared Frobenius norm in the
$j,j$ block divided by $\|\sigma X\|_{\rm F}^2$ of the original
tensor. These positive numbers sum to at most one. Put
$D_\sigma=\sum_j p_j\log(p_j/q_{\sigma,j})\ge0$.
For the prescribed line prices,
\begin{align*}
 \sum_{v\nmid\infty} n_v\sup_{\lambda>0}
  \left(\frac{H(X)-P_{v,\lambda}(X)}{\lambda}+\log m_v(X)\right)
 \le h(X)-\tfrac12\min\{A(p),B(p)\}
                   -\frac1{2d}\sum_\sigma D_\sigma .
\end{align*}
In particular the half correction holds whenever
$\sum_j p_j\log(m_j/n_j)=0$. More generally it suffices that
the average of $D_\sigma$ cover the difference
$\log Z-\min\{A(p),B(p)\}$.
\end{thm}
\begin{proof}
Scale $X$ to be integral and first omit the content terms.
Choose fixed rational physical bases adapted to the two flags,
with the order reversed on the right, so the column blocks
there come in the order $r_*,\ldots,1$. Triangularize the two
basis matrices by integral invertible row operations at each
finite place and by unitary operations at each embedding as
in Theorem~\ref{F}. In the original indexing, the row changes
can only decrease the row block index and the column changes
can only increase the column block index. Thus projection onto
the common type in Theorem~\ref{r30fxi:price} keeps exactly
$Y_N$ acted on by the two block diagonal changes, tensorized
along each word. Denote the result by $Y_{N,\nu}$.
The initial coordinate compression and this projection are
allowed integral restrictions at $v$.

Let $C_{\nu,j},D_{\nu,j}$ denote the one-copy diagonal changes.
The normalized determinant sum in Lemma~\ref{r30fxi:local}
divided by $N$ is
\[
 \sum_j p_j^{(N)}
 \left(\frac{\log|\det C_{\nu,j}|_\nu}{m_j}+
       \frac{\log|\det D_{\nu,j}|_\nu}{n_j}\right).
\]
Indeed each word has the same multiplicities and block dimensions.
Outside a fixed finite set of finite places the determinants
are units and $Y_N$ is integral for all $N$. At the limit
the global weighted sum of these expressions is nonnegative
by the prefix-minor formula \eqref{eq:allflags}. In fact
$p_j/m_j=Z^{-1}r_j^{-\beta}$ decreases in the row order and
$p_j/n_j=Z^{-1}r_j^\alpha$ decreases in the reversed column
order. Only prefixes ending at block boundaries enter.

At an embedding, orthogonality of the word blocks gives exactly
\[
 \|Y_{N,\sigma}\|_{\rm F}^2=
 \|\sigma X\|_{\rm F}^{2N}\binom N{Np^{(N)}}
               \prod_j q_{\sigma,j}^{Np_j^{(N)}} .
\]
Apply Lemma~\ref{r30fxi:local} to $Y_N$ with any fixed finite
list containing the exceptional places above. Use
$P_{v,\lambda_v}(Y_{N,v})\le N P_{v,\lambda_v}(X)$,
divide by $N$ and take the limit. The price term tends to
$H(X)$, the norm correction to $-D_\sigma/2$, and
$N^{-1}\log(a_N b_N/(a_N+b_N-1))$ to
$\min\{A(p),B(p)\}$. Drop the nonnegative flag height from
the saving. Local domination makes the uncorrected losses of
integral $X$ nonnegative. For each finite list containing the
exceptional places the bound holds for every independent choice
of positive scales. The supremum of this finite sum is therefore
the sum of the suprema. Enlarging the list exhausts all places
by monotone convergence. The content terms $n_v\log m_v(X)$
are supported on a finite set and add to $h(X)-h_\infty(X)$.
Replacing $X$ by a scalar multiple adds opposite logarithmic
terms in each local summand and preserves the global height by
the product formula. This restores the original scale.
Finally $A(p)-B(p)=\sum_jp_j\log(m_j/n_j)$ and
$\log Z=\alpha A(p)+\beta B(p)$. Thus at balance both endpoint
entropies are $\log Z$, while away from balance the stated
average of the $D_\sigma$ supplies the missing amount.
\end{proof}

A singular pencil illustrates the role of the two balanced quotients.

\begin{ex}[A singular square pencil with balanced quotients]
Take $L=R$ and two middle slices
$E_{11}+E_{23}$ and $E_{12}+E_{33}$ of size three.
The first two input coordinates map into one row. The two
successive families have sizes $1\times2$ and $2\times1$
and meet their expansion bounds, giving $p=(1/2,1/2)$.
Indeed a subspace projecting nontrivially to the last input
coordinate has image projecting onto the last two rows.
Every scalar combination is singular and the full square
expansion condition fails. Nevertheless
$H(X)=w\log(2\sqrt2)$ and the full half correction holds,
also after arbitrary invertible rational changes at the three
sites, since they preserve the expansion data. The same proof
works with larger blocks and any number of slopes. For general
imbalanced slopes the minimum in the bound can be strictly
smaller than $\log Z$. The proof does not give the half
correction for arbitrary planar placements.
\end{ex}

\section{Limitations and open problems}\label{s:open}

The sufficient test in Section~\ref{new:half} depends on the
maximizing counts and the order chosen for the flags. Can this
dependence be removed for arbitrary supports while retaining
the prescribed laws? The following questions distinguish that
problem from the choice of prices and from finite precision.

\subsection{Arithmetic bounds beyond rectangular kernels}
Fix a simultaneous law as in Hypothesis~\ref{hyp:atg} on all
placements, with the designated diagonal normalizations. Does
every nonzero placed graded tensor satisfy
\[
 \mathfrak D_T(q)\le\lambda\bigl(\Bb_T(q)-\Hh_T(q)/(2W(S))\bigr)
 \qquad(q\in Q_T)
\]
for that same law? A quotient can decrease both
the local and geometric prices. Theorem~\ref{t:qbound} controls the
difference when the missing rectangle supplies disjoint index sets
and its numerical criterion holds. The rank-two case in Section~\ref{new:half} uses an additional entropy test.
In Theorem~\ref{G} the contribution $|B|m_g$ also prevents taking all
primes at fixed positive margin. Theorem~\ref{pl14:main} removes the kernel restriction for a
choice of prices on one triangle under \eqref{pl14:CY}. It does
not require these prices to be the prescribed ones.

\subsection{Precision at finite places}
As Section~\ref{s:witt} illustrates, an integral comparison must specify the lattice at every relevant
place. Over a discrete valuation ring with uniformizer $\pi$, reduction
modulo $\pi^m$ does not distinguish the matrices
$\operatorname{diag}(1,\pi^m)$ and $\operatorname{diag}(1,\pi^{m+1})$.
Their prices in Theorem~\ref{D}(i) differ by strict monotonicity of
the logarithm. This obstruction also applies to truncations of the
Witt ring of a finite field with $\pi=p$. Thus any recovery from such
truncations needs a precision estimate or control of the omitted
elementary divisors. We do not infer a Diophantine height inequality
from congruence transport. For which families of lattices can
one bound the missing elementary divisors uniformly from the
given family data before computing the individual ranks?

\section{Code and reproducibility}\label{s:code}
Zenodo hosts the software and reference outputs
\cite{zen32b}. The persistent identifier is
\href{https://doi.org/10.5281/zenodo.25852265}{10.5281/zenodo.25852265}.
The file \path{programs.csv} maps each article to its programs.
The exhaustive test over the integers modulo four is in \path{origin/checks}. The injection data and their generator are in \path{origin/applications}.

\subsection{A complete binary-format Witt test}\label{s:wittcheck7}
The distinction between unknown and vanishing divisors in
Theorem~\ref{t:decide7} can be tested without a field decision
procedure at small dimensions. We use $\Z_2$ with $w=\lambda=1$
and enumerate all $4^8=65\,536$ arrays of format $2\times2\times2$
modulo four. All three one-site cuts are included. The enumeration
checks the two elementary divisor valuations capped at two, with a
zero divisor also recorded as two. It does not discard even arrays.

For each $2\times4$ matrix the first calculation removes the common
factor of two when there is no unit and the matrix is nonzero
modulo four. On the primitive matrix the least valuation of a
two-row minor gives the second valuation by Lemma~\ref{l:smith}.
After division by two only the parity of these minors is needed,
since one is added back to both valuations before capping. The other
calculation selects a unit pivot if one exists, or an entry equal
to two otherwise, and clears its column and row directly in
$\Z/4\Z$. In the latter case every entry is a multiple of two, so
the clearing uses integral row and column additions. The remaining
row gives the second pivot. Both methods return $(2,2)$ for the
zero matrix. The following counts agree entry by entry in
\texttt{witt7.py}.
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
Capped pair & $(0,0)$ & $(0,1)$ & $(0,2)$ & $(1,1)$ & $(1,2)$ & $(2,2)$\\
\midrule
Matrices & $161\,280$ & $30\,240$ & $4\,320$ & $630$ & $135$ & $3$\\
\bottomrule
\end{tabular}
\end{center}
Of the arrays, $65\,280$ are primitive. Each of the $255$ nonzero
reductions modulo two has $256$ lifts modulo four. Their ordered
triples of ranks over $\mathbb F_2$ have counts $27$ for $(1,1,1)$,
$18$ for each permutation of $(1,2,2)$, and $174$ for $(2,2,2)$,
counting reductions. For every rank-one cut of every such reduction
both second valuations one and capped two occur among its lifts.

For neutral tensors the sharp diameter ratio over all primitive
pairs congruent modulo $2^l$, $l\ge1$, is $1+2^{-l}$ for any
of the three cuts. Indeed the first divisor size is one. If the
second is larger than $2^{-l}$ it is fixed by the residue by the
perturbation argument of Corollary~\ref{c:witt}. Otherwise the
exponentiated local price lies in $[1,1+2^{-l}]$. With $e_{abc}$
the coordinate tensors, the pair $e_{000}$ and
$e_{000}+2^l e_{111}$ attains the ratio at all three cuts.
This proves sharpness for arbitrary lifts, including the ratios
$3/2$ and $5/4$ at lengths one and two.

There is also a graded test at nonzero means. Give the three binary
indices $a,b,c$ degrees $a,-b,0$ respectively, with ordinary
symmetry. Require $a=b$ on the support and require both resulting
blocks to be primitive. There are $12^2=144$ residue arrays
modulo four of this form. At the cut separating the third site,
the two nonzero columns are primitive vectors $x,y$ at degrees
zero and one in the resulting one-dimensional mean coordinate.
Write $s=|\det(x,y)|_2$ and $z=\exp(\beta(1))$. By
Theorem~\ref{t:weighted7} the exponentiated tilted price is
\[
 F_s(z)=\max(1,z)+s\min(1,z).
\]
Indeed the largest weighted entry size is $\max(1,z)$ and the
largest weighted two-row minor size is $sz$, allowing zero.
At the other cuts the two rows have disjoint supports and unit
maxima, giving $1+z$. At the third cut the counts for $s=1$,
$s=1/2$ and $s\le1/4$ are $96,24,24$ respectively. For the
canonical integer lifts with entries $0,1,2,3$, the script checks
all three expressions for $z=2^t$, $-2\le t\le2$ integral.
Specifically it multiplies the degree-$a$ entries by
$2^{\max(0,t)-ta}$, computes the two determinantal ideals over
the integers by gcd and compensates for the common scalar.
All $2\,160$ exact comparisons agree.

For any two such graded lifts congruent modulo $2^l$, the ratio
of tilted values is at most $1+2^{-l}$, by the same determinant
threshold and $\min(1,z)\le\max(1,z)$. Equation~\eqref{eq:dualdist7}
transfers this to every mean. At $q=1/2$ the infimum of
$F_s(z)/\sqrt z$ is $1+s$, since it equals $u+s/u$ with
$u=\max(\sqrt z,1/\sqrt z)\ge1$ and $0\le s\le1$.
Consequently the pair $e_{000}+e_{110}$ and
$e_{000}+e_{110}+2^l e_{111}$ attains the bound at this interior
mean on the third cut.

The recorded enumeration ran on the CPU using the Python standard
library. The optional CuPy kernel in \texttt{witt7.py} checks the
$196\,608$ capped pairs by minors of the original integer lifts.
Its arithmetic was also checked serially in C++ on the CPU. The subsequent CUDA run of
Section~\mbox{27.3~\cite{companion4}} compared the entire output to the CPU bytes.

\section*{Provenance and review}
ChatGPT and Codex assisted
in the mathematical development, literature review, computations,
writing and preparation of the diagrams. Letters and numbers refer to results within this article unless an external citation is given. The numerical tests do not certify the
general proofs. This draft awaits independent mathematical review.

\end{document}